\documentclass[11pt]{article}
\newif\ifapplications
\applicationstrue
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{theorem}[proposition]{Theorem}
\newtheorem{corollary}[proposition]{Corollary}
\usepackage{mathrsfs}
\ifdefined\pdfmapfile\pdfmapfile{+rsfs.map}\fi
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\author{}
\date{}
\hypersetup{pdftitle={Nematic order for three-dimensional continuum hard rods}}
\title{Nematic order for three-dimensional continuum hard rods\\[4pt]
 \large A proposed proof at positive diameter}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We consider hard spherocylinders of central length one and
diameter $\delta$ in three dimensions. The rods translate and
rotate freely. We propose a proof that, for large fixed $\lambda$
and all sufficiently small $\delta>0$, the gas at activity
$\lambda/\delta$ has Gibbs states with a preferred axis.
The main difficulty is to control the accumulated effect of small
changes in this axis over arbitrarily large distances. We first
add a quadratic penalty on finitely many moments of the rod
distribution. The resulting gas permits a comparison with
Onsager's functional by insertion of a single rod. We then
remove the penalty in stages, keeping the diameter fixed.
The key assertion is the uniform iteration in
Proposition~\ref{prop:rg}.\ifapplications\ We also study the stationary states
and the long-wavelength fluctuations of their directors.\fi
\end{abstract}
\setcounter{tocdepth}{1}
\begingroup
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\small\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\section{The model and the claim}\label{sec:pure-intro}

In a nematic phase the rods have a preferred axis even in
the absence of a field. For long thin rods Onsager
\cite{Onsager} explained how exclusion alone can favor this
order. Tilting two nearly parallel rods away from each other
increases the volume that either excludes to the center of
the other. This explains a local preference for alignment.
Why should distant regions agree on an axis when a small
change of direction costs so little?

\subsection{The Gibbs states}

A rod of pose $(x,u)\in\mathbb R^3\times\mathbb{RP}^2$ occupies
\[
    x+[-1/2,1/2]u+\overline B(0,\delta/2),
\]
using either unit representative of $u$. The reference measure
of an axis is normalized area $d\sigma$ on the projective plane,
the pushforward of probability area on the sphere. Configurations
are locally finite, with disjoint rod interiors. For a bounded Borel
set $\Lambda$ and an admissible exterior $\xi$, conditionally on
the rods centered outside $\Lambda$ the law of the remaining
rods is the normalization of
\[
  \sum_{l\ge0}\frac{z^l}{l!}
       \mathbf 1_{\rm hc}((x_i,u_i)_{i\le l},\xi)
                         \prod_{i=1}^l dx_i\,d\sigma(u_i),
              \qquad x_i\in\Lambda .
\]
Here $\mathbf 1_{\rm hc}$ requires disjoint interiors. A Gibbs
state satisfies these conditional equations. With
$Q(u)=uu^{\mathsf T}-I/3$ put
\[
   M(dx)=\sum_i Q(u_i)\delta_{x_i}(dx).
\]
Rotations act simultaneously on space and the axes.

\begin{theorem}\label{thm:pure}
There exists $\lambda_*<\infty$ such that for each fixed
$\lambda>\lambda_*$ there exists $\delta_0(\lambda)>0$ with
the following property. For every $0<\delta<\delta_0(\lambda)$
at $z=\lambda/\delta$, and every line $n$, there is a
translation-invariant Gibbs state $\mu_n$ satisfying
\[
       \delta\,\mathbb E_{\mu_n} M(dx)=a_{\lambda,\delta}Q(n)\,dx,
        \qquad a_{\lambda,\delta}
            =\beta_\lambda+O_\lambda(\delta^{0.53}),\quad
                 \beta_\lambda>0 .
\]
Here $\beta_\lambda$ is the prolate coefficient of the homogeneous
Onsager minimizer in Proposition~\ref{prop:pure-orbit}.
In particular there are uncountably many distinct
translation-ergodic Gibbs states with nonzero mean quadrupole.
\end{theorem}

One consequence concerns the ordinary empirical tensor in a
cube. Average $\mu_n$ at a fixed $n$ over all spatial rotations
with normalized Haar measure to obtain a stationary isotropic
Gibbs state $\mu_{\rm sym}$. For $C_R=[-R/2,R/2)^3$ set
$T_R=\delta M(C_R)/R^3$. Then, for every $R>0$,
\begin{equation}\label{eq:pr-sym}
       \mathbb E_{\mu_{\rm sym}} T_R=0,\qquad
       \mathbb E_{\mu_{\rm sym}}|T_R|^2
                \ge \tfrac23 a_{\lambda,\delta}^2 .
\end{equation}
Indeed conditional on the rotation the mean has squared
Frobenius norm $\tfrac23a_{\lambda,\delta}^2$. Jensen's
inequality gives the result.\ifapplications\ For the limit and the
fluctuations within a phase see Corollary~\ref{cor:pr-window}.\fi

The order of limits matters. We fix the diameter, take the
thermodynamic limit at each strength of an auxiliary field,
and then let the field tend to zero. For a segment of length
$\ell$ and physical diameter $d$, the parameters are
$\delta=d/\ell$ and $z_{\rm phys}=\lambda/(\ell^2d)$.

\subsection{Two scales of the problem}\label{subsec:pr-map}

The approach of Lebowitz, Mazel and Presutti \cite{LMP}
suggests comparing the gas with a variational problem.
For liquid crystals with a Kac interaction see \cite{EG}.
An earlier proposal for a density jump in the hard-rod gas
\cite{pressure} uses a comparison at fixed auxiliary field.
Here we need to follow two modes that cost nothing at zero
momentum. We use no assumption about coexistence.

\paragraph{The cost of a tilt.}
The reference free energy has a homogeneous minimizer
$f_n(u)=F(u\cdot n)$ with just two infinitesimal zero modes.
At wave vector $p$ its Hessian has a simple form. Write $H(0)$
for the homogeneous Hessian and $S_p$ for multiplication by
$\operatorname{sinc}(p\cdot u/2)$. The Hessian on a wave is
\[
     S_p H(0) S_p+(I-S_p^2)M_{1/f_n}.
\]
The infinitesimal tilt $F'(u\cdot n)(u\cdot b)$, $b\perp n$,
lies in the kernel of $H(0)$. Since $S_p-I=O(|p|^2)$, the
first term contributes only at fourth order. The second has leading term
\[
       \frac1{12}\int (p\cdot u)^2
           \frac{[F'(u\cdot n)(u\cdot b)]^2}{f_n(u)}\,d\sigma(u).
\]
It is positive for $b,p\ne0$. The actual iteration needs
a local version of this estimate. For example, around $n=e_3$
the affine tilt $b(x)=(-x_2,x_1,0)$ varies across a patch but
$u\cdot b(x+tu)$ is constant along a rod. Both the local
orientational loss and the line variance can have zero second
variation on this perturbation. A divergence of a smoothed
quadrupole contributes positively on exactly these remaining
modes and integrates to zero on the torus. Proposition
\ref{prop:pure-localgap} gives the nonlinear estimate, and
\eqref{eq:pr-rows} gives the first positive rows with local
reconstruction. This is how the proof uses spatial information
about hard rods in addition to the homogeneous Onsager theory.

\paragraph{From exclusion to a smooth field.}
For $t=u\cdot v$ write
\[
    2|u\times v|=2-\sum_{\ell\ge1}a_\ell t^{2\ell},
         \qquad a_\ell>0,\quad \sum_\ell a_\ell=2.
\]
Take as the observation a spatially averaged rod density weighted
by the finite list of tensors $\sqrt{a_\ell}u^{\otimes 2\ell}$
through degree $2N$, scaled by $\delta$. Each rod contributes
along its entire axis segment. At $j=0$ the quadratic penalty
then compensates the first $N$ negative terms in the excluded
volume. Indeed the leading scaled overlap operator in space
has one segment average on each side of the angular kernel.
For large $N$ and narrow smoothing the sum of this operator and
the added kernel is arbitrarily close in operator norm to the
nonnegative operator with constant angular kernel $2$ and the
same line averages. The true overlap at positive diameter costs
an additional $O(\delta)$ in that norm.

This comparison is useful for a gas with a bounded scaled
activity. A large source could violate that bound. To handle
it we omit, from the observation only, every particle lying
in any exceptionally crowded ball of position and axis space.
Every such ball is crowded by omitted particles alone. We
can sum those particles with the original hard-core weights.
They pay a Poisson upper-tail cost, while the remaining
observation has a uniform bound. This allows the source in the
comparison gas to be capped. The excess source is handled with
its quadratic cost on marked blocks. Section~\ref{sec:pure-delete}
gives the exact equality of partition functions and the local
error estimates for this operation.

For the gas with a bounded source and this added repulsion
the insertion and removal dynamics has a spectral gap,
by a coercivity calculation as in \cite{KKO}. The error in
the equation for the density is controlled by the volumes
of circuits of three and four overlapping rods
(Proposition~\ref{prop:pure-cavity}). These estimates lead
to a local expansion about the orbit of minimizing profiles
(Proposition~\ref{prop:pure-initial}).

\subsection{Removing the penalty}

The key quantity is the log partition function $F_j(X)$
of \eqref{eq:observation}. At constant $X$ the added energy is
\[
     \frac{u_j}2\|\mathsf P_j\mathsf B-X\|_2^2,
\]
where $\mathsf P_j$ is a composition of spatial averages.
At a stationary point of the pressure the mean observation
is $X$ itself. Our aim is to find such points near the
ordered orbit for a sequence $u_j\downarrow0$. Changing the
rods in a fixed box changes the penalty by $O_\delta(u_j)$,
so the limiting state satisfies the original Gibbs equations.

\paragraph{One integration.}
The parameters have to satisfy two opposing requirements. The
penalty per unit physical volume tends to zero, while a coherent
rotation on its own scale should cost increasingly much. On
changing length from $s_j$ to $Ls_j$, take
\[
 u_{j+1}=ru_j,\quad r=(1-\epsilon)L^{-2},\qquad
 \tau=u_j s_j^3,\qquad
 \tau'=(1-\epsilon)L\tau .
\]
Here primed quantities refer to the next scale. One starts at
$\tau_0=s_0^3/\delta\gg1$ with $s_0$ fixed. Take $\epsilon$ small
and summable. Thus $u_j s_j^2$ has a positive limit. The gain
$L$ in $\tau'$ comes from the dimension three.

Write $A$ and $B$ for the next two averaging convolutions at
lengths one and $L$ in units of $s_j$. Then $\mathsf P_j=A\mathsf
P_{j-1}$ and $\mathsf P_{j+1}=B\mathsf P_j$. A centered Gaussian
$Z$ of covariance $\tau^{-1}A^2(I-r B^2)$ satisfies
\[
 e^{F_{j+1}(X)}
   =e^{-\tau r\|X\|_2^2/2}
         \mathbb E\exp\{F_j(Y)+\tau\|Y\|_2^2/2\},
               \qquad Y=rAX+Z ,
\]
now with the norms in units of $s_j$. This identity is exact.
It integrates a positive Gaussian at every step. The issue is
estimating that integral including fields $Y$ that leave the
neighborhood in which a quadratic expansion is accurate.

\paragraph{The stiffness calculation.}
First freeze the local axis and suppose the negative log weight
has just a quadratic part with coefficient $\tau H(p)/2$ on a
Fourier mode of momentum $p$ in the old units. Put
$x(p)=1-\widehat A(p)^2$ and $y(p)=x(Lp)$. For a scalar eigenvalue
$h<1$ of $H(p)$, the corresponding eigenvalue of the new
dimensionless coefficient at momentum $Lp$ obeys
\[
 \frac{h'}{1-h'}
       =\frac{h/(1-h)+x(p)}{r(1-x(p))}-y(p)
\]
near the origin, by completing the square. Suppose $h$ is
$c|p|^2+o(|p|^2)$ along a ray, and $x(p)=c_A|p|^2+O(|p|^4)$.
Then the coefficient of $|Lp|^2$ is
\[
                  \frac{c+\epsilon c_A}{1-\epsilon}.
\]
In dimension three the corresponding singularity
$|p|^{-2}$ in the covariance is integrable at zero. The proof needs a matrix version for all momenta
and perturbations controlled \emph{relative} to the quadratic
form. An absolute error, however small, would dominate the two
rotational eigenvalues near zero.

The iteration builds on \cite{range} and on the work of
Ba{\l}aban and O'Carroll on classical spins \cite{Balaban,BO}.
Three issues occupy most of the argument.
\begin{enumerate}
\item A small absolute error in the quadratic form can overwhelm
the cost of the longest waves. We use rotation invariance of the
bulk response to restore stationarity and the two exact zero
modes at each scale (Section~\ref{sec:rg-jets}).
\item On changing scale, a sum of small local errors could
grow by $L^3$. The cancellation of the first two variations of
their sum gives a gain on slowly varying fields. The part of
the quadratic term invisible on plane waves needs separate
treatment on patches with boundary
(Sections~\ref{subsec:rr-slow} and \ref{subsec:rr-alt}).
\item When a field leaves the neighborhood of the orbit,
the Gaussian weight has to pay both for the excursion and
for the loss of the local expansion. The joint estimate
\eqref{eq:markedmain} is needed here. It applies to an
arbitrary prescribed set of exceptional blocks.
\end{enumerate}
The uniform estimates are gathered in Proposition~\ref{prop:rg}.
The argument for Theorem~\ref{thm:pure} ends in
Section~\ref{sec:pure-conclusion}. It uses neither reflection
positivity nor an inequality between two copies.

\ifapplications
\subsection{Further results}

Sections
\ref{sec:pure-allstates}--\ref{sec:pure-classes} ask which
stationary Gibbs states occur. They first constrain the spatial
mean in each ergodic component, then bound the spectral mass
at small nonzero momentum. The bound on a ball of radius $q$
is $C\delta q$ for the observed field at sufficiently small
$q$. An estimate for local tests under the weakly penalized
law allows comparison with the gas conditioned on a distant
exterior. This comparison gives uniqueness at a specified director.

Sections~\ref{sec:pure-more} and~\ref{sec:pa-finite} transfer the
orbit constraint to the empirical tensor in a periodic box.
Section~\ref{sec:pure-clt} identifies a Gaussian field for
the two slow angular fluctuations and relates its limiting
precision to the tilt integral above. It gives a Gaussian
limit on scale $R^{-1/2}$ for the director estimated from
all particles centered in a cube of side $R$. Section~\ref{sec:pr-direction}
uses the determinant on the nonconstant modes to find the
distribution of axes in a large periodic cube. The last
section returns to the overlap graph of two independent
samples, as a consequence of the angular results.

Appendix~\ref{sec:pr-one} can be read after \eqref{eq:pr-action}.
It gives a separate argument for alignment on boxes of side
$o(\delta^{-1/2})$ and a logarithmic correction to the pressure.
Appendix~\ref{sec:pr-profile} uses the full iteration to extract
the corresponding correction to the one-particle density.

\fi
\paragraph{Notation.}
The scaled activity $\lambda$ is fixed throughout. In the iteration
$\varpi=\rho'/\rho$ denotes the ratio of two successive radii of
regularity. Spatial lengths are physical unless rescaled explicitly.
We use both $d\sigma$ and $d\omega$ for normalized area on the axes.
The measure $d\omega(x,z)$ in the Gaussian integrals instead refers
to position and displacement. In the gas estimates $X$ denotes a
pose, while in the observation formulas it denotes an external
field. In the variational calculation $\beta=\beta_\lambda$ is
the tensor coefficient of the minimizer. In the deletion estimates
we abbreviate the inverse diameter by $\beta$.
The constants in the estimates at fixed $\lambda$ need
not be uniform as this parameter tends to infinity.

\section{The homogeneous Onsager orbit}\label{sec:pure-orbit}

In the limiting Onsager functional take the density in units of
$\delta^{-1}$ and use probability area $d\sigma$ on $\mathbb{RP}^2$.
Write $\mathcal H=L^2(d\sigma)$, $D(u,v)=|u\times v|$,
$(Tf)(u)=\int D(u,v)f(v)\,d\sigma(v)$,
$Q(u)=uu^{\mathsf T}-I/3$ and
$\mathcal Qf=\int Q(u)f(u)\,d\sigma(u)$. Set
\begin{equation}\label{eq:pure-homogeneous}
 \phi_\lambda(s)=s(\log(s/\lambda)-1),\quad
 \Omega_\lambda(f)=\int\phi_\lambda(f)\,d\sigma+\langle f,Tf\rangle,
 \quad m_\lambda=\inf_{f\ge0}\Omega_\lambda(f).
\end{equation}
Here $\phi_\lambda(0)=0$. The kernel with the usual pair factor
$1/2$ is $2D$. We rescale about a principal axis as in
\cite{high,vRM}. A triangular transport and its linearization prove uniqueness
on the limiting plane and identify all zero modes of the Hessian.

\begin{proposition}\label{prop:pure-orbit}
For all sufficiently large $\lambda$ the minimizers form one orbit
\[
 \mathcal O=\{f_n:n\in\mathbb {RP}^2\},\qquad
 f_n(u)=F(u\cdot n),\qquad
 \mathcal Q f_n=\beta Q(n),\quad \beta>0 ,
\]
where $F$ is even, strictly positive and smooth. The common mass
$m=\int f_n\,d\sigma$ is comparable to $\lambda^{1/3}$ and
$\beta/m\to1$. By the Hessian we mean the second variation in bounded
directions, extended by continuity to $\mathcal H$.
The operator $H_n=M_{1/f_n}+2T$, with $M_g$ denoting
multiplication by $g$, is nonnegative. Its kernel is the two-dimensional
tangent space $\mathcal T_n$ of the orbit. On the linear slice
\[
 (I-nn^{\mathsf T})(\mathcal Q h)n=0
\]
one has $\langle h,H_nh\rangle\ge c\int h^2/f_n\,d\sigma$, with
$c>0$ uniform at large $\lambda$. For each fixed such $\lambda$ and
$M\ge\lambda$ there is $c_M>0$ such that
\begin{equation}\label{eq:pure-globalgap}
 G(p):=\Omega_\lambda(p)-m_\lambda
       \ \ge\ c_M\,\operatorname{dist}_{\mathcal H}(p,\mathcal O)^2
             \qquad(0\le p\le M).
\end{equation}
\end{proposition}

\subsection{Concentration and the planar limit}

Clipping at $\lambda$ decreases the entropy strictly wherever
$f>\lambda$, and $D\ge0$. On the box $0\le f\le\lambda$,
weak compactness in $\mathcal H$, convexity and lower semicontinuity
of the entropy, and compactness of $T$ give a minimizer. It satisfies
\begin{equation}\label{eq:pure-EL}
 f=\lambda e^{-2Tf}.
\end{equation}
The right side minimizes the entropy plus the affine tangent to
the interaction. Moving toward it, unless already there, would
lower their sum to first order with a quadratic error. This gives
positivity and smoothness. Indeed $T$ gains one continuous
derivative on bounded functions by dominated convergence, since
$|\nabla_u D|\le1$ off the diagonal. Rotation generators
commute with $T$ on $C^1$ inputs, so \eqref{eq:pure-EL} bootstraps
to every order. See also \cite{Ball}.

Write $p=f/m$ with $m=\int f\,d\sigma$. Since $m\ge\lambda e^{-2m}$,
all minimizing masses diverge with $\lambda$. At its mass, $p$ minimizes
\[
 \int p\log p\,d\sigma+m I(p),\qquad I(p)=\langle p,Tp\rangle
\]
among probability densities. The metric $D(u,v)=
|uu^{\mathsf T}-vv^{\mathsf T}|/\sqrt{2}$ is the sine of the
projective angle. Polar integration gives
$Z(t)=\int e^{-tD(u,n)}d\sigma(u)\asymp t^{-2}$ for $t\ge1$.
The uniform law on an angular ball of radius $1/m$ has objective
at most $2\log m+C$. Choose $n$ minimizing $Tp$. Relative entropy
against $Z(m/2)^{-1}e^{-m D(u,n)/2}$ gives
\[
 \int p\log p\,d\sigma+mI(p)
 \ge -\log Z(m/2)+mI(p)-(m/2)Tp(n)
 \ge 2\log m-C+(m/2)I(p).
\]
Consequently $mTp(n)\le mI(p)\le C$ and
$\int p\log p\,d\sigma=2\log m+O(1)$. Integrating
\eqref{eq:pure-EL} in logarithmic form against $p$ now gives
$\log\lambda=3\log m+O(1)$. The triangle inequality bounds
$|Tp(u)-D(u,n)|$ by $Tp(n)$, so that
\begin{equation}\label{eq:pure-cap}
 p(u)\asymp m^2 e^{-2mD(u,n)}.
\end{equation}
The second moment $\int uu^{\mathsf T}p\,d\sigma$ differs from
$nn^{\mathsf T}$ by at most $\sqrt 2 Tp(n)$. Thus its top eigenvalue
is simple and its top axis $e$ satisfies $D(e,n)\le C/m$, by projecting
the eigenvector equation perpendicular to $n$. Thus
\eqref{eq:pure-cap} holds with the principal axis in place of $n$.

Put $t=\lambda^{1/3}$ and rotate the principal axis to $e_3$.
Use the disk $E_t=\{x\in\mathbb R^2:|x|<\pi t/2\}$ and write
\[
 j_t(x)=\operatorname{sinc}(|x|/t),\quad
 u_t(x)=\big(j_t(x)x/t,\cos(|x|/t)\big),\quad
 q_t(x)=\frac{j_t(x)}{2\pi t^3} f(u_t(x)).
\]
Here $\operatorname{sinc}s=\sin(s)/s$ with value one at zero.
Thus $q_t\,dx$ is the image of $f\,d\sigma/t$, of mass $m/t$.
Extend $q_t$ by zero outside the disk. The moment constraints are
\[
 \int l_t(x)q_t(x)\,dx=0,\qquad
                  l_t(x)=j_t(x)\cos(|x|/t)x.
\]
Set $W_t(x,y)=tD(u_t(x),u_t(y))$. On compact sets this converges to
$W(x-y)=|x-y|$ and everywhere in the two disks it is at most
$|x|+|y|$. The rescaled objective is
\begin{equation}\label{eq:pure-rescale}
 t^{-1}\Omega_\lambda(f)=
 \int_{E_t} q_t\big(\log(2\pi q_t/j_t)-1\big)\,dx
       +\iint_{E_t^2} W_t(x,y)q_t(x)q_t(y)\,dx\,dy.
\end{equation}
By \eqref{eq:pure-cap}, $c e^{-C|x|}\le q_t(x)\le C e^{-c|x|}$
on $E_t$. The logarithms are locally equi-Lipschitz by
\eqref{eq:pure-EL} and the metric inequality.
Every sequence $t\to\infty$ thus has a subsequence converging
locally uniformly and in all polynomial moments to $q>0$ with
$\int xq(x)\,dx=0$. By dominated convergence and comparison
with bounded compactly supported trials in \eqref{eq:pure-rescale},
$q$ minimizes
\[
 \mathcal F(q)=\int q(\log(2\pi q)-1)\,dx
                  +\iint W(x-y)q(x)q(y)\,dx\,dy .
\]
The comparison extends by truncation in position and height to
all densities of finite mass, first moment and entropy. For the
negative part use $s\log s\ge -s|x|-e^{-|x|-1}$. For every such
minimizer the affine tangent argument of \eqref{eq:pure-EL} gives
\begin{equation}\label{eq:pure-plane}
 \log(2\pi q)=-2W*q .
\end{equation}
Indeed the minimum is negative by testing small multiples of
a bounded probability density of compact support. With $a=\int q>0$,
the trial $(2\pi)^{-1}\exp(-2W*q)$ is admissible since
$\big|(W*q)(x)-a|x|\big|\le\int |y|q(y)\,dy$. Thus $q(x)\asymp e^{-2a|x|}$.
The logarithmic gradient and Hessian are bounded and continuous.
Indeed $\nabla W$ is bounded, and the distributional Hessian is the
locally integrable matrix
\[
 D^2W(z)=|z|^{-1}(I-\widehat z\,\widehat z^{\mathsf T}),
                      \qquad \widehat z=z/|z|.
\]
The boundary term in this derivative on a circle shrinking to the
origin tends to zero. The convolution of this Hessian with $q$ is
bounded and continuous by splitting off the integrable singularity.

\subsection{Uniqueness and second variation on the plane}

All planar minimizers have the same mass. For a probability
density $P$ write $q(x)=a^3 P(ax)$. Then
\[
 \mathcal F(q)=a\left(3\log a-1+
        \int P\log(2\pi P)+\iint |x-y|P(x)P(y)\,dx\,dy\right).
\]
At a minimum, $P$ minimizes the sum of the two integrals. With
this common value fixed, the right side is strictly convex in $a$.

Transport one minimizer $q$ to another of the same mass by matching
increasing quantiles, first in $x_1$ and then in the conditional
variable $x_2$ \cite{KR}. Positivity and exponential decay of the
densities and their first derivatives make the map $S$ a triangular
$C^1$ diffeomorphism with positive diagonal derivatives, by implicit
differentiation. Each $S_s=(1-s)I+sS$, $0\le s\le1$, is likewise a
diffeomorphism. Along the pushforwards of $q$ the entropy changes by
$-\int q\log\det DS_s$, convex in $s$ by triangularity.
The two diagonal logarithms at $s=1$ are differences of log
marginal or conditional densities before and after transport.
They are integrable by the exponential bounds and dominate the
intermediate logarithms in absolute value. The interaction is convex
by the triangle inequality, as in \cite{McCann}.

Equality must hold in both convexities. Strict convexity of
$-\log$ gives $S(x)=(x_1+b_1,x_2+h(x_1))$. Equality for the
interaction makes $S(x)-S(y)$ parallel to $x-y$ for almost all
pairs. For $x_1\ne y_1$ the proportionality constant is one,
so $h$ is constant. The centered minimizer is therefore unique
and radial. All centered rescalings converge to it.

\paragraph{The planar kernel.}
For signed $g$ use the squared entropy norm $\int g^2/q$. The Hessian form is
\[
 \mathcal B(g)=\int g^2/q + 2\iint W(x-y)g(x)g(y)\,dx\,dy.
\]
In $h=g/\sqrt q$ coordinates the operator is the identity plus a
Hilbert--Schmidt kernel. It is nonnegative by minimality, first
for bounded perturbations of compact support, then by density.
Scaling $q_s(x)=s^3 q(sx)$ in \eqref{eq:pure-plane} gives
$\log(2\pi q_s)+2W*q_s=3\log s$. Hence $w=3q+x\cdot\nabla q$
has finite entropy norm and satisfies $w/q+2W*w=3$.
Pairing with $w$ shows that every kernel element $g$ satisfies $\int g=0$. Its equation is
\begin{equation}\label{eq:pure-null}
 h_0:=g/q=-2W*g .
\end{equation}
In particular $h_0$ is bounded, by subtracting $W(x)\int g$,
and has a bounded continuous first derivative. The required first
absolute moment of $g$ follows by Cauchy--Schwarz.

Linearize the triangular transport. With first marginals $q_1,g_1$,
solve $-\operatorname{div}(qV)=g$ by
\begin{align*}
 V_1(x_1)&=-q_1(x_1)^{-1}\int_{-\infty}^{x_1}g_1(s)\,ds,\\
 V_2(x)&=-q(x)^{-1}\int_{-\infty}^{x_2}
          \big(g+\partial_1(qV_1)\big)(x_1,s)\,ds.
\end{align*}
Either tail may be used in each formula, since $\int g_1=0$ and
$g_1+\partial_1(q_1V_1)=0$. The field and its first derivatives
grow at most polynomially. Indeed, integrating over $[-1,1]$ for
a lower bound and splitting at $|x_1|$ for an upper bound gives
\[
 c e^{-2a|x_1|}\le q_1\le C(1+|x_1|)e^{-2a|x_1|}.
\]
As $|q_1'|+|q_1''|+|g_1|+|g_1'|\le Cq_1$, this bounds
$V_1,V_1',V_1''$ by polynomials. The integrand for $V_2$ and
its $x_1$ derivative are then bounded by $C(1+|x_1|)^C q(x_1,s)$.
Splitting the tail integral at $|x|$ gives
\[
 \int_{|x_2|}^\infty e^{-2a\sqrt{x_1^2+s^2}}\,ds
           \le C(1+|x|)e^{-2a|x|},
\]
which gives the remaining bounds.

Integration by parts yields
\begin{align}
 \mathcal B(g)
   ={}&\int q\big((\partial_1 V_1)^2+(\partial_2 V_2)^2\big)\,dx
                                                 \notag\\
     &+\iint q(x)q(y)
       (V(x)-V(y))^{\mathsf T}D^2W(x-y)(V(x)-V(y))\,dx\,dy .
                      \label{eq:pure-lineartransport}
\end{align}
Indeed, expanding the square of $\operatorname{div}(qV)/q$ and
integrating the first derivatives gives
\[
 \int g^2/q=\int q\,\operatorname{tr}((DV)^2)
                   -\int q\,V^{\mathsf T}D^2\log q\,V .
\]
For the triangular field the trace reduces to the two diagonal squares.
Use $D^2\log q=-2D^2W*q$ and integrate the interaction twice,
once in each variable, to obtain the cross term in
\eqref{eq:pure-lineartransport}. These calculations first apply to
compact smooth fields with the full trace. Cut off $V$ on expanding balls and mollify
on compact supports. The polynomial bounds and exponential tails
give convergence of the weighted first derivatives and of the
divergences in entropy norm. The nonlocal Hessian term is continuous
in $L^2(q)$ for the fields because
$\sup_x\int |x-y|^{-1}q(y)\,dy<\infty$.

Both terms in \eqref{eq:pure-lineartransport} are nonnegative.
If they vanish, $V_1$ is constant and $V_2$ depends only on $x_1$.
Again $V(x)-V(y)$ is parallel to $x-y$ almost everywhere, so $V_2$
is constant. Thus $g=-b\cdot\nabla q$, and conversely these
translations lie in the kernel by \eqref{eq:pure-plane}. Since
$\int xg=ab$, the form has a strictly positive gap on the closed
slice $\int xg=0$. Indeed its compression in the $h$ coordinates
is the identity plus a compact operator, and any zero of the form
would belong to the original kernel by nonnegativity.

\subsection{Transfer to the sphere}

Rotate any two minimizers at the same $\lambda$ to principal axis
$e_3$ and use the common chart of \eqref{eq:pure-rescale}. Their
rescaled densities and every convex interpolation $q_{t,s}$ between
them converge locally uniformly to $q$, with the same exponential
majorant. In the entropy coordinates of the interpolated Hessian the
kernel of the perturbation of the identity is
\[
 2\sqrt{q_{t,s}(x)}\,W_t(x,y)\sqrt{q_{t,s}(y)}
\]
extended by zero outside $E_t^2$. This converges in Hilbert--Schmidt
norm to its planar counterpart uniformly in $s$, by domination.
The two constraint vectors $l_{t,i}\sqrt{q_{t,s}}$ converge in
$L^2$ to $x_i\sqrt q$. Their limiting Gram matrix is invertible,
so the corresponding orthogonal projections converge in operator
norm. Every unit vector in the disk slice, extended by zero, is
therefore $o(1)$ from the planar slice. This proves a uniform
gap along the whole segment for sufficiently large $\lambda$.
For a variation $h$ at $f$, the squared entropy norm in chart
units is $t^{-1}\int h^2/f\,d\sigma$, with the same prefactor
as in \eqref{eq:pure-rescale}.

The endpoint difference is centered and both endpoint derivatives
vanish by \eqref{eq:pure-EL}. Strict convexity on the segment
forces equality. Rotations fixing the principal line now yield
$f_n(u)=F(u\cdot n)$ with $F$ even. At the poles a smooth radial
function of transverse coordinates is smooth in the squared radius
$1-(u\cdot n)^2$, by the even Taylor expansion along a diameter.
Thus $F$ is smooth up to the endpoints.

By symmetry $\mathcal Qf_n=\beta Q(n)$ with $\beta$ the difference
of the principal and transverse eigenvalues. Concentration gives
$\beta/m\to1$. Differentiating the moment and \eqref{eq:pure-EL}
along a tilt $b\perp n$ gives, for $\tau_{n,b}(u)=F'(u\cdot n)(u\cdot b)$,
\[
 (\mathcal Q\tau_{n,b})n=\beta b,\qquad H_n\tau_{n,b}=0 .
\]
These tilts thus complement the centered slice. The slice bound
proves the kernel assertion and gives a positive gap also on
$\mathcal T_n^\perp$ at fixed $\lambda$, since subtracting a tilt
there can only increase the ordinary norm.

For \eqref{eq:pure-globalgap}, any minimizing sequence in $[0,M]$
converges in distance to the orbit. Indeed weak subsequential limits
minimize by compactness of the interaction, and uniform convexity
of the entropy on $[0,M]$ then gives strong convergence. If the
estimate fails, take such a sequence $p_i$ and rotate a nearest
orbit point to $f=f_{e_3}$. Set
$h_i=(p_i-f)/\|p_i-f\|_2$. These unit vectors are orthogonal to
$\mathcal T_{e_3}$ by nearest-point stationarity. Pass to a
subsequence with $p_i\to f$ almost everywhere and $h_i\rightharpoonup h$.
The pointwise coefficients
\[
 b_i=\frac{2(\phi_\lambda(p_i)-\phi_\lambda(f)
                    -\phi_\lambda'(f)(p_i-f))}{(p_i-f)^2}
\]
are defined by continuity at equality. They lie between $1/M$
and a fixed constant since $f$ is bounded away from zero, and
$b_i\to 1/f$ almost everywhere. By writing $h_i=h+(h_i-h)$ and
using $b_i h\to h/f$ in $\mathcal H$ one obtains
\[
 \liminf_i\frac{2G(p_i)}{\|p_i-f\|_2^2}
 \ge \langle h,H_{e_3}h\rangle+M^{-1}(1-\|h\|_2^2)>0 .
\]
This contradiction proves \eqref{eq:pure-globalgap}. For $p$ exceeding
the cap one can first clip at $M$, retaining the entire entropy
decrease as a lower bound on the energy decrease.

\section{A local form of the spatial Onsager gap}\label{sec:pure-local}
Let $I=[-1/2,1/2]$ and let $L$ be the segment average
\[
 p(x,u)=(Lr)(x,u)=\int_I r(x+tu,u)\,dt,\qquad
 e(x,t,u)=r(x+tu,u)-p(x,u).
\]
Choose either representative of $u$, reversing $t$ if the sign
changes. We can equivalently lift to the sphere with probability
area. On a torus the spatial Onsager functional is
\[
 \mathcal F_\lambda(r)=
   \int \phi_\lambda(r(x,u))\,d\sigma(u)\,dx
      +\int\langle p(x),Tp(x)\rangle\,dx .
\]
Indeed the normal prism over the parallelogram $su-tv$, $s,t\in I$,
has volume element $2\delta D(u,v)\,ds\,dt$, with edge and vertex
remainder $O(\delta^2)$ uniformly in the axes. Divide by $\delta$,
include the pair factor $1/2$ and use the common crossing position
\cite{cross}.

For a fixed cap $0\le r\le M$ define
\begin{align}
 J(x)&=\int\left[\int_I\phi_\lambda(r(x+tu,u))\,dt-
                         \phi_\lambda(p(x,u))\right]d\sigma(u),
                      \notag\\
 J(x)&\ge (2M)^{-1}\int\!\!\int_I |e(x,t,u)|^2\,dt\,d\sigma(u),
                      \label{eq:pure-Jensen}\\
 \mathcal F_\lambda(r)-m_\lambda|\Lambda|
       &=\int_\Lambda [J(x)+G(p(x))]\,dx. \notag
\end{align}
The inequality follows from convexity of
$\phi_\lambda(s)-s^2/(2M)$, also at zero. The identity follows by
translation. Both losses vanish at a constant minimizing profile.

The two losses alone miss an infinitesimal twist. At $n=e_3$,
\[
 h(x,u)=F'(u_3)(x_1u_2-x_2u_1)
\]
is constant along lines of direction $u$ and tangent at every
$x$. Both second variations vanish on a patch although the
director changes across it. We add a divergence that integrates
to zero on a torus and is positive on these twists. For the role
of boundary terms in hard-rod nematics see \cite{RF}.

Fix a ball $U$ of radius $R_0>0$ centered at zero. Write $\mathop{\mathrm{av}}_U$
for its normalized average. Let $\zeta$ be a smooth nonnegative radial
function supported strictly inside $U$, of integral one. Define
\[
 q=\zeta*\mathcal Qp,\qquad
 \mathcal N(q)=\sum_{i,j,k=1}^3
    \big(\partial_i q_{ik}\,\partial_j q_{jk}
                -\partial_j q_{ik}\,\partial_i q_{jk}\big).
\]
The integral of $\mathcal N$ on a torus is zero by integration by
parts and commutation of mixed derivatives. Set
\begin{align*}
 \ell_x(r)&=\mathop{\mathrm{av}}_U[J(x+y)+G(p(x+y))]\,dy,\\
 \Delta_x^2(p)&=\inf_n\mathop{\mathrm{av}}_U
                      \|p(x+y)-f_n\|_{\mathcal H}^2\,dy .
\end{align*}
All local statements below apply also on a single patch whenever
the fields are available on its required enlargement.

\begin{proposition}\label{prop:pure-localgap}
Fix sufficiently large $\lambda$ and $M>\lambda$. There exist
$\epsilon_0,c_0>0$, depending only on these fixed parameters and
$U,\zeta$, for which
\begin{equation}\label{eq:pure-localgap}
 \ell_x(r)+\epsilon_0\mathcal N(q)(x)
       \ \ge\ \tfrac12\ell_x(r)+c_0\Delta_x^2(p)
                     \qquad(0\le r\le M).
\end{equation}
In fact it suffices that $r$ obey the cap along the segments whose
line centers belong to $x+U$.
\end{proposition}

\subsection{Local compactness from segment increments}
We work at $x=0$ and use $y$ for the variable in $U$. For a field
$w=w(y,u)$ define
\[
 \mathcal D_U(w)=\int_U\int\int_{-1/2}^{1/2}
   {\bf1}_{y+s u\in U}|w(y+s u,u)-w(y,u)|^2\,ds\,d\sigma(u)\,dy.
\]
Then
\begin{equation}\label{eq:pure-transport}
 \mathcal D_U(p)\le C\int_U\int\int_I|e(y,t,u)|^2\,dt\,d\sigma(u)\,dy.
\end{equation}
For $t$ with $t,t-s\in I$ use
$p(y+s u,u)-p(y,u)=e(y,t,u)-e(y+s u,t-s,u)$.
The set of such $t$ has length at least $1/2$. Average over it,
square and integrate, using translation on the second term.

\paragraph{Compactness up to the boundary.}
A bounded sequence $w_i$ in $L^2(U;\mathcal H)$ with
$\mathcal D_U(w_i)\to0$ has a strongly convergent subsequence
if for every $\gamma>0$ some finite-rank angular orthogonal
projection $P$ with smooth range satisfies
\begin{equation}\label{eq:pure-angle-tail}
 \limsup_i\|(I-P)w_i\|_{L^2(U;\mathcal H)}<\gamma .
\end{equation}
Pass to a weak limit $w$. The bounded linear difference map
defining $\mathcal D_U$ vanishes on $w$, and $v_i=w_i-w$ satisfies
the same hypotheses by weak convergence. The cross term
\[
 \int_U\int\int_{-1/2}^{1/2}
   {\bf1}_{y+s u\in U} v_i(y,u)v_i(y+s u,u)\,ds\,d\sigma(u)\,dy
\]
tends to zero. Indeed replacing both factors by $Pv_i$ costs
$O(\gamma)$ in the limit superior. For fixed $P$ the new term
is a finite sum of pairings in $L^2(U)$ with kernels bounded
by $C_P|z-y|^{-2}$, by the change of variables $z=y+su$.
They are compact since cutting out $|z-y|<a$ leaves
Hilbert--Schmidt kernels with operator norm error $O_P(a)$ by
Schur's test. Now use weak convergence and let $\gamma\downarrow0$.

Expanding $\mathcal D_U(v_i)$ and using symmetry of the two
endpoints now yields
\[
 \int_U\int b(y,u)|v_i(y,u)|^2\,d\sigma(u)\,dy\to0,\qquad
 b(y,u)=\int_{-1/2}^{1/2}{\bf1}_{y+s u\in U}\,ds .
\]
For $|y|\le R_0/2$, $b$ is uniformly positive. Else, on
$|u\cdot y|\ge a|y|$ it is bounded below by
$\min(1/2,aR_0)$ by directing the segment into the ball.
On the complementary angular band the squared norm of $Pv_i$
is bounded by $C_P a\|v_i\|^2$ after integration, since the
band has angular measure $a$ and $P$ has bounded basis functions.
First choose $P$ for a small $\gamma$, then $a$ small for that
$P$, and finally take the limit in $i$. This gives $v_i\to0$
in the unweighted norm, as required.

We will apply this criterion to multiples of normalized secants
$(f_n-f_{n'})/\|f_n-f_{n'}\|_2$ with $n\ne n'$. The secants are
relatively compact in $\mathcal H$. Indeed the orbit map is
a smooth embedding by its $\mathcal Q$ moment, and at coalescing
endpoints a subsequence converges to a unit tangent by taking
a limit of unit chord directions in a chart. Thus smooth angular
projections approximate the secants uniformly.

\subsection{Rigidity and its linearization}

Suppose $w\in L^2(U;\mathcal H)$ satisfies $\mathcal D_U(w)=0$.
We use two cases.
\begin{enumerate}
\item If $w(y)=f_{n(y)}$ almost everywhere, then $w$ is constant.
\item If $w(y)\in\mathcal T_n$ for a fixed $n$ almost everywhere,
then
\[
 w(y,u)=F'(u\cdot n)\,u\cdot(b+By),\qquad
 b\perp n,\quad B^{\mathsf T}=-B,\quad Bn=0.
\]
\end{enumerate}

First recover interior smoothness. In both cases choose the
smooth angular representatives. Each angular derivative is
bounded by $C\|w(y,\cdot)\|_2$, by compactness of the orbit or
finite dimensionality of the tangent plane. On a fixed interior
subball take a smooth probability density $\chi$ of positive
lengths supported away from zero and below both $1/2$ and the
distance to the boundary. In $\mathcal Q w(y)$ average
$w(y+su,u)$ against $\chi(s)$ on the even lift. This preserves
the moment almost everywhere by $\mathcal D_U(w)=0$, which
includes both signs of $s$. Setting $z=y+su$ gives the integrand
in $dz$
\[
 \frac{\chi(|z-y|)}{4\pi |z-y|^2}
      Q\left(\frac{z-y}{|z-y|}\right)
      w\left(z,\frac{z-y}{|z-y|}\right).
\]
All $y$ derivatives are integrably dominated since $|z-y|$
stays away from zero. Thus $\mathcal Qw$ is smooth. It recovers
$nn^{\mathsf T}$ in the first case, and $b$ in the second by
$\mathcal Q\tau_{n,b}=\beta(bn^{\mathsf T}+nb^{\mathsf T})$.
Both moment images are closed, so the recovered relations
hold everywhere for this version. Taking local lifts gives smooth
$w$. Line invariance implies $u\cdot\nabla_y w(y,u)=0$ everywhere
in the interior by continuity. For a local unit lift $n(y)$
in the first case this says
\[
       F'(u\cdot n(y))\,u^{\mathsf T}(\nabla n(y))u=0 .
\]
Since $F$ is nonconstant the quadratic vanishes on an open set
of directions, hence $\nabla n$ is skew. For $w=\tau_{n,b(y)}$
the same argument makes $\nabla b$ skew. Any such field $v$ is
affine, since differentiating $\partial_i v_j+\partial_j v_i=0$
and taking the cyclic combination gives $2\partial_i\partial_j v_k=0$.
The unit field $n$ is therefore locally constant and its line
constant on $U$. For $b$ the condition $b(y)\perp n$ gives
the stated restrictions.

\subsection{Proof of Proposition~\ref{prop:pure-localgap}}

Subtracting any constant profile before differentiating the convolution
gives $|\mathcal N(q)(0)|\le C\Delta_0^2(p)$. We show there are
$c_1,c_2>0$ such that
\begin{equation}\label{eq:pure-null-claim}
 \ell_0(r)\le c_1\Delta_0^2(p),\quad \Delta_0(p)>0
       \quad\Longrightarrow\quad
 \mathcal N(q)(0)\ge c_2\Delta_0^2(p).
\end{equation}
Consider any sequence with $\alpha_i=\Delta_0(p_i)>0$
and $\ell_0(r_i)/\alpha_i^2\to0$. Let $n_i$ attain the
infimum for $\Delta_0$ and
\[
                 w_i=(p_i-f_{n_i})/\alpha_i .
\]
Then $\mathop{\mathrm{av}}_U\|w_i(y)\|_2^2\,dy=1$ and $\mathcal D_U(w_i)\to0$
by \eqref{eq:pure-Jensen} and \eqref{eq:pure-transport}. By
\eqref{eq:pure-globalgap}, $p_i$ differs by $o(\alpha_i)$ in
$L^2(U;\mathcal H)$ from a measurable orbit-valued field.
One may choose approximate nearest points from a countable
dense subset with error at most $\alpha_i/i$ pointwise.
Thus $w_i$ differs by $o(1)$ from a field of multiples of the
normalized secants, whose scalar multipliers are bounded in
$L^2(U)$. This gives \eqref{eq:pure-angle-tail}. After extraction
$w_i\to w$ strongly, $n_i\to n$ and $\alpha_i\to\alpha\ge0$,
using the uniform cap. We have $\mathcal D_U(w)=0$ and the
averaged squared norm of $w$ is one.

If $\alpha>0$, the limit $f_n+\alpha w$ is orbit-valued and
line invariant. The first rigidity statement makes it constant,
contradicting that its patch distance is $\alpha$.
If $\alpha=0$, then $w(y)\in\mathcal T_n$ almost everywhere.
Indeed pass to almost everywhere convergence in $\mathcal H$ of
both $w_i$ and the orbit-difference approximants. At a point with
nonzero limit their secants tend to a unit tangent, since both
endpoints tend to $f_n$. Also $\int_U w\perp\mathcal T_n$ by
stationarity in the nearest-constant problem for $n_i$.
The second rigidity statement and centering of the ball give
\[
 w(y)=\tau_{n,By},\qquad B^{\mathsf T}=-B,\quad Bn=0,\quad B\ne0 .
\]
The derivative of $q_i$ at zero divided by $\alpha_i$ converges
to the derivative of $\zeta*\mathcal Q w$, since the derivative
of the kernel is a bounded local test. Its entries are
$\beta(B_{ji} n_k+n_j B_{ki})$ for $\partial_i q_{jk}$.
Substitution gives
\[
        \mathcal N(q_i)(0)/\alpha_i^2\ \longrightarrow\
                                  \beta^2 |B|^2 .
\]
In fact the divergence term is zero and the other contraction
is $\beta^2\operatorname{tr}(B^2)$. The norm $|B|$ is bounded
away from zero by the normalization of $w$ and the uniform bound
on the derivative of the orbit map. This proves
\eqref{eq:pure-null-claim} by contradiction.
Choose $\epsilon_0>0$ with $\epsilon_0 C<c_1/4$ in the
absolute bound on $\mathcal N$. If \eqref{eq:pure-null-claim}
applies, retain the positive correction. Otherwise a quarter of
$\ell_0$ pays for any negative correction, with another quarter
remaining for $\Delta_0^2$. When $\Delta_0=0$ the derivative
of the convolution vanishes. This proves \eqref{eq:pure-localgap}.

The spatial minimum on a torus is thus
$m_\lambda|\Lambda|$ and all minimizing profiles in the cap
are constant members of $\mathcal O$. Equality forces the patch
distance to vanish and the line variance to vanish, hence a single
constant angular profile by overlapping the balls and then translating
along the segments. For arbitrary nonnegative profiles one may clip
at $\lambda$ before this comparison, since both the interaction
kernel and the averaging operator are nonnegative.

\subsection{Reserving a full spatial difference}

Let $b_N(u)=(\sqrt{a_j}\,u^{\otimes 2j})_{1\le j\le N}$ in a tensor
space $E$, where $2(1-\sqrt{1-s^2})=\sum_{j\ge1}a_j s^{2j}$.
These coefficients are positive and sum to two. Write
\[
 \mathcal Bp=\int b_N(u)p(u)\,d\sigma(u),\quad
 C_N=\mathcal B^*\mathcal B,\quad
 \bar m=P_0\mathcal B Lr,\quad m_n=\mathcal B f_n ,
\]
with $P_0$ a smooth radial probability convolution supported strictly
inside $U$. The traceless part of the degree-two tensor, divided by
$\sqrt{a_1}$, defines $\mathfrak q:E\to\mathrm{Sym}_0(3)$ with
$\mathfrak q b_N=Q$. Thus $m_n$ is a smooth embedded orbit
$\mathcal M$ with $\mathfrak q m_n=\beta Q(n)$. Denote its
orthogonal normal and tangent projectors by $\Pi_{N,n},\Pi_{T,n}$.

Let $P,Q$ be smooth radial probability convolutions of radii
at most $s_0$, with $Q$ here a spatial operator, distinct from
the single-axis matrix $Q(n)$. Write $K=P_0P$ and $A=QP$.
For any symmetric probability convolution $A$, use $A^2$ for its
convolution square and write
\[
 \partial_A Z(x,z)=\frac{Z(x+z)-Z(x)}{\sqrt2},\qquad
 d_{A,x}(Z)=\int |\partial_A Z(x,z)|^2 A^2(z)\,dz .
\]
In particular $\int d_{A,x}(Z)\,dx=\|Z\|_2^2-\|AZ\|_2^2$.
Take $s_0$ sufficiently small, after $M,U,\zeta,P_0$ and the angular
feature have been fixed. On a torus, for any source $Y_c$ we have
\begin{align}
 &\mathcal F_\lambda(r)-m_\lambda|\Lambda|+\tfrac12\|QP\bar m\|_2^2
                -\langle Y_c,\bar m\rangle+\tfrac12\|Y_c\|_2^2
                                                        \notag\\
 &\hspace{25mm}=\int\left[\mathcal S_x(r)+
                    \tfrac12|Y_c(x)-\bar m(x)|^2\right]dx ,
                      \label{eq:pure-localrep}\\
 &\mathcal S_x(r)=\ell_x(r)+\epsilon_0\mathcal N(q)(x)
                     -\tfrac12 d_{QP,x}(\bar m),\notag\\
 &\mathcal S_x(r)\ge \tfrac12\ell_x(r)+\tfrac12c_0\Delta_x^2(p)
                 +\tfrac12 d_{QP,x}(\bar m)
                  \qquad (0\le r\le M).
                      \label{eq:pure-Sgap}
\end{align}
Indeed if $n$ minimizes the patch distance at $x$, then for
$|v|\le r_0$, with $r_0$ fixed sufficiently small compared to
the margin of the support of $P_0$ inside $U$,
\[
 |\bar m(x+v)-m_n|+|\nabla\bar m(x+v)|
                     \le C_{P_0}\Delta_x(p).
\]
Subtract $f_n$ under the convolution and use Cauchy--Schwarz,
including the derivatives of $P_0$. Taking $4s_0\le r_0$ gives
$d_{QP,x}(\bar m)\le C s_0^2\Delta_x^2(p)$. This and
\eqref{eq:pure-localgap} prove \eqref{eq:pure-Sgap}.

For $Y_c=\chi\,PX$, $0\le\chi\le1$, replacing
$\|Y_c\|_2^2/2$ by $\|X\|_2^2/2$ in \eqref{eq:pure-localrep}
adds half the integral of $d_{P,x}(X)+|PX|^2-|Y_c|^2$. These
two terms give pointwise control,
\[
 |PX(x)-X(x)|^2\le C_P d_{P,x}(X),\qquad
 |PX-Y_c|^2\le |PX|^2-|Y_c|^2 .
\]
For the first use Cauchy--Schwarz with weight $P^2(z)$, assuming
$P$ strictly positive inside its support ball. Its convolution
square $P^2$ is then bounded below on the support of $P$.

Define on a capped patch
\[
 W(x)=d_{P,x}(X)+|PX(x)|^2-|Y_c(x)|^2
                       + |Y_c(x)-\bar m(x)|^2+\mathcal S_x(r).
\]
Let $V$ be any subset of the ball of radius $r_0$ about $x$.
With the same $n$ minimizing the patch distance at $x$ one has
\begin{equation}\label{eq:pure-match}
 \int_V|X-m_n|^2
   \le C\int_V\left[d_{P,y}(X)+|PX|^2-|Y_c|^2
       +|Y_c-\bar m|^2\right]dy+C|V|\mathcal S_x(r).
\end{equation}
Only the patch at $x$ needs to obey the cap here. If the cap
holds on all patches centered in a cube $i$ of side $b$, then
\begin{equation}\label{eq:pure-matchcube}
 \inf_n\int_i |X-m_n|^2
       \le C(1+b)^2\int_i W(x)\,dx .
\end{equation}
For $b\ge r_0/10$ partition $i$ into equal cubes of side between
$r_0/20$ and $r_0/10$. In each choose a point where $\mathcal S$
is at most twice its cube average. Use \eqref{eq:pure-match}
with the associated $m_n$ on that cube and its face neighbors.
By bounded overlap, the total approximation error and the sum
of squared neighbor differences of the constants times the small
cube volume are bounded by $C\int_i W$. The variance about their
mean is at most $C(1+b)^2$ times the latter sum, by telescoping
one coordinate at a time and applying conditional variance.
Replacing the mean by its nearest orbit point at most doubles
that variance. For a smaller cube average \eqref{eq:pure-match}
with $V=i$ over $x\in i$.

\subsection{The square root of the localized Hessian}

We use variations coming from one profile so that
\eqref{eq:pure-transport} applies. At $x=0$ let $\mathcal V$
be the closure of
\[
 (v,w)=\big((Lh)(y,u),h(y+tu,u)-(Lh)(y,u)\big),\qquad y\in U ,
\]
for bounded $h$ on the enlargement by half a segment, with norm
\[
 \|(v,w)\|_{\mathcal V}^2
       =\mathop{\mathrm{av}}_U\left(
          \|v(y)\|_{\mathcal H}^2+
                \int_I\|w(y,t)\|_{\mathcal H}^2\,dt\right)dy .
\]
This space is independent of $n$. Let $\mathcal Z_n$
be its subspace of constant tangents $(\tau_{n,b},0)$, and
$\mathcal P_n$ the orthogonal projection onto $\mathcal Z_n$.
On $\mathcal V$ define a bounded symmetric operator $\mathcal A_n$
by its quadratic form
\begin{align}
 \langle(v,w),\mathcal A_n(v,w)\rangle
   &=\mathop{\mathrm{av}}_U\left[
       \langle v,H_n v\rangle+
             \int_I\int\frac{w^2}{f_n}\,d\sigma\,dt\right]dy
                  \notag\\
   &\quad+2\epsilon_0\mathcal N(\zeta*\mathcal Qv)(0)
                 -d_{QP,0}(P_0\mathcal Bv).
                       \label{eq:pure-patch-H}
\end{align}
All convolutions on the last line see only $U$. This form is
precisely the second derivative of $\mathcal S_0(f_n+t h)$
at zero on bounded directions. In computing the entropy terms
use that the segment average of $w$ vanishes. There are constants
$c,C>0$ such that
\begin{equation}\label{eq:pure-patch-low}
     c(I-\mathcal P_n)\le \mathcal A_n\le C(I-\mathcal P_n) .
\end{equation}
In fact the upper bound follows by boundedness and annihilation
of $\mathcal Z_n$. For the lower bound apply
\eqref{eq:pure-Sgap} and \eqref{eq:pure-Jensen} to $f_n+t h$,
which lies inside the cap for sufficiently small $|t|$.
The term $\Delta_0^2(f_n+t v)/t^2$ tends to
$\inf_b\mathop{\mathrm{av}}_U\|v(y)-\tau_{n,b}\|_2^2\,dy$.
This follows by comparison with the point $f_n$ to localize every
minimizing orbit point at distance $O(|t|)$, then expanding in
a smooth chart with injective differential. Density now proves the
bound on $\mathcal V$.

The square root and a left inverse on the complement are
\begin{equation}\label{eq:pure-patch-root}
 \mathcal R_n=(\mathcal A_n+\mathcal P_n)^{1/2}(I-\mathcal P_n),
 \qquad \mathcal J_n=(\mathcal A_n+\mathcal P_n)^{-1/2}.
\end{equation}
They satisfy $\mathcal R_n^*\mathcal R_n=\mathcal A_n$ and
$\mathcal J_n\mathcal R_n=I-\mathcal P_n$. In particular any
bounded patch functional $D$ vanishing on $\mathcal Z_n$ is
reconstructed by $D\mathcal J_n$ acting on the square row.
For example one recovers $\Pi_{N,n}(P_0\mathcal Bv)(0)$ this way.

The operators in \eqref{eq:pure-patch-root} have bounded derivatives
of all fixed orders in smooth axis charts. This follows by Gram
inversion for $\mathcal P_n$ and smoothness and positivity of $f_n$
in \eqref{eq:pure-patch-H}. For the powers use the binomial series
after dividing $\mathcal A_n+\mathcal P_n$ by a large scalar.
By \eqref{eq:pure-patch-low} the distance to the identity is then
uniformly less than one, and each derivative costs only a polynomial
in the summation index. Translation gives the row at any $x$.
The form and powers respect the inversion $(y,t)\mapsto(-y,-t)$
and joint rotations in position and axis on the even lift.

\subsection{Spatial stiffness of the unpinned minimizer}

Put
$S_k(u)=\operatorname{sinc}(k\cdot u/2)$ with
$\operatorname{sinc}(t)=\sin(t)/t$ and value one at zero. With
$S_k$ also denoting multiplication, the Hessian at $f_n$ has
symbol
\[
 H_n(k)=M_{1/f_n}+2S_k T S_k
               = S_k H_n S_k + (I-S_k^2)M_{1/f_n}.
\]
Let $\mathsf P_n$ be the angular orthogonal projection onto
$\mathcal T_n$. Uniformly in $k\in\mathbb R^3$ and $n$,
\begin{equation}\label{eq:pure-wave}
    c\,[I-\mathsf P_n+\min\{|k|^2,1\}\mathsf P_n]
      \le H_n(k)
      \le C\,[I-\mathsf P_n+\min\{|k|^2,1\}\mathsf P_n].
\end{equation}
For the upper bound use $\|I-S_k\|\le C\min\{|k|^2,1\}$
and $H_n\mathsf P_n=0$. For the lower bound apply
\eqref{eq:pure-patch-low} to the plane wave $h=e^{ik\cdot x}g(u)$,
adding the real and imaginary quadratic forms. The null correction
cancels as the two contractions of $k_i k_j$ are identical,
and the subtracted difference is nonnegative. Writing
$\gamma(k)=\mathop{\mathrm{av}}_U e^{ik\cdot y}\,dy$ gives
\begin{align*}
 \langle g,H_n(k)g\rangle
 &\ge c\left[\|(I-S_k^2)^{1/2}g\|_2^2+
      \|(I-\mathsf P_n)S_k g\|_2^2
       +(1-|\gamma(k)|^2)\|\mathsf P_n S_k g\|_2^2\right].
\end{align*}
Here $1-|\gamma(k)|^2\ge c\min\{|k|^2,1\}$ by the nondegenerate
covariance of the ball, strict inequality away from zero and
decay at infinity. Also $(1-S_k)^2\le C(1-S_k^2)$ pointwise,
since the sinc function is separated from $-1$ in the
sense $\inf\operatorname{sinc}>-1$. These prove \eqref{eq:pure-wave}.
The same reasoning using \eqref{eq:pure-localgap} at the
nonlinear level gives, with orthonormal torus Fourier coefficients,
\[
 \mathcal F_\lambda(r)-m_\lambda|\Lambda|
    \ge c\sum_k\min\{|k|^2,1\}\|\widehat r(k,\cdot)\|_2^2
                  \qquad(0\le r\le M).
\]
Indeed the segment variance supplies $1-S_k^2$, while $\Delta_x^2$
bounds the patch variance of $p$ around its unrestricted average,
supplying $(1-|\gamma(k)|^2)S_k^2$.

For small $k$ the normal block of $H_n(k)$ stays boundedly
invertible by \eqref{eq:pure-wave}, and the off-diagonal blocks
are $O(|k|^2)$. Minimizing over the normal component at tangent
$\tau=\tau_{n,b}$ therefore gives
\[
 \inf_{g\perp\mathcal T_n}\langle \tau+g,H_n(k)(\tau+g)\rangle
   =\frac1{12}\int(k\cdot u)^2\frac{\tau(u)^2}{f_n(u)}\,d\sigma(u)
       +O(|k|^4|b|^2).
\]
Here the term from $S_k H_n S_k$ on tangents is $O(|k|^4)$.
The leading integral is strictly positive for nonzero $b,k$.
For $k\perp n$ of fixed length the coefficient when $k$ is parallel
to $b$ is three times that for $k\perp b$, by the azimuthal
averages of $\cos^4\theta$ and $\cos^2\theta\sin^2\theta$.

\section{The stabilized gas with hard exclusion}
\label{sec:pure-audit}

An inserted rod may exclude many neighbors on average. We shall
bound the error in its log insertion probability by the cost of
closing a triangle or a four-cycle of overlaps. The estimate uses
a spectral gap that survives arbitrary deletions of poses.

Write $X=(x,u)$, $dX=dx\,d\omega(u)$ and
\[
 Lh(x,u)=\int_{-1/2}^{1/2}h(x+tu,u)\,dt,\qquad B(u,v)=2|u\times v|.
\]
Let $H_\delta$ indicate hard overlap. To compensate the negative
part of the angular interaction take
\[
 C_N(u,v)=\sum_{n=1}^N a_n(u\cdot v)^{2n},\qquad
 2(1-\sqrt{1-t^2})=\sum_{n\ge1}a_n t^{2n}.
\]
The coefficients are positive and sum to two. Thus $C_N$ is
pointwise nonnegative and, by the tensor power representation,
positive semidefinite. With $K,Q$ smooth radial probability
convolutions of radii at most $s$, put
\[
 T=LK^2Q^2 C_N L,\qquad
 \mathsf F=LBL+T,\qquad
 f_\delta=1-e^{-\Phi_\delta},\qquad \mathsf F_\delta=f_\delta/\delta .
\]
Angular kernels act at fixed position. The pair energy $\Phi_\delta$
is infinite on overlap and $\delta T(X,Y)$ elsewhere. We use the
same symbols for kernels and operators.

The activity is $a_X/\delta$, with $0\le a_X\le M$ for fixed finite
$M>0$. It includes all factors due to frozen particles and any
diagonal factor $\exp(-\delta T(X,X)/2)$ of the quadratic penalty.
Zeros of $a$ implement deletions. Choose $N$ large and $s$ small
at fixed $M$, then $\delta$ small at fixed kernels. Allow a margin
for perturbations up to $2M$. We work uniformly on bounded domains
extended by zero and on tori large compared with the interaction range.

\subsection{The pair operator and two short loops}
\label{subsec:pure-loops}

For the constant angular kernel $\mathbf 1_{\rm ang}(u,v)=1$ we have
\begin{align}
 \|\mathsf F_\delta-\mathsf F\|_{2\to2}
   &\le C_{K,Q}\delta,\qquad
 \|\mathsf F-2L\mathbf 1_{\rm ang}L\|_{2\to2}
   \le C\Big(s+\sum_{n>N}a_n\Big),\label{eq:pure-op}\\
 \sup_X\int f_\delta(X,Y)\,dY&\le C\delta,\qquad
 \sup_X f_\delta^3(X,X)\le C\delta^3\log(e/\delta),\qquad
 \sup_X f_\delta^4(X,X)\le C\delta^4 .
 \label{eq:pure-loops}
\end{align}
The powers denote operator products. In particular we may arrange
$\mathsf F,\mathsf F_\delta\ge-I/(8M)$ on every compression.
Both squares map $L^2$ into $L^\infty$ uniformly, although $LBL$
itself integrates against a singular measure.

Indeed, the excluded displacement body is the $\delta$-neighborhood
of $[-1/2,1/2]u+[-1/2,1/2]v$. Apart from the normal prism
$P_\delta$ of thickness $2\delta$, it lies in $\delta$-tubes about
the four edges, of total volume $O(\delta^2)$ even in the
degenerate case. For the unit normal $n(u,v)$ and
$S_p(u)=\operatorname{sinc}(p\cdot u/2)$,
\[
 \widehat P_\delta(p;u,v)=\delta B(u,v)S_p(u)S_p(v)
                  \operatorname{sinc}(\delta p\cdot n(u,v)).
\]
Parallel pairs have zero prism volume. The multiplier of $LBL$
omits $\delta$ and the last sinc. Since
$\int S_p(v)^2\,d\omega(v)\le C/(1+|p|)$, the angular
Hilbert--Schmidt norm of the difference between
$\widehat P_\delta/\delta$ and this multiplier is at most
\[
 C\min(1,\delta^2|p|^2)/(1+|p|)\le C\delta .
\]
Removing $K^2Q^2$ from $T$ costs $Cs$ by the same calculation
with the second moments of the convolutions. The remaining
angular error is bounded by the coefficient tail.
Both $H_\delta-P_\delta$ and $f_\delta-H_\delta-\delta T$
have absolute row integrals $O_{K,Q}(\delta^2)$, the latter by
boundedness and finite range of $T$. Schur's test gives
\eqref{eq:pure-op} and the row bound follows as well.

For the triangle use $f_\delta\le H_\delta+\delta T$.
A soft edge costs $O(\delta)$ in supremum and the other two
cost $O(\delta^2)$ together in row integrals. A hard remainder
costs $O(\delta^2)$ in row integral, so we need only retain one
more edge in that case. For three prisms write $y-x,z-x$ in
longitudinal coordinates with normal errors of size at most
$\delta$. For marks $u,v,w$ of $X,Y,Z$ the last prism forces the
two parameters along $u$ to differ by at most
$3\delta/|u\cdot n(v,w)|$, by projection on $n(v,w)$. The two
prism volumes contribute at most $4\delta^2$. As $n(v,w)$ is
isotropic up to sign, the restriction contributes at most
$C\int_0^1\min(1,\delta/t)\,dt=C\delta\log(e/\delta)$.

For the four-cycle it suffices to bound the row $L^2$ norm of
$f_\delta^2$ by $C\delta^2$. The rows of
$R_\delta=f_\delta-P_\delta$ have $L^2$ norm $O(\delta)$.
Thus $R_\delta f_\delta$ has the required row bound by Schur's
test and $P_\delta R_\delta$ by integration of rows. Finally
\[
 |(\widehat P_\delta(p)^2)(u,v)|
 \le C\delta^2 |S_p(u)S_p(v)|/(1+|p|).
\]
After squaring and integrating over $v$ and the directions of
$p$ the bound is $C\delta^4/(1+|p|)^4$, integrable against
$|p|^2\,d|p|$. Plancherel proves \eqref{eq:pure-loops}.
Omitting the normal sinc and the factors of $\delta$ gives the
same square estimate for $LBL$, hence also for $\mathsf F$
by boundedness and finite range of $T$. The cycle integrals on
large tori lift to Euclidean space. Deletions only decrease the
nonnegative integrals.

\subsection{Spectral gap and locality under deletions}
\label{subsec:pure-gap}

We give the argument using the insertion formula of \cite{NZ}
and the coercivity calculation of \cite{KKO}. For the role of
the negative spectrum of the Mayer operator see also
\cite{GJM,pressure}.

Let $\mu$ denote the gas law. For an admissible configuration
$\eta$ set
\[
 U_X(\eta)=\exp\Big(-\sum_{Y\in\eta}\Phi_\delta(X,Y)\Big),\qquad
 \ell_X=\delta^{-1}a_X U_X,\qquad
 D_X F=F(\eta+X)-F(\eta).
\]
Only admissible insertions enter integrals against $\ell_X$.
For the generator $\mathcal L$ with birth rates $\ell_X$ and
unit death rates, singling out one particle in the grand sum gives
\[
 \mathbb E\sum_{X\in\eta} g(\eta-X,X)
   =\mathbb E\int \ell_X g(\eta,X)\,dX,\qquad
 \mathcal D(F,G):=\mathbb E\int\ell_X D_XF D_XG\,dX
   =\mathbb E[F(-\mathcal L)G].
\]
On functions $v_X(\eta)$ use the measure $\mu(d\eta)\ell_X(\eta)dX$.
Write $\mathcal L^X$ for the generator of the background with
$X$ frozen. Its birth rates are $(1-f_\delta(X,Y))\ell_Y$,
and it is reversible for the indicated measure at fixed $X$.
Subtracting the two generator formulas gives
\begin{equation}\label{eq:pure-commutator}
 D(-\mathcal L)=\mathcal H D,\qquad
 (\mathcal H v)_X=(I-\mathcal L^X)v_X+
          \int f_\delta(X,Y)\ell_Y v_Y\,dY .
\end{equation}
The identity term comes from death of $X$. The integral operator
is symmetric. At each background its quadratic form is at least
\[
 -\frac{\delta}{8M}\int|\ell_X v_X|^2\,dX
      \ge-\tfrac14\int\ell_X |v_X|^2\,dX
\]
by \eqref{eq:pure-op} and $\delta\ell_X\le2M$.
Thus $\mathcal H\ge3I/4$. At fixed volume hard packing bounds
the particle number and the cap bounds total birth rates.
Reversibility then gives bounded generators and bounded $D$, so
the identities extend from bounded functions by density. In
particular
\[
 \|\mathcal L F\|_2^2=\langle DF,\mathcal H DF\rangle
                      \ge\tfrac34\mathcal D(F,F).
\]
Successive deaths reach the empty configuration, so the kernel
consists of constants. The spectral theorem gives
$\operatorname{Var}F\le(4/3)\mathcal D(F,F)$.

Solving $(-\mathcal L)h=G-\mathbb E G$ and applying
\eqref{eq:pure-commutator} gives
$\operatorname{Cov}(F,G)=\langle DF,\mathcal H^{-1}DG\rangle$.
If $DF,DG$ are supported in spatial sets $A,B$, conjugate
$\mathcal H$ by $\exp(m\operatorname{dist}(x,B))$. This commutes
with the frozen generator. On the integral term it costs $O(m)$
in operator norm for $0<m<1$ by finite range, \eqref{eq:pure-loops}
and Schur's test with measure $\ell_X dX$ at each background.
The inverse stays bounded for small fixed $m$, giving
\begin{equation}\label{eq:pure-cov}
 |\operatorname{Cov}(F,G)|\le C e^{-c\operatorname{dist}(A,B)}
                      \mathcal D(F,F)^{1/2}\mathcal D(G,G)^{1/2}.
\end{equation}

For activities differing only on $B$, the laws restricted to $A$
therefore differ in total variation by at most
\begin{equation}\label{eq:pure-TV}
 C\delta^{-1}|A|^{1/2}|B|^{1/2} e^{-c\operatorname{dist}(A,B)} .
\end{equation}
Indeed, along $a_t=(1-t)a_0+t a_1$ the derivative of a test
expectation is its covariance with $N_{g_t}=\sum_{X\in\eta}g_t(X)$,
$g_t=(a_1-a_0)/a_t$, with $0/0=0$. The squared form norms of a
test bounded by one on $A$ and of $N_{g_t}$ are at most $C|A|/\delta$
and $C|B|/(\delta t(1-t))$, respectively. Integrate
\eqref{eq:pure-cov} and use continuity at the endpoints.
For $A$ of bounded diameter, changing one unit cube of $B$ at
a time and summing gives $C\delta^{-1}e^{-c'\operatorname{dist}(A,B)}$
uniformly in volume. Exterior rods affect the induced activities
only in a collar of fixed width.

\subsection{The insertion probability}
\label{subsec:pure-cavity}

The scaled intensity has the version $r_X=a_X\mathbb E U_X$ by
insertion. The random background in $U_X$ omits the frozen factors
already in $a_X$. We differentiate in log activity, replacing $a$
by $a\exp(\sum_i z_i h_i)$ even on its zero set.

\begin{proposition}\label{prop:pure-cavity}
For every pose, including deleted poses,
\begin{equation}\label{eq:pure-cavity}
 \mathbb E U_X=\exp[-(\mathsf F_\delta r)_X+e_X],\qquad
 |e_X|\le C\delta\log(e/\delta).
\end{equation}
If $\|h_i\|_\infty\le1$ and the union of the spatial supports
has volume $V_h$, then for each fixed $k$,
\begin{equation}\label{eq:pure-cavity-der}
 |D^k e_X[h_1,\ldots,h_k]|\le C_k\delta\log(e/\delta)
                     \big((1+V_h)/\delta\big)^{k/2}.
\end{equation}
For arbitrary such unit tests one may replace $1+V_h$ by
$C_k\log^3(e/\delta)$. If activities and test data agree
within distance $R$ of $X$, the corresponding derivatives of
$e_X,r_X,\mathbb E U_X$ differ by at most
$C_k\delta^{-C_k}e^{-c_kR}$.
\end{proposition}

\begin{proof}
Fix $X$, write $f=f_\delta$, and use subscript $t$ for the gas
with activity $a_t(Y)=a_Y(1-t f(X,Y))$, $0\le t\le1$. Put
\[
 A_X=\delta^{-1}\int a_Y f(X,Y)U_Y\,dY,\qquad
 q_t(Y)=\frac{f(X,Y)}{1-t f(X,Y)}\quad(t<1).
\]
The partition ratio at the two endpoints is $\mathbb E U_X$.
The log derivative is $-\mathbb E_t N_{q_t}=-\mathbb E_t A_X$
by insertion. Since $0\le A_X\le C$, this proves
$\mathbb E U_X\ge e^{-C}$ and
\[
 \log\mathbb E U_X=-\int_0^1\mathbb E_t A_X\,dt,\qquad
 \mathbb E_0 A_X=(\mathsf F_\delta r)_X .
\]
Now $\mathcal L_t N_{q_t}=A_X-N_{q_t}$. Hence
$-\partial_t\mathbb E_t A_X=\operatorname{Cov}_t(A_X,N_{q_t})
 =\operatorname{Var}_t A_X+\mathcal D_t(A_X,N_{q_t})$ and
\begin{equation}\label{eq:pure-cavity-id}
 e_X=\int_0^1(1-t)
       [\operatorname{Var}_t A_X+\mathcal D_t(A_X,N_{q_t})]\,dt .
\end{equation}
The two terms see different loops. From
\[
 D_Z A_X=-\delta^{-1}\int a_Y f(X,Y)f(Y,Z)U_Y\,dY
\]
we get $|D_Z A_X|\le(M/\delta)f^2(X,Z)$ and, by the gap for
$a_t$, $\operatorname{Var}_t A_X\le C\delta^{-3}f^4(X,X)$.
In the form the rate cancels the denominator of $q_t$, leaving
\[
 \mathcal D_t(A_X,N_{q_t})=-\delta^{-2}\iint
 a_Y a_Z f(X,Y)f(X,Z)f(Y,Z)\mathbb E_t(U_Y U_Z)\,dY\,dZ .
\]
Its absolute value is at most $C\delta^{-2}f^3(X,X)$.
These uniform estimates justify integration up to $t=1$ and
prove \eqref{eq:pure-cavity} by \eqref{eq:pure-loops}.

For a complex perturbation $a\mapsto ae^h$ with
$\|h\|_\infty\le c\sqrt{\delta/(1+V_h)}$, first use the real law
at $a_t e^{\operatorname{Re}h}$. Under it,
$\operatorname{Var}N_{\operatorname{Im}h}\le
 C\delta^{-1}V_h\|h\|_\infty^2$ by the gap. Centering the phase
and using $\cos x\ge1-x^2/2$ shows that the normalizing factor
$\mathbb E\exp(iN_{\operatorname{Im}h})$ has modulus at least
$1/2$ for small $c$. Thus the complex partition never vanishes
and each normalized expectation is bounded by twice the real
expectation of the absolute value. Formula \eqref{eq:pure-cavity-id}
holds with bilinear variance and the logarithm fixed by integration
along the deletion path. The triangle estimate persists. For the
variance subtract from the complex $A_X$ its mean under the real
law. The real second absolute moment after subtraction is $O(\delta)$
by the same difference bound and Poincar\'e inequality. Domination
then bounds both terms of the complex variance by $C\delta$.
Consequently \eqref{eq:pure-cavity} holds on this complex ball
with a changed constant. Cauchy's formula in the $k$ variables,
each of radius $c\sqrt{\delta/(1+V_h)}/k$, proves
\eqref{eq:pure-cavity-der}.

We record how to localize this argument. An analytic function
bounded by $C$ in a disk and by $\varepsilon$ on its real diameter
is bounded by $\sqrt{C\varepsilon}$ in the concentric quarter
disk. Indeed the harmonic measure of the semicircle in either
half-disk there is at most $4\arctan(1/4)/\pi<1/2$, by mapping
the unit half-disk to a quadrant with $z\mapsto(1+z)/(1-z)$.
Apply the maximum principle to the log modulus.

Compare two data sets truncated outside radius $R+2$ and agreeing
up to radius $R$. Along a real unit direction in each, agreeing
there too, the differences of $\mathbb E U_X,r_X,e_X$ are
$O(\delta^{-1}e^{-cR})$ by \eqref{eq:pure-TV}, finite range
and the lower bound on $\mathbb E U_X$. The quantities are
uniformly bounded on a complex disk of radius
$c'\sqrt{\delta/(1+R)^3}$ by the preceding estimates. The
quarter-disk bound, Cauchy's formula and polarization give a
difference at order $k$ of at most
\[
 C_k\delta^{-1/2}e^{-cR/2}((1+R)^3/\delta)^{k/2}.
\]
For unrestricted data truncate first at $R$ and restore successive
unit shells in each model. The sum gives the asserted locality.
Starting at $R=C'_k\log(e/\delta)$ with $C'_k$ sufficiently
large and using \eqref{eq:pure-cavity-der} on the initial ball
gives the volume-independent estimate.
\end{proof}

\subsection{Connected expansions for insertions and pressure increments}
\label{subsec:pure-peel}

We need decay in the number of cells on which a term depends.
Decay in the diameter of a ball would be too weak. Tile the torus
by cells of side $b$, at most a fixed power of $\log(e/\delta)$
and with $b/\log(e/\delta)\to\infty$. Distances between indices
use the maximum norm with periodic identifications. Thus even
cells meeting at a corner are neighbors.

\paragraph{One integration.}
Write $H_D$ for the cells within distance one of $D$, $S_D$ for
those at distance two, and $P_D=H_D\cup S_D$. Let $\mathcal A$
contain all cell variables of the current test and take
$D\in\mathcal A$. Condition on the variables outside $H_D$ and
on the other active cells in $H_D$. The marginal on $D$, after
integrating the free cells in $H_D$, is denoted by
$\kappa_D^{\mathcal A}$. Only $S_D$ matters among the exterior
arguments, by finite range. Use $\kappa_{D,0}^{\mathcal A}$ for
the same marginal with the random shell $S_D$ empty. Permanent
restrictions, frozen rods and active arguments inside $H_D$
are unchanged. The induced activities differ only in a fixed
boundary collar of $H_D$. Thus \eqref{eq:pure-TV} gives
\begin{equation}\label{eq:pure-peel-tv}
 \|\kappa_D^{\mathcal A}-\kappa_{D,0}^{\mathcal A}\|_{\rm TV}
         \le C\delta^{-1}b^3 e^{-cb}
\end{equation}
uniformly in every compatible choice of fixed variables. We use
the Gibbs formula also for fixed tuples of probability zero.

For complex log-activity perturbations bounded by
$c\delta^2/(1+b)^3$, each kernel is analytic on finite-dimensional
slices and dominated in absolute measure by twice the unperturbed
kernel. Indeed the rods centered in $H_D$ number at most
$C(1+b)^3/\delta^2$ by packing, so the weight ratio and its
normalization stay uniformly close to one. On a fixed smaller
ball the difference of kernels has total variation at most
$e^{-c'b}$. For each test bounded by one apply the quarter-disk
bound above from the real part of the perturbation in the
direction of its imaginary part. Use \eqref{eq:pure-peel-tv}
on the real diameter, then take the supremum over tests.
For example, take the perturbation norm at most one eighth
of the radius above. The disk centered at its real part with
half the original radius stays in the domain and its real
diameter respects the $2M$ activity bound.

\paragraph{Histories.}
Start with $\prod_{i\in\mathcal U}F_i$, a finite product of
bounded factors. Assign each label $i$ a connected set $A_i$
containing its root, arguments and data. Initially
$\mathcal A=\bigcup_i A_i$. Always integrate the least active
cell $D$ in a fixed order. Split the integral into two terms,
updating the active set as follows.
\[
 \begin{array}{c|c}
 \text{kernel}&\text{new active set}\\ \hline
 \kappa_{D,0}^{\mathcal A}&\mathcal A\setminus\{D\}\\
 \kappa_D^{\mathcal A}-\kappa_{D,0}^{\mathcal A}&
        (\mathcal A\setminus\{D\})\cup S_D .
 \end{array}
\]
In both terms record all of $P_D$, enlarged by any fixed
neighborhood used to produce the activity. We keep formal arguments
even if the test happens to be constant in them. The first kernel
can depend on every other active variable in $H_D$. A removed
cell can return through a later shell.

For real data the expectations of the two new tests sum to the
previous expectation by conditioning. Compatible active tuples
suffice at every step. The empty-shell draw respects the fixed
active variables in the halo and cannot conflict directly with
any shell variable, since $b$ exceeds the range. Any remaining
cells can be filled by the empty configuration.

Put $s_*=\sum_i|A_i|$ and $J_*=\sup_D|S_D|$. With $j$ differences
there are at most $s_*+J_*j$ steps, since each removes one
argument and only differences add any. The union $W$ of the
original sets and the records has size at most $C(s_*+j)$.
There are at most $2^{s_*+J_*j+1}$ binary histories of these
lengths. Each ordinary step costs at most two in supremum norm
and each difference at most $e^{-c'b}$. Thus for every fixed
$A>0$ the sum of the absolute values of complete histories,
weighted by $e^{A|W|}$, is bounded by
\begin{equation}\label{eq:pure-peel-bound}
 e^{C_A s_*}\prod_{i\in\mathcal U}\|F_i\|_\infty .
\end{equation}
Histories with at least one difference gain a further $e^{-c''b}$.
The same length bound for unfinished histories forces
$j\to\infty$ with the number of steps. Their residual expectation
therefore tends to zero at real data.

The estimates bound sums of suprema on the smaller complex ball
when the factors are analytic there. The series represents the
expectation near real data by uniqueness of analytic continuation
at fixed volume. Derivatives of order $k$ on unit log-activity
directions cost at most $C_k((1+b)^3/\delta^2)^k$ by Cauchy's
formula. For smooth factors apply this estimate to the kernels
alone with the factors fixed, then use the product rule. At most
$k$ factors need derivative bounds in place of their suprema,
with a polynomial in $1+|\mathcal U|$ for the choices. A smooth
map into log activities uses the ordinary chain rule.

\paragraph{Factorization.}
Join two records or original sets whenever they intersect. Each
component has a connected union, disjoint from the others, and
contains an original set, since every processed cell came from
one or from a preceding record. The subsequence in a component
is exactly a history for its own labels alone. Indeed, any other
active cell in $P_D$ belongs to an original set or an earlier
record meeting $P_D$. Hence removing other components changes
neither the conditioning nor the update. The least active cell
in a component is still processed first there. In particular
the integrations factor over components.

Conversely, complete histories on disjoint unions have a unique
interleaving, obtained by choosing the least active cell globally.
Thus the expectation is the sum of products on disjoint unions
covering all labels. A weight for a nonempty group of labels
and a union $W$ sums their histories with connected intersection
graph and that union. There is no interleaving factor in
\eqref{eq:pure-peel-bound}. We may average the order over independent
continuous priorities on cells. A component uses only the relative
order on its own union, so disjoint components still factor.
This choice respects translations of the mesh and inversion
for covariant assignments.

\paragraph{Simultaneous rare events.}
Write $\beta=\delta^{-1}$. Suppose $l$ factors at distinct root
cells vanish unless, for each of them, one among at most
$\operatorname{poly}(b)$ prescribed balls contains at least
$\beta m$ random rods. Include all possible counting arguments
in each assignment. Each ball has pose measure at most $v$,
meets only a bounded cell neighborhood of its root, and has
$a\le M_{\rm reg}$ throughout. If $m>0$ is fixed and
$m\ge4(e-1)vM_{\rm reg}$, the bound in \eqref{eq:pure-peel-bound}
improves to
\begin{equation}\label{eq:pa-rare}
 \exp(C_A s_*-c\beta m l)\prod_{i\in\mathcal U}\|F_i\|_\infty .
\end{equation}
The derivative estimates persist when the differentiated factors
satisfy the same support condition.

Choose greedily a fixed fraction of the roots with disjoint cell
neighborhoods, then one witnessing ball at each chosen root.
Expand every difference into two signed terms. The absolute
measure of each complex kernel is bounded by twice the real one.
For a fixed choice of signs sample the real kernels in reverse
order. If a cell was processed repeatedly, the original argument
uses its \emph{first} draw in forward processing order. Only this
draw is counted. Conditional on draws already made in reverse
order, the count in the part $B'$ of a witnessing ball in that
cell has exponential moment at parameter one at most
\[
             \exp((e-1)\beta M_{\rm reg}|B'|).
\]
Indeed, repeated insertion in the free halo gas bounds the
factorial moment of order $q$ by $(\beta M_{\rm reg}|B'|)^q$,
also for an empty shell. Iterated conditioning multiplies these
bounds. Markov's inequality gives $e^{-c'\beta m l}$ even after
summing the polynomial choices of witnesses per selected root.
Including signs and domination costs at most $e^{C(s_*+j)}$.
Take the geometric mean with the earlier bound on the same
history to retain half the decay in $bj$ before summing. This
proves \eqref{eq:pa-rare}.

\paragraph{Pressure increments.}
Let $Z[a]$ be the partition function at activity $a/\delta$.
For a cell $D$ and a set $\mathcal B$ of other cells put
$a_t=a(\mathbf 1_{\mathcal B}+t\mathbf1_D)$. Insertion gives
\begin{equation}\label{eq:pure-pressure-root}
 I_D(a;\mathcal B)=\delta\log Z[a_1]-\delta\log Z[a_0]
 =\int_0^1\int_{x\in D}a_X\,\mathbb E_{a_t}U_X\,dX\,dt .
\end{equation}
The integrand extends to $t=0$. Taking $\mathcal B$ to be the
predecessors of $D$ in a total order makes these increments
telescope to $\delta\log Z[a]$. We can average this order over
fresh independent cell priorities. Each term compares the root
priority only to those at cells whose activities it uses.

Apply the history expansion to $U_X$, with the same fixed initial
neighborhood of $D$ for all $X,t$. The history using only empty
shells has a fixed support of bounded size. Its fixed-order
derivatives cost a polynomial in $b,\delta^{-1}$. Group the
remaining histories by connected support $W\ni D$ into terms
$I_D(W)$. For any fixed $A,k,H>0$,
\begin{equation}\label{eq:pure-pressure-tail}
 \sup_i\sum_D\sum_{W\ni i,D}e^{A|W|}\|I_D(W)\|_{C^k}
                      \le C_{A,k,H}\delta^H ,
\end{equation}
where derivatives use unit log-activity directions. The gain
$e^{-c''b}$ absorbs the derivative costs and the volume of $D$.
At size $n$ there are at most $Cn^3$ possible roots relative to
$i$, paid by starting with a larger exponent. The bounds hold
uniformly before averaging, for every predecessor pattern, and
also for increments of $\log Z$ by increasing $H$. In particular
any change of data and directions outside the fixed leading
support changes the increment and its fixed derivatives by
$O(\delta^H)$. Every record that fails to lift consistently from
a torus has size at least a constant times the period in cells.
Smaller terms use the same rules as in space.

Finally, differentiating the two endpoints directly yields
\begin{equation}\label{eq:pure-pressure-first}
 D I_D(a;\mathcal B)[h]=\int h_X(r_X[a_1]-r_X[a_0])\,dX .
\end{equation}
This first derivative needs just the densities. We use this
saving in the comparison of pressures below.

\section{Local comparison with the deterministic pressure}
\label{sec:palt}

We will write the pressure error as a sum of local terms. The
important estimate is on the first derivative of each term.
By differentiating the difference of two pressures at the
endpoints of a cell insertion, we need only compare their
one-particle densities. Each subsequent derivative costs
$\delta^{-1/2}$ up to logarithms.

\subsection{The two pressures}

Keep the notation and the cap of Section~\ref{sec:pure-audit}.
For a nonnegative activity profile $m$ on a large finite torus let
$a=j_\delta m$ with $0\le m,a\le M$. The fixed factor $j_\delta$
is one or $\exp(-\delta T(X,X)/2)$ according to the diagonal
convention. Both choices are rotation invariant in space and
marks and have $\|j_\delta-1\|_\infty\le C\delta$. We compare
$W_\delta(m)=\log Z[a]$ with $\delta^{-1}W_0(m)$, where
\begin{equation}\label{eq:palt-deterministic}
 W_0(m)=\sup_{q\ge0}\left\{
     \int q(1+\log(m/q))\,dX-\tfrac12\langle q,\mathsf Fq\rangle
                \right\}.
\end{equation}
The integrand is zero at $q=0$ and $-\infty$ at $q>0=m$.
Put
\[
 \mathcal E(m)=W_\delta(m)-\delta^{-1}W_0(m),\qquad
 \ell_\delta=\log(e/\delta).
\]
All derivatives $D^s$ are in log activity, on unit sup-norm
directions unless otherwise stated.

Recall two facts. First, $\mathcal S=\mathsf F,\mathsf F_\delta$
have nonnegative kernels, bounded row sums and finite range, with
\begin{equation}\label{eq:palt-operators}
 \mathcal S\ge-\gamma I,\qquad M\gamma<1,\qquad
 \|\mathsf F_\delta-\mathsf F\|_{2\to2}\le C\delta,\qquad
 \|\mathcal S^2\|_{2\to\infty}\le C
\end{equation}
by \eqref{eq:pure-op}--\eqref{eq:pure-loops}. We may compress
to any measurable domain, using kernel domination for the square.
Second, for the scaled intensity $r$ and $p_X=\log\mathbb E U_X$,
Proposition~\ref{prop:pure-cavity} gives
\begin{equation}\label{eq:palt-input}
 r=a e^p,\qquad p=-\mathsf F_\delta r+e,\qquad
 \|D^s e\|_\infty\le C_s\ell_\delta^{C_s}\delta^{1-s/2}.
\end{equation}
In particular $p$ is defined even on the zero set of $m$.

\subsection{A local inverse for measurable profiles}

For any multiplier $0\le d\le M$ write $U_d=I+\mathcal S d$.
For real spatial weights $w$ of sufficiently small Lipschitz
constant we have
\begin{equation}\label{eq:palt-inverse}
 \|e^w U_d^{-1}e^{-w}\|_{p\to p}\le C,\qquad p=2,\infty .
\end{equation}
Indeed
\[
 U_d^{-1}=I-\mathcal S\sqrt d\,
        (I+\sqrt d\,\mathcal S\sqrt d)^{-1}\sqrt d .
\]
The central inverse has $L^2$ norm at most $(1-M\gamma)^{-1}$.
Conjugation changes $U_d$ by $O(\operatorname{Lip}w)$ on $L^2$
by finite range and Schur's test. This proves the weighted $L^2$
bound independently of any lower bound on $d$.

On a unit cube $C$ of output use
\[
 U_d^{-1}=I-\mathcal S d+(\mathcal S d)^2U_d^{-1},\qquad
 |(\mathcal S d)^2v|\le M^2\mathcal S^2|v|.
\]
The square needs only the $L^2$ norm on a fixed enlargement of
$C$ to control the sup norm there on $C$. Apply the $L^2$ bound
to $U_d^{-1}e^{-w}v$ with weight
$w-c\operatorname{dist}(\cdot,C)$, taking $c$ and $\operatorname{Lip}w$
small. On the enlargement its exponential is comparable to $e^w$.
The weighted right hand side has $L^2$ norm at most
$C'\|v\|_{2,\mathrm{ul}}$, where
\[
 \|v\|_{2,\mathrm{ul}}
   =\sup_C\|v\|_{L^2(C\times\mathbb{RP}^2)} .
\]
This follows by summing the decreasing exponential over unit
cubes. It proves both the $L^\infty$ estimate and the weighted
inverse bound in this uniformly local norm.

All these bounds persist for small complex perturbations of
$d$ in sup norm by a Neumann series. Also
$\mathsf F_\delta-\mathsf F$ costs $O(\delta)$ in the uniformly
local $L^2$ norm. Restrict the input to the range enlargement
of each output cube and apply \eqref{eq:palt-operators}.

\paragraph{The optimizer.}
Clipping $q$ at $M$ improves the entropy in \eqref{eq:palt-deterministic}
and cannot increase the interaction. On $[0,M]$ the negative
functional is strongly convex with constant $M^{-1}-\gamma$.
Indeed, subtract $q^2/(2M)$ from the negative entropy integrand
and add it to the interaction. The remaining entropy is convex
and norm lower semicontinuous by Fatou's lemma after a constant
shift, hence weakly lower semicontinuous. The quadratic part
is positive. Weak compactness gives a unique optimizer $r^0$.
It satisfies
\begin{equation}\label{eq:palt-euler}
 p^0=-\mathsf F r^0,\qquad r^0=m e^{p^0},\qquad
 W_0(m)=\int r^0\,dX+\tfrac12\langle r^0,\mathsf F r^0\rangle .
\end{equation}
To see this without differentiating on zero sets, replace the
interaction by its affine tangent at $r^0$. The pointwise
optimizer is $m e^{-\mathsf F r^0}$. If different, moving a
fraction $t$ of the way to it gains at least $ct$ by concavity
for some $c>0$, against an $O(t^2)$ quadratic remainder.

The same proof works in a domain $D$ with bounded nonnegative
exterior density $q_{\rm out}$, which only decreases the effective
activity. On $D$ the equation reads
\[
 p^0+\mathbf1_D\mathsf F(\mathbf1_D m e^{p^0})
       +\mathbf1_D\mathsf F(\mathbf1_{D^c}q_{\rm out})=0 .
\]
The solution is uniformly bounded and analytic in a fixed complex
$L^\infty$ neighborhood of each real pair $(m,q_{\rm out})$ with
the stated bounds. Indeed the derivative in $p^0$ is the compressed
$U_{r^0}$. Subtract the left hand side multiplied by this fixed
inverse from the current iterate. The exponential Taylor estimate
and \eqref{eq:palt-inverse} make this a contraction of ratio at
most $1/2$ in a small fixed ball around the solution. It maps
the ball into itself for sufficiently small changes in the data.
The iterates converge uniformly there. Nearby real solutions
agree with this branch, since subtracting the equations and using
\eqref{eq:palt-inverse} on the divided difference gives Lipschitz
dependence. In particular all fixed derivatives are uniformly
bounded. On the full torus,
\begin{equation}\label{eq:palt-stationary}
 D W_0(m)[h]=\langle h,r^0\rangle,\qquad
 D W_\delta(m)[h]=\delta^{-1}\langle h,r\rangle .
\end{equation}
For the first formula use $D r^0=r^0(h-\mathsf F D r^0)$ in
\eqref{eq:palt-euler}. The second follows by insertion.

\subsection{Comparison of the responses}

For $s=0$ on any torus, and for each fixed $s\ge1$ on tori of
volume at most a fixed power of $\ell_\delta$, we claim
\begin{equation}\label{eq:palt-response}
 \|D^s(p-p^0)\|_{2,\mathrm{ul}}+
 \|D^s(r-r^0)\|_{2,\mathrm{ul}}
 \le C_s\ell_\delta^{C_s}\delta^{1-s/2}.
\end{equation}
This holds for measurable $m$ throughout the cap. When $m$ and
the test directions are uniformly Lipschitz in space, uniformly
in the mark, it holds in sup norm as well.

Put $d=a\int_0^1 e^{p^0+t(p-p^0)}\,dt$. At real data $0\le d\le M$
since $p,p^0\le0$. Subtraction gives
\begin{equation}\label{eq:palt-subtract}
 (I+\mathsf F_\delta d)(p-p^0)
  =e-(\mathsf F_\delta-\mathsf F)r^0
                 -\mathsf F_\delta((a-m)e^{p^0}).
\end{equation}
The right hand side is $O(\delta\ell_\delta)$ in the uniformly
local $L^2$ norm. Apply \eqref{eq:palt-inverse} and use
$r-r^0=d(p-p^0)+(a-m)e^{p^0}$.

For the sup norm use
\begin{equation}\label{eq:palt-lip}
 \|(\mathsf F_\delta-\mathsf F)v\|_\infty
       \le C\delta(\|v\|_\infty+\operatorname{Lip}_x v).
\end{equation}
In the normal prism the spatial arguments differ by at most
$\delta$. The hard remainder, soft Taylor error and missing soft
term on overlap have row integrals $O(\delta)$ after division
by $\delta$. For Lipschitz $m$, compare its translates in the
implicit equation. Translation covariance and the bounded
derivative in additive $m$ directions give a uniform spatial
Lipschitz bound on $r^0$. This argument applies also on the
smaller complex neighborhoods, by uniqueness in the contraction
ball for small translations. Translating all directions and using
the next derivative gives the same conclusion for derivatives
along Lipschitz directions.

For the higher orders we can use the same subtraction on a
complex ball. Let $V$ be the volume and
$R=c\sqrt{\delta/(1+V)}$. For $m\mapsto m e^h$ with
$\|h\|_\infty\le R$, the complex estimate in the proof of
Proposition~\ref{prop:pure-cavity} gives $\|e\|_\infty\le
C\delta\ell_\delta$. It also bounds $\|r\|_\infty$ by domination,
hence $\|p\|_\infty$ by \eqref{eq:palt-input}. Thus $d$ is
analytic and uniformly bounded on this ball. By the Cauchy
estimate on each complex line, $d(h)-d(0)$ costs at most
$C\varepsilon$ in sup norm on the ball of radius $\varepsilon R$
for $0<\varepsilon<1/2$. Fix $\varepsilon$ small enough for the
complex inverse in \eqref{eq:palt-inverse}. The order-zero argument
now gives the same error throughout this smaller ball, in sup norm
when restricted to the stated Lipschitz perturbations. Cauchy's
formula in the $s$ directions, with radii $\varepsilon R/s$, gives
for either applicable norm
\begin{equation}\label{eq:palt-derivative}
 \|D^s(p-p^0)\|+\|D^s(r-r^0)\|
       \le C_s\delta\ell_\delta\big((1+V)/\delta\big)^{s/2}.
\end{equation}
This proves \eqref{eq:palt-response}.

For $V$ at most a fixed power of $\ell_\delta$, it follows that
\begin{align}
 |\mathcal E(m)|&\le C\ell_\delta^C,\notag\\
 |D^s\mathcal E(m)[h_1,\ldots,h_s]|
   &\le C_s\ell_\delta^{C_s}\delta^{-(s-1)/2}
                      \prod_{i=1}^s\|h_i\|_\infty,\qquad 1\le s\le k .
 \label{eq:palt-finite}
\end{align}
Take one derivative by \eqref{eq:palt-stationary} and the others
by \eqref{eq:palt-response}. For the value, integrate along $tm$,
writing $p_t,p_t^0$ for its two responses,
\[
 \mathcal E(m)=\delta^{-1}\int_0^1
      \langle m,j_\delta e^{p_t}-e^{p_t^0}\rangle\,dt .
\]
There is no singularity at zero. This gives a bound $C\ell_\delta$
per unit volume even on arbitrary large tori.

These bounds apply to $m=\chi\lambda e^H$ with any fixed mask
$0\le\chi\le1$ and bounded $H$ in the cap. Composition with a
smooth source $H$ with bounded derivatives through order $k$
preserves the estimates by the chain rule. In particular a fixed
smooth convolution of bounded range takes fields bounded in
$L^2$ on each unit cube to bounded functions, by Cauchy--Schwarz.
This still holds after line averaging, contraction against bounded
mark functions, further probability smoothings and smooth cutoffs
with bounded derivatives.

\subsection{Connected supports for the deterministic response}
\label{subsec:palt-trees}

Use the cells of Section~\ref{subsec:pure-peel}, called blocks
below. The deterministic counterpart of integrating a cell is
solving the equation on its one-block halo. Let $v=e^{p^0}$,
so $0<v\le1$ even at deleted poses. Denote by $S_i(v_{\rm out})$
the value of $v$ on block $i$ obtained by solving on the blocks
of distance at most one from $i$ with prescribed exterior density
$m v_{\rm out}$. Only the shell of distance two enters. Thus
\[
 v_i=S_i((v_j)_{\operatorname{dist}(i,j)=2}),\qquad v_i^*=S_i(0)
\]
defines a local approximation $v_i^*$. Uniformly for
$0\le v_{\rm out}\le1$ and throughout a fixed small complex
neighborhood of these profiles and the real $m$,
\begin{equation}\label{eq:palt-shell}
 \|D_{\rm out} S_i\|_{\infty\to\infty}\le C e^{-cb}.
\end{equation}
Indeed for the halo $D$ the change in boundary data contributes
$-\mathbf1_D\mathsf F(\mathbf1_{D^c}m\dot v_{\rm out})$ to the
linearized equation for $p^0$. This is supported within fixed
distance of $\partial D$, and bounded by $C\|\dot v_{\rm out}\|_\infty$.
Apply \eqref{eq:palt-inverse} with $w$ a small multiple of the
distance to that boundary. The implicit solution stays in the
range of this inverse estimate under the stated perturbations.

Set $w_i=v_i-v_i^*$. Expand in symmetric multilinear coefficients
on the shell,
\[
 w_i=S_i((v_j^*+w_j)_j)-S_i(0)
       =\sum_{d\ge0}U_{i,d}[w,\ldots,w].
\]
Take the activity neighborhood small enough that all $v_j^*$
stay within the allowed complex neighborhood of the real shell
data. Integrating \eqref{eq:palt-shell} from zero to $(v_j^*)_j$
bounds the constant term. Integrating from $(v_j^*)_j$ to a
nearby shell argument and applying Cauchy's estimate and
polarization ($d^d/d!\le e^d$) gives
\begin{equation}\label{eq:palt-tree-small}
 \|U_{i,d}\|\le e^{-cb} C^{d+1},\qquad d\ge0 .
\end{equation}
Each coefficient uses $m$ only within three blocks of $i$,
including the evaluations of $v_j^*$.

Iterating the series gives ordered rooted trees. Each child
chooses a shell block of its parent and contributes in that
block slot of the parent's multilinear form. Labels may repeat.
The union of the three-block neighborhoods is connected and
has size at most $C_0 n$ for $n$ vertices. There are at most
$4^n$ tree shapes by recording the up and down steps of a
traversal, and boundedly many choices per edge. Each term is
bounded by $e^{-cbn}C^{2n}$ since the child counts sum to $n-1$.
For any fixed $A_*>0$ the sum of suprema with weight
$e^{A_*|\mathrm{support}|}$ is therefore at most $Ce^{-c'b}$,
also for fixed-order derivatives on a smaller complex ball.
Absolute convergence allows substitution into the series.
By \eqref{eq:palt-shell} this is a contraction on a small fixed
ball and the actual real solution satisfies
$\|w\|_\infty\le Ce^{-cb}$. Thus the trees sum to that solution.

This gives a local leading term and connected tails for $e^{p^0}$
and $r^0$ on each block, including arbitrary masks. Finite
products on a fixed neighborhood have the same property on
including that neighborhood, as does the pressure density in
\eqref{eq:palt-euler}. Integration over a block costs $b^3$.
We may sum over roots for any block of the support by starting
with a larger exponent, as in \eqref{eq:pure-pressure-tail}.
Since $b/\ell_\delta\to\infty$, the tails are $O(\delta^J)$
for every fixed $J$, even after any fixed power of $\delta^{-1}$.

\subsection{Pressure increments on large tori}
\label{subsec:palt-increments}

Give the blocks independent continuous uniform priorities. Let
$\chi_{i,t}$ equal one on predecessors of $i$, $t$ on $i$ and
zero elsewhere. Put $m_{i,t}=\chi_{i,t}m$ and denote the
responses there by $p_{i,t},p^0_{i,t}$. For any realization,
$\mathcal E(m)=\sum_i E_i(m)$ with
\begin{align}
 E_i(m)&=\mathcal E(m_{i,1})-\mathcal E(m_{i,0}) \notag\\
 &=\delta^{-1}\int_0^1\!dt
    \int_{x\in i}\!dX\,m(X)
        \left(j_\delta(X)e^{p_{i,t}(X)}-e^{p^0_{i,t}(X)}\right).
 \label{eq:palt-increment}
\end{align}
This is \eqref{eq:palt-stationary} with direction $\mathbf1_i/t$,
after cancellation of $t$. The integrand extends continuously
to zero by insertion and the deterministic implicit equation.

The actual pressure increment is $\delta^{-1}I_i$ from
\eqref{eq:pure-pressure-root}. Use the history with empty shells
for its leading term, and $v_i^*$ for the deterministic one.
By \eqref{eq:pure-pressure-tail} and Section~\ref{subsec:palt-trees},
for every fixed $A_*,k,J$ we obtain
\begin{equation}\label{eq:palt-local}
 E_i(m)=E_i^{\rm loc}(m)+\sum_{U\ni i}E_{i,U}^{\rm tail}(m),\qquad
 \sup_l\sum_{i,U:\,l\in U}
       e^{A_* |U|}\|E_{i,U}^{\rm tail}\|_{C^k}\le C_J\delta^J .
\end{equation}
Here $C^k$ includes the value and unscaled derivatives in unit
log-activity directions, uniformly over the cap. The leading
support is a fixed neighborhood of $i$. Each connected support
includes its root and all priorities inspected in constructing
the mask. A source of fixed range can be included by enlarging
each block by boundedly many neighbors and increasing the initial
exponent. The estimate includes both block integration and the
factor $\delta^{-1}$.

To estimate the leading term, lift its whole neighborhood to a
torus of side a sufficiently large fixed multiple of $b$. Copy
the activities, directions and priorities there, putting zero
activity and directions outside and extending the priorities in
any order without ties. Use the same local orders for the kernel
integrations. The leading term is unchanged. This auxiliary torus
has volume polynomial in $\ell_\delta$, so we can apply
\eqref{eq:palt-finite} to the two endpoints in the first line
of \eqref{eq:palt-increment}. Subtracting the tails on the
auxiliary torus gives, uniformly on the leading support,
\begin{equation}\label{eq:palt-main}
 \|E_i^{\rm loc}\|_\infty\le C\ell_\delta^C,\qquad
 \|D^s E_i^{\rm loc}\|_\infty\le
 C_s\ell_\delta^{C_s}\delta^{-(s-1)/2},\qquad 1\le s\le k .
\end{equation}
The saving of $\delta^{1/2}$ comes from taking the first
derivative at the endpoints as in \eqref{eq:pure-pressure-first}.
Using the insertion integral directly would require an extra
response derivative.

Average over priorities, keeping the same notation. Their
restriction to any support has the same law on every lift.
The terms respect block translations and inversion, and all
bounds still hold. We have proved the exact formula
\begin{equation}\label{eq:palt-pressure-final}
 W_\delta(m)=\delta^{-1}W_0(m)
       +\sum_i E_i^{\rm loc}(m)+\sum_{i,U}E_{i,U}^{\rm tail}(m) .
\end{equation}
Any dependence on winding is recorded on a support of size at
least a constant times the period in blocks.

\subsection{Subtracting the homogeneous pressure error}
\label{subsec:palt-homogeneous}

Let $m_n$ be spatially constant activities obtained by rotating
one angular function with its axis $n$. There is a number
$e_{\rm hom}$ independent of $n$ such that for each fixed $J$,
\begin{equation}\label{eq:palt-constant}
 |E_i^{\rm loc}(m_n)-b^3 e_{\rm hom}|\le C_J\delta^J,\qquad
 |b^3 e_{\rm hom}|\le C\ell_\delta^C .
\end{equation}
Indeed the averaged total increment at $i$ equals the pressure
error divided by the number of blocks, by translation invariance.
Take $e_{\rm hom}$ to be the limiting error per unit volume at
fixed $\delta$. The homogeneous deterministic solution is constant
in space by uniqueness and its pressure respects rotations.
For the gas, deleting a collar of volume $V'$ costs at most
$MV'/\delta$ in log partition by repulsiveness and the ideal
gas bound. A collar of interaction width makes free and periodic
boundary conditions equivalent on the remaining interior. Tiling
a large cube by cubes of side $l$ gives an upper bound by removing
cross interactions, and a lower bound by emptying the internal
collars. The uncovered fraction tends to zero for each fixed $l$
even in a rotated outer cube, and the collar fraction is $O(1/l)$.
Thus upper and lower limiting pressures, in any orientations,
differ by at most $C_\delta/l$ for every large $l$. Rotation of
space and marks now proves independence of $n$. The leading term
is identical on all large tori, while \eqref{eq:palt-local}
bounds the omitted tails uniformly. This proves
\eqref{eq:palt-constant}.

Finally let the field on the enlarged leading support lie within
$C\ell_\delta^C\rho$ of a single homogeneous reference tensor in
$L^2$ per unit cube. Assume the source maps this tensor to $m_n$
and has the bounded log-activity derivatives described after
\eqref{eq:palt-finite} on the intervening segment. With $k=16$,
$\rho=O(\delta^{0.48})$ and a factor $\rho$ for each field
direction we have
\begin{equation}\label{eq:palt-final-small}
 \|E_i^{\rm loc}(m)-b^3 e_{\rm hom}\|_{k,\rho}
      \le C\ell_\delta^C\delta^{0.18}+C_J\delta^J .
\end{equation}
Use \eqref{eq:palt-constant} and the first derivative on the
segment for the value. At order $1\le s\le16$, the chain rule
and \eqref{eq:palt-main} give at most
$C\ell_\delta^C\delta^{1/2-0.02s}$. The smallest exponent is
$0.18$. On an arbitrary marked block the cap alone gives a
value bound $C\ell_\delta^C$ after subtraction. The derivative
bounds persist for smooth source cutoffs with bounded derivatives.
Thus only $e_{\rm hom}$ is charged to the entire volume, and
all remaining terms obey the indicated local estimates.

\section{Observations of the hard fluid}\label{sec:rg-observations}

The observation is a bounded local tensor field. We change the length
at which it is averaged by an exact Gaussian identity. The iteration in
Section~\ref{sec:statement} starts from estimates at a single
length. We will obtain the Gibbs state by taking a limit of
finite-volume measures.

\subsection{Tensor space and projective orbit}\label{subsec:rg-orbit}

Let $E$ be a fixed finite-dimensional real Euclidean space of even
tensors, with orthogonal $O(3)$ action $U\mapsto\mathcal U$ and
trivial action of $-I$. Scalar components, multiple copies and invariant
subspaces are allowed. Write $\mathfrak q:E\longrightarrow
\mathrm{Sym}_0(3)$ for an equivariant linear map to the traceless
symmetric matrices, with $Q(n)=nn^{\mathsf T}-I/3$.
Fix a reference line $n_\circ\in\mathbb {RP}^2$, its stabilizer $G_\circ$
in $O(3)$ and the fixed subspace $E_\circ=E^{G_\circ}$. For a coefficient
vector $\mathbf a\in E_\circ$ write
\[
 m_{\mathbf a}(n)=\mathcal U\mathbf a\quad(Un_\circ=n),\qquad
 \mathfrak q m_{\mathbf a}(n)=q(\mathbf a)Q(n).
\]
Indeed two choices of $U$ differ on the right by a stabilizer
element, and $Q(n_\circ)$ spans the stabilizer-fixed subspace of
traceless symmetric matrices. The coefficient $q$ on $E_\circ$
is linear. We work on a fixed compact coefficient set with
$q(\mathbf a)>c>0$, allowing a slightly larger such set when
estimating changes. The map
$n\mapsto m_{\mathbf a}(n)$ is an embedding. For instance, one can use
$m_{\mathbf a}(n)=\int b_N(u)r_n(u)\,d\sigma(u)$ for equivariant
even tensor marks through degree $2N$ and an axially symmetric prolate
density, with $\mathfrak q b_N=Q$. In the hard-rod application this
integral specifies the initial orbit.

Let $\Pi_{T,n}$ and $\Pi_{N,n}$ be the orthogonal tangent and normal
projectors of the orbit at $m_{\mathbf a}(n)$, leaving the coefficient
implicit. They depend smoothly on it and on the axis. Co-rotating tensor
frames on an axis chart make both projectors constant in the axis.
Smooth charts with all required uniform bounds are obtained by rotating
local frames at the reference line. Distances between axis lines are
uniformly comparable to chord distances in the orbit, by applying
$\mathfrak q$ in one direction and smoothness in the other.
In particular
\[
 |\Pi_{N,n}(m_{\mathbf a}(n')-m_{\mathbf a}(n))|
       \le C |m_{\mathbf a}(n')-m_{\mathbf a}(n)|^2.
\]
The metric nearest point is smooth in a uniform tubular neighborhood.
Indeed the equation of orthogonality of a residual to a local tangent
basis has uniformly nonsingular derivative in the axis there, and the
chord estimate excludes any second minimizer outside the chart.

For the centers of local rows use the retraction
\begin{equation}\label{eq:rg-retraction}
 \pi_{\mathbf a}(v)=m_{\mathbf a}(n(v)),\qquad
 n(v)=\text{top eigenline of }\mathfrak q v,\qquad
 P^{\parallel}_{\mathbf a,n}=D\pi_{\mathbf a}(m_{\mathbf a}(n)).
\end{equation}
This retraction and the eigenline have uniformly bounded derivatives
of every fixed order on a smaller tube by the uniform eigenvalue gap.
Its derivative $P^{\parallel}_{\mathbf a,n}$ has tangent image, is the
identity on tangents and is constant in co-rotating frames. It can be
an oblique projector. Thus $I-P^{\parallel}_{\mathbf a,n}$ is bounded by
a constant times the orthogonal normal projection in norm. We reserve
metric nearest points for distances, cutoffs defined by distances, and
the normality of residuals in the reconstruction estimates. In
particular the selector $n(v)$ used in the rows remains the same
when the orbit coefficients change.

\subsection{The source}

The physical measure $d\mu_{\rm phys}$ on a torus is the unnormalized grand canonical
hard-spherocylinder weight, with segment length one, diameter $\delta$,
probability mark measure $d\sigma$ on lines and activity
$z_\delta=\lambda/\delta$ for fixed $\lambda>0$. We retain this
normalization in identities for the log partition and normalize
to probability when taking expectations. Let
$\mathsf C_\delta(\cdot;\omega)$ be a bounded measurable local
$E$-valued observable on admissible configurations, covariant under
translations and simultaneous orthogonal transformations of positions
and marks. Its range is finite and its bound is uniform in $\delta$.
The observable is read using periodic extension on large tori.
Put $\mathsf B=\chi_{\rm src}*\mathsf C_\delta$ for a smooth,
nonnegative compactly supported radial probability density of any
fixed positive width, independent of $\delta$. Fix the initial length $s_0>0$ of the sequence of
averages below. It can be smaller than one and may equal the
width of $\chi_{\rm src}$, as it will in the application.
The hard interaction is the only physical interaction. The following
quadratic weights serve to observe the fluid.

\subsection{The exact recursion}
For $Q_{j-1}$ a radial probability convolution at length $s_j$, set
\[
 \mathsf P_{-1}=I,\quad \mathsf P_j=\mathsf P_{j-1}Q_{j-1},\qquad
 u_0=\delta^{-1},\quad \tau_0=s_0^3/\delta .
\]
The $Q_i$ used as operators are unrelated to the individual tensor
marks. With the $L^2$ pairing on fields in physical units, define
\begin{equation}\label{eq:observation}
 F_j(X)=\log\int\exp\{u_j(X,\mathsf P_{j-1}\mathsf B)
             -u_j\|\mathsf P_j\mathsf B\|^2/2\}\,d\mu_{\rm phys}
       -u_j\|X\|^2/2.
\end{equation}

In a step from $j$ to $j+1$ take $A=Q_{j-1}$ and $B=Q_j$,
dilates of the same smooth radial probability density at lengths
$s_j$ and $Ls_j$. Here $L$ is a positive integer and
$u_{j+1}=r u_j$ with $0<r<1$. Change to coordinates in units $s_j$,
keeping the field values fixed. Thus $u_j$ times a physical
pairing becomes $\tau=u_j s_j^3$ times the rescaled pairing.
We use the Gaussian shift formula \cite{Bog} and
Fredholm determinant identities for trace-class perturbations
of the identity \cite[Ch.~3]{Simon} in the Gaussian calculations
below. A squared convolution denotes composition. In particular $A^2(z)$
is the density of the sum of two independent $A$-displacements
in these units. Set
\[
 (\partial_B f)(x,z)=2^{-1/2}(f(x+Lz)-f(x)),\qquad
 d\omega(x,z)=dx\,A^2(z)\,dz .
\]
Expanding the square gives $\partial_B^*\partial_B=I-B^2$.
On the sum of the tensor field spaces with measures $dx$ and
$d\omega$ define
\[
 T=A[\sqrt{1-r}\ I,\sqrt r\,\partial_B^*],\qquad
 G=TT^*=A^2(I-r B^2).
\]
Take independent white noises on these spaces, together denoted by
$v$, of covariance $\tau^{-1}I$. The smoothing $A$ is
Hilbert--Schmidt on each finite torus. Hence $Tv$ is an $L^2$
field of covariance $G/\tau$. With both arguments expressed
in the same coordinates the recursion is
\begin{equation}\label{eq:RGidentity}
 e^{F_{j+1}(X)}
 =e^{-\tau r\|X\|^2/2}
  \mathbb E_v \exp\{ F_j(Y)+\tau\|Y\|^2/2\},
 \qquad Y=r AX+Tv .
\end{equation}

This is a Hubbard--Stratonovich transformation
\cite{Strat,Hubbard}. The Gaussian Laplace transform in
\eqref{eq:observation} changes
the linear term to $u_{j+1}(X,\mathsf P_j\mathsf B)$ and adds the quadratic
$u_j(\mathsf B,\mathsf P_j^2(I-rB^2)\mathsf B)/2$ in physical units.
This leaves precisely the next penalty. The integrands are nonnegative, and the resulting rod integral
is finite by boundedness of the observable.

\subsection{Local positive squares}
For square-integrable deterministic $v$ the bare quadratic in \eqref{eq:RGidentity} with the white density included is
\[
 \mathscr A(X,v)=r\|X\|^2+\|v\|^2-\|Y\|^2 .
\]
Write $d_A=I-A^2$, $D_A(X)=\langle X,d_A X\rangle$, similarly for $B$, and define $U=T^*T/(1-r)$, $Z=Tv/(1-r)$. Then
\begin{equation}\label{eq:bare-positive}
 \mathscr A(X,v)=r D_A(X)+r(1-r)\|AX-Z\|^2
   +\|(I-U)v\|^2+\langle Z,[(1-r)d_A-rA^2d_B]Z\rangle .
\end{equation}
Indeed $I-U=(I-U)^2+T^*[(1-r)I-G]T/(1-r)^2$. For $r L^2=1-\epsilon$ with $r<\epsilon/2$ the operator in the last pairing is
\[
 (\epsilon-r)d_A+r(L^2d_A-d_B)+r d_A d_B.
\]
The term $d_A d_B$ corresponds to
$\|\partial_A\partial_B Z\|^2$ with independent displacement
labels, where $\partial_A$ uses $z$ in place of $Lz$.
For the middle term use
\[
 L^2 D_A(X)-D_B(X)=\frac12\int d\omega(x,z)
 \left[L\sum_{i=0}^{L-1}|\Delta_i X|^2-\left|\sum_{i=0}^{L-1}\Delta_i X\right|^2\right],
\]
where $\Delta_i X=X(x+(i+1)z)-X(x+iz)$.
The bracket is $L$ times the sum of squares about the mean increment. Thus the decomposition is local on the new length scale and retains a multiple of $\epsilon D_A(Z)$. These are identities between quadratic forms. In the stochastic integral the identity part of a white Gaussian precision must be kept exactly, since its square is not integrable as a random variable.

\section{Scale parameters and the induction}\label{sec:statement}

The induction has two parts. Starting with an expansion near
one orbit, we integrate at the next length using the same orbit.
Only afterwards do we locate the new stationary points. We call
the representation between these two operations
\emph{preliminary}. This is also the representation supplied by
the microscopic calculation at the first length.

At step $j$ use length units $s_j$ and write $s_{j+1}=L s_j$.
Unless specified otherwise the step uses the old coordinates.
Put
\[
 \tau=\tau_j=u_j s_j^3,\quad
 \tau^{\kappa/2}\le L=L_j\le \tau^\kappa,\quad \epsilon=(\log\tau)^{-1},
 \]
\[
 r=(1-\epsilon)L^{-2},\quad u_{j+1}=r u_j,
 \quad\tau'=\tau_{j+1}=rL^3\tau .
\]

Choose any dyadic integer $L$ in this interval at each step.
At each finite stage use tori commensurate with all the grids used
so far. Primes denote the next scale. In the iteration $\varpi$
denotes the ratio of the two radii of regularity. Set
\[
 a=0.48,\qquad \rho=\tau^{-a},\qquad \eta=\tau^{-0.01},\qquad
 d=\frac{\eta}{\tau\rho^2}=\tau^{-0.05},\qquad
 \varpi=\rho'/\rho\asymp L^{-a}.
\]

Take $k=16$ derivatives. Fix the orders of all polynomial losses in
$L$ before choosing $\kappa>0$, and choose $\tau_0$ large last.
Only terms with a spare power of $\tau$ can absorb an unspecified
polynomial loss in $L$. For all allowed sequences,
\[
 (1+\kappa/3)\log\tau_j\le\log\tau_{j+1}
      \le(1+2\kappa)\log\tau_j
\]
once $\tau_0$ is large. In particular $\sum_j\epsilon_j$ tends to
zero as $\tau_0\to\infty$ at fixed $\kappa$.

Use dyadic blocks of side $b_j$ in current coordinates, with $b_0$
a large fixed power of $\log\tau_0$ rounded dyadically and
$b_{j+1}\asymp b_j(\log\tau_j)^p$ for a sufficiently large fixed $p$.
Set $h_j=C b_j\log\tau_j$ with a sufficiently large fixed $C$.
The superblock side is a larger fixed power of $1+h_j$, rounded
dyadically. The regularity test uses a still larger polynomial
radius to cover the collars. Only tests used as inputs to an
activity enlarge its support. The grids are nested after rescaling.

We use $C_*$ for polynomial bounds in $1+h_j$ and $c_*$ for
their reciprocals. Their degrees may vary between estimates but
are bounded independently of $j$. Indeed
$\log(1+h_j)\le C(1+j+\log\log\tau_0)^2$ by the product for $b_j$.
Thus for fixed $p_1,\gamma>0$,
$(1+h_j)^{p_1}=o(L_j^\gamma)$ uniformly as $\tau_0\to\infty$.
Constants inherited from preceding steps need a separate bound
to prevent growth of the polynomial degree.

At stage $j$ write $m_j(n)=m_{\mathbf a_j}(n)$,
$\mathcal M_j=\{m_j(n)\}$ and $\pi_j=\pi_{\mathbf a_j}$ with
coefficient vector in the compact set above. A block is regular
if there is one $m\in\mathcal M_j$ such that every unit cube
in its prescribed enlarged neighborhood satisfies
$\|X-m\|_2\le\rho$ there. The choice of $m$ may vary with the
tested block. Derivative estimates use a fixed enlargement in
the radius, and inner cutoffs may use a smaller fraction.
For a local function on this domain use
\[
 \|f\|_{k,\rho}=\sum_{\ell=0}^k\frac{\rho^\ell}{\ell!}
 \sup_{X;\,f_1,\ldots,f_\ell}
     |D^\ell f(X)(f_1,\ldots,f_\ell)| ,
\]
where each direction has $L^2$ norm at most one on every unit
cube. Write $\|f\|_{k,\rho;X}$ for the same sum at a fixed $X$.
Leibniz's formula gives submultiplicativity of both norms.
Local functions in these bounds have continuous Fréchet derivatives
through order $k$ on the indicated local domains, with the fixed
enlargement supplying open neighborhoods when required. On each
fixed bounded support the direction norm is equivalent to $L^2$
with constants depending on the support.

\subsection{Regular and marked weights}
Let $D_0$ be any union of superblocks, with all blocks outside it regular. We seek a representation
\begin{equation}\label{eq:RGrep}
 e^{F_j(X)}=\exp\left\{
 c_j|\Lambda|-\tfrac12\tau\sum_{i\notin D_0}\mathcal E_i(X)
 +\sum_{U\cap D_0=\varnothing} V_U(X)\right\}\mathcal K_j(D_0;X).
\end{equation}
Identify sets of blocks with their spatial unions. Cardinalities
count ordinary blocks, while $|\Lambda|$ is volume in current
coordinates. A regular activity $V_U$ depends only on the field
on a connected set $U$ of blocks, with corner adjacency included.
The coefficients are covariant under translations by the block
mesh and inversion. Require
\begin{equation}\label{eq:RGreg}
 \sup_i\sum_{U\ni i}e^{A_0|U|}\|V_U\|_{k,\rho}\le\eta
\end{equation}
for a sufficiently large fixed $A_0$.

We impose three conditions on the bulk sum of the regular
activities at each constant $m\in\mathcal M_j$. Its value per
block vanishes, its first variation on every boundedly supported
$L^2$ test vanishes, and its Hessian is small. More precisely let
$V_{il}''(m)$ be the sum of the Hessian blocks from $L^2(l)$ to
$L^2(i)$ of all activities containing $i,l$. Require
\[
 \rho^2\sup_i\sum_l(1+|i-l|_\infty)^4
      \|V''_{il}(m)\|_{2\to2}\le C_*\eta L^{-4},
\]
using block indices. Take the sum defining $V''_{il}$ before
the operator norm. The bound on tests of unit norm per unit
cube follows with at most a further factor $b_j^3$. These
conditions on the first three Taylor coefficients, called the
jets below, refer to the infinite-volume sums at fixed stage.
Wrapping terms remain in the exact finite-volume representation.

Each marked weight $K_j(W,D;X)$ has connected support $W$ and
a nonempty subset $D\subseteq W$ of marked blocks, itself a union
of superblocks. Its coefficients respect inversion and translation
by the superblock mesh. Its inputs and every marking decision it
uses lie in $W$. The factor $\mathcal K_j(D_0;X)$ sums products
of the weights over disjoint supports $W$ with the corresponding
sets $D$ partitioning $D_0$. In particular
$\mathcal K_j(\varnothing;X)=1$.

Write $D^-$ for the union of the cores of the superblocks in $D$,
retaining the ordinary blocks at distance at least $C h_j$ from
all faces of their superblock. Use
\[
 P_D(X)=\sum_{i\in D^-}\inf_{m\in\mathcal M_j}\|X-m\|_{L^2(i)}^2 .
\]
A sufficient marked norm, for each specified marked subset $D\ne\varnothing$, is
\begin{equation}\label{eq:RGmarked}
 \sum_{W\supseteq D} e^{A_0|W|}
 \sup_X\left[e^{\alpha_j\tau P_D(X)}
       \|K_j(W,D;\cdot)\|_{k,\rho;X}\right]\le
       \exp(\tau^{0.003}|D|).
\end{equation}
The supremum uses the local exterior tests specified below.
Take $c_*\le\alpha_j\le1$ with a fixed degree in the lower
bound. We also use a bound summed over all $W$ containing a
given block and all nonempty $D\subseteq W$, with an additional weight
$e^{-2\tau^{0.003}|D|}$. It follows from \eqref{eq:RGmarked}
at a smaller positive support exponent. Indeed there are at
most $C^l$ connected supports of size $l$ through one block
by a doubled spanning-tree walk, and at most $2^l$ marked
subsets of each.

\subsection{The positive rows}

Write $A=Q_{j-1}$ at this scale and $B=Q_j$ at the next, two dilates of the same smooth radial probability supported on a ball, strictly positive on its interior. Thus $d_A(p)=1-\widehat A(p)^2$. Set
\[
 \mathcal D_n X=(\Pi_{N,n}X,\partial_A X),\qquad
 \partial_A X(x,z)=(X(x+z)-X(x))/\sqrt 2,
\]
with difference variable distributed by $A^2(z)\,dz$. Here $\Pi_{N,n},\Pi_{T,n}$ are the normal and tangent projectors at $m_j(n)$. Each $\mathcal E_i$ integrates over its block the positive rows
\[
 |R_{n(x)}(X-m(x))(x)|^2.
\]

The center $m(x)=m_j(n(x))$ is obtained by applying the retraction
\eqref{eq:rg-retraction} to $AX(x)$. We use the observation kernel itself for this
average. Its support lies in the interior of the support of
the difference density $A^2$.

The same constant $m(x)$ is subtracted throughout the input of
the row centered at $x$. At fixed axis $R_n$ is translation
invariant, inversion covariant up to a fixed isometry on output
labels, and of range at most $h_j$. The outputs may be Hilbert
valued. Each row kills constant tangents. Require the even symbol
$H_n=R_n^*R_n$ to satisfy
\begin{equation}\label{eq:RGlow}
 c(\Pi_N+d_A\Pi_T)\le H_n\le C(\Pi_N+d_A\Pi_T)
\end{equation}
with uniform positive constants. Use a translation-invariant and inversion-covariant local left reconstruction $J_n R_n=\mathcal D_n$, with $\|J_n\|\le C_*$ and range at most $h_j$.
In fixed smooth axis charts, transport input tensor frames with the axis, and make the corresponding fixed tensor rotations in the output spaces when needed. Concretely, a chart gives an orthogonal map sending the
reference axis to $n$. Apply its tensor action to the tensor indices
of each bare channel, keeping spatial and displacement labels fixed.
One may keep the identity frame on any initial auxiliary
Hilbert space, including spaces of functions of a mark or of a patch
coordinate. In particular no derivative of a rotation acting by
composition on such a function space is taken.
On duplicating a row take the direct sum of its frame changes.
Their derivative norms are thus bounded independently of the
number of duplications.

Require the frozen families $R_n,J_n$ to be $C^{k+2}$ in operator
norm in these charts.

For $1\le l\le k+2$ require
\begin{equation}\label{eq:RGaxis}
 \rho^l\|\partial_n^l R_n X\|_2
 \le C_* d\, L^{a(l-k+2)_+}\|\mathcal D_n X\|_2 .
\end{equation}
Use the same bound for $J_n$ with the full input norm. These estimates are in the co-rotating frame. Derivatives of the frame itself cost $O(\rho)$ per scaled derivative on unrestricted inputs. The maximum polynomial losses of this type in the one-step estimates can be taken fixed, by showing the newly inherited terms are smaller than their targets by a strict power of $L$. The norm of the undifferentiated reconstruction must be controlled separately.

\subsection{Conventions for local domains}
For a term with support $W$ and marks $D$ (possibly empty),
impose the enlarged regular tests jointly for $i\in W\setminus D$
and nowhere else. Project this open domain to the fields on $W$.
The projection is open, and the expression and its derivatives
must be independent of the choice of extension. Thus a test
used only to guarantee a bound may extend beyond $W$.

When a term uses the value of a test, its support includes the
whole test neighborhood, even on branches where the term vanishes.
In particular this applies when we multiply by a smooth cutoff
which equals one on a smaller regular domain and vanishes before
leaving the required domain, then extend by zero. All such old
neighborhoods are smaller than one new block. At the new scale
the large tests serve only for estimates or for terms attached
to prescribed marks.

Likewise include in the support every block whose marking a term
reads. For a prescribed component include the entire neighborhood
needed to determine its effects. Regular components meeting this
enlarged support are excluded by intersection and accounted for
in the marked factor, as detailed in Section~\ref{sec:rg-close}.
When terms merge, the marking on each of their supports agrees
with the joint marking there. Data passing the joint tests thus
restrict to admissible data for each term.

\subsection{How the scales enter the proof}
The following accounting explains the choice of the exponents.
The Gaussian size on a unit cell is of order $\tau^{-1/2}$
before losses from the scale ratio. Thus $\rho=\tau^{-0.48}$
allows a saving $\tau\rho^2=\tau^{0.04}$ on a failed test.
This is larger than the marked allowance $\tau^{0.003}$
in the exponent. On the regular part, the typical cubic
Taylor cost at the edge of the tube is at most a constant
times $\tau\rho^3=\tau^{-0.44}$ before polynomial scale
losses. The difficult terms are the old remainders allowed
to be as large as $\eta=\tau^{-0.01}$ per old block.
Taking absolute values before grouping them would cost a
volume factor $L^3$ at each integration.

For those terms, think of an input with a director variation
of size $\rho'$ on the next length. An old scaled first
difference costs $\varpi/L$, where $\varpi=\rho'/\rho$.
A sum of absolute quadratic gradient costs would thus be
of order $\eta L\varpi^2$, which grows relative to $\eta$.
The second variation test on plane waves makes the symmetric
part small. The alternating part can be kept in local positive
rows without using the topology of an axis field on the
complement of a defect. The resulting remainder gains another
factor $\varpi$, giving $\eta L\varpi^3=o(\eta')$.
This is the calculation in
Sections~\ref{subsec:rr-slow} and~\ref{subsec:rr-alt}.
There is no smallness assumption on the total change of
orientation between distant cells.

At fixed diameter, $u_j\to0$ while $\tau_j=u_j s_j^3\to\infty$.
The former removes the modification in a bounded conditional Gibbs law.
The latter makes the corrections to the stationary orbit summable.

\subsection{Form of the induction}
By a preliminary representation we mean \eqref{eq:RGrep} with the
following margins, before extraction of the new homogeneous
constant, stationary coefficients and second variation.

\begin{enumerate}
\item Use $\omega\eta$ instead of $\eta$ in \eqref{eq:RGreg}
with a larger fixed exponent $A_1$ as in
Section~\ref{sec:rg-jets}. Take $\omega=L_-^{-0.03}$ at an output
stage, with $L_-$ the ratio at the preceding step. At the initial
stage use $\omega=\tau_0^{-\nu}$ for some fixed $0<\nu\le0.03$. No vanishing jets are imposed
on the preliminary residual.
\item The preliminary row and reconstruction have range at most
$C_{\rm p} b_j$, with $C_{\rm p}$ fixed before the choice of
$A_1$.
The reconstruction and the row before the alternating correction
have the bounds of \eqref{eq:RGaxis} with a strict saving
$\omega$ and no loss at the upper orders. The alternating
correction, when present, satisfies the bounds after
\eqref{eq:rr-dup}, including zero integrated linear correction at
constant axis. In particular the preliminary row still has the
positive-order scaled derivative bound $C_*\omega d$ relative to
$\mathcal D_n$, and the same bound on the full norm holds for
the derivatives of its homogeneous quadratic coefficient.
\item The marked weight has \eqref{eq:RGmarked} with a larger fixed
support exponent, $2\alpha_j$ in the penalty, and
$o(\tau^{0.003})$ instead of $\tau^{0.003}$ per marked block in
the logarithm of its allowance. Its penalty may refer to the
preliminary orbit.
\end{enumerate}
All the assertions on a regular domain can be made on a fixed
enlargement of that domain in its radius. For example, demand
the output on a radius $2\rho'$ about the final orbit, working
at radius $4\rho'$ about the preliminary orbit. The shift proved
below is $o(\rho')$. In the integration the old regular cutoffs
vanish well inside $\rho$, while on the deterministic plateau
the distance is $C_*\rho'=o(\rho)$. This does not require
iteratively increasing the enlargement.

The construction can be ordered as follows. Start the preliminary
calculation with no prescribed marks on the larger tube about
the old orbit. The homogeneous response there determines the next
stationary coefficient vector. At any prescribed marking the exterior
tests can then use this vector because the shift is
$o(\rho')$. The same preliminary estimates hold on that
exterior by the tube margins. The final change of row and
constant is applied in both calculations.

\paragraph{Bulk convention at the input.}
We require the preliminary representation on all sufficiently large
commensurate tori. Its compact rules are periodized bulk rules.
The regular and marked activities agree with their lifts to infinite space on
local supports. Any finite-volume discrepancy is included as an
activity with the same norm bounds, carried by a connected footprint
that records a winding path. Bulk identities use sums at fixed
stage, with periods tending to infinity. This suffices even for
terms depending on a history of earlier supports.

\begin{proposition}[Iteration for tensor observations]\label{prop:rg}
Suppose the zeroth observation \eqref{eq:observation} has a preliminary
representation as above, with initial orbit coefficients in the
interior of the compact set at a fixed positive distance from its
boundary, uniformly as $\delta\to0$. Use the hierarchy and fixed
support margins specified above and in Section~\ref{sec:rg-close}.
Uniformly over the allowed choices of scale ratios, for
sufficiently small fixed $\kappa>0$ and sufficiently large
$\tau_0$, the following assertions hold.
\begin{enumerate}
\item The representation of Section~\ref{sec:statement} implies
a preliminary representation at the next stage, still at the
current orbit.
\item A preliminary representation converts to the representation
of Section~\ref{sec:statement}. Its coefficient vector changes
by at most $C_*\omega d\rho$. The comparison constants of
\eqref{eq:RGlow} remain within fixed positive upper and lower
bounds throughout the iteration.
\item For every axis $n$ there is a translation-invariant Gibbs
state $\mu_n$ of the physical hard fluid satisfying
\[
  \mathbb E_{\mu_n}\mathsf B(0)=m_{\mathbf a_\infty}(n),\qquad
  q(\mathbf a_\infty)>c .
\]
The difference between $\mathbf a_\infty$ and the preliminary
coefficient at stage zero tends to zero with $\delta$.
\end{enumerate}
\end{proposition}

Here is how the proof is organized. In the first step,
Lemma~\ref{lem:stiff} propagates the stiffness bound and
Lemma~\ref{lem:det-step} controls the error at the minimizing
field. Lemma~\ref{lem:excursions} bounds the cost of leaving
the regular domain. Section~\ref{sec:rg-polymer} integrates
the remaining fluctuations and sums the local terms.
Lemma~\ref{lem:normalize} gives the second step.
Section~\ref{sec:rg-close} checks the boundary terms and the
uniform choice of constants. We first deduce the last assertion
from the first two.

\subsection{Removal of the observations}\label{subsec:rg-removal}

The coefficient shifts are summable, with sum tending to zero as
$\tau_0\to\infty$, by the growth of $\log\tau_j$. Fix a diameter in
the resulting interval and a line $n$. At constant $m=m_j(n)$ the
positive squares and their first variations vanish. The derivative
of the remaining bulk sum vanishes by the first variation condition.
On a torus of physical volume $V$, for a constant tensor $v$,
\[
 \frac{D F_j(m)[v]}{u_j V}
    =\big\langle v,\mathbb E_{j,m}\mathsf B(0)-m\big\rangle
     \longrightarrow 0 \qquad (V\to\infty).
\]
Here the expectation uses \eqref{eq:observation}. The identity
uses translation invariance and unit mass of the convolutions.
For the limit, fix $j$ and differentiate the activity sum per
block. The derivative norms are summable, all bounded supports
eventually lift to the bulk, and the remaining tails tend uniformly
to zero as the support cutoff increases. Choose one torus per
stage, with period tending to infinity and much larger than all
finite ranges at that stage, so the mean differs from $m_j(n)$
by at most $1/(j+1)$.

Consider the torus law in a fundamental cube centered at the origin.
Changing the rods with centers in a fixed bounded region $D$ alters
$\mathsf B$ only on a fixed enlargement of $D$, at bounded $L^1$
and $L^\infty$ cost. Probability convolutions contract both norms.
In the quadratic term bound the $L^1$ norm of the difference
times the $L^\infty$ norm of the sum. Thus the oscillation of
the added exponent over admissible interiors is at most
$C_{D,\delta}u_j$, uniformly in the exterior. Conditionally on the
rest of the torus the density relative to the hard specification
lies between $e^{-C_{D,\delta}u_j}$ and $e^{C_{D,\delta}u_j}$.
For large periods the hard specification here reads only the
ordinary exterior near $D$ in the fundamental cube.

On any fixed box $D$ take Poisson probability of activity
$z_\delta$ and mark law $d\sigma$ as reference. The empty
configuration has probability $e^{-z_\delta |D|}$ and is always
allowed. Thus the local marginal density is bounded by
$e^{z_\delta |D|+C_{D,\delta}u_0}$. A diagonal weak-star
subsequence on increasing boxes exists by separability of $L^1$.
The limiting marginals are consistent and extend to a law supported
on admissible configurations. Expectations converge along this
subsequence for every bounded measurable local test. In particular
the limiting mean of $\mathsf B(0)$ is $m_{\mathbf a_\infty}(n)$,
and translation invariance passes from the tori.

For a bounded local test $f$ its conditional average under the
hard specification in $D$ is another bounded measurable local
test by finite range. Their expectations differ on the torus by
at most $\|f\|_\infty(e^{C_{D,\delta}u_j}-1)$, which tends to
zero at this fixed diameter. The limiting law therefore satisfies
the Gibbs equations, first on local tests and then by a monotone
class argument. This proves the last assertion.

\subsection{Passage to translation-ergodic components}\label{subsec:rg-clip}

Apply ergodic decomposition for the translation action on the
standard Borel configuration space \cite{erg}. To see that almost
every component is Gibbs, approximate any bounded invariant
variable in $L^1$ by local variables and translate each approximant
far outside a fixed box. The error is unchanged, so the invariant
sigma field is contained modulo null sets in the exterior sigma
field of that box. We may therefore multiply the Gibbs equation
by any such invariant variable before taking expectations. On
conditioning, almost every component satisfies the equations
simultaneously for a countable determining family of local tests
and an increasing sequence of boxes. Monotone classes extend the
tests. Consistency of the specifications then gives the equation
for each bounded Borel region by enclosing it in one of the boxes.

In particular a nonzero mean of any integrable local tensor
requires a nonzero mean in some translation-ergodic Gibbs
component.

\section{A bounded observation of the hard gas}\label{sec:pure-delete}

The comparison gas requires an activity bound even where the
external field $X$ is arbitrarily large. We omit poses in crowded
balls from the observation, sum over them at their original
activity, and cap the source of the comparison gas. The unused
part of its quadratic cost will control the large fields.

Work in physical coordinates and put $\beta=\delta^{-1}$ here.
Use the mark $b_N$ of Section~\ref{sec:pure-local} on
$E_N=\bigoplus_{l=1}^N {\rm Sym}^{2l}\mathbb R^3$, including
the orthogonal complement of its span. Thus
$b_N(u)\cdot b_N(v)=C_N(u,v)\ge0$, $|b_N|\le\sqrt2$ and
$a_1=1$. The traceless projection $\mathcal Q_2=\mathfrak q$
of the first component satisfies $\mathcal Q_2 b_N(u)=Q(u)$.

Use $K=P_0P$ with $P_0$ a fixed smooth radial probability bump
rescaled to radius $s/2$, and $P=Q$ the narrower radial probability
smoothing at $s_0\le s/2$. The unsaturated mark field of a
configuration $\eta$ is
\[
 m_{\rm raw}(\eta)(x)=\beta^{-1}
 \sum_{(y,u)\in\eta} b_N(u)\int_{-1/2}^{1/2} P_0(x-y-tu)\,dt .
\]
The physical activity of every pose is $\beta\lambda$.

\subsection{Crowded balls in pose space}
\label{subsec:pure-balls}

Use the metric
\[
 d((x,u),(y,v))=\max(|x-y|,|u\times v|).
\]
The angular distance is the Frobenius distance of the rank-one
projectors divided by $\sqrt2$. Use periodic spatial distance on
a torus. Put $h=s/10$, with $s$ sufficiently small, and let $v_h$
be the measure of a pose ball of radius $h$, using Lebesgue measure
and probability area on the axes. Then
\[
 v_h=\tfrac{4\pi}3 h^3(1-\sqrt{1-h^2})\asymp h^5 .
\]
Fix $M_{\rm d}$ large. An open $h$-ball is crowded when its count
exceeds
$k_h=\lfloor\beta M_{\rm d}v_h\rfloor$. Delete from the observation
every particle in at least one crowded ball. Write $\eta_{\rm g}$
for the retained configuration. This map is measurable, since
any strict ball incidences can be tested on a countable dense set
of centers. It commutes with translations, inversion and
simultaneous rotations of positions and marks in the full space.
It is local since the status of a particle depends only on poses
within distance $2h$. Every crowded ball consists entirely of
deleted particles. In particular the retained configuration has
no crowded ball, and each deleted particle belongs to a ball
crowded by deleted particles alone.

Define the observed fields
\[
             m=m_{\rm raw}(\eta_{\rm g}),\qquad B=P m .
\]
There is a constant $C_{\rm m}$, independent of $N,s,s_0,\delta$,
such that
\begin{equation}\label{eq:pure-delete-unif}
             \|m\|_\infty+\|B\|_\infty\le C_{\rm m}M_{\rm d}.
\end{equation}
In fact for fixed $x$ and $t\in[-1/2,1/2]$, the poses with
$|x-y-tu|<s/2$ can be covered by $C h^{-2}$ pose balls of
radius $h$. Cover the axes by angular patches of radius $h/8$.
Within a patch take both choices of lift of the central axis.
The center $x-tu$ for either lift varies by at most $h/4$,
and the spatial radius $s/2=5h$ costs a bounded number of
spatial balls. Thus the number of relevant retained poses is
at most $C h^{-2}\beta M_{\rm d}v_h$. Use
$\|P_0\|_\infty\le C s^{-3}$ and integrate in $t$ to obtain
\eqref{eq:pure-delete-unif}. The same pointwise bound for
$m_{\rm raw}(\eta)(x)$ holds if absence of crowding is known
only for balls whose spatial centers are within distance two of
$x$. The covering can be made using only such balls.

\paragraph{Order of choices.}
Set $H_{\rm lo}=2+\sqrt2\lambda$ and
$M_{\rm lo}=\lambda\exp(\sqrt2 H_{\rm lo})$. On each initial
regular patch $|PX|< H_{\rm lo}$, since $|m_n|\le\sqrt2\lambda$
and $P$ takes the local $L^2$ error in units of $s_0$ to an
$O(\rho)$ uniform error, independently of $N,s,s_0$. This holds
throughout any fixed physical enlargement of the unmarked
block once $s_0$ is fixed and $\beta$ is large.

Choose $M_{\rm d}$ a sufficiently large geometric multiple of
$M_{\rm lo}$, then $H>\max(H_{\rm lo},4C_{\rm m}M_{\rm d})$.
Fix $M>\lambda\exp(2\sqrt2 H)$ with the margins of
Section~\ref{sec:pure-audit}. Use this same $M$ in
Proposition~\ref{prop:pure-localgap}. Choose $N$ large and $s$
small for \eqref{eq:pure-op}, with $P_0$ supported strictly
inside $U$. Then choose $s_0\le h/32$ small enough for
\eqref{eq:pure-Sgap}. Finally take $\delta$ small. Only the
regular bound $M_{\rm lo}$ enters the choice of the crowding
threshold.

\subsection{The capped linear reference}

Let $d\mu_{\rm h}$ denote the unnormalized physical hard gas and put
\begin{equation}\label{eq:pure-delete-observ}
 e^{F_0(X)}=\int
 \exp\{\beta[(X,B)-\|X\|^2/2-\|QB\|^2/2]\}\,d\mu_{\rm h}.
\end{equation}
Take a fixed smooth radial cutoff $\chi$ equal to one on $[0,1]$,
zero on $[2,\infty)$ and valued in $[0,1]$. Write
\[
 Y=PX,\qquad \chi_Y=\chi(|Y|/H),\qquad Y_{\rm c}=\chi_Y Y,
 \qquad D_P(X)=\|X\|^2-\|PX\|^2 .
\]
On unrestricted hard configurations $\sigma$, define
\begin{align*}
 Z_{\rm c}(X)
 &=\int\exp\{\beta[(Y_{\rm c},m_{\rm raw}(\sigma))
              -\|QP m_{\rm raw}(\sigma)\|^2/2]\}\,d\mu_{\rm h}(\sigma),
 \\
 F_0^{\rm lin}(X)
 &=\log Z_{\rm c}(X)-\tfrac\beta2
                \big[D_P(X)+\|Y_{\rm c}\|^2\big].
\end{align*}
The normalized reference expectation is denoted by
$\mathbb E_{\rm c}$. Its off-diagonal soft pair is exactly
$\delta T$ of Section~\ref{sec:pure-audit} and its scaled activity
is
\begin{equation}\label{eq:pure-delete-act}
 a_{x,u}=\lambda
 \exp\{b_N(u)\cdot L P_0Y_{\rm c}(x,u)
                   -\delta T((x,u),(x,u))/2\}.
\end{equation}
Thus the activity including its diagonal is bounded by $M$,
and by $M_{\rm lo}$ near regular blocks. These are also bounds
for the scaled conditional insertion rates by repulsiveness.

Partition space into the initial blocks of Section~\ref{sec:statement},
the cells of Section~\ref{subsec:pure-peel} at physical side
$b=s_0 b_0$, a large fixed power of $\log\beta$ up to fixed factors
and dyadic rounding. Prescribe any union $D$ of initial superblocks,
with all blocks outside $D$ regular. Use the high-field quantities
\[
 \begin{split}
 E_i(X)&=\int_i(1-\chi_Y^2)|Y|^2\,dx,\\
 R_i(X,\sigma)&=\int_i\big\{(Y-Y_{\rm c})\cdot m_{\rm raw}(\sigma)
                   -(|Y|^2-|Y_{\rm c}|^2)/2\big\}\,dx .
 \end{split}
\]
Both vanish identically on regular exterior cells, with room
for the allowed enlargements of the domain. Let $\Theta_j(\sigma)$
be the indicator of no crowded ball with spatial center in cell
$j$. Use closed cells for this test, so boundary centers need
no tie convention. Assign to cell $i$ a fixed neighborhood
$\mathcal N_i$ containing all cells within physical distance
two of it, including $i$ itself. Define
\[
     H_i(X,\sigma)=\exp(\beta R_i(X,\sigma))
                            \prod_{j\in\mathcal N_i}\Theta_j(\sigma).
\]
By the local version of \eqref{eq:pure-delete-unif},
on the support of the indicators one has
\[
 (1-\chi_Y)Y\cdot m_{\rm raw}(\sigma)
    \le \tfrac14(1-\chi_Y^2)|Y|^2
\]
wherever $1-\chi_Y$ is nonzero in $i$. Therefore
\begin{equation}\label{eq:pure-delete-high}
       0\le H_i\le e^{-\beta E_i/4},\qquad
       \|H_i\|_{k,\rho;X}\le C_*\beta^{C_k}e^{-\beta E_i/8}.
\end{equation}
Here $k=16$ will suffice. The local norm scales each field
direction by $\rho\le1$ with unit $L^2$ bound on every unit
cube in coordinates of length $s_0$. We use $C_*$ for powers
of $1+\log\beta$ at this stage. For the derivative estimate
differentiate the original exponent only on the support of the
indicators. Derivatives of $Y$ in the indicated directions are
bounded, and $Y_{\rm c}$ has bounded derivatives through every
fixed order. The derivatives of $R_i$ cost at most a fixed
polynomial in $1+b$ and $1+\|Y\|_{L^2(i)}$. Use
$\|Y\|_{L^2(i)}^2\le4H^2 b^3+E_i$ and part of the first
exponential saving to obtain the second bound. The logarithmic
activity in \eqref{eq:pure-delete-act} has bounded derivatives
in the same directions even at arbitrary interior fields.

\subsection{Exact deletion sectors and their Poisson estimate}
\label{subsec:pure-delete-sectors}

Partition pose space into small cells of diameter at most $h/4$
and measure comparable to $v_h$. Take spatial cubes of side
between $h/32$ and $h/16$, a dyadic multiple of $s_0$ dividing
$b$, and angular Voronoi cells about a maximal $h/16$-separated
set. Assign boundaries up to null sets. Declare two cells
adjacent when their spatial projections are at distance at most
three. The degree is bounded at fixed $h$.

For a finite nonempty connected set $S$ of small cells define
$J_S(\sigma)$ as the integral over an extra configuration $\zeta$
supported in $S$, with at least one pose in each of its cells.
Use activity $\beta\lambda$ with grand factorials and impose
the following requirements.
\begin{enumerate}
 \item The extra poses are hard compatible with one another and
 with $\sigma$.
 \item Every extra pose is in a ball of radius $h$ crowded by
 $\zeta$ alone.
 \item Every $h$-ball meeting both $\sigma$ and $\zeta$ has
 total count at most $k_h$.
\end{enumerate}
The resulting function of $\sigma$ has no field dependence and
uses only the spatial enlargement of $S$ by three. In particular
$\sigma$ may occupy cells of $S$.

Say $S,S'$ are compatible if they are disjoint with no
adjacencies between them. There are no hard factors or
ball tests between different compatible sets. Define
\[
 \Xi(\sigma)=\sum_{\{S_1,\ldots,S_r\}\ {\rm compatible}}
                         \prod_{a=1}^r J_{S_a}(\sigma) ,
 \qquad \mathcal N(D)=\bigcup_{i\in D}\mathcal N_i .
\]
The empty family contributes one. Then the exact identity is
\begin{equation}\label{eq:pure-delete-rep}
 \exp\{F_0(X)-F_0^{\rm lin}(X)\}
   =\mathbb E_{\rm c}\left[
       \prod_{i\in D} H_i
       \prod_{j\notin\mathcal N(D)}\Theta_j\ \Xi\right].
\end{equation}
To see this, all the $\Theta_j$ on the right occur at least
once, and repetitions have no effect. Split each physical
configuration into retained and deleted poses. The former give
$\sigma$ satisfying every $\Theta_j$. The connected components
of occupied small cells of the latter satisfy the three tests,
since a crowded ball contains only deleted poses. Conversely
the tests force this unique labeling. No mixed ball is crowded
and the added poses all lie in crowded balls. The grand factorials
split by the multinomial formula. Only $\sigma$ enters the observed
field, and the ratio of the two integrands on $\sigma$ is
$\prod_{i\in D}\exp(\beta R_i)$ since $R_i=0$ off $D$.

There is $c_h>0$ such that
\begin{equation}\label{eq:pure-delete-small}
                       \sup_\sigma J_S(\sigma)
                            \le \exp(-c_h\beta |S|).
\end{equation}
To prove this, select one extra pose per occupied small cell.
The ball of radius $2h$ about this pose contains more than
$k_h$ extra particles. A given extra particle can occur in only
a bounded number of the selected neighborhoods, because its
$3h$-ball intersects only a bounded number of small cells,
uniformly for small $h$. Hence the number of extra particles
is at least $c\beta M_{\rm d}v_h |S|$. The total measure of
the cells is at most $C v_h |S|$. Dropping all further
constraints, and bounding the exponential counting moment
of the unnormalized Poisson measure with parameter one,
gives the upper bound
\[
              \exp\{\beta v_h |S|(C e\lambda-c M_{\rm d})\}.
\]
This proves \eqref{eq:pure-delete-small} by the parameter choice.
In particular no factor involving $\exp(H)$ occurs at a
deleted pose.

Write $\Theta_j=1-q_j$ outside $\mathcal N(D)$. A pose net of mesh
$h/2$ for the possible centers in $j$ has at most $C_h(1+b)^3$
points. The event $q_j=1$ requires more than $\beta M_{\rm d}v_h$
poses in a $2h$-ball about a net point. The regular test at $j$
bounds the scaled activity there by $M_{\rm lo}$. Thus
\eqref{eq:pa-rare} applies with $m=M_{\rm d}v_h$, $v=v_{2h}\le C v_h$
by the choice of $M_{\rm d}$ with a fixed margin. Indicators
inside $H_i$ require no such estimate.

\subsection{Regular and marked factors from the deletion identity}
\label{subsec:pure-delete-factors}

For every fixed support exponent $A_*>0$, write the right side of
\eqref{eq:pure-delete-rep} as
\begin{equation}\label{eq:pure-delete-product}
 \exp\left(\sum_{U\cap D=\varnothing} V_U^{\rm d}(X)\right)
             \mathcal K^{\rm d}(D;X) .
\end{equation}
The $U$ are connected sets of ordinary blocks. The last factor
sums products on disjoint connected supports $W$ with the
marked subsets partitioning $D$, without splitting a superblock.
Its value is one for $D=\varnothing$. The estimates are
\begin{align}
 \sup_i\sum_{U\ni i}e^{A_*|U|}
             \|V_U^{\rm d}\|_{k,\rho}&\le e^{-c_h\beta},
                      \label{eq:pure-delete-reg}\\
 \sum_{W\supset D_1} e^{A_*|W|}
  \sup_X \left[
   e^{c\beta\sum_{i\in D_1}E_i(X)}
              \|K^{\rm d}(W,D_1;\cdot)\|_{k,\rho;X}\right]
                  &\le e^{C_* |D_1|},\qquad D_1\ne\varnothing .
                      \label{eq:pure-delete-mark}
\end{align}
Here $D_1$ is any fixed prescribed subset consisting of
superblocks, and positive constants in the earlier estimates
may be decreased. The local domains in the suprema require
only the regularity tests on the indicated unmarked blocks.
In particular the support bounds do not require regularity
of data in other parts of the torus.

\paragraph{Supports.}
Use one compulsory label per prescribed superblock carrying the
product of its $H_i$. Its assignment contains the superblock, all
$\mathcal N_i$ involved and all inputs. Expand the remaining
$\Theta_j=1-q_j$ and sum over compatible deleted sets in $\Xi$.
Assign each selected $-q_j$ its block and all blocks it reads,
and each $J_S$ all blocks meeting its enlarged spatial support.
Take fixed adjoining layers so these sets are connected and
incompatible deleted sets have intersecting assignments. A
$J_S$ costs at most $C|S|$ blocks. A forbidden pair consisting
of a compulsory label at $i$ and $q_j$ with $j\in\mathcal N_i$
necessarily intersects at $j$. Thus all exclusions can be
checked within intersecting assignments.

Apply the histories of Section~\ref{subsec:pure-peel}, recording
also the bounded neighborhoods used in \eqref{eq:pure-delete-act}.
Write $z(W,D_1)$ for a connected component with union $W$ and
compulsory superblocks $D_1$. By the interleaving identity the
sum is a product expansion on disjoint $W$. Components without
compulsory labels have exactly the coefficients of the case
$D=\varnothing$, since every possible exclusion by a prescribed
label forces an intersection.

\paragraph{Absolute bounds.}
Let $n$ be the number
of selected $q_j$ plus the sum of $|S|$ over the deleted sets.
For prescribed labels the initial support sum in the history
expansion is at most $C(n+|D_1|)$. For any fixed $A'>0$,
the sum over histories weighted by $e^{A'|W|}$, including
derivatives, is bounded by
\begin{equation}\label{eq:pure-delete-history}
 (1+\beta+n+|D_1|)^C
 \exp\left\{C_{A'}(n+|D_1|)-c_h\beta n
                         -c\beta\sum_{i\in D_1}E_i(X)\right\}.
\end{equation}
Use \eqref{eq:pure-delete-high}, \eqref{eq:pure-delete-small}
and \eqref{eq:pa-rare}. Differentiate the kernels first in the
logarithmic activity on their complex neighborhoods, then apply
the ordinary chain rule to the smooth cutoff. The factors $H_i$
are differentiated separately on their indicator sets, at most
$k$ of them per term. All these operations are continuous in the
field norm, since $P$ takes it to the sup norm and the explicit
quadratic is smooth in $L^2$. The history bounds after removing
the displayed high-field exponential are summable uniformly
in the data, also for the derivatives. Thus the supremum in
\eqref{eq:pure-delete-mark} can be taken before summation.

For a fixed union $W$ of size $r$, the possible labels at
given $D_1,n$ number at most
\[
        \binom{\lceil C_h(1+b)^3 r\rceil}{n}.
\]
Indeed a compatible collection of deleted sets is determined
by the union of its occupied small cells, since its members
are the connected components. Every such small cell and every
selected test root belongs to $W$. There are at most $C_1^r$
connected choices of $W$ through a specified block by a
doubled spanning-tree walk. Use \eqref{eq:pure-delete-history}
for each specified $W$, taking out $e^{-A'r}$. After extracting
half the rare-event saving when $n>0$, the binomial sum is
bounded by
\[
       \exp\{C_h(1+b)^3 e^{-c_h'\beta}r\}.
\]
Polynomial losses in $n,\beta,|D_1|$ are absorbed in a reduced
rare-event saving for $n>0$, or in $e^{C_*|D_1|}$ for
$D_1\ne\varnothing$. Taking $A'$ sufficiently large therefore
gives \eqref{eq:pure-delete-reg} and
\eqref{eq:pure-delete-mark} for the connected coefficients
$z(W,\varnothing)$ and $z(W,D_1)$, with any required further
fixed reserve in the support exponent. In the first estimate
$n\ge1$ necessarily.

\paragraph{The logarithm of the regular part.}
We record the cluster estimate used here and at every later
scale. We use the abstract polymer expansion of
Koteck\'y and Preiss \cite{KP} and the tree bound in \cite{FP}.

\begin{lemma}[Clusters of intersecting supports]\label{lem:polymers}
Let $w(F)$ be scalar weights on nonempty subsets of a finite
grid, possibly functions of a common input. Use a submultiplicative
norm controlling absolute values, such as the scaled derivative
norm on jointly admissible inputs. Suppose $A\ge0$ and
\[
 \sup_i\sum_{F\ni i}e^{(A+1)|F|}\|w(F)\|\le\varepsilon<1/4 .
\]
The logarithm of the sum of products over disjoint families,
including the empty family, is a sum of terms $V_U$ indexed by
unions of connected clusters. Here two supports are adjacent
when they intersect. We have
\[
 \sup_i\sum_{U\ni i}e^{A|U|}\|V_U\|\le2\varepsilon .
\]
Deleting all supports meeting $W_0$ deletes exactly the terms
with $U\cap W_0\ne\varnothing$ from this expansion.
\end{lemma}

\begin{proof}
Group by $U=\bigcup_i F_i$ the contributions of ordered tuples
of length $n\ge1$, with repetitions allowed,
\[
 \frac{\prod_i w(F_i)}{n!}
 \sum_{\substack{G\text{ connected}\\\text{on }\{1,\ldots,n\}}}
 \prod_{\{i,l\}\in G}(-\mathbf1_{F_i\cap F_l\ne\varnothing}).
\]
The identity follows formally by decomposing graphs into
connected components. The absolute value of the graph sum is
bounded by the number of spanning trees of the intersection
graph \cite{FP}. Root a tree at an occurrence containing a
specified block. With $a_F=e^{A|F|}\|w(F)\|$, a bound for its
descendants including the root is obtained by iteration from
zero of
\[
 t_F\longmapsto a_F\exp\Big\{\sum_{F'\cap F\ne\varnothing}t_{F'}\Big\}.
\]
The factorials arise by distributing the remaining labels
among the subtrees. This recursion preserves
$\sup_i\sum_{F\ni i}t_F\le2\varepsilon$ since the exponent is
then at most $2\varepsilon |F|$. Absolute convergence persists
upon multiplying the weights by a common scalar of modulus
at most two, with the bound doubled. Exponentiation proves
the identity at one. The deletion assertion follows term by term.
\end{proof}

Fix the components carrying prescribed labels, and let $W_0$
be their union. It contains $D$. Apply Lemma~\ref{lem:polymers}
to $z(W,\varnothing)$ in the scaled derivative norm.
The preceding count permits $\varepsilon$ exponentially small
in $\beta$. Denote the resulting terms by $V_U^{\rm d}$.
The remaining gas contributes the sum over $U$ disjoint from
$W_0$ to the logarithm, with the bound \eqref{eq:pure-delete-reg}.

Extracting the exponential in \eqref{eq:pure-delete-product}
requires the correction
\[
 \exp\left\{-\!\!\sum_{\substack{U\cap W_0\ne\varnothing\\
                                     U\cap D=\varnothing}}
                                    V_U^{\rm d}\right\}.
\]
Expand with factorials and attach each term to every component
it meets. Merge all intersections, including between attached
terms. The attachment test uses the original $W_0$ and each
eligible term is counted once, also when it meets more than
one original component. The resulting disjoint components
are the marked weights in \eqref{eq:pure-delete-product}.
The factorials split by the multinomial formula. In absolute
norm the attachment costs at most $\exp(2\varepsilon |W_0|)$
including the support weights, covered by the support reserve.

For fixed final $D_1$ we may bound even families whose union
after attachment is disconnected. Choose the original support
of the first uncovered prescribed block and repeat. Each such
support carries precisely its intersection with $D_1$.
There are at most $C_1^r$ choices at size $r$, paid by the
support reserve, and at most $|D_1|$ selections. The high-field
exponents add on the disjoint prescribed subsets. This proves
\eqref{eq:pure-delete-mark}. Each factor sees the same marking
on its support as the merged component, so the bound uses only
the unmarked tests there. Symmetric assignments, independent
priorities and a small spatial grid aligned with the block grid
give translation and inversion covariance. The grid is absent
from the observable itself.

\subsection{Return to the actual hard-rod tensor}
\label{subsec:pure-delete-physical}

Let $\nu$ be any stationary physical Gibbs state at
$z=\beta\lambda$. For a bounded Borel region $J$ write
\[
     M(J)=\sum_{(x,u)\in\eta,\ x\in J}(uu^{\mathsf T}-I/3).
\]
There is a uniform estimate
\begin{equation}\label{eq:pure-delete-physical}
 \left|\frac1{\beta |J|}\mathbb E_\nu M(J)
         -\mathcal Q_2\mathbb E_\nu B(0)\right|
                      \le C\lambda e^{-c_h\beta}
               \qquad (0<|J|<\infty).
\end{equation}
Indeed, if an inserted pose would be deleted then its
radius-$2h$ ball already contains at least $k_h$ poses.
The physical insertion rate is at most $\beta\lambda$.
Repeated insertion bounds the factorial moments of a ball
count by those of a Poisson variable of mean
$\beta\lambda v_{2h}$. Its exponential moment at parameter one
is at most $\exp\{(e-1)\beta\lambda v_{2h}\}$, by expanding in
factorial moments. The deletion probability for the proposed
pose is thus at most $e^{-c_h\beta}$, increasing the fixed
margin in $M_{\rm d}$ if needed. Use the insertion
identity \cite{NZ} once more to bound the expected number of deleted
poses with centers in $J$ by $\beta\lambda|J|e^{-c_h\beta}$.
Stationarity of the retained pose measure and unit mass of
the longitudinal and spatial smoothings identify its scaled
tensor intensity with $\mathcal Q_2\mathbb E_\nu B(0)$.
This proves \eqref{eq:pure-delete-physical}. In particular the same bound holds on stationary
ergodic components. For the passage from the modified laws to
a Gibbs state in Section~\ref{subsec:rg-removal}, a local change
affects $B$ only on a fixed enlargement, at bounded $L^1$ and
$L^\infty$ cost by \eqref{eq:pure-delete-unif}. The local
measurable convergence proved there applies also to $B(0)$.

\section{Verification of the initial estimates}\label{sec:pure-base}
Use $P=Q=Q_{-1}$, a smooth radial probability density positive
inside its support ball of radius $s_0$, and $K=P_0P$ as in
Section~\ref{sec:pure-delete}. Here $\lambda$ denotes the physical
scaled activity.

\begin{proposition}[Initial representation]\label{prop:pure-initial}
For every sufficiently large fixed $\lambda$, choose the tensor cutoff $N$
and the two smoothing lengths in the order of
Section~\ref{sec:pure-delete}. In \eqref{eq:observation} set
$\mathsf C_\delta=m_{\rm raw}(\eta_{\rm g})$, $\chi_{\rm src}=P$
and $\mathsf B=P\mathsf C_\delta$. For all sufficiently small
$\delta>0$ the first observation has the preliminary representation
of Proposition~\ref{prop:rg} with $\nu=0.03$. Its preliminary orbit is
\[
       \mathcal M=\{m_n=\mathcal B f_n:n\in\mathbb {RP}^2\}.
\]
All the comparison constants are uniform in $\delta$.
\end{proposition}

We localize the leading cost once. On marked blocks it gives
a penalty for the distance to $\mathcal M$. On regular blocks
its Hessian supplies the positive rows and their local inverse.

\subsection{Localization of the positive action}\label{subsec:pr-positive}
Use the linear reference from Section~\ref{sec:pure-delete}.
Denote its deterministic scaled activity, without the diagonal,
by
\[
 m_X(x,u)=\lambda\exp\{b_N(u)\cdot (LP_0Y_{\rm c})(x,u)\},
 \qquad Y=PX,\quad Y_{\rm c}=\chi_Y Y .
\]
The diagonal multiplier belongs to $W_\delta$ by
\eqref{eq:pure-delete-act}. Write $r_X$ for $r^0$ of
\eqref{eq:palt-euler} at activity $m_X$. The bounds on $Y_{\rm c}$
and the row sums of $\mathsf F$ give, with fixed $c>0$,
\[
        c\le r_X=m_X e^{-\mathsf F r_X}\le m_X<M .
\]
These bounds hold also for the local solutions with zero exterior.
At constant input $X=m_n$ the cutoff is inactive. The contribution
$C_N f_n$ to $\log m_X$ cancels $T f_n=C_N f_n$ in the equation,
so \eqref{eq:pure-EL} and uniqueness give $r_{m_n}=f_n$.

For any bounded positive profile $r$ put
\[
 w_r=P_0\mathcal B Lr,\qquad
 \mathcal L_x(X,r)=\tfrac12 d_{P,x}(X)
      +\tfrac12|Y_{\rm c}(x)-w_r(x)|^2+\mathcal S_x(r).
\]
The last term is given by \eqref{eq:pure-localrep}.
At $r=r_X$ we have
\begin{equation}\label{eq:pr-action}
 -W_0(m_X)-m_\lambda|\Lambda_{\rm ph}|
        +\tfrac12 D_P(X)+\tfrac12\|Y_{\rm c}\|^2
          =\int_{\Lambda_{\rm ph}}\mathcal L_x(X,r_X)\,dx ,
\end{equation}
with $\Lambda_{\rm ph}$ the physical torus. In fact at the
optimizer the entropy term with activity $\lambda$ and the
excluded-volume term give $\mathcal F_\lambda(r_X)$, the added
quadratic is $\|QP w_{r_X}\|^2/2$, and the linear source term
is $-(Y_{\rm c},w_{r_X})$ in the cost. Apply
\eqref{eq:pure-localrep}. Thus by \eqref{eq:palt-pressure-final},
\begin{align}
 F_0^{\rm lin}(X)
  &=(-\delta^{-1}m_\lambda+e_{\rm hom})|\Lambda_{\rm ph}|
       -\delta^{-1}\int\mathcal L_x(X,r_X)\,dx \notag\\
  &\quad +\sum_i (E_i^{\rm loc}(m_X)-b^3 e_{\rm hom})
             +\sum_{i,U}E_{i,U}^{\rm tail}(m_X).
 \label{eq:pr-split}
\end{align}
Here $b=s_0 b_0$ is the physical side of an initial block.
The last line contains pressure errors, distinct from the
field costs $E_i(X)$ of the deletion calculation.

On block $i$ put $r^\flat=m_X v_i^*$ with the zero exterior
solution from Section~\ref{subsec:palt-trees}. Use this single
bounded measurable profile across all block faces. Define
\[
     L_i(X)=\int_i\mathcal L_x(X,r^\flat)\,dx .
\]
Each $L_i$ has support in a fixed number of neighboring blocks.
By \eqref{eq:pure-Sgap} and \eqref{eq:pure-matchcube},
for every fixed $a_*>0$ there is $c>0$ such that
\begin{equation}\label{eq:pr-marked}
 L_i\ge0,\qquad L_i+a_* E_i\ \ge\
 \frac{c}{(1+b)^2}\inf_{m\in\mathcal M}\int_i|X-m|^2 .
\end{equation}

Replacing $\int\mathcal L_x(X,r_X)\,dx$ by $\sum_i L_i$ in
\eqref{eq:pr-split} produces connected tails satisfying
\eqref{eq:palt-local} in field derivatives, including the
factor $\delta^{-1}$. Indeed $d_{P,x}(X)$ cancels. In $J+G$
the two entropies of $Lr$ cancel, leaving only the segment
average of the entropy of $r$. Since $r^\flat\ge c$, the
remaining integrated expression on $i$ is analytic on a fixed
complex sup-norm neighborhood of $(Y_{\rm c},r^\flat)$, with
bilinear extensions of the squares. Its degree-$d$ Taylor
coefficient in $r$ has norm at most $b^3 C^{d+1}$ by polarization.
Fill each of the $d\ge1$ slots with the rooted tree correction to
$r^\flat$ on the boundedly many blocks used near $i$. Include this
neighborhood and all tree supports. The absolute sum with any
fixed support weight is bounded by $Cb^3(Ce^{-cb})^d$, still on
a fixed complex neighborhood in the capped source. Sum in $d$
and use Cauchy estimates before composing with the smooth cutoff.
As in \eqref{eq:palt-local} a larger support exponent pays for
summing over roots. Since $b/\log(1/\delta)\to\infty$, the
result is $O(\delta^J)$ for any fixed $J$.

\subsection{A compact linear response and the initial rows}

In physical units the full-space linear response at $m_n$ is
\begin{equation}\label{eq:pr-Z}
  Z_n=\big(M_{1/f_n}+\mathsf F\big)^{-1}
                      L\mathcal B^* P_0 P .
\end{equation}
This follows by differentiating \eqref{eq:palt-euler} with $L$
the segment average. Write the inverse as
$M_{f_n}(I+\mathsf F M_{f_n})^{-1}$. The weighted $L^2$ proof
of \eqref{eq:palt-inverse} applies in full space. With a weight
decaying exponentially from any unit cube, truncations of bounded
inputs converge in weighted $L^2$. Their solutions therefore
converge locally, and the same estimate gives uniqueness among
uniformly locally square-integrable solutions. In particular a
periodic input gives the periodic response.

Write $\mathsf D_x h$ for the patch pair $(v,w)$ of
\eqref{eq:pure-patch-H} translated to $x$, and $W(v,w)$ for
$(P_0\mathcal B v)(0)$. The latter map is bounded from
$\mathcal V$ to $E$ by Cauchy--Schwarz. Define the translation
invariant row $V_n X(x)=\mathsf D_x Z_n X$. For inputs supported
on a physical unit cube $C'$ we have
\begin{equation}\label{eq:pr-V}
 \|\partial_n^l V_n X(x)\|_{\mathcal V}
 \le C_l e^{-c_l\operatorname{dist}(x,C')}\|X\|_{L^2(C')},
                 \qquad 0\le l\le k+2 .
\end{equation}
The right smoothing in \eqref{eq:pr-Z} gives a bounded input
on a fixed enlargement. Apply \eqref{eq:palt-inverse} with
weight increasing exponentially away from $C'$, first truncated
and then by a limit. Axis derivatives insert bounded multipliers
between these weighted inverses. The patch map is bounded on local
$L^2$ since its squared norm is the average of
$|h(x+y+tu,u)|^2$ over $y,t,u$, and one can translate $y$.

Take $\bar X=PX$. The density $P^2$ is bounded below on
the closed support ball of $P$. Truncate the row by
\begin{equation}\label{eq:pr-compact}
 V_n^b X(x)=V_n\big(\mathbf1_{\{|\,\cdot-x|\le b/4\}}X+
                  \mathbf1_{\{|\,\cdot-x|> b/4\}}\bar X(x)\big)(x).
\end{equation}
Use the full-space rule and periodize the compact row.
It agrees exactly with $V_n$ on constants. The difference has
operator norm $O(e^{-cb})$ on $L^2$, also through $k+2$ axis
derivatives, by \eqref{eq:pr-V} and summation of the exponentially
decaying cube bounds over displacements. The same estimate holds
from the unit-cube norm to the uniform patch norm. All these
bounds allow any fixed polynomial moment of the displacement.
By differentiating $r_{m_n}=f_n$ along the orbit,
$V_n^b$ sends a constant tangent $\dot m_n$ to
$(\dot f_n,0)\in\mathcal Z_n$, and $W$ takes the latter
to $\dot m_n$.

Using \eqref{eq:pure-patch-root}, set
\begin{equation}\label{eq:pr-rows}
 R_n X(x)=
 \left(\partial_P X(x,\cdot),\
             PX(x)-W V_n^b X(x),\
                    \mathcal R_n V_n^b X(x)\right).
\end{equation}
These rows kill constant tangents. To reconstruct $\Pi_{N,n}X(x)$
from outputs $(g_1,g_2,g_3)$ use
\[
 \Pi_{N,n}\left[-\sqrt2\int g_1(x,z)P(z)\,dz+
                    g_2(x)+W\mathcal J_n g_3(x)\right].
\]
Indeed $\Pi_{N,n} W\mathcal P_n=0$. Copy $g_1$ for the other
channel of $\mathcal D_n$. The integral in this formula has
bounded norm on the difference space by the comparison after
\eqref{eq:pure-localrep}. This gives the required $J_n$.
After fixed spatial rescaling all ranges are $O(b_0)$ and
all operators are uniformly bounded. Under inversion the
difference label changes sign, and the patch labels change by
$(y,t)\mapsto(-y,-t)$. These are fixed isometries.
In particular the quadratic symbol is even.

The reconstruction gives the lower bound of \eqref{eq:RGlow}.
On a plane wave of tangent amplitude subtract its value at
the output point before applying $R_n$. By \eqref{eq:pr-V}
with one moment the multiplier then costs at most
$C\min(|p|,1)\le C'\sqrt{d_P(p)}$. On normal amplitudes use
boundedness. This proves the upper bound. In co-rotating
tensor frames, keeping the patch space fixed, every row kills
the same constant tangents. Its axis derivatives through order
$k+2$ therefore obey the same plane wave bound, and derivatives
of $J_n$ are uniformly bounded on its full input. Since
$\rho^l\le\tau_0^{-0.48}$ for $l\ge1$, \eqref{eq:RGaxis} holds
with saving $\omega=\tau_0^{-0.03}$ even without upper-order
losses. The same product estimate applies to the derivatives
of $R_n^*R_n$ in full operator norm.

\subsection{Regular Taylor bound}

Fix a regular block $i$ and hold its comparison point
$m_*=m_{n_*}$ fixed in differentiation. Extend $X-m_*$ and
the directions by zero outside its tested neighborhood. This
preserves $L_i$ and the compact rows on $i$. The smoothed
perturbation is $O(\rho)$ uniformly, so the cap is inactive.
On this extension, in sup norm through $k$ scaled derivatives,
\begin{equation}\label{eq:pr-response}
 r^\flat=f_{n_*}+Z_{n_*}(X-m_*)+O(\rho^2+e^{-cb}).
\end{equation}
Indeed the tree correction from $r^\flat$ to $r_X$ is
$O(e^{-cb})$. The implicit bounds of Section~\ref{sec:palt}
give the quadratic remainder for $r_X$ and its scaled first
derivative by integration on the segment. Every higher derivative
already carries at least two factors of $\rho$.
Here $Z_{n_*}$ acts on the periodic extension.

At $(m_*,f_{n_*})$ the value and first variations of
$\mathcal L_x$ vanish. Keep the integrated difference square
exactly, so no pointwise bound on $X$ is needed. The other terms
have bounded derivatives of all fixed orders in the smoothed
field and profile sup norms. The quadratic part of $\mathcal S_x$
is half the form in \eqref{eq:pure-patch-H}. Thus
\eqref{eq:pr-response} and \eqref{eq:pr-compact} give
\[
 L_i(X)=\tfrac12\int_i |R_{n_*}(X-m_*)(x)|^2\,dx
             +O\big(C_*(\rho^3+e^{-cb})\big)
\]
in the scaled norm. Indeed the cubic remainder at orders zero,
one and two follows by integrating a bounded third derivative.
At orders at least three the scaled directions supply the power
of $\rho$ directly. The factor $C_*$ allows for the block volume.

Now use $n(x)=n(\bar X(x))$ from \eqref{eq:rg-retraction}.
In a chart $n(x)-n_*=O(\rho)$ through the same scaled derivatives.
Acting on $X-m_*$, the resulting change of row is $O(\rho^2)$
by \eqref{eq:pr-V}. Changing the subtracted constant to
$m_{n(x)}$ also costs $O(\rho^2)$, since the row kills its
constant tangents and the normal chord vanishes to second order.
Both estimates include derivatives by the smooth chart bounds.
The raw difference channel stays unchanged. Squaring and
rescaling lengths gives
\begin{equation}\label{eq:pr-Taylor}
 \big\|-\delta^{-1} L_i+\tfrac12\tau_0\mathcal E_i\big\|_{k,\rho}
       \le C_*\tau_0(\rho^3+e^{-cb}) .
\end{equation}

\subsection{Assembly at an arbitrary prescribed marking}

Set $c_0=s_0^3(-\delta^{-1}m_\lambda+e_{\rm hom})$ in
\eqref{eq:RGrep}, with $c_0$ here the preliminary volume
coefficient. On every unmarked block keep the positive row and
the correction of \eqref{eq:pr-Taylor}. The other compact
correction is $E_i^{\rm loc}(m_X)-b^3 e_{\rm hom}$. For a
regular center use \eqref{eq:palt-final-small}, since at $m_n$
the source is obtained from the same homogeneous activity by
rotation. The exterior regularity test includes all the local
dependencies. Both compact corrections are bounded by
$C_*(\tau_0^{-0.44}+\delta^{0.18})$ in the scaled norm. All
connected tails described after \eqref{eq:pr-marked} or in
\eqref{eq:pr-split} are small to arbitrary power, on arbitrary
inputs. Include the regular terms from \eqref{eq:pure-delete-reg}.
Keeping just the terms with support disjoint from the marking
in the regular exponent gives \eqref{eq:RGreg} with the
preliminary margin and any fixed support exponent.

For each marked center retain the factor
\[
        \exp\{-\delta^{-1}L_i+E_i^{\rm loc}(m_X)-b^3 e_{\rm hom}\}.
\]
Combine these factors with the deletion weights from
\eqref{eq:pure-delete-mark}, enlarging their supports by the
compact neighborhoods at their marked centers. The scaled
derivative bound on each displayed factor is at most
$\exp(C_*)\exp(-\delta^{-1}L_i/2)$. To see this, all terms in
$L_i$ other than the explicit difference square have uniformly
bounded unscaled derivatives up to block volume factors. The
difference square after differentiation costs at most
$C_*(1+\sqrt{L_i})$ by Cauchy--Schwarz. Use
\eqref{eq:palt-main} and absorb the resulting polynomials in
$\delta^{-1}$ and $\sqrt{L_i}$ into the stated allowance.
Apply \eqref{eq:pr-marked} with $a_*$ sufficiently small
compared with the constant in \eqref{eq:pure-delete-mark}.
This supplies a penalty of the form in \eqref{eq:RGmarked}
with coefficient at least $c/(1+b)^2$ on \emph{every} marked
block after rescaling.

Finally expand the exponentials of the omitted tails and the
compact corrections centered outside the marking whose supports
meet it. Keep the positive row at every unmarked center in
\eqref{eq:RGrep}, even if its input reaches a mark. Each expanded
term is assigned its full support and meets a prescribed block.
Merge every intersection, including those from the compulsory
enlargements. The new connected components use precisely the
marking on their own supports. Conversely their disjoint products
recover the expansion since every test for intersection with a
mark is decided there and the factorials split by the multinomial
formula. In particular a correction at an unmarked center uses
only the regular test there, including when some inputs are marked.

For a fixed resulting marked subset $D$, the sum of weighted norms
of possible attachments is at most $C|D|$. Exponentiation thus
costs $e^{C|D|}$. Sum the original disjoint deletion components
by choosing successively the component of the first uncovered
block of $D$ as in Section~\ref{subsec:pure-delete-factors}.
A larger fixed support exponent covers the compulsory enlargements
and this summation. Hence the left side of \eqref{eq:RGmarked}
is bounded by $\exp(C_*|D|)$ with a fixed reserve in the penalty.
Since $C_*=o(\tau_0^{0.003})$, these are the preliminary margins.
All rules respect the mesh translations and inversion. Compact
rules are periodized from the bulk, and any winding history
records its entire path. This proves Proposition~\ref{prop:pure-initial}.

\section{Gaussian integration near the ordered orbit}
\label{sec:rg-regular}

There are three tasks in the regular region. We first minimize
the Gaussian quadratic and control its inverse, including near
an imposed mark. We then recover positive rows of finite range
at the new scale. Finally we evaluate the old regular activities
at the minimizing argument. The last calculation uses the
bulk Hessian cancellation and is summarized in
\eqref{eq:rr-total}.

Use Section~\ref{sec:statement} throughout. Unless specified
otherwise all distances and Lebesgue norms use old coordinates.
A new unit box has old volume $L^3$. Each scaled external
derivative tests a direction of $L^2$ norm at most $L^{3/2}\rho'$
per such box. Estimates for several derivatives use the
multilinear norm, with possibly different directions.
As in Section~\ref{sec:statement}, the axis selector acts on
the averages $A$ at the old scale and $B$ at the new one.
The retraction has uniform derivative bounds on a fixed tube.

Recall $D=\partial_B$, with displacement $Lz$ and label density
$A^2(z)$, and
\begin{align*}
 T&=A[\sqrt{1-r}\,I,\sqrt r\, D^*],\qquad
 G=TT^*=A^2(I-r B^2),\\
 \mathscr A(X,v)&=r\|X\|^2+\|v\|^2-\|Y\|^2,\quad Y=rAX+Tv.
\end{align*}
For $U=T^*T/(1-r)$ and $Z=Tv/(1-r)$, \eqref{eq:bare-positive} gives
\begin{align}
 \mathscr A(X,v)
 &=\|(I-U)v\|^2+rD_A(X)+r(1-r)\|AX-Z\|^2
       +\langle Z,[(1-r)I-G]Z\rangle,                    \label{eq:rr-bare}\\
 (1-r)I-G&=(\epsilon-r)d_A+r(L^2d_A-d_B)+r d_A d_B .\notag
\end{align}
Write $\mathcal B(X,v)$ for the corresponding square rows,
using the telescoping squares for $L^2d_A-d_B$ and independent
difference labels for $d_A d_B$. Keep a separate row for the
reserve $(\epsilon/2)d_A$ in $(\epsilon-r)d_A$. Each row has
range $O(L)$ and is unchanged on adding $(m,T^*m)$ to $(X,v)$
for constant $m$.

\subsection{The stiffness at a fixed axis}
\label{subsec:rr-frozen}

Suppress the axis in $H=R^*R$. At homogeneous $m$ consider
\[
 \mathscr A(X,v)+\|R(Y-m)\|^2 .
\]
At $X=m$ the minimizing $v$ equals $T^*m$, and $Y=m$. In deviations from
these constants the noise precision, minimizing old argument and
minimized Hessian in the new normalization are
\begin{align}
 M&=I-T^*T+T^*HT,\qquad
 Y_*-m=S_n(X-m),\qquad S_n=r[I-G(I-H)]^{-1}A,              \label{eq:rr-S}\\
 H'_{\rm cl}
 &=I-r A^2(I-H)[I-G(I-H)]^{-1}.                         \label{eq:rr-map}
\end{align}
Indeed the equation for $v-T^*m$ is $M(v-T^*m)=rT^*(I-H)A(X-m)$.
Multiply by $T$, use the expression for $Y$, and differentiate the
minimized form in $X$. For fixed axis the scalar convolutions commute
with all tensor multipliers. Here the Hessian means the quadratic
coefficient, equivalently the Hessian of one half of the integrated
square.

Put $x=1-\widehat A(p)^2$ and $y=1-\widehat B(p)^2$.

\begin{lemma}[Stiffness after one integration]\label{lem:stiff}
If $c(\Pi_N+x\Pi_T)\le H\le C(\Pi_N+x\Pi_T)$ with $c>0$
sufficiently small and $C$ sufficiently large, then for $L$ large
at fixed $c,C$,
\[
 c(\Pi_N+y\Pi_T)\le H'_{\rm cl}
     \le C\big(1+C_3(\epsilon+r)\big)(\Pi_N+y\Pi_T).
\]
The same thresholds for $c,C$ apply at every scale.
\end{lemma}

\begin{proof}
For large $L$, with constants fixed by the bump,
\begin{equation}\label{eq:rr-disp}
 y\le L^2x,\qquad x/r\ge y+c_0 y^2,\qquad
 x/r\le (1+C_0\epsilon+C_0 y)y\quad\text{when }y\le y_0 .
\end{equation}
The first inequality follows from telescoping and Cauchy--Schwarz. At
$q=Lp$ near zero use $d_A(q)=c_2|q|^2-c_4|q|^4+O(|q|^6)$ with
$c_2,c_4>0$. On fixed annuli $d_A(q)<c_2|q|^2$ strictly by the cosine
integral defining the symbol. For large $|q|$, $x/r\ge
c_1\min(|q|^2,L^2)$, whereas $y\le1$. These prove the estimates, since
$y$ small implies $q$ small.

The map on nonnegative scalar $h$ in \eqref{eq:rr-map} is increasing,
and the matrix map is increasing in the positive order by inverse order
for positive matrices. Indeed at $\widehat G>0$ it is
\[
 I+\frac{r\widehat A^2}{\widehat G}
          \big[I-(I-\widehat G(I-H))^{-1}\big],
\]
and at $\widehat G=0$ it equals $I$. For $h<1$, $x<1$ its scalar value $h'$ satisfies
\[
 \frac{h'}{1-h'}=\frac{h/(1-h)+x}{r(1-x)}-y.
\]
For $h=c x$ this is at least $cy+c_0 y^2$ and hence at least $cy/(1-cy)$
for small enough fixed $c>0$. For $c\le h\le C$ one has
$h'=1+O_{c,C}(r)$, uniformly also at the zeros of $\widehat A$. For the
upper tangent bound choose $C$ sufficiently large and initially let
$0\le y\le 2/C$. There $h=Cx=O(r)$, and the displayed quotient is
bounded by
\[
 C(1+C_1(\epsilon+r))y+C_2(C+1)y^2
\]
with $C_1,C_2$ independent of large $C$. This implies $h'\le
C(1+C_3(\epsilon+r))y$ by comparison with $z/(1-z)\ge z+z^2$ for $0\le
z<1$, using $z=C(1+C_3(\epsilon+r))y$. If $z\ge1$ use $h'\le1$ in this
region. For $y>2/C$, use $h'\le1$ when $h\le1$ and $h'\le1+O_C(r)$
otherwise. Apply the scalar comparisons separately to the two projector
bounds in \eqref{eq:RGlow}. Thus the lower constant can start
sufficiently small, the upper constant sufficiently large, and errors
dominated in both signs by $e_j(\Pi_N+y\Pi_T)$ are allowed with
$\sum_j(e_j+r_j+\epsilon_j)$ sufficiently small. No factor growing at a
fixed rate per step is required for the two constants.
\end{proof}

\subsection{Variable coefficients and local inverse bounds}
\label{subsec:rr-loc}

A row with varying axis $n(x)$ acts by evaluating the frozen output at
$x$. The same constant tensor $m(x)$ is subtracted throughout its input
when centering. If a family $K_n$ is twice continuously differentiable
in operator norm on a chart of radius $\sigma$ and $n(x)$ is in its
concentric half chart, then
\begin{equation}\label{eq:rr-eval}
 \|1_E (K_{n(x)} f)(x)\|_{L^2_x}
 \le C\sum_{\ell=0}^2 \sigma^\ell
      \sup_n\|1_E\partial_n^\ell K_n f\|_2 .
\end{equation}
Apply Sobolev embedding \cite[Sec.~5.6]{Evans} on the rescaled two-dimensional chart
for almost every $x$ and integrate the squared bound. More
generally, for a $C^{k+2}$ family the output at fixed $f$ belongs
locally to $L^2_x W^{k+2,2}_n$, hence to $L^2_x C^{k,\beta}_n$
for $0<\beta<1$. This specifies the representative for evaluation
and gives a Taylor remainder uniform on bounded sets of inputs.
Composition with an $L^\infty$ axis field is therefore $C^k$
in operator norm. For differences from a chart center use a
first derivative and a factor $\sigma$ in the order-zero term.
For rotations of the input or subtraction of $m(x)$ expand in
the finitely many tensor components before evaluating.

On a patch of diameter $O(h_j)$ let $n(x)$ vary within
$C_*\rho'$ of $n_0$, with positive scaled derivatives of size
$C_*\rho'$. In co-rotating frames the change of row, through
$k$ scaled derivatives, costs $C_*d\varpi$ relative to
$\mathcal D_{n_0}$. Indeed \eqref{eq:RGaxis} and
\eqref{eq:rr-eval} leave two derivatives for evaluation since
\[
 (\rho'/\rho)^q L^{a(q-k+2)_+}\le C_k\varpi^{\min(q,k-2)}
       \qquad(1\le q\le k+2).
\]
To localize, subtract the mean tangent component on an enlarged
cube before cutting off the input there. All transported rows
and their derivatives annihilate those constants. The remaining
$L^2$ norm costs $C_*$ times the local difference and normal
norm. Indeed subdivide into fixed small cubes with $A^2$ bounded
below on displacements within a cube or between neighbors.
The difference energy controls the sum of within-cube variances
and squared differences of adjacent means. Telescoping then
costs a polynomial in $1+h_j$.

Undoing the rotations costs $C_*\rho'$ on the full input.
Thus in fixed frames, through $k$ scaled derivatives on the
coefficients, we have
\begin{equation}\label{eq:rr-rowchange}
 \|1_E(R_{n(\cdot)}-R_{n_0})f\|_2\le
 C_*\big[d\varpi\,\|\mathcal D_{n_0}f\|_{\rm loc}
                    +\rho'\|f\|_{\rm loc}\big],
\end{equation}
where the local norms include the support enlargement of the
patch $E$. Within a varying row, subtracting $m(x)$ in place
of $m_0=m_{\mathbf a_j}(n_0)$ costs only $C_*(\rho')^2$ per
square root volume. The row kills the tangent part, and
$\Pi_{N,n(x)}(m_0-m(x))$ vanishes to second order at $n_0$.
The same estimate holds through $k$ derivatives by the product
rule.

Let $\mathcal R$ denote the variable row with any additional fixed
output mask between zero and one, supported only where the indicated
good patches exist. Its operator norm is bounded by a uniform constant.
To prove this, divide space into $h_j$-boxes, compare with one frozen
operator on each output box and use the fixed overlap of enlarged boxes.
The comparison errors in full operator norm tend to zero by
\eqref{eq:rr-rowchange}. In the rest of this subsection one only needs a
bounded row of range $h=h_j\ll L$. Write
\[
 M=I-T^*T+T^*\mathcal R^*\mathcal R T.
\]
Uniformly in the mask and axes,
\begin{equation}\label{eq:rr-prec}
 (v,Mv)\ \ge\ c\big(r\|v_0\|^2+\|v_1\|^2\big)+\|\mathcal R Tv\|^2 .
\end{equation}
In fact \eqref{eq:rr-bare} at $X=0$ controls $\|(I-U)v\|^2+r\|Z\|^2$. In
$Uv=T^* Z$ the second component has norm at most $\sqrt r\|Z\|$ and the
first at most $\|Z\|$.

\paragraph{Weighted inverse.}
Let $w$ be real Lipschitz of Lipschitz constant at most $\vartheta/(hL)$, with $\vartheta>0$ sufficiently small. For $t\ge0$,
\begin{equation}\label{eq:rr-weight}
 \operatorname{Re}\langle v,e^w(M+tI)e^{-w}v\rangle
 \ge c\big((r+t)\|v_0\|^2+(1+t)\|v_1\|^2+\|\mathcal R Tv\|^2\big).
\end{equation}
Here and below distance weights can be truncated before use. For a bounded propagation operator $K$ of range $u$ and $\alpha=u\,\operatorname{Lip}(w)\le C$,
\[
 \|e^{\pm w}Ke^{\mp w}-K\|\le C\alpha\|K\|,\qquad
 \|e^wKe^{-w}+e^{-w}Ke^w-2K\|\le C\alpha^2\|K\|.
\]
Divide space into $u$-boxes, subtract one value of $w$ on each
communicating pair, expand the exponentials, and use overlap.
For $K_\pm=e^{\pm w}Ke^{\mp w}$ the real part of the conjugated
$K^*K$ form is $\operatorname{Re}\langle K_-v,K_+v\rangle$.
For $K=T$ the columns have ranges $O(1),O(L)$ and norms
$O(1),O(\sqrt r)$. Thus
\begin{align*}
 \|(T_\pm-T)v\|&\le C\vartheta\sqrt r(\|v_0\|+\|v_1\|),\\
 \|(T_++T_--2T)v\|&\le C\vartheta^2(r\|v_0\|+\sqrt r\|v_1\|).
\end{align*}
Pair the second bound with $Tv$ and use the first for the
product of differences. The total change costs
$C\vartheta^2(r\|v_0\|^2+\|v_1\|^2)$. For $K=\mathcal R T$
the first bound still holds since
$\|\mathcal R_\pm-\mathcal R\|\le C\vartheta\sqrt r$.
Pair with $\mathcal R Tv$ and absorb the errors in
\eqref{eq:rr-prec}. This proves \eqref{eq:rr-weight} also for
compressions to any spatial domain on both white channels.

\paragraph{Compact inverses and trace estimates.}
Put $\ell=hL$, allowing dyadic rounding by a factor of two.
By \eqref{eq:rr-weight} with a truncated distance weight,
the norm of a block of $(M+tI)^{-1}$ between sets at distance
$s$ is at most $C(r+t)^{-1}e^{-cs/\ell}$. For an output
cube $C$ of side $\ell$ compute the inverse on the enlargement
$\Omega$ by $N\ell$, compressing both white channels.
With $K=M+tI$ the exact error is
\[
 1_C(K^{-1}-K_\Omega^{-1}1_\Omega)
  =-1_C K_\Omega^{-1}1_\Omega(M-I)1_{\Omega^c}K^{-1}.
\]
The compressed inverse must reach the cut, so the norm is at
most $C(r+t)^{-2}e^{-cN}$, including inputs outside $\Omega$.

We also need trace estimates for white noise. Set
$F=M-I=T^*(\mathcal R^*\mathcal R-I)T$. Both $T1_E$ and $1_E T$
have Hilbert--Schmidt norm at most $C|E|^{1/2}$ by the two
smooth spatial kernels and the probability measure on difference
labels. Thus the trace norm of $1_E F1_{E'}$ is bounded by
$C|E|^{1/2}|E'|^{1/2}$. Use
\begin{equation}\label{eq:rr-resolvent}
 (M+tI)^{-1}=(1+t)^{-1}I-(1+t)^{-2}F
       +(1+t)^{-2}F(M+tI)^{-1}F .
\end{equation}
The first two terms agree with their compressed versions on
$C$ for large $N$. In the last term both outer factors are
Hilbert--Schmidt after restricting the input and output to
$\ell$-boxes. For input boxes within $N\ell/2$ of $C$ these
outer factors agree, and the middle resolvents differ by the
cut estimate. For farther inputs use exponential separation in
each resolvent. Summing the trace norms of the error blocks
over all input boxes gives
\[
 C\ell^C(1+t)^{-2}\big((r+t)^{-1}+(r+t)^{-2}\big)e^{-cN}.
\]
Here and below decrease $c$ to absorb powers of $N$. The same
bound holds for the sum over output boxes at fixed input since
the pair estimates depend only on distance. For the nonidentity
part itself omit $e^{-cN}$ and add $1$ in the parentheses.

These bounds allow fixed polynomial weights in separation and
derivatives through order $k$ in the scaled profile, at polynomial
cost in $\ell,1/r$ and the coefficient norms. For a frozen axis
they also allow axis derivatives through $k+2$. Indeed each
resolvent derivative inserts differentiated $F$'s separated by
resolvents. The inserted factors have bounded propagation and
the same two smoothing factors as $F$. In the error estimate
differentiate the cut identity. A product from the output to
the cut retains the exponential factor by using the same
distance weight throughout the product. The decay in $t$ in
the preceding display is preserved.

Choose $N=C_{N_0}\log\tau$ with a sufficiently large fixed
constant for any prescribed $N_0$. Use the compressed rule at
$t=0$ for $M^{-1}$ and integrate
\[
 \tfrac12\big((M+tI)^{-1}-(1+t)^{-1}I\big)\,dt
\]
over $[0,\infty)$ for $-\frac12\log M$. Symmetrize each
approximation and average the rule over grid origins and
inversion, with the appropriate label isometries. On a torus
use the grid on the covering space with periodically extended
coefficients, then periodize the averaged local rule. Every
single compression embeds in sufficiently large tori, so the
same comparison with the torus inverse applies. This construction
is equivariant under translations and inversion. Both propagation
and dependence on the coefficients are limited to $CN\ell$.

The error is at most $\tau^{-N_0}$ in operator norm by the
Schur test and in trace norm per output box, including the
indicated derivatives, on increasing the auxiliary accuracy.
For constant coefficients this includes any fixed number of
momentum derivatives of the symbols. Indeed commutation with a
spatial coordinate differentiates the multiplier and costs at
most the box separation plus two box diameters in the block
estimates.

\paragraph{A compact change of white coordinates.}
Write $D_*$ for the approximation to $-\frac12\log M$ and take
\[
 W=\sum_{m=0}^{n_*} D_*^m/m!,\qquad n_*=\lceil C'_{N_0}\log\tau\rceil .
\]
Then $W$ is self-adjoint and strictly positive, with propagation
and dependence radii $O(\ell(\log\tau)^2)=o(Lb_{j+1})$. For each
next block $C$ we have, through $k$ scaled profile derivatives,
\begin{equation}\label{eq:rr-white}
 WMW=I+Q_*,\qquad \|Q_*\|\le\tau^{-N_0},\qquad
 \|1_CQ_*\|_{\rm tr}\le\tau^{-N_0}.
\end{equation}

Here are details on the exponential approximation. Group into
boxes of side comparable to $N\ell$ and take the maximum of the row and column
sums of block operator norms. This norm is submultiplicative.
Replacing the block operator norms by trace norms in one factor
of a product bounds the corresponding trace sum of the product.
In the operator sums both logarithms cost $O(1+|\log r|)$.
Indeed use their full operator norms for adjacent boxes and the
exponential bounds for all others. Their trace sums cost a
polynomial in $\tau$, and the difference has arbitrarily small
power bounds in both sums.

Now telescope the difference of powers in the two exponential
series. Putting the trace estimate on the difference factor
costs at most $\exp(C(1+|\log r|))$ times the small error.
For the Taylor tail take one factor in trace norm. The tail
of $\sum_m (C(1+|\log r|))^m/m!$ past $n_*$ beats any prescribed
power of $\tau^{-1}$ by increasing $C'_{N_0}$. Derivatives
distinguish at most $k$ factors with polynomial bounds, costing
also a fixed power of $m$. Thus $W$ approximates $M^{-1/2}$ to
the stated accuracies. Since $M$ has finite range, multiplying
out and summing over the boxes of $C$ proves \eqref{eq:rr-white}.
Positivity follows from the uniform lower bound on $M^{-1/2}$.
In particular $W-I$ is trace class on finite tori. The operator
norms of $W$ and its scaled derivatives cost at most $C_* L^C$,
since \eqref{eq:rr-rowchange} removes the inverse powers of $\rho$
in the coefficients and the resolvents cost powers of $1/r$.
Thus $1_E T W$ has the same Hilbert--Schmidt bound on a unit cell $E$.

\paragraph{Jacobian.}
We have
\begin{equation}\label{eq:rr-det}
 \log\det W=\operatorname{Tr}D_*+\operatorname{Tr}g(D_*),\qquad
 g(z)=\log\left(e^{-z}\sum_{m=0}^{n_*}z^m/m!\right).
\end{equation}
On the disk of radius $R=C_4(1+|\log r|)$ for any fixed $C_4$,
take $n_*$ large enough that the argument of the logarithm
differs from one by at most $\tau^{-2N_0}$. Cauchy's estimate
bounds the $m$th coefficient of $g$ by $\tau^{-N_0}R^{-m}$,
and $g$ vanishes through order $n_*$. Insert next block
projections in each trace of a power. The paths have boundedly
many choices per step, including wrapping paths. Each path
and its dependence neighborhoods occupy at most $C(m+1)$
connected blocks. To sum paths meeting a given block choose
a visit to its fixed neighborhood as root, at cost $O(m+1)$.
Estimate one factor in trace norm, all others in operator norm.
Increasing $C_4$ absorbs the path count, the norm constant
and any fixed exponential support weight. Derivatives cost
only fixed polynomial losses. Thus the second trace gives
activities of arbitrarily small power size per next block.
The first trace is a sum of strictly local block traces.

\paragraph{The deterministic shift.}
For a prescribed mask $0\le\theta\le1$ use
\begin{equation}\label{eq:rr-Q}
 \mathcal Q(X,v)=\mathscr A(X,v)+
     \int\theta(x)\left|R_{n(x)}(Y-m(x))(x)\right|^2\,dx ,
 \qquad m(x)=\pi_j(B X(x)).
\end{equation}
Only points with $\theta>0$ require a center and its projective
axis $n(x)$. The imposed marking determines $\theta$ independently
of the profile and noise. Take $\mathcal R=\sqrt{\theta}R_{n(\cdot)}$
and write the integral as $\|\mathcal R Y-b_m\|^2$, with $b_m$
the output on the subtracted row constants. The normal equation is
\[
 M v=h_X,\qquad h_X=T^*((I-\mathcal R^*\mathcal R)r A X+\mathcal R^* b_m).
\]
Apply the compact inverse to $h_X$ to obtain $f$ and put
$Y^0=r AX+Tf$. Setting $v=f+W\xi/\sqrt\tau$ gives
\begin{equation}\label{eq:rr-shift}
 \tfrac{\tau}{2}\mathcal Q(X,v)=
 \tfrac{\tau}{2}\mathcal Q(X,f)+\tfrac12\|\xi\|^2+
 \tfrac12\langle\xi,Q_*\xi\rangle+
 \sqrt\tau\,\langle \xi,W(M f-h_X)\rangle .
\end{equation}
The linear coefficient has local $L^2$ norm at most
$\tau^{-N_0}(1+\|X\|_{\rm loc})$, also through $k$ scaled
derivatives, on increasing the inverse accuracy. Indeed the
residual operator has finite propagation. Restrict $X$ to the
dependence neighborhood, extend unread rows by zero, and use
the operator error there. By \eqref{eq:rr-eval} the affine term
costs at most $C_*$ times the square root of this volume.
Thus the bound is independent of the input farther away.
Equation \eqref{eq:rr-shift} is a Hilbert space identity.
In the corresponding Gaussian integral the identity term
$\|\xi\|^2/2$ supplies the reference measure. Only the
trace-class change and a finite-norm linear test remain,
as justified in Section~\ref{sec:rg-polymer}.

\paragraph{A common trace density.}
For a next block $C$ with $\theta=1$ on the dependence neighborhood,
compare $\operatorname{Tr}(1_C D_*1_C)$ to its value at a fixed
axis from the patch. The difference through $k$ scaled derivatives
is at most
\begin{equation}\label{eq:rr-trace}
 C_* L^C(d\varpi+\rho').
\end{equation}
Use the compressed resolvent identity in the integral for the
logarithm. The difference contains
$T^*(\mathcal R^*\mathcal R-R_n^*R_n)T$ between two resolvents
of norm at most $C/(r+t)$. The two localized $T$ factors cost
a polynomial in volume in Hilbert--Schmidt norm and the middle
difference costs $C_*(d\varpi+\rho')$ by \eqref{eq:rr-rowchange}.
The same small factor remains on differentiating. On arbitrary
masked patches the trace and its derivatives cost $C_*L^C$
per block.

To remove a number independent of the axis use the physical
homogeneous Hessian divided by $-\tau$. In the bulk this is
$H_n^{\rm ph}=H_n+E_n$, with $\|E_n\|\le C_*d L^{-4}$ by
the jet hypothesis and the block Schur test. Indeed the first
derivative of the centered row at a constant orbit point is
$R_n$ on the variation, since the change of the subtracted
constant is tangent. The physical Hessian is translation
invariant and covariant under simultaneous tensor and spatial
rotations by the pressure argument of \eqref{eq:jet-cov},
which applies at the input stage.

The homogeneous trace density computed with $H_n^{\rm ph}$ is
\[
 -\tfrac12\int\log\det\big(I-\widehat G(p)(I-H_n^{\rm ph}(p))\big)
                       \frac{dp}{(2\pi)^3}.
\]
Here we reversed the two factors in the nonidentity part of the
precision to take a finite-dimensional determinant. The density
is independent of $n$ by radiality of $G$ and physical covariance.
Since $\|E_n\|=o(r)$ both precisions have lower bound $cr$.
Changing $H_n^{\rm ph}$ to $H_n$ in the integrand costs at most
$C r^{-1}|\widehat G(p)|\|E_n\|$, integrable since
$0\le\widehat G\le\widehat A^2$. Compact truncation adds an
arbitrarily small power error per block. Together with
\eqref{eq:rr-trace} this leaves at most $C_*L^C(d+\rho')$
per regular next block after subtraction of the common density.

\subsection{Elliptic estimates on the mask transition}
\label{subsec:rr-mask}

In the transition to a prescribed marked region only a fraction
of the old row is active. The next estimate controls the normal
component with that same fraction. Fix an axis and put
$P=\Pi_N$, $H=R^*R$.

\paragraph{Constant mask.}
For $0\le t\le1$ let $\mathcal L_t=I-G+t GH$. Then
\begin{equation}\label{eq:rr-ell-constant}
 r\|y\|_2+\|(I-A^2)y\|_2+t\|P y\|_2
       \le C_*\|\mathcal L_t y\|_2 .
\end{equation}
Indeed $1-\widehat G$ lies between $\max(r,d_A)$ and $r+d_A$
by \eqref{eq:rr-bare} and the formula for $G$, so
$\mathcal L_t$ controls the first two terms.
The symbol $H(p)$ is even with $H(0)=H(0)P$ and
$\|\partial_p^l H\|_\infty\le C_l(1+h_j)^l$. For this last
bound convolve the symbol with a smooth frequency kernel whose
inverse transform equals one on the spatial support, using a
fixed cutoff dilated by $2h_j$. Thus
$\|H(p)-H(0)\|\le C(1+h_j)^2d_A(p)$.
Near zero $\widehat G$ is bounded below and $H(0)\ge cP$,
so the equation controls $t P y$ there by moving
$tG(H-H(0))y$ to the right. Away from zero $d_A$ is bounded
below.

\paragraph{Slowly varying mask.}
Take $0\le\theta\le1$ smooth with
\begin{equation}\label{eq:rr-mask}
 |\nabla\theta|\le (r+\theta)/(P_0 L),
\end{equation}
where $P_0$ is a large fixed polynomial in $1+h_j$.
Interpolating $\log(r+\theta)$ over a smoothed distance
gives a transition of width $O(P_0L\log(1/r))$ in the regular
collar, as detailed in Section~\ref{sec:marked}. With the same
translation invariant $R$, set $\mathcal L_\theta=I-G+G R^*\theta R$.
We claim
\begin{equation}\label{eq:rr-ell-variable}
 E(y):=r\|y\|_2+\|(I-A^2)y\|_2+\|\theta Py\|_2
     \le C_*\|\mathcal L_\theta y\|_2 .
\end{equation}

Choose a partition $\sum_i\sigma_i^2=1$ at length $P_1L$
with bounded overlap and derivatives of order $l$ bounded by
$C_l(P_1L)^{-l}$. Choose $P_1$ large before $P_0$. Freeze
$t_i$ at one point of each support. The errors in applying
\eqref{eq:rr-ell-constant} to $\sigma_i y$ are given by
\begin{align*}
 \mathcal L_{t_i}\sigma_i y-\sigma_i\mathcal L_\theta y
  &=[I-G+t_i GH,\sigma_i]y\\
  &\quad+\sigma_i G\big((t_i-\theta)H-[R^*,\theta]R\big)y .
\end{align*}
We estimate their $\ell^2_i(L^2)$ norms.

\begin{enumerate}
\item The commutator of $A^2$ costs $C E(y)/P_1$.
Split the increment of $\sigma_i$ times the shifted $y$ into
the part with unshifted $y$ and the product of two increments.
Evenness bounds the first by $C(P_1 L)^{-2}\|y\|$. The second
costs $C(P_1L)^{-1}\|d_A^{1/2}y\|$, where
$\|d_A^{1/2}y\|\le C L E(y)$. The other convolution in $G$ has
coefficient $r$ and range $O(L)$, costing $C r\|y\|/P_1$.
The same estimates apply to the commutator with $G$ on $Hy$
since $H$ commutes with scalar convolutions.
\item For $[H,\sigma_i]$ the first-order term is a derivative
of $\sigma_i$ multiplying the corresponding commutator of $H$
with a coordinate. Its multiplier has norm bounded by
$C(1+h_j)^2\min(|p|,1)$ by evenness. This costs $C_*E(y)/P_1$.
The remainder costs $C(h_j/(P_1L))^2\|y\|$. Indeed on each
output box of side $h_j$ and the interacting inputs, subtract
one affine Taylor polynomial of $\sigma_i$. Its remainder
has supremum $O((h_j/(P_1L))^2)$ and gradient
$O(h_j/(P_1L)^2)$. Apply the bounds on $H$ and its coordinate
commutator, then sum by overlap. This argument works for
operator kernels that are distributions.
\item On the support enlarged by the range of $G$,
$|\theta-t_i|\le C(P_1/P_0)(\theta+r)$ by \eqref{eq:rr-mask}.
Since $\|(\theta+r)Hy\|\le C_* E(y)$ by the estimate on
$H-H(0)$, the freezing error costs $C_*P_1 E(y)/P_0$.
For the last commutator, comparison on interacting $h_j$-boxes
gives
\[
 \|[R^*,\theta]R y\|\le
 C h_j(P_0 L)^{-1}\|(\theta+r)Ry\|\le C_*E(y)/P_0 .
\]
On tangents use $\|R\Pi_T y\|\le C\|d_A^{1/2}y\|$.
On normals move $\theta+r$ through $R$ using comparability
of this weight on the enlarged boxes.
\end{enumerate}
The left sides of \eqref{eq:rr-ell-constant} recover $E(y)$
up to the already estimated commutator with $A^2$ and variation
of $t_i$. Choose $P_1$ and then $P_0$ large enough to absorb
$C_*(P_1^{-1}+P_1/P_0)E(y)$. This proves \eqref{eq:rr-ell-variable}.

\paragraph{Derivative and sixth moment scales.}
For $\mathcal L_\theta y=rAX$ the preceding estimates imply
\begin{align}
 &\|y\|\le C_*\|X\|,\qquad
 \|(I-A^2)y\|+\|\theta Py\|+\|\nabla^2 y\|\le C_*r\|X\|,          \label{eq:rr-Htwo}\\
 &\|\nabla y\|+\|\sqrt{\theta+r}\,Py\|\le C_*L^{-1}\|X\|,\qquad
 \|\nabla(\sqrt{\theta+r}\,Py)\|\le C_*L^{-2}\|X\| .             \label{eq:rr-weight-normal}
\end{align}
At low frequencies use $|p|^2\le C d_A(p)$.
At high frequencies use $(I-G)y=r A X-G R^*\theta R y$ and
$\|R^*\theta R y\|\le C_*E(y)$ from the last commutator
estimate and $R^*\theta R=\theta H+[R^*,\theta]R$.
The multipliers $A,G$ smooth at high frequencies and
$1-\widehat G$ is bounded below there. Interpolation gives
the first estimate of \eqref{eq:rr-weight-normal}. For the
second write $w=\theta+r$, $v=Py$. Integration by parts gives
\[
 \|\sqrt w\,\nabla v\|^2
 \le \|wv\|\,\|\Delta v\|
    +(P_0L)^{-1}\|\sqrt w\,v\|\,\|\sqrt w\,\nabla v\|.
\]
Use the Hessian bound and $|\nabla\sqrt w|\le\sqrt w/(2P_0L)$.

\paragraph{Local comparison on a regular patch.}
Choose $m_*=m_{\mathbf a_j}(n_*)$ from the enlarged regularity
test. Keep the data on the entire dependence neighborhood of
the compact computation, of volume at most $C_*L^3$. Extend
$X-m_*$ by zero and the axes by $n_*$ outside, keeping the smooth
mask. The input deviation has norm at most $C_*L^{3/2}\rho'$.
For the exact minimizing argument on this extension,
$y=Y_*-m_*$ solves
\[
 (I-G+G\mathcal R^*\mathcal R)y
   =rA(X-m_*)+G\mathcal R^*(b_m-\mathcal R m_*).
\]
By \eqref{eq:rr-rowchange} the change from $\mathcal L_\theta$
has norm $C_*(d\varpi+\rho')=o(r)$ and the additional source
before $G$ has norm $O(C_*L^{3/2}(\rho')^2)$. Absorb the
operator change in \eqref{eq:rr-ell-variable}. This gives
\eqref{eq:rr-Htwo}--\eqref{eq:rr-weight-normal} with input norm
$C_*L^{3/2}\rho'$, since the extra forces retain the smoothing
by $G$.

The compact computation of $Y^0$ is unchanged on the patch.
Its difference from the exact solution on the extension is
$O(\tau^{-N_0})$ there for arbitrary $N_0$, also in fixed
spatial derivatives, by the inverse estimates and the final
smoothing in $rAX+Tf$. For the constant background $T^*m_*$
use the block error estimates with a distance weight of degree
greater than three and sum over the input boxes. This avoids
a volume factor from the torus. All auxiliary accuracies below
allow any fixed polynomial losses.

For a box $C$ of side $L$ in the active region or its stipulated
neighborhood the rescaled Sobolev inequalities now give
\begin{align}
 \|Y^0-m_*\|_{L^\infty(C)}&\le C_*\rho',                       \label{eq:rr-Yinf}\\
 \|\nabla Y^0\|_{L^6(C)}
   +\|\sqrt{\theta+r}\,\Pi_{N,n_*}(Y^0-m_*)\|_{L^6(C)}
      &\le C_* L^{-1/2}\rho'.                                \label{eq:rr-Ysix}
\end{align}
Use the $H^2$ embedding for the first bound and
$\|f\|_6\le C(\|\nabla f\|_2+L^{-1}\|f\|_2)$ for the second.
Changing the normal projection and center to any nearby orbit
point within $C_*\rho'$ changes the projected deviation by
$O(C_*(\rho')^2)$ pointwise, by the curvature estimate and
\eqref{eq:rr-Yinf}. Its $L^6$ cost is $O(C_*L^{1/2}(\rho')^2)$.

In particular, for unit cells $C_i\subset C$, enlargements
$C_i^+$ of polynomial radius in $h_j$ and nearby orbit points
$m_i$ of axis $n_i$, the following quantities have $\ell^6_i$
norm at most $C_*L^{-1/2}\rho'$,
\begin{align}
 &\|\nabla Y^0\|_{L^2(C_i^+)}
  +\|\sqrt\theta\,\Pi_{N,n_i}(Y^0-m_i)\|_{L^2(C_i^+)}
  +\|1_{C_i}(\mathcal R Y^0-b_m)\|_2
  +C_*(\rho')^2 .                                             \label{eq:rr-sixcell}
\end{align}
For the first two terms use H\"older and overlap, even with
$\sqrt{\theta+r}$ in place of $\sqrt\theta$.
For the row term subtract the mean tangent component at $n_*$
on the row neighborhood. Its size is $O(C_*\rho')$, so its
contribution at the varying axis is $O(C_*(\rho')^2)$ by
tangent annihilation and the angle between the planes.
The remaining tangent component is controlled by the gradient
by Poincar\'e's inequality. On the normal component use local
comparability of $\theta+r$ to move the weight through the
bounded row. This also proves the same assertion on old
blocks or with shifted test centers, at polynomial cost in $1+h_j$.

\subsection{Compact positive rows and reconstruction}
\label{subsec:rr-reconstruct}

At a fixed axis form the linear map $F_n$ from $X-m$ to $v_*-T^*m$ in
\eqref{eq:rr-S}, replacing the inverse by the compact approximation at
constant coefficients. Adjust this map by a convolution with a local
even probability times the missing value at zero momentum on the tangent
subspace. This correction has arbitrarily small operator norm with fixed
moments and derivatives by the preceding inverse comparison. Write
\[
 S_n^{\rm loc}=rA+TF_n,\qquad
 R'_{0,n} X=\frac1{\sqrt r}
 \left(\mathcal B(X,F_n X),\ R_n S_n^{\rm loc} X\right).
\]
This defines a row in the new coordinates by changing all spatial
variables by $L$, with the corresponding rescaling of probability
labels. In particular the quadratic normalization satisfies
\[
 \tau'\int |R'_{0,n}X|^2\,d(x/L)
 =\tau\int \big(|\mathcal B(X,F_nX)|^2+|R_n S_n^{\rm loc}X|^2\big)\,dx .
\]
Every row kills constant tangents by the zero-momentum adjustment. The
integrated quadratic coefficient differs from \eqref{eq:rr-map} by an
arbitrarily small error through the first fixed number of symbol
derivatives. Since the difference also kills constant tangents and is
even, the error satisfies the two-sided form bound with an arbitrarily
small multiple of $\Pi_N+d_B\Pi_T$. To see this, Taylor expand the
tangent and mixed blocks to second order at zero, and use the operator
bound away from zero. The row has range $O(h_j(\log\tau)^2)$ in new
units, which can be made a small fraction of $b_{j+1}$.

There is a local left reconstruction $J'_{0,n}$ for these rows. The rows
from \eqref{eq:rr-bare} contain $\partial_A X$, $\sqrt{1-r}(AX-Z)$, and
$\sqrt{\epsilon/(2r)}\,\partial_A Z$, where now $Z=TF_n X/(1-r)$. The
first reconstructs $X-AX$ by averaging over the difference variable with
a bounded density ratio, since $A^2$ is strictly positive on the compact
support of the density of $A$. Then
\begin{align*}
 \partial_B X&=\partial_B[(X-AX)+(AX-Z)]+\partial_B Z,\\
 \Pi_N X&=\Pi_N(X-AX)+(1-r)\Pi_N(AX-Z)+\Pi_N S_n^{\rm loc} X .
\end{align*}
In the first line use the exact telescoping of $\partial_B Z$ as $L$
translated unit differences, at cost $L\sqrt{2r/\epsilon}$ from the
stored row. In the second use the old $J_n$ on the old output with
factor $\sqrt r$. The support radius in new units is bounded by $C+C
h_j/L$, and
\begin{equation}\label{eq:rr-J}
 \|J'_{0,n}\|\le C\epsilon^{-1/2}+C\sqrt r\,\|J_n\|.
\end{equation}
Later duplication of the output into a fixed number of copies with one
untouched multiplies the right side by a fixed constant. Consequently
the norm can be kept bounded by a fixed polynomial in $1+h_{j+1}$
without repeated multiplication of unrelated polynomial losses. In the
co-rotating frames the reconstruction uses only the preceding $J_n$ and
fixed label maps. Its positive-order derivative terms therefore satisfy
\eqref{eq:RGaxis} at the next scale with room to spare.

\paragraph{Axis derivatives.}
Here is an estimate without an extra factor $L$ in the leading change of
the transported rows. Work first with the exact homogeneous minimizer on
deviations at zero center. At a frozen axis the norm of the old residual
in the joint square is at most
\[
 C\sqrt r\,\|\mathcal D'_n X\|,\qquad
 \mathcal D'_n=(\Pi_N,\partial_B),
\]
by \eqref{eq:rr-map} and the uniform tangent upper bound. Let $\partial$
denote an axis derivative in a co-rotating frame scaled by $\rho'$. The
variation of the minimizing $v$ satisfies
\[
 \langle w,M\partial v\rangle
 =-\langle RY,(\partial R)Tw\rangle
  -\langle(\partial R)Y,RTw\rangle .
\]
The bare rows commute with the common tensor rotation. For
$1\le l\le k+2$ reconstruction and \eqref{eq:RGaxis} give
\[
 \|(\partial^l R)z\|\le
 C_*d\varpi^{\min(l,k-2)}\|Rz\|,\qquad z=Y\ \text{or}\ Tw.
\]
As $\|RTw\|\le\|M^{1/2}w\|$, testing with $w=\partial v$
bounds $\|M^{1/2}\partial v\|$ by $C_*d\varpi$ times the
old residual norm. At order $q$ the right side is a sum of
pairings of $(\partial^lR)Tw$ with
$(\partial^m R)\partial^u Y$, where $l+m+u=q$ and $l+m>0$.
For $u>0$ use $\partial^uY=T\partial^u v$ and the preceding
precision bounds. The exponents of $\varpi$ add to at least
$\min(q,k-2)$. The part of the output derivative from
$\partial^q v$ has norm $\|M^{1/2}\partial^q v\|$ before
division by $\sqrt r$. This proves inductively, for $1\le q\le k+2$,
\begin{equation}\label{eq:rr-rowaxis}
 (\rho')^q\|\partial_n^q R'_{0,n}X\|
      \le C_*d\varpi^{\min(q,k-2)}\|\mathcal D'_n X\|.
\end{equation}
For the compact truncation the error in the tangent difference estimate
follows from annihilating constant tangents after adjustment and
bounding the first momentum derivative of the error. Since $d'/d\asymp
L^{-(1-2a+0.01)}$ and $a>1-2a+0.01$, these bounds have a strict power of
$L$ to spare at the next scale. This is why the polynomial constants
from the finite number of applications of reconstruction need not be
carried as products through the entire induction.

\subsection{Comparison with the positive deterministic rows}
\label{subsec:rr-detcompare}

Work on a patch with $\theta=1$ throughout its compact dependence
neighborhood. Fix a comparison center $m_*=m_{\mathbf a_j}(n_*)$
provided by the enlarged test, keeping it fixed in all profile
derivatives. As in the proof of \eqref{eq:rr-Yinf} extend $X-m_*$
by zero and the axis by $n_*$ outside that neighborhood, here
with $\theta=1$ everywhere. The neighborhood has volume at most $C_*L^3$.
First compare exact minimizers on the extension. The compact
approximations have negligible errors on the patch.

\paragraph{Comparison in the precision norm.}
For the constant axis write the minimizing noise as $T^*m_*+w_*$
and $y_*=rA(X-m_*)+Tw_*$. With $R_*=R_{n_*}$ let
\[
 b_*=\big(\mathcal B(X-m_*,w_*),R_* y_*\big),\qquad
 \mathcal L w=\big(\mathcal B(0,w),R_*Tw\big).
\]
Thus $\mathcal L^* b_*=0$ and $\|w\|_*=\|\mathcal L w\|$
is the constant precision norm. By \eqref{eq:rr-map},
reconstruction and \eqref{eq:rr-Htwo},
\[
 \|b_*\|+\|\mathcal D_{n_*}y_*\|\le C_*\sqrt r\,L^{3/2}\rho',
 \qquad \|y_*\|\le C_* L^{3/2}\rho'.
\]
These bounds hold through $k$ scaled derivatives since the
constant solution on deviations is linear.

Write the old variable row on deviations $y$ from $m_*$ as
$R_*y+\Delta R\,y+e$, with $e$ the change of center. By
\eqref{eq:rr-rowchange} in fixed frames, also for all coefficient
derivatives through $k$,
\[
 \|\Delta R\,y\|\le C_*(d\varpi\|\mathcal D_{n_*}y\|+\rho'\|y\|),
 \qquad \|e\|\le C_* L^{3/2}(\rho')^2.
\]
Set $\mathcal T w=(0,\Delta R\,Tw)$ and $b_\Delta=(0,\Delta R\,y_*+e)$.
The precision controls $\|R_*Tw\|$ and $\sqrt r\|Tw\|$ by
\eqref{eq:rr-prec}. Hence with $\delta_*=C_*(d\varpi+L\rho')$
we have
\[
 \|\mathcal T w\|\le\delta_*\|w\|_*,
 \qquad
 \|b_\Delta\|\le\delta_*\sqrt r\,L^{3/2}\rho'.
\]
For the displacement $\Delta w$ of the minimizer the new
residual is $b_*+b_\Delta+(\mathcal L+\mathcal T)\Delta w$.
Its normal equation reads
\[
 (\mathcal L+\mathcal T)^*(\mathcal L+\mathcal T)\Delta w
    =-\mathcal T^* b_*-(\mathcal L+\mathcal T)^* b_\Delta .
\]
The left form dominates $(1-\delta_*)^2\|\cdot\|_*^2$ and the
right side in dual norm is bounded by $C_*\delta_*\sqrt r\,
L^{3/2}\rho'$. Each differentiated operator on the left contains
a derivative of $\mathcal T$, with the same small relative bound.
Solving successively through order $k$ gives, also for the change
of residual on the patch,
\begin{equation}\label{eq:rr-vchange}
 \|\Delta w\|_*\le C_*(d\varpi+L^C\rho')\sqrt r\,L^{3/2}\rho' .
\end{equation}
For compact minimizers use the local $L^2$ norm of the rows
$\mathcal L\Delta w$ on the patch after including the truncation
errors.

\paragraph{Regularity of the old argument.}
For $y=Y^0-m_*$ we obtain through $k$ scaled derivatives
\begin{equation}\label{eq:rr-ysmooth}
 \|y\|_\infty\le C_*\rho',\quad
 \|\nabla y\|_2\le C_*L^{3/2}\rho'/L,\quad
 \|\nabla^2 y\|_2+\|\Pi_{N,n_*}y\|_2\le C_*L^{3/2}\rho'/L^2 .
\end{equation}
At positive order $q$ one may replace $\rho'$ by $\rho\varpi^q$.
Indeed $y_*$ has these estimates by \eqref{eq:rr-Htwo} with
$t=1$ and rescaled embedding, and its higher derivatives vanish.
For $y-y_*$ use \eqref{eq:rr-vchange}, $\|\Delta w\|\le
C r^{-1/2}\|\Delta w\|_*$ and smoothing by $T$. Including the
compact errors this costs $C_*L^C(d+\rho')\rho'$ in all the
required norms, smaller than $\rho\varpi^k/L^2$ for small
enough $\kappa$.

\paragraph{Comparison of the squares.}
On an exterior next block put
\[
 \mathcal B^0(X)=\big(\mathcal B(X,f),R_{n(x)}(Y^0-m(x))\big),
 \qquad m(x)=\pi_j(BX(x)).
\]
In integrated square replace this by
$\sqrt r\,R'_{0,n(x)}(X-m(x))$. The error including the
physical factor $\tau$ is bounded through order $k$ by
\begin{equation}\label{eq:rr-detcost}
 C_*\tau r L^3(\rho')^2(d\varpi+L^C\rho')
 \ \le\ C_*\eta L^{1-3a}+C_*\tau r L^{3+C}(\rho')^3 .
\end{equation}
Indeed \eqref{eq:rr-vchange} bounds the change from $b_*$ to
$\mathcal B^0$ on this block. At the fixed axis the compact
row times $\sqrt r$ agrees with $b_*$ to negligible error.
Varying its axis and center costs the same bound as
\eqref{eq:rr-vchange} by \eqref{eq:rr-rowaxis}, \eqref{eq:rr-eval}
and annihilation of constant tangents, now in the new coordinates.
Multiply the difference estimate by the bound on the two norms,
$C_*\sqrt r L^{3/2}\rho'$ in old units, and use the product rule.

The same cost applies to changing the prescribed old row center
at $Y^0$ to its actual value $\pi_j(AY^0)$.
By \eqref{eq:rr-ysmooth} its displacement from $m_*$ and its
scaled derivatives are $O(C_*\rho')$, and the difference and
normal norms of $y$ are $O(C_*\sqrt r L^{3/2}\rho')$.
Apply \eqref{eq:rr-rowchange} to both choices of center.

\subsection{A local cancellation for the transported regular remainder}
\label{subsec:rr-slow}

We now evaluate the old $V_U$ at $Y^0$ on the regular plateau.
The difficulty is the factor $L^3$ in the number of old blocks.
A quadratic expression in the gradient of a slowly varying orbit
point can still cost $C_*\eta L\varpi^2$, larger than the target.
We first move the linear terms between nearby blocks by an exact
identity. The resulting quadratic density is small on rank-one
gradients by the bulk Hessian hypothesis. Its remaining part,
alternating in pairs of tangent arguments, will enter the new
positive rows in Section~\ref{subsec:rr-alt}.

\paragraph{An orbit profile.}
Put $m_s=\pi_j(AY^0)$. On an enlarged next block $C$
the following bounds hold, also through $k$ scaled profile derivatives,
\begin{align}
 \sup_C |m_s-m_*|+\sup_C|\nabla m_s| &\le C_*\rho', \notag\\
 \left(\sum_{i\subset C}\sup_i|\nabla m_s|^2\right)^{1/2}
                       &\le C_* L^{3/2}\rho'/L,\notag\\
 \left(\sum_{i\subset C}\sup_i|\nabla^2 m_s|^2\right)^{1/2}
       +\|Y^0-m_s\|_{L^2(C)}
                       &\le C_* L^{3/2}\rho'/L^2 .           \label{eq:rr-smooth}
\end{align}
Here $i$ ranges over old blocks or unit cells. Enlargements of
polynomial radius in $h_j$ cost a polynomial by overlap. Apply
$\sup_i|A f|\le C\|f\|_{L^2(i^+)}$ and
\eqref{eq:rr-ysmooth}, with $i^+$ enlarged by the convolution radius.
Evenness bounds the smoothing error in $L^2$ by the local Hessian
norm. The linear part of the projection error at $m_*$ vanishes
on tangents by \eqref{eq:rg-retraction}. Its quadratic remainder
has $L^2$ norm $O(C_* L^{3/2}(\rho')^2)$. In the second derivative
of the composition, a product of two first spatial derivatives
uses one supremum and one summed bound. The extra $\rho'$
absorbs the missing power of $L$.

At positive parameter order $q$ one can replace $\rho'$ by
$\rho\varpi^q$ throughout \eqref{eq:rr-smooth}. Indeed the
linear terms have these estimates by \eqref{eq:rr-ysmooth}.
Products of $m$ differentiated inputs of total order $q$
carry $\rho^m\varpi^q$, so for $m\ge2$ the excess power of
$\rho$ absorbs any fixed polynomial loss in $L$.

\paragraph{One translated function.}
Keep the deterministic evaluations of $|U|>C_5\log\tau$ separately.
After decreasing the old exponential rate their sum per old
block is smaller than any prescribed power of $\tau^{-1}$ for
$C_5$ sufficiently large. Indeed composition with $Y^0$ uses
\eqref{eq:rr-ysmooth} locally at each site, with no common
axis required over $U$. Including the compact dependence
neighborhoods, a connected set of $s$ old blocks meets at most
$C(1+s b_j/(L b_{j+1}))$ next blocks. Walk a doubled spanning
tree and divide the walk into pieces of length $L b_{j+1}$.
This transfers the estimate to any fixed new support exponent,
even after counting the old roots in an enlarged next block.
Take tori larger than all fixed cutoffs at this step. Wrapping
activities stay in the tail.

Write $b=b_j$, $C_0=[-b/2,b/2)^3$ and $x_i=bi$, placing the
origin at an old block center. Assign $1/|U|$ of each remaining
$V_U$ to each of its blocks. The sum at anchor $i$ is the translate
of one function $F$ on the blocks at offsets $e\in I$, where
$I$ is a symmetric cube of radius $O(\log\tau)$. Inversion
acts by $(e,z)\mapsto(-e,-z)$ for $z\in C_0$ and preserves $F$.
On the Hilbert sum of the block $L^2$ spaces,
$\|D^qF\|\le C_*\eta\rho^{-q}$ through $q=k$ by \eqref{eq:RGreg}.
All segments used below stay in the common domain since
$C_*\rho'=o(\rho)$, including the margins for old tests.

At constant $m\in\mathcal M_j$ write
$P_e^0(m)$ for the partial derivative in block $e$, acting on
$L^2(C_0)$, and $C(m)=D^2F(m)$. Up to an arbitrarily small
power error,
\begin{equation}\label{eq:rr-anchorjets}
 F(m)=0,\qquad \sum_{e\in I}P_e^0(m)=0.
\end{equation}
Before truncation these follow in the bulk from the zero density
and the zero first variation, the latter tested on a single
block with arbitrary shape. Differentiate the identities on
the orbit through orders $k$ and $k-1$ respectively. The
discarded tails still have arbitrary power accuracy after
all fixed losses in $\rho^{-1}$ and the stencil size.

\paragraph{Smoothing coefficients on the orbit.}
The first and second derivatives of $F$ used as coefficients have
only $k-1$ and $k-2$ derivatives. We use a linear smoothing
$\mathfrak S$ in orbit charts at width $\rho'$.
Multiply by a smooth partition of unity supported inside the
charts, extend by zero and convolve with a smooth compact kernel
of mass one whose moments of orders $1,\ldots,k$ vanish. Such
a kernel is a linear combination of dilates of a single bump,
by a Vandermonde system. Sum the results on the charts, using
fixed smooth local frames for tensor components. For Banach-valued
$f$ satisfying $\|\partial^q f\|_\infty\le M_f\rho^{-q}$
through $s\le k$, this gives
\begin{align}
 (\rho')^q\|\partial^q(f-\mathfrak S f)\|_\infty
       &\le C M_f\varpi^s &&(0\le q\le s), \notag\\
 (\rho')^q\|\partial^q\mathfrak S f\|_\infty
       &\le C_q M_f\varpi^{\min(q,s)} &&(0\le q\le k+2).
                                                               \label{eq:rr-moll}
\end{align}
For the first line use Taylor expansion of the $q$th derivative
through degree $s-q-1$ when $q<s$ and the direct bound at $s$.
For $q>s$ in the second line put $q-s$ derivatives on the kernel.
Smooth chart and frame factors preserve the estimates.

\paragraph{Exact redistribution.}
Subtract $\sum_e P_e^0$ from $P_0^0$, a negligible change by
\eqref{eq:rr-anchorjets}, and apply the same $\mathfrak S$
to each member of the adjusted array. Denote the result by $P_e$.
Linearity and inversion give
\[
 \sum_e P_e(m)=0,\qquad P_{-e}(m)[f(z)]=P_e(m)[f(-z)] .
\]
Set $m_i=m_s(x_i)$, $g_i=\nabla m_s(x_i)$,
$t_i(z)=Y^0(x_i+z)-m_i$, and $\Delta_e m_i=m_{i+e}-m_i$.
Let $F_i$ be $F$ evaluated on $Y^0$ at anchor $i$. Use the replacement
\begin{align}
 F_i^\sharp={}&F_i-\sum_e P_e(m_{i+e})[t_{i+e}]\notag\\
 &-\tfrac12\sum_e\big(P_e(m_i)+P_e(m_{i+e})\big)[\Delta_e m_i].
                                                   \label{eq:rr-counter}
\end{align}
The first subtraction sums to zero upon fixing the endpoint
$i+e$. In the second, the test is constant in $z$, so exchanging
$(i,e)$ with $(i+e,-e)$ reverses the sign. Both cancellations are exact for the smoothed coefficients. With prescribed
holes keep the unmatched terms from pairs crossing the boundary,
as in Section~\ref{sec:rg-close}. Each has norm at most $C_*\eta$
through $k$ derivatives by \eqref{eq:rr-smooth} and
\eqref{eq:rr-moll}. There are at most $C_*L^C$ per incident next
block. The stencil including the response neighborhoods fits
within a small fraction of a next block in diameter.

\paragraph{The quadratic density.}
Put $d_e=be$, $u_g(e,z)=g(d_e+z)$ for a tangent-valued linear
map $g$, and let $1_e$ insert a test in block $e$ alone.
In the first argument of $C(m)$ a constant denotes a constant on
all the blocks. Define
\begin{equation}\label{eq:rr-density}
 N(m,g)=\tfrac12 C(m)[u_g,u_g]
       -\tfrac12\sum_e C(m)[g d_e,1_e g(d_e+2z)] .
\end{equation}
Its coefficients have bounds $C_*\eta\rho^{-2-q}$ through order
$q=k-2$. For $0\le q\le k-3$ the sum over old anchors in a next
block of the absolute errors in
\[
 F_i^\sharp \simeq b^{-3}\int_{x_i+C_0}
                N(m_s(x),\nabla m_s(x))\,dx
\]
at scaled derivative order $q$ is at most
\begin{equation}\label{eq:rr-pay}
 C_* L^3\eta\big(\varpi^3 L^{-2}+\varpi^2 L^{-3}
                    +\varpi^2 L^{-4}+\varpi^{k-1}\big)+O(\tau^{-N_0}).
\end{equation}
The tests and profile are common to the sum. We take the supremum
after summing, since we group the anchors into one new activity.

To prove this estimate write the profile in the stencil as $m_i+u_i$
with $u_i(e,z)=\Delta_e m_i+t_{i+e}(z)$. By \eqref{eq:rr-smooth}
both summands cost $C_*\rho'$ uniformly and $C_*L^{3/2}\rho'/L$
in the $\ell^2$ sum of local $L^2$ norms over anchors. The errors
in the replacements
\[
 \Delta_e m_i\longmapsto g_i d_e,\qquad
 t_{i+e}(z)\longmapsto g_i z
\]
cost $C_* L^{3/2}\rho'/L^2$ in the same summed norm. This follows
from the affine Taylor estimate on the stencil and the bound on
$Y^0-m_s$. The bounds hold also for differentiated increments.

For estimates through order $k-3$ use $P_e^0$ in
\eqref{eq:rr-counter}, paying at most the last term of
\eqref{eq:rr-pay} and a negligible error by \eqref{eq:rr-moll}.
Taylor expansion of $F(m_i+u_i)$ through degree two leaves,
besides its negligible constant and cubic remainder,
\[
 \tfrac12 C(m_i)[u_i,u_i]
 -\sum_e\big(P_e^0(m_{i+e})-P_e^0(m_i)\big)
            [t_{i+e}+\tfrac12\Delta_e m_i].
\]
Extend $P_e^0$ off the orbit by nearest-point projection and
expand the difference to first order. Its derivative in a tangent
direction $v$ on a test $f$ is $C(m_i)[v,1_e f]$.
Thus the indicated replacements give precisely $N(m_i,g_i)$.
Every cubic error uses one uniform increment and two summed
ones, costing $C_*L^3\eta\varpi^3/L^2$. In the quadratic terms
one or two replacement errors cost the next two terms of
\eqref{eq:rr-pay} by Cauchy--Schwarz. Averaging $N$ over the
cell costs the same bounds, since its spatial derivative contains
three gradients or a gradient times a Hessian. In these estimates
differentiate the integral Taylor remainders. Each differentiated
increment retains its bound and each differentiated input of a
coefficient costs at most $C_*\rho'/\rho$. This uses at most
$q+3$ derivatives of $F$.

\paragraph{What the Hessian detects.}
For a tangent vector $v$ and spatial covector $p$, write
$l(e,z)=p\cdot(d_e+z)$. From \eqref{eq:rr-density},
\begin{equation}\label{eq:rr-rankone}
 N(m,v\otimes p)=\tfrac12 C(m)[v l,v l]
                -\tfrac12 C(m)[v,v l^2]
                +O(\tau^{-N_0})|v|^2|p|^2 .
\end{equation}
The missing term $(p\cdot z)^2$ in the second test has negligible
sum by differentiating \eqref{eq:rr-anchorjets} along $v$.
The displayed main terms are half the coefficient of $t^2$ in
$C(m)[v e^{it l},v e^{-it l}]$ by complex multilinearity.

This last expression is the Hessian on opposite plane waves per
anchor. In the sum translate the first test block to the origin
and group by the offset of the second block. The common translation
phases cancel. Each second derivative in $t$ costs at most the
square of the spatial separation, bounded by $C_* (1+|e-e'|)^2$
for blocks $e,e'$ and unit $p$. The moment hypothesis on the
summed bulk Hessian, and the exponentially small tail with these
same moments, therefore give
\[
 |N(m,v\otimes p)|\le C_*\eta\rho^{-2}L^{-4}|v|^2|p|^2 .
\]

Write $g_i$ here for the three tangent columns of $g$.
For each mixed term in $g_i,g_l$, split the bilinear coefficient
into symmetric and alternating parts in the tangent arguments.
Let $N_{\rm s}$ contain the diagonal and symmetric terms. The rest is
\[
 N_{\rm a}(m,g)=\sum_{i<l}\omega_{il,m}(g_i,g_l)
\]
for two-forms $\omega_{il}$ on the orbit. Testing $p=e_i,e_i+e_l$
and polarizing in $v$ bounds the coefficients of $N_{\rm s}$
by $C_*\eta\rho^{-2}L^{-4}$. Whenever a profile derivative hits
such a coefficient we can instead use the a priori derivative
bounds of \eqref{eq:rr-density}. At least one factor $\rho'/\rho$
then occurs. Thus the coefficient composed with $m_s$ costs
$C_*\eta\rho^{-2}(L^{-4}+\varpi)$ through $k-3$ derivatives.
Together with two gradients this suffices.

Apply $\mathfrak S$ to the two-forms in local frames, preserving
alternation, and denote the resulting density by $\widetilde N_{\rm a}$.
By \eqref{eq:rr-moll} the smoothing error in the coefficients is
$C_*\eta\rho^{-2}\varpi^{k-2}$ in scaled norms through order $k-2$.
Hence replacing $N$ by $\widetilde N_{\rm a}$ in the preceding
comparison adds at most
\[
 C_*L^3\eta\varpi^2 L^{-2}(L^{-4}+\varpi+\varpi^{k-2})
\]
through order $k-3$.

\paragraph{The top derivatives.}
The new activity groups the following terms by next block,
\begin{equation}\label{eq:rr-after}
 F_i^\sharp-b^{-3}\int_{x_i+C_0}
          \widetilde N_{\rm a}(m_s(x),\nabla m_s(x))\,dx .
\end{equation}
For $q=k-2,k-1,k$ use this formula directly. By
\eqref{eq:rr-ysmooth}--\eqref{eq:rr-smooth} a positive derivative
of order $j$ of $Y^0,m_s,\nabla m_s$ or an increment costs
$C_*\rho\varpi^j$ locally. Hence $D^q F_i$ in scaled tests costs
$C_*\eta\varpi^q$. In \eqref{eq:rr-counter}, each composed $P_e$
at order $j$ costs $C_*\eta\rho^{-1}\varpi^{\min(j,k-1)}$.
Indeed, each order $u$ derivative of its argument supplies
$C_*\rho'\varpi^{u-1}$ in \eqref{eq:rr-moll}. The composed
two-form coefficients similarly cost
$C_*\eta\rho^{-2}\varpi^{\min(j,k-2)}$. Each of the one or two
remaining factors contributes $\rho$ and, at order $l$, at
least $\varpi^l$. The product rule therefore bounds every term
by $C_*\eta\varpi^{k-2}$ per anchor, using only $k$ derivatives
of the input activities.

Combining the two ranges of derivative orders gives the new scaled
norm per next block
\begin{equation}\label{eq:rr-contract}
 C_*\eta\left(L^{1-3a}+L^{-2a}+L^{3-a(k-2)}\right)
       +O(\tau^{-N_0}).
\end{equation}
One can include the full block and all neighboring blocks used
by the compact rules in the support. Any fixed new exponential
weight changes this bound only by a constant. The largest power
is $1-3a=-0.44$, compared to $-0.04$ for $\omega'\eta'/\eta$.

\subsection{Keeping the alternating density in positive local rows}
\label{subsec:rr-alt}

We must add back the density subtracted in \eqref{eq:rr-after}
even when the exterior has holes. We factor its two gradients
through the existing rows, then keep the change of anchor as
an explicit sum over pairs of blocks.

\paragraph{Recovering the gradients.}
Write $x$ in old units and $\bar x=x/L$ in new units. For fixed
axis $n$ put
\[
 K_n X=L P^{\parallel}_{\mathbf a_j,n}\nabla_x
                    A S_n^{\rm loc}X ,
\]
with $P^{\parallel}$ acting on each tensor column. This field
of triples in new coordinates annihilates constants. It factors
locally through $R'_{0,n}$. Indeed there is a fixed bounded
operator $B_\nabla$ of bounded old range such that
$\nabla A=B_\nabla\partial_A$. To see this use
\[
 \nabla Af(x)
 =-\int \nabla A(z)\big(f(x+z)-f(x)\big)\,dz .
\]
Thus $B_\nabla$ integrates the difference input against
$-\sqrt2\,\nabla A(z)\,dz$. It is bounded by Cauchy--Schwarz
since $A^2$ has a positive lower bound on the support of
$\nabla A$. It acts at a single spatial point and has the
inversion sign of a gradient.

Let $\operatorname{pr}_{\rm old}$ select the component
$R_nS_n^{\rm loc}/\sqrt r$ of $R'_{0,n}$, and
$\operatorname{pr}_{\rm diff}$ the difference channel of $J_n$.
With spatial coordinates rescaled in each operator,
\[
 L_n^\flat=L\sqrt r\,P^{\parallel}_{\mathbf a_j,n} B_\nabla
                   \operatorname{pr}_{\rm diff}J_n
                   \operatorname{pr}_{\rm old},
 \qquad L_n^\flat R'_{0,n}=K_n .
\]
Thus $L_n^\flat$ has range $O((1+h_j)/L)$ in new units
and norm $C_*$ since $L\sqrt r\le1$. Only $J_n$ varies in the
co-rotating frames. By \eqref{eq:RGaxis} and \eqref{eq:rr-rowaxis},
for $1\le q\le k+2$,
\begin{align}
 \|K_n X\|&\le C_*\|\mathcal D'_n X\|,\notag\\
 (\rho')^q\|\partial_n^q K_n X\|
       &\le C_*d\varpi^{\min(q,k-2)}\|\mathcal D'_n X\|.
                                                        \label{eq:rr-K}
\end{align}
The analogous bounds for $L_n^\flat$ use the full input norm.
In fixed frames the full operator derivative estimates include
an additional $C_*\rho'$.

Let $n(x)$ be the axis of $m(x)=\pi_j(BX(x))$.
On a regular next block we claim, through $k$ scaled derivatives,
\begin{equation}\label{eq:rr-gradchange}
 \big\|L\nabla_x m_s(x)-(K_{n(x)}X)(\bar x)\big\|_{L^2_{\bar x}}
      \le C_*(d\varpi+L^C\rho')\rho' .
\end{equation}
First fix $n_*$. In the chain rule for $\nabla_x m_s$ the derivative
of $\pi_j$ differs from $P^{\parallel}_{\mathbf a_j,n_*}$ by
$C_*\rho'$ by \eqref{eq:rr-ysmooth}, and
$L\nabla_x AY^0$ has local new norm $C_*\rho'$.
To replace $Y^0$ by the homogeneous response, apply
$B_\nabla\operatorname{pr}_{\rm diff}J_{n_*}$ to the old
residual difference in \eqref{eq:rr-vchange}, including the
negligible truncation errors. The conversion to new norms and
derivatives costs $L^{-3/2}L$, leaving $L\sqrt r\le1$.
Finally subtract $m_*$ and use \eqref{eq:rr-K} and
\eqref{eq:rr-eval} on $X-m_*$ to vary the axis.

\paragraph{The quadratic correction.}
Define the symmetric matrix $C_n$ on triples of ambient tensors by
\begin{equation}\label{eq:rr-C}
 \langle g,C_n g\rangle
 =-\frac{2L}{b^3\tau'}\,
       \widetilde N_{\rm a}\big(m_{\mathbf a_j}(n),\Pi_{T,n}g\big).
\end{equation}
The sign accounts for the negative quadratic in the exponent.
By \eqref{eq:rr-moll} and $L/\tau'=1/((1-\epsilon)\tau)$,
\[
 \|C_n\|\le C_*d,\qquad
 (\rho')^q\|\partial_n^q C_n\|\le C_*d\varpi^{\min(q,k-2)}
           \quad(1\le q\le k+2)
\]
in either system of frames. Per next block the sum of the
integrals subtracted in \eqref{eq:rr-after} equals
\[
 -\tfrac12\tau'\int
    \left\langle (K_{n(x)}X)(\bar x),
                 C_{n(x)}(K_{n(x)}X)(\bar x)\right\rangle\,d\bar x
\]
up to a local error bounded through order $k$ by
\begin{equation}\label{eq:rr-alt-error}
 C_*\tau'(\rho')^2 d(\varpi+L^C\rho').
\end{equation}
Indeed the net factor from volume and two derivatives is $L$.
Changing from the axis of $m_s(x)$ to $n(x)$ in $C_n$ costs
$C_*d\varpi$ since the two centers are $O(C_*\rho')$ apart
and all their positive scaled derivatives are $O(C_*\rho')$.
For the two gradients use \eqref{eq:rr-gradchange} and
Cauchy--Schwarz. The term with $\varpi$ in \eqref{eq:rr-alt-error}
is $O(C_*\eta L\varpi^3)$.

For each constant $n$,
\[
 K_n^* C_n K_n=0.
\]
Indeed each summand in the integrated form pairs two partial
derivatives of the same linear profile against a constant
alternating form. Integration by parts and commutation of the
derivatives give zero, first on compactly supported smooth
inputs and then by continuity. This identity holds also on
a torus and uses the actual compact response $S_n^{\rm loc}$.

Set $D_n^\flat=(L_n^\flat)^* C_n L_n^\flat$ and use the new row
\begin{equation}\label{eq:rr-dup}
 R'_{1,n}=
 \frac{1}{\sqrt2}
 \begin{pmatrix}
 R'_{0,n}\\
 (I+D_n^\flat)R'_{0,n}
 \end{pmatrix}.
\end{equation}
Apply $\sqrt2 J'_{0,n}$ to the first component to reconstruct
$\mathcal D'_n$. For fixed $n$ the Hessian increases by
$\frac12(D_n^\flat R'_{0,n})^*(D_n^\flat R'_{0,n})$, bounded by
$C_*d^2(\Pi_N+d_B\Pi_T)$. The scaled co-rotating derivative
of order $q$ of the new row costs at most
$C_*d\varpi^{\min(q,k-2)}$ relative to $\mathcal D'_n$ by
\eqref{eq:rr-rowaxis} and \eqref{eq:rr-K}. This is smaller
than the target $d'$ by a strict power of $L$. The range
remains a small fraction of $b_{j+1}$. At varying axis the
square of the added term costs $C_*\tau'd^2(\rho')^2$ per
regular next block through $k$ derivatives by \eqref{eq:rr-eval}.

\paragraph{Moving the cross term between blocks.}
For fixed $n$ let $u_n=R'_{0,n}(X-m_{\mathbf a_j}(n))$ and set
\[
 P_{il}(n)=\left\langle 1_i C_n L_n^\flat u_n,\,
                              L_n^\flat 1_l u_n\right\rangle ,
\]
where $1_i,1_l$ restrict to next blocks. Since $K_n$ kills
constants, we have the two identities
\[
 \int_i\langle K_n X,C_n K_n X\rangle=\sum_l P_{il}(n),
 \qquad
 \int_l\langle u_n,D_n^\flat u_n\rangle=\sum_i P_{il}(n).
\]
The second integrand is the cross term of \eqref{eq:rr-dup}.
Each sum has boundedly many offsets. The identities concern
fixed operators, before evaluation at a varying axis.

In each block freeze the axis at $n_i$, obtained from the same
coarse average at its center. This changes either integral by
at most $C_*d\varpi(\rho')^2$, before multiplication by
$\tau'$, through $k$ scaled derivatives. Indeed apply
\eqref{eq:rr-eval} to each frozen operator, including the
product $D_n^\flat R'_{0,n}$ in the changed row. After
subtracting a common local $m_*$, the inputs have norm
$C_*\rho'$. The variation of $C_n$ costs $C_*d\varpi$, that
of $L_n^\flat$ or $R'_{0,n}$ costs $C_*(d\varpi+\rho')$,
and changing the subtracted center inside a row costs
$C_*(\rho')^2$ by tangent annihilation. The product rule
then gives the claimed bound, as well as
\[
 |P_{il}(n_i)-P_{il}(n_l)|\le C_*d\varpi(\rho')^2
\]
in the same norms on interacting regular pairs. Assign these
differences to the pair supports. Across a hole retain the
unmatched $P_{il}$ at the regular endpoint with the sign
of its occurrence. It costs $C_*d(\rho')^2$, hence at most
$C_*\eta L^{1-2a}$ after multiplication by $\tau'$, per
incident next block. All inputs lie in the regular collar.

\begin{lemma}[The deterministic contribution]\label{lem:det-step}
Under the hypotheses of Section~\ref{sec:statement}, work
on the regular exterior with the coefficient choices above.
The deterministic regular terms consist of the constant trace density,
the quadratic reference with rows \eqref{eq:rr-dup} at the old orbit
coefficients, and regular local activities. The latter have new scaled
norm per next block bounded by
\begin{equation}\label{eq:rr-total}
 C_*\left[
 \eta\big(L^{1-3a}+L^{-2a}+L^{3-a(k-2)}\big)
 +L^C\big(d+\rho'+\tau(\rho')^3\big)
 +\tau' d^2(\rho')^2\right]+O(\tau^{-N_0}).
\end{equation}
\end{lemma}
\begin{proof}
Sum \eqref{eq:rr-trace}, \eqref{eq:rr-detcost},
\eqref{eq:rr-contract}, the local alternating correction and the
negligible truncation errors. The only long regular supports in this
calculation come from the old exponential tails or the small expansion
in \eqref{eq:rr-det}, which retain any prescribed fixed new exponential
rate. The compact terms occupy a bounded number of neighboring next
blocks, including the dependencies on the input. The bound is smaller
than $\eta'$ by a fixed power of $L$ for small enough $\kappa$. The
prescribed-collar costs of the changes of anchor have the separately
stated size. \end{proof}

It remains to integrate the fluctuations about the minimizer.
This requires a bound on the fields for which the old regular
expansion fails. We turn to these fields before giving the full
construction.

\section{Excursions and the penalty on imposed marks}\label{sec:marked}
An excursion is detected by a test on the old field. A prescribed
mark on the next grid has a different meaning. It permits an
arbitrary input there, even one close to the orbit. We must both
pay for the excursions and pass a quadratic penalty to the
prescribed marks. For earlier treatments of large fields in
classical spin models see \cite{large}.

The joint bound is \eqref{eq:markedmain} below. Its proof uses a
local Sobolev estimate at the scale $L$ to count excursions and a
reconstruction of the normal component on the old scale to pass
the penalty. We identify a primed region with its dilation to
current coordinates. Thus $|D'|$ counts next blocks and
$\|X\|_{L^2(D')}^2$ is in current units. Write $P'_{D'}$ for
the penalty of \eqref{eq:RGmarked} in next units, initially with
the current orbit. Put
\[
 D_{A,H}(q)=\|\mathbf1_H\partial_A q\|_2^2,\qquad
 b_H(q)=D_{A,H}(q)+r\|\mathbf1_H q\|_2^2,\qquad
 p_i(q)=\inf_{m\in\mathcal M_j}\|q-m\|_{L^2(i)} .
\]
The constants follow Section~\ref{sec:statement}. We may take
$c_*\le\alpha_j\le1$ by reducing the old coefficient if needed.
The polynomial degree in the lower bound for $\alpha_{j+1}$
will be independent of the degree used for $\alpha_j$.

\subsection{Supports, tests and quadratic comparison}

Fix an imposed union $D'$ of next superblocks. Use the mask of
\eqref{eq:rr-mask}, equal to one outside $D'$ and on an inner
collar of width greater than twice the total propagation radius
of the compact Gaussian construction. Include all old test and
reconstruction radii and a further $C L h_{j+1}$ in this width.
The transition to zero takes an additional $O(P_0L\log(1/r))$
as in Section~\ref{subsec:rr-mask}. The smoothed, clipped distance
to $(D')^c$ uses marking information only within the clipping
distance plus the smoothing radius. Take $\theta=0$ for empty
complement. Choose the next regularity radius large enough that
every point of $\{\theta>0\}$, together with all neighborhoods
used in its estimates, lies in the test of an exterior block.
In next units this needs only a polynomial in $1+h_{j+1}$.
The old test and superblock diameters are $o(L)$.

Put $m(x)=\pi_j(B X(x))=m_{\mathbf a_j}(n(x))$
on these patches. Define
\[
 (\mathcal R q)(x)=\sqrt{\theta(x)}(R_{n(x)}q)(x),\qquad
 F_i(q)=\int_i\theta(x)|[R_{n(x)}(q-m(x))](x)|^2\,dx .
\]
At zero mask these expressions require no axis. As in
\eqref{eq:rr-Q} the subtraction uses the same constant on the
whole input of the row. Use the compact shift $v^0=f$ of
\eqref{eq:rr-shift},
$Y^0=rAX+Tv^0$, and $Y=Y^0+z$. For the white-noise integral
$z=TW\xi/\sqrt\tau$, $W$ the compact approximate whitening for
\[
 M=I-T^*T+T^*\mathcal R^*\mathcal R T .
\]
An old superblock $S$ is called active if it meets $\{\theta>0\}$.
For every old block $i$ in such a superblock choose $m_i$ by the
same coarse averaging and projection at its center. This includes
zero-mask blocks of $S$. The regularity margin gives
$|m(x)-m_i|\le C_*\rho'$ on the required nearby patch wherever
the mask is positive. Here and below it suffices that the coarse
orbit displacement obey
$|\mathbf a_{j+1}-\mathbf a_j|\le C_*\eta'/(\tau'\rho')$.
The mask, shift and whitening are determined by $X,D'$ before
choosing any old marks.

Let $U_i$ be the cube for testing old regularity at $i$, enlarged
by one unit so the unit-cube convention is immaterial. For active
$S$ use $t_i=\|Y-m_i\|_{L^2(U_i)}^2$. For inactive $S$ use
$t_i=\inf_{m\in\mathcal M_j}\|Y-m\|_{L^2(U_i)}^2$. Choose a smooth
cutoff $\chi$ equal to one on $[0,1/64]$ and zero on $[1/16,\infty)$,
with values in $[0,1]$. Use the partition
\[
 1=(1-\psi_S)+\psi_S,\qquad
 1-\psi_S=\prod_{i\subseteq S}\chi(t_i/\rho^2).
\]
On the support of the first factor every old test passes, with
room for larger cutoffs. In the inactive case the minimizing
constant is the metric projection of the cube average where the cutoff
can be nonzero. This average is in a fixed smooth projection tube
by Jensen's inequality. The composite extends smoothly by zero
outside that tube. Each differentiated $\psi_S$ through the
required order, as well as $\psi_S$ itself, is supported where at
least one $t_i\ge\rho^2/64$. The cutoff derivatives in old scaled
variables cost at most $C_*$ for fixed order, since a differentiated
single cutoff uses $\|Y-m\|_{L^2(U_i)}\le\rho/4$ and the volume
and number of tests are polynomial. For prescribed axes one uses
also the derivatives of the smooth coarse projection on the
regularity patch.

Denote the selected old marks by $D=D_{\rm a}\cup D_{\rm i}$,
according to active and inactive superblocks. We allow an additional
disjoint collection $D_{\rm e}$ of active superblocks on which a
factor $-\psi_S$ has been selected in expanding a remaining
$1-\psi_S$. Their quadratic rows stay in the action. In the
imposed region keep all $1-\psi_S$ unexpanded for $S\not\subseteq D$
where $S$ meets $\{\theta<1\}$, together with the neighboring
superblocks needed for the retained tests.
For $i\subseteq D^c$ set
\[
 E_i^{\rm rem}(Y)=
 \int_i (1-\theta(x))
       |[R_{n_Y(x)}(Y-m_Y(x))](x)|^2\,dx ,
\]
with $m_Y(x)=\pi_j(AY(x))=m_{\mathbf a_j}(n_Y(x))$.
Only rows with $1-\theta>0$ need to be evaluated, and there the
regularity tests are retained. On passing tests in an active
superblock,
\[
 \tau\left|\mathcal E_i(Y)-E_i^{\rm rem}(Y)-F_i(Y)\right|
       \le C_*\tau(d\rho^2+\rho^3)\le C_*\eta .
 \tag{M1}
\]
Indeed all the centers on this row patch are within $C_*\rho$
of $m_i$. Varying a row by this amount on the local input
$Y-m_i$ costs $C_*(d+\rho)\rho$ in output norm by
\eqref{eq:RGaxis}. Subtracting the actual center instead of
$m_i$ costs $C_*\rho^2$, since the tangent part of the constant
displacement is killed. For a varying axis the normal coefficient
can be expanded in a fixed finite tensor basis and multiplied
pointwise into the constant-input outputs. For the variable coefficient use \eqref{eq:rr-eval} on a
chart of size $C_*\rho$ with two reserved axis derivatives.
Both row norms are $O(C_*\rho)$, proving (M1). The estimate also
holds with the looser cutoffs of Section~\ref{sec:rg-polymer}.

\subsection{A simultaneous estimate}

Let $\mathscr A_H$ integrate the positive square densities
of \eqref{eq:bare-positive} with centers in $H$. Put
$Z=Tv/(1-r)$ and $\mathcal J=(1-r)I-TT^*$. Define
\[
 Q^0_{D'}=\mathscr A_{D'}(X,v^0)+\sum_{i\subseteq D'}F_i(Y^0),
 \qquad E^{\rm rem}=\sum_{i\subseteq D^c} E_i^{\rm rem}(Y).
\]
In the full completion of the Gaussian square the part of its
deterministic action in $D'$ is precisely $Q^0_{D'}$. No
localization of the linear cancellation at the minimizer is
required. The small error from using a compact inverse is addressed
below.

Let $H$ be the enlargement of $D'\cup D_{\rm a}\cup D_{\rm e}$
by a sufficiently large fixed multiple of $L$ and put
$N=|D|+|D_{\rm e}|$. Thus the volume of $H$ in current units
is at most $C_* L^3(N+|D'|)$.

\begin{lemma}[Cost of excursions and prescribed marks]\label{lem:excursions}
Assume each superblock of $D\cup D_{\rm e}$ contains a test
$t_i\ge\rho^2/64$, and the unmarked tests retained above pass.
Then for a sufficiently small $\beta>0$ with $\beta^{-1}\le C_*$
there exist $c_*>0$ and $\alpha_{j+1}\ge c_*>0$ such that
\begin{align}
 &\frac{\tau}{2}\left[\sum_{i\subseteq D}F_i(Y)-Q^0_{D'}
                              -E^{\rm rem}\right]
                  -\alpha_j\tau P_D(Y)
 \nonumber\\
 &\quad\le\frac{\tau}{2}\left[
       \|\mathbf1_D\mathcal R z\|^2+\beta b_H(z)\right]
       -4\alpha_{j+1}\tau' P'_{D'}(X)
       -c_*\tau\rho^2 L^{-2}N
       +C_* L^C|D'| .
 \tag{M2}\label{eq:markedmain}
\end{align}
The inequality still holds with
$\tau^{-2}\|X\|_{L^2(D')}^2$ added on the left.
\end{lemma}
We will use
this margin for the errors of the Gaussian completion. The
coefficient of $\|\mathbf1_D\mathcal R z\|^2$ inside the brackets
is exactly one, as needed for the Gaussian comparison below.

\paragraph{Proof of Lemma~\ref{lem:excursions}. Local quadratic estimates.}
Write $J^+$ for the enlargement of any region $J$ by a sufficiently
large fixed multiple of $L$. Directly from the squares,
\[
 r D_{B,J}(X)+r\|X-Y^0\|_{L^2(J)}^2+D_{A,J}(Y^0)
                \le C_*\,\mathscr A_{J^+}(X,v^0).
 \tag{M3}
\]
Indeed $A$ is bounded by a constant times the density $A^2$ on
its support, so $\|X-AX\|_{L^2(J)}^2\le C D_{A,J}(X)$.
Use $Y^0=rAX+(1-r)Z$ at $v=v^0$. The second term follows by
the triangle inequality. Jensen bounds $D_{A,J}(AX)$ by the
enlarged $D_A(X)$, and $\epsilon-r\ge\epsilon/2$ controls
$D_{A,J}(Z)$. For the first term insert $Z$ in both ends of
the difference of $X$. This costs
\[
 D_{B,J}(X)\le C\|X-Z\|_{L^2(J^+)}^2+C L^2 D_{A,J^+}(Z)
\]
by telescoping the difference of $Z$ along $L$ steps. Use
$rL^2\le1$ and $\epsilon^{-1}\le C_*$.
With $X=0$ the same squares give
\[
 \langle v,(I-T^*T)v\rangle
   \ \ge\ c_0 b_\Lambda(Tv)+\tfrac r2\|v\|^2,\qquad
                       c_0\ge c_*>0 .
 \tag{M4}
\]
Here use half the action for the two smoothed controls and half
for $I-T^*T\ge rI$, which follows from $\mathcal J\ge0$.
Fix $0<\beta\le c_0/4$ with polynomially bounded reciprocal.
All further choices can be made for this $\beta$.

We will use a local Poincar\'e bound on cubes of side $s\ge1$,
\[
 \|q-\bar q\|_{L^2(J)}^2\le C s^2 D_{A,J}(q) ,
 \tag{M5}
\]
also with $B$ on side $sL$ by rescaling. To prove it, subdivide
the cube into a grid of subcubes of sides between two fixed small
constants. Since $A^2$ is bounded below on a fixed ball, the
summed variances in subcubes and the nearest-neighbor sum of
squared differences of subcube averages are bounded by
$C D_{A,J}$. The grid bound follows by the one-dimensional
telescoping inequality in each of the three coordinates.
In particular, within any cube of polynomial old side, the local
distance to a constant orbit value on one old block, plus the
gradient on the cube, bounds that distance on the entire cube,
at the cost $C_*$. This last statement follows by inserting the
cube mean and bounding its difference from the chosen constant
using its restriction to that block.

\paragraph{Cost of active excursions.}
Enlarge each old $i$ to a cube $V_i$ of polynomial old side
containing its superblock, its test cube, all the row patches and
enough margin for local Poincar\'e estimates. Let
$\theta_i^*=\sup_{x\in i}\theta(x)$. On active superblocks write
$\Pi_{N,m_i}$ for the normal projection at $m_i$ and set
\[
 h_i^0=\sqrt{F_i(Y^0)}
      +\sqrt{\theta_i^*}\|\Pi_{N,m_i}(Y^0-m_i)\|_{L^2(i)}
      +\|\nabla Y^0\|_{L^2(V_i)}+(\rho')^2 .
\]
We use exactly the following local deterministic bounds from the
masked response estimates \eqref{eq:rr-Yinf}--\eqref{eq:rr-sixcell}. For every cube $C$ of side $L$,
\begin{equation}
 \|Y^0-m_i\|_{L^2(V_i)}\le C_*\rho',\qquad
 \left(\sum_{i:\,{\rm center}(i)\in C}(h_i^0)^6\right)^{1/6}
                     \le C_*L^{-1/2}\rho'.
 \tag{M6}\label{eq:markedresponse}
\end{equation}
The sum is over blocks in active superblocks. Here changing a
common frozen axis on a response patch to $m_i$ changes its normal
estimate by $C_*(\rho')^2$ per block, because the center change is
tangent to first order. In using the weighted normal estimate,
$\theta_i^*\le C(\theta(x)+r)$ on $V_i$ by the mask condition.
Local $L^6$ bounds on the gradient and weighted normal field imply
the summed sixth powers of the local $L^2$ norms by H\"older and
polynomial overlap. The same implication for the row follows by
subtracting the mean constant tangent on a row patch, then using
(M5) or ordinary Poincar\'e and the bounded variable row norm.
The residual contribution $C_*L^{1/2}(\rho')^2$ is smaller than
$L^{-1/2}\rho'$.

For a cube $C$ of side $L$ and an enlargement $C^+$ by a fixed
multiple of $L$, a dimension-three local inequality gives
\[
 \left(\sum_{i:\,{\rm center}(i)\in C}
        \|z\|_{L^2(V_i)}^6\right)^{1/3}
                   \le C_* b_{C^+}(z).
 \tag{M7}
\]
To verify this for arbitrary square integrable $z$, use the small
grid of (M5) on an intermediate enlarged cube. Interpolate the
subcube averages by a multilinear function on grid cells between
their centers. Its gradient squared integral is bounded by the
sum of nearest-neighbor squares. Norm equivalence on the space of
multilinear functions on a fixed cell bounds the sum of the sixth
powers of the averages on covered nodes by the sixth-power integral
of the interpolant. Its squared $L^2$ norm is bounded by
$C\|z\|_{L^2(C^+)}^2$. Apply the Sobolev inequality on a cube \cite[Sec.~5.6]{Evans}
rescaled by $L$, with the term $L^{-2}\|z\|^2$. The within-subcube
standard deviations have their $\ell^6$ norm bounded by their
$\ell^2$ norm, already controlled by the difference energy. Grouping
into enlarged $V_i$ costs at most polynomial factors by their volume
and overlap. This proves (M7) since $r\asymp L^{-2}$.

Partition the torus into disjoint $L$-cubes and let $k_C$
count all blocks of $D_{\rm a}\cup D_{\rm e}$ with centers
in $C$. For each such block $i$, some block $l$ of the same
superblock has $t_l\ge\rho^2/64$. Take $V_i$ to contain all
these possible $U_l$. By (M6) at $l$ and $C_*\rho'=o(\rho)$,
\[
 \|z\|_{L^2(V_i)}\ge \rho/8-\|Y^0-m_l\|_{L^2(U_l)}
                 \ge \rho/16.
\]
The enlarged $C^+$ have bounded overlap, and for nonzero $k_C$
lie in $H$. Apply (M7) to $z$ and H\"older's inequality with
(M6) to the deterministic terms. This gives
\begin{align*}
 b_H(z)&\ge c_*\rho^2\sum_C k_C^{1/3}
     \ \ge\ c_*\rho^2 L^{-2}(|D_{\rm a}|+|D_{\rm e}|),\\
 \sum_{i\subseteq D_{\rm a}}(h_i^0)^2
    &\le C_*L^{-1}(\rho')^2\sum_C k_C^{2/3}
     \le C_*(\rho')^2\sum_C k_C^{1/3}.
\end{align*}
Both last inequalities use $k_C\le C L^3$. Thus
$\sum_{i\subseteq D_{\rm a}}(h_i^0)^2\le C_*\varpi^2 b_H(z)$.
The common factor $\sum_C k_C^{1/3}$ gives this comparison even
for one exceptional superblock.

For $i\subseteq D_{\rm a}$ take a nearest orbit constant $q_i$ to
$Y$ on $i$. Write $\bar z_i$ for the mean of $z$ on $i$.
On the row patch, $z-\bar z_i$ has norm bounded by
$C_*D_{A,V_i}(z)^{1/2}$ by (M5). The constant tangent part of
$\bar z_i$ relative to $m_i$ costs at most
$C_*\rho'\|z\|_{L^2(i)}$ in row norm, since the row axis
changes by $O(C_*\rho')$. For the normal part use
\[
 |\Pi_{N,m_i}(q_i-m_i)|\le C|q_i-m_i|^2,\qquad
 |q_i-m_i|\le C_*(\|z\|_{L^2(i)}+\rho').
\]
The first bound holds on the whole compact orbit. The second
follows by comparing the minimizing $q_i$ to $m_i$ and using
(M6). Averaging $z=(Y-q_i)+(q_i-m_i)-(Y^0-m_i)$ on $i$ gives
\[
 \sqrt{\theta_i^*}|\Pi_{N,m_i}\bar z_i|
 \le C_*\big(p_i(Y)+h_i^0+\|z\|_{L^2(i)}^2\big).
\]
Here the mask weight on the deterministic normal part is
essential. A constant normal input is bounded in the row norm
by $C_*$ times this weighted magnitude, by the fixed tensor
basis argument of (M1).

If $i$ is outside the old core, select an
ordinary core block $i_*$ of the \emph{same} superblock within
$C h_j$, and otherwise take $i_*=i$. Such a choice exists since
the eroded interior has width greater than $2h_j$ for the chosen
superblock size. By (M5) applied between the two blocks,
\[
 p_i(Y)\le C_*
     \left[p_{i_*}(Y)+D_{A,V_i}(z)^{1/2}
                         +\|\nabla Y^0\|_{L^2(V_i)}\right].
\]
Include the fixed displacement radius of $A^2$ in the margin of $V_i$.
These bounds and $2\rho'\|z\|_{L^2(i)}\le
(\rho')^2+\|z\|_{L^2(i)}^2$ give
\[
 \|\mathbf1_i\mathcal Rz\|_2
   \le C_*\left(D_{A,V_i}(z)^{1/2}
          +p_{i_*}(Y)+h_i^0+\|z\|_{L^2(i)}^2\right).
 \tag{M8}
\]

Expand $F_i(Y)$ around $Y^0$. Its cross term has magnitude
at most $2h_i^0\|\mathbf1_i\mathcal Rz\|$. In (M8) apply
Young's inequality to the gradient and old core terms. The
overlaps of the $V_i$ and the multiplicities of $i_*$ are
polynomially bounded, so the sum of the cross terms in absolute
value is bounded by
\begin{align*}
 &\tfrac18\beta b_H(z)+\tfrac18\alpha_j P_D(Y)
  +C_*(1+\beta^{-1}+\alpha_j^{-1})\sum_{i\subseteq D_{\rm a}}(h_i^0)^2\\
 &\hspace{22mm}{}+ C_*\sup_{i\subseteq D_{\rm a}}h_i^0
                         \|\mathbf1_{D_{\rm a}}z\|^2 .
\end{align*}
For $D_{\rm a}=\varnothing$ the cross terms vanish. Otherwise
the last line is $o(\beta b_H(z))$ by (M6) since
$C_*L^{-1/2}\rho'\ll\beta r$. The squared deterministic terms,
including $F_i(Y^0)$ itself, cost $o(\beta b_H(z))$ by the
factor $\varpi^2$ above. This proves
\begin{align}
 \sum_{i\subseteq D} F_i(Y)
   &\le \|\mathbf1_D\mathcal Rz\|^2+
      \tfrac14\alpha_j P_D(Y)+\tfrac14\beta b_H(z).
 \tag{M9}\label{eq:markrestore}
\end{align}
The inactive contributions to the left are zero. Another
$\beta b_H(z)/8$ suffices to pay
$c_*\rho^2 L^{-2}(|D_{\rm a}|+|D_{\rm e}|)$ by the first
counting estimate above.

\paragraph{Inactive excursions.}
An inactive superblock lies in the part of $D'$ separated from its
exterior by the initial plateau. If $S\subseteq D_{\rm i}$, the
inactive test gives distance at least $\rho/8$ to every constant
in $\mathcal M_j$ on at least one $U_i$. Compare with the best
constant on a core block of $S$ and use (M5) on the cube covering
both. Thus
\[
 \rho^2\le C_*\left[p_{i_*}(Y)^2+
          D_{A,V_i}(Y^0)+D_{A,V_i}(z)\right].
\]
The cube and its (M3) enlargement lie in $D'$. Summing with
polynomial overlap and counting all ordinary blocks of each
superblock, we find
\[
 c_*\rho^2|D_{\rm i}|
  \le \tfrac18\big[Q^0_{D'}+\alpha_j P_D(Y)+\beta b_H(z)\big].
 \tag{M10}
\]
For the deterministic gradients first sum the
$D_{A,V_i}(Y^0)$ with polynomial overlap of the old patches $V_i$.
Apply (M3) once to their union, whose enlargement is still in $D'$.
This ordering also applies to (M13) below. It avoids counting
overlaps of separately enlarged patches of radius $O(L)$.
No estimate on the magnitude of $Y^0$ is used in this region.

\paragraph{Passing the coarse penalty.}
Take a next block $I\subseteq D'$ at distance greater than $C L$
from $(D')^c$, with $C$ large enough for all enlargements in (M3)
and (M5) used in this paragraph. In particular every core block
is eligible because of the individual superblock erosion. We work
with all these interior blocks even when adjacent prescribed
superblocks have a common face. This covers interior portions
outside their cores where the coarse input may be unbounded.

For each old block $i\subseteq I$ we will estimate $r p_i(X)^2$.
Use row reconstruction on a neighborhood of $i$ of old radius
$O(h_j)$. If $\theta\ge1/2$ at its center, then $\theta\ge1/3$
on this neighborhood. Choose $m$ as the metric projection of the mean
of $Y^0$ on $i$ and freeze the rows at this $m$. From (M6) all
the involved data are within $C_*\rho'$ of $m$ in local $L^2$
and the prescribed centers are within $C_*\rho'$ of it. Applying
$J_mR_m=\mathcal D_m$ after freezing controls the normal part
of $Y^0-m$ on $i$. The mean of $Y^0-m$ is normal by the first
variation defining its projection. The within-block variance is
controlled by (M5) and the reconstructed difference. The squared
row comparison error is bounded by
$C_*[d^2(\rho')^2+(\rho')^4]$ by the argument of (M1), using
the full allowed $O(d)$ operator change for simplicity. Therefore
\[
 p_i(Y^0)^2\le C_*\left[
          \sum_{\ell\subseteq V_i} F_\ell(Y^0)
                    +d^2(\rho')^2+(\rho')^4\right].
 \tag{M11}
\]
Use a union of old blocks for $V_i$, always rounding the indicated
enlargements outwards. This bound holds even if the old block
itself is marked. The deterministic $F_\ell(Y^0)$ has stayed
in $Q^0_{D'}$ throughout (M9).

If $\theta<1/2$ at the center of $i$, then $1-\theta\ge1/3$
throughout the reconstruction neighborhood. If the neighborhood
has no old marked block, repeat the reconstruction on the actual
$Y$, using the retained tests, with $m$ the metric projection of the mean
of $Y$ on $i$. Every actual center on the needed neighborhood is
within $C_*\rho$ of this $m$ by the passing enlarged test. This
time
\[
 p_i(Y)^2\le C_*\left[
      \sum_{\ell\subseteq V_i,\,\ell\not\subseteq D}
                    E_\ell^{\rm rem}(Y)+d^2\rho^2+\rho^4\right].
 \tag{M12}
\]
If the reconstruction neighborhood meets a marked block, choose
a core block $i_*$ of that marked superblock within $C h_j$
of $i$. In place of (M12) use
\[
 p_i(Y)^2\le C_*\left[p_{i_*}(Y)^2+
                  D_{A,V_i}(Y^0)+D_{A,V_i}(z)\right].
 \tag{M13}
\]
All comparisons in (M11)--(M13) have only polynomial overlap.
The mask transition causes no loss of a power of $L$.

In (M11) compare $X$ with $Y^0$, and in (M12)--(M13) compare $X$
with $Y^0+z$. Insert $r\|X-Y^0\|^2$ and $r\|z\|^2$ as needed.
On any such $I$, write $p_I$ for distance to the old orbit in
current units. We have
\[
 p_I(X)^2\le C\sum_{i\subseteq I}p_i(X)^2+
                        C b_{j+1}^2D_{B,I}(X).
\]
Indeed the distance of the common mean on $I$ to the orbit can
be bounded on each old block by the distance of $X$ to its
best constant there plus the fluctuation of $X$ around the common
mean. Sum this bound and use (M5) at length $L$.
Using (M3) and summing over interior $I$ gives
\begin{align}
 r\sum_{I\ {\rm interior}}p_I(X)^2
  \le C_*\big[&Q^0_{D'}+b_H(z)+r E^{\rm rem}+r P_D(Y)
 \nonumber\\
              &+ r L^3 |D'|(d^2\rho^2+\rho^4)\big].
 \tag{M14}\label{eq:markcoarse}
\end{align}
The constant here uses the reconstruction and local geometry
but no factor $\alpha_j^{-1}$. The factor $r$ multiplying $P_D$
matters. It allows us to choose $c_1\ge c_*>0$ depending on
these local constants and $\beta$ such that
\[
 c_1 r\sum_{I\ {\rm interior}}p_I(X)^2
 \le\tfrac14\big[Q^0_{D'}+\beta b_H(z)+E^{\rm rem}
                          +\alpha_jP_D(Y)\big]
      +C_*rL^3|D'|(d^2\rho^2+\rho^4).
\]
This works for any fixed polynomial lower bound on $\alpha_j$
because $r=o(\alpha_j)$. In particular one may choose the degree
of the polynomial for $\alpha_{j+1}$ once and use the same
degree on the next step. The old coefficient only affects how
large the starting scale must be and the constants of the
excursion gains (M9)--(M10).

After multiplication by $\tau$, the displayed error is at most
$C_*L^C|D'|$ since $\tau d^2\rho^2=\tau^{-0.06}$ and
$\tau\rho^4=\tau^{-0.92}$. For the preliminary orbit $\tau'P'_{D'}$ is exactly
$\tau r\sum_{I\in (D')^-}p_I(X)^2$, by change of variables.
If the next orbit has already been shifted within the stated
bound, one may instead use
\[
 \tau' P'_{D'}(X)
 \le 2\tau r\sum_{I\ {\rm interior}}p_I(X)^2+
          C_* \tau' |D'|\, |\mathbf a_{j+1}-\mathbf a_j|^2 .
\]
The last term is at most $C_*|D'|$. In addition, by boundedness
of the orbit and coarse exterior regularity at the outer boundary,
\[
 \|X\|_{L^2(D')}^2\le
           2\sum_{I\ {\rm interior}}p_I(X)^2+C_* L^3|D'|.
 \tag{M15}
\]
The same assertion holds on the fixed enlargements used for
completion errors after increasing the volume term by $C_*$.
It does not suppose that a noncore block on an internal face
is regular.

For explicit accounting, in units $\tau/2$ the available terms
are $Q^0_{D'}+E^{\rm rem}+2\alpha_jP_D+\beta b_H$.
Use (M9) and its additional eighth of the smoothed reserve,
then (M10) and the quarter just allocated to (M14). Even for the
smoothed reserve these fractions add to at most
$1/4+1/8+1/8+1/4=3/4$. Keep half the gain on the interior sum
for (M15) and use the other half for the new penalty.
Indeed $\tau c_1 r/4\gg\tau^{-2}$, and we may take
$\alpha_{j+1}=c_1/64$ or a smaller fixed inverse polynomial.
This proves \eqref{eq:markedmain} including the margin for
completion errors.\hfill$\square$

\subsection{Trace and support costs of the estimate}

On substituting $z=TW\xi/\sqrt\tau$ the positive term of
\eqref{eq:markedmain} is $\langle\xi,H_0\xi\rangle/2$ with
$H_0\ge0$ trace class. Before conjugation by $W$ the restored
rows subtract $T^*\mathcal R^*\mathbf1_D\mathcal R T$ from $M$,
leaving at least $I-T^*T$. Subtracting the localized smooth
reserve $\beta b_H(T\,\cdot\,)$ leaves at least $rI/2$ by (M4).
The operator norm accuracy in \eqref{eq:rr-white} and the uniform
upper bound on $M$ imply $\|Wv\|\ge c\|v\|$ and hence
\[
 0\le H_0\le (1-cr)I,\qquad
 {\rm Tr}\,H_0\le C_* L^C(N+|D'|).
\]
Indeed $T$ restricted at its output to a set of volume $V$ has
Hilbert--Schmidt norm at most $C\sqrt V$ by its smoothing first
factor $A$ and bounded white-channel map. The row and difference
operators require only fixed support enlargements and have
bounded operator norms. Use $\|W\|\le C r^{-1/2}$. Thus
\[
 \mathbb E_\xi e^{\langle\xi,H_0\xi\rangle/2}
 \le \exp\{C_*L^C(1+|\log r|)(N+|D'|)\}.
\]
This follows by the chord bound on $-\log(1-t)$ between zero and
$1-cr$. Only quadratic forms with smoothed inputs enter this estimate.
The identity part of the white precision stays unchanged. The tilted covariance
has norm at most $C/r$, even in the presence of an additional
positive trace-class majorant of operator norm at most $cr/2$.
The old marked allowance, trace losses and fixed polynomial
losses per excursion are absorbed by a fraction of the gain
$c_*\tau^{0.04} L^{-2} N$ for sufficiently small $\kappa$.
The cost $C_*L^C(1+|\log r|)|D'|$ in the exponent is
$o((\tau')^{0.003}|D'|)$, again by the choice of $\kappa$.

All estimates apply within one connected family if the supports
include every neighborhood used in the defining factors and are
enlarged for the estimates as follows. Include the imposed
superblocks with the neighborhoods computing the mask and
its consequences. Include old marked superblocks in full with
their tests and the old marked supports. For restored rows and
additional excursions include cubes out to the distance defining
$H$, enlarged by the compact whitened noise and row propagation.
Families with common blocks after enlargement are joined. This
keeps every core test, comparison in (M9)--(M14), and Gaussian
charge internal to the family. For example, if (M13) invokes
a nearby old marked block, the assigned supports meet even
before adding the larger mask neighborhood. Section~\ref{sec:rg-close}
details the two local extensions used here. For the operator bound
on $H_0$ one may set unread masked rows to zero, while
\eqref{eq:markedresponse} uses the smooth mask and a separate
regular extension on each test patch.
The estimates depend on the selected cutoffs only through
their support conditions. This permits differentiating the
original factors first, as detailed in
Section~\ref{sec:rg-polymer}.

\section{From one integration to local activities}\label{sec:rg-polymer}
The aim is to recover the form of \eqref{eq:RGrep} on the next
grid. First we integrate in independent Gaussian coordinates, grouping
factors that read a common block. We then take the logarithm of the
gas of components free of prescribed marks. Components carrying a
prescribed mark enter a separate sum of products. The distinction
allows the old and new marked weights to have either sign. The
estimates below allow any fixed exponential weight on the output
supports, chosen before the starting scale.

\subsection{Indicators and a finite range of dependence}
Fix the prescribed new marked set $D'$. Choose the mask of the preceding estimates and the corresponding approximate minimizer $f$ and compact preconditioner $W$. Put
\[
  v=f+W\xi/\sqrt\tau,\qquad Y^0=rAX+Tf,\qquad
  Y=Y^0+TW\xi/\sqrt\tau,
\]
where $\xi$ is standard white noise. Denote the masked square
$F_i$ of Section~\ref{sec:marked} by $\widehat{\mathcal E}_i$.
At each old superblock $B_0$ use its partition into $\psi_{B_0}$
and $1-\psi_{B_0}$. Let $D$ be the union of the superblocks
selecting $\psi_{B_0}$. On the support of this partition term
all tests outside $D$ pass. Apply \eqref{eq:RGrep} at $Y$ and
extract the Gaussian action \eqref{eq:rr-Q}. The remaining factor
$\mathscr L_D$ is
\begin{align}
 \mathscr L_D={}&\mathcal K_j(D;Y)
   \prod_{B_0\subseteq D}\psi_{B_0}
   \prod_{B_0\not\subseteq D}(1-\psi_{B_0})
     \exp\{\tfrac\tau2\sum_{i\in D}\widehat{\mathcal E}_i(Y)\}
 \notag\\
 &\hspace{5mm}\cdot
 \exp\{-\tfrac\tau2\sum_{i\notin D}(\mathcal E_i(Y)-\widehat{\mathcal E}_i(Y))
                   +\sum_{U\cap D=\varnothing}V_U(Y)\}.
 \label{eq:oldmarked}
\end{align}
Thus \eqref{eq:RGidentity} and \eqref{eq:rr-shift} give
\[
 e^{F_{j+1}(X)}
 =e^{c_j|\Lambda|-\tau\mathcal Q(X,f)/2}\det W\,
 \mathbb E_\xi\left[
 e^{-\langle\xi,Q_*\xi\rangle/2
     -\sqrt\tau\langle\xi,W(Mf-h_X)\rangle}
 \sum_D\mathscr L_D\right].
\]
Here $|\Lambda|$ is in old units. The positive exponential
restoring the rows of $D$ will be estimated together with the
marked factors and the part of $\mathcal Q(X,f)$ centered in $D'$.

This change of variables holds on a fixed finite torus. Indeed
$W-I$ is self-adjoint trace class, $W$ is strictly positive with
bounded inverse and $f$ belongs to the Cameron--Martin space.
In a diagonal basis of $W$ the finite coordinate density changes
are products of the one-dimensional Gaussian likelihoods. Their
logarithms converge since the eigenvalue deviations are summable
and the translation coordinates are square summable. For the
likelihoods themselves a moment of order $1+\varepsilon$ is
bounded uniformly in the number of coordinates. One can take
$\varepsilon>0$ small by the two spectral bounds on $W$.
Completing each one-dimensional square bounds the logarithm of
this moment by a constant times the sum of the absolute eigenvalue
deviations and $\tau\|f\|^2$. Thus the density formula passes to
the limit, first for cylinder tests and then for nonnegative
integrands. In the displayed identity the identity part of the
white quadratic has already canceled.

Use a connected set of next blocks, called the \emph{footprint},
for every local factor. Record all field and white-noise inputs,
assigning the entire displacement variable of a white channel to
the cell of its spatial coordinate. Also record the blocks whose
marking the factor reads. Each prescribed superblock has a compulsory
footprint containing all neighborhoods on which it can affect the
mask, tests or boundary rules, as specified in
Section~\ref{sec:rg-close}. The sum of their sizes is at most
$C_*|D'|$. Call a component \emph{distinguished} if it contains
one of these compulsory footprints. The large test of a new
regular block is a domain condition. Its inputs need only be
recorded if the expression uses them.

\subsection{Small brackets}
Use one label $U$ for each interaction $V_U$ and a separate
label $U=\{i\}$ for each row center block. For the former put
$P_U(Y,X)=V_U(Y)$. For the latter put
\[
 P_{\{i\}}(Y,X)=-\tfrac{\tau}{2}
  \big(\mathcal E_i(Y)-E_i^{\rm rem}(Y)
                         -\widehat{\mathcal E}_i(Y)\big).
\]
This difference uses just the fraction $\theta$ of both rows.
It is zero on blocks of zero mask. Keep the nonpositive residual
exponent $-\tau E^{\rm rem}/2$ intact with the distinguished
components. On a regular stencil extract $P_U(Y^0,X)$ into
the deterministic exponent. More generally use the fraction
$t_U$ specified in Section~\ref{sec:rg-close}, with $t_U=0$ in
the interior and $t_U=1$ on wholly exterior stencils. The factor
left after extraction is $1+B_U$ with
\begin{equation}\label{eq:brack}
 B_U=\exp\{ {\bf1}_{\{U\cap D=\varnothing\}}P_U(Y,X)
                         -t_U P_U(Y^0,X)\}-1 .
\end{equation}
For a row the indicator tests only the center block. When an
indicator or $t_U$ is zero, omit its evaluation. Thus the
deterministic subtraction remains even if an old mark suppresses
the random evaluation. The following cutoff convention specifies
$P_U$ on all arguments used after expansion.

\paragraph{Cutoff extensions and the component identity.}
\label{para:rg-cutoff-algebra}
Select disjoint old supports in $\mathcal K_j$,
say $\mathscr H=\{(W_a,D_a)\}$ with $D=\bigcup_a D_a$.
Write $\gamma_S=1-\psi_S$ on old superblocks. Before expanding
any $\gamma_S$, multiply each $P_U(Y,X)$ by a product of smooth
cutoffs on $t_i/\rho^2$, $i\in U$, equal to one through $1/16$
and zero from $1/4$ on. For a row use only the center test.
Extend by zero outside the original domains. These expressions
agree with the original ones wherever all $\gamma_S$ for
$S\not\subseteq D$ are nonzero. When $t_U>0$ the deterministic
argument lies inside the inner cutoffs by \eqref{eq:rr-Yinf}
and the exterior plateau.

Let $\mathscr I(D')$ consist of the old superblocks meeting
$\{\theta<1\}$ together with the test neighborhoods retained
around them, fixed before choosing $\mathscr H$. Keep $\gamma_S$
unexpanded on
\[
 \mathscr R=\{S:S\not\subseteq D,\quad
       (S\in\mathscr I(D')\ \text{or}\
                          S\cap\textstyle\bigcup_a W_a\ne\varnothing)\}.
\]
At every remaining unmarked superblock choose $1$ or $-\psi_S$
and let $\mathscr E$ record the latter choices. The resulting
old coefficients and tests are
\[
 \prod_a K_j(W_a,D_a;Y)
 \prod_{S\subseteq D}\psi_S\prod_{S\in\mathscr R}\gamma_S
 \prod_{S\in\mathscr E}(-\psi_S).
\]
Each retained cutoff occurs once even if several $W_a$ require
it. Keep it in the same component as those factors and any
residual square requiring it. Their product extends by zero
through the boundary of its domain, with a positive margin
by the cutoff thresholds. This uses only bounds on the declared
domain of each $K_j$. The additional excursions $\mathscr E$
are active, since $\mathscr I(D')$ includes every superblock
meeting $\{\theta<1\}$.

For an explicit inverse to the grouping operation, keep the records
of each prescribed superblock, each $(W_a,D_a)$, each selected
$S\in\mathscr E$ and each selected bracket. Retain also the records
of the other selected local factors. Include all superblocks
touching $W_a$ with their test inputs in its record. A selected
bracket records its whole omission set $U$, even if the only
surviving evaluation is deterministic. In particular every block
counted in $t_U$ is recorded. The unit branch in $1+B_U$ reads
no flags. Choose the prescribed neighborhoods in advance large
enough to cover every site where changing that prescribed
superblock could change $\mathscr I$, an active test or a mask
coefficient. They also include the inputs of all compulsory
factors there. An ordinary record reads compact coefficients only
on its recorded patches, so a change resulting from such a
prescribed superblock forces intersection with its neighborhood.

Delete a whole intersection component, including its prescribed
marks. In every remaining record the tests in $\mathscr R$ and
eligibility of $\mathscr E$ are unchanged, since a change would
require a common superblock or intersection with a prescribed
neighborhood. The old omission flags and $t_U$ are unchanged
for the same reason. Conversely, adjoining disjoint components
cannot create an old support conflict, repeat a selected factor
or change any of these decisions. Here each coefficient is read
on its own local domain. Removing a component does not require
the field to pass any new tests at the deleted marks. Consequently
the component decomposition is a bijection on
unordered choices before integration. This also applies to records
of zero or negative weight.

\paragraph{Bounds on the small factors.}
Let $m_U=|U|$ before enlargement, so $m_U=1$ for a row.
There are nonnegative numbers $a_U$, independent of all marking
decisions, satisfying
\begin{align*}
 \sup_i\sum_{U\ni i}e^{A_0 m_U/2}a_U&\le C_*\eta,\qquad
                              \sup|B_U|\le a_U,\\
 \|P_U\|_{\ell,\rho}&\le C_* (1+m_U)^k
                  L^{a(\ell-k+4)_+}a_U,\qquad 0\le\ell\le k .
\end{align*}
Here take variations of $Y$ in old units and of the explicitly
prescribed coarse axes in charts, both scaled by $\rho$. For
$V_U$ take $a_U$ a fixed multiple of its original norm. At most
$k$ cutoffs are differentiated and their derivatives cost $C_*$
each. For a row take $a_U=C_*\eta$. To verify this choice,
fix one orbit center $m_*$ on the test patch, holding it fixed
during differentiation. Both row arguments can be written with
input $Y-m_*$, of local norm $C_*\rho$, and a subtracted constant
whose normal part at the moving axis is quadratic in its
displacement from $m_*$. Its scaled derivatives through order
$k$ are $O(C_*\rho^2)$ by the chain rule. The tangent part is
annihilated identically. For the input $Y-m_*$ subtract the same
frozen row at $m_*$ from the two row operators. By
\eqref{eq:RGaxis} and \eqref{eq:rr-eval} the resulting output
differences through order $\ell$ cost at most
\[
 C_*(d+\rho)\rho L^{a(\ell-k+4)_+}.
\]
The two extra axis derivatives for evaluation are included here.
For products of derivatives of total order $\ell$ one uses
$\sum_i(\ell_i-k+4)_+\le(\ell-k+4)_+$. Taking the difference
of squares supplies a second factor $\rho$, and
$\tau\rho^2(d+\rho)\le C\eta$. This proves the stated bounds.

For a single bracket on a wholly exterior stencil with no
incident old mark, the estimate improves to
\begin{equation}\label{eq:singleton}
 \|\mathbb E_\xi B_U\|_{k,\rho'}\le
 C_*(1+m_U)^{C} a_U
 \left[\frac{L^C}{\rho\sqrt{\tau}}+L^{4a}\varpi^k\right].
\end{equation}
Indeed put $z=Y-Y^0$. For fixed test directions scaled by
$\rho'$ in the new coordinates, on each old unit cell $E$ and
for any fixed finite $p\ge1$,
\[
 \left(\mathbb E\|D_X^\ell z\|_{L^2(E)}^p\right)^{1/p}
       \le C_{*,p}L^C/\sqrt\tau,\qquad 0\le\ell\le k .
\]
This follows from the localized Hilbert--Schmidt bound for $TW$.
Taking a maximum over the test cells costs a polynomial in
$1+m_U$ and $1+h_j$. A differentiated deterministic argument of
order $q>0$ costs $C_*\rho\varpi^q$ by \eqref{eq:rr-ysmooth},
and the projected coarse axis costs $C_*(\rho')^q$.

Consider first the exponent in \eqref{eq:brack}, now a difference
of evaluations. Each chain rule term with a differentiated $z$
gains $1/(\rho\sqrt\tau)$ up to the displayed polynomial losses.
In the other terms the input directions of the two evaluations
agree. Through order $k-1$ integrate the difference along
$Y^0+t z$, $0\le t\le1$, using one extra derivative on the
extended domain. This gives the same gain. At order $k$, bound
the two evaluations separately. The deterministic directions,
divided by the old scale $\rho$, supply $\varpi^k$, and the
loss on derivatives of the coefficient is at most $L^{4a}$.
These estimates hold in every fixed finite moment. For the
exponential use its bounded value, the mean value bound in
order zero and the product rule in positive orders. Each
nonconstant product contains at least one of the preceding
small factors. This proves \eqref{eq:singleton} without using
a $(k+1)$st derivative of the old activity.

For two or more brackets one needs only the uniform bound $a_U$
on each undifferentiated factor. At most $k$ factors receive
derivatives, so H\"older's inequality for a fixed number of
moments suffices without any independence assumption. In regular
components this costs $C_*L^C$ times a fixed polynomial in the
total number of old cells, besides the product of the $a_U$.
Here $\tau^{-1/2}/\rho\le1$. We sum the resulting products below.

\subsection{Integration on the exceptional supports}
Fix one component. Let $m$ count ordinary old blocks in $D$
and in the additional superblocks $\mathscr E$, and let $m'$
count its prescribed new blocks $D'$. For each old weight keep
the number
\[
 A(W_a,D_a)=\sup_Y e^{\alpha_j\tau P_{D_a}(Y)}
                    \|K_j(W_a,D_a;\cdot)\|_{k,\rho;Y}.
\]
In applying the chain rule this leaves the full penalty at the
actual $Y$ for every old factor. The penalties add because
superblocks are indivisible. No quotient by a signed factor is
involved. Since each selected $\psi_S$ still implies an excursion
after differentiation, \eqref{eq:markedmain} applies to the
product of these penalties with the restoration, deterministic
interior and residual exponentials. Their combined bound is
\[
 \exp\left\{
 \tfrac12\langle\xi,H_0\xi\rangle
 -c_*\tau\rho^2 L^{-2}m+C_*L^C m'
 -4\alpha_{j+1}\tau'P'_{D'}(X)
 -\tau^{-2}\|X\|_{L^2(D')}^2
 \right\}.
\]
Here $H_0$ is the positive trace-class operator of
Section~\ref{sec:marked}, with $\|H_0\|\le1-cr$ and
$\operatorname{Tr}H_0\le C_*L^C(m+m')$. Derivatives of the
exponents introduce additional polynomial factors, treated below.
The last negative term includes the internal faces between
neighboring prescribed superblocks, where there may be no
exterior regularity test.

\paragraph{Errors of the Gaussian completion.}
Insert the projections on next blocks into the two errors in
\eqref{eq:rr-shift}, combining the two orders of each off-diagonal
pair. Their exponents $x_b$ involve at most two neighboring white
blocks, by the range in \eqref{eq:rr-white}. Include all coefficient
inputs in the corresponding footprint. For any fixed large $N$,
increasing the approximation accuracies gives
\[
 x_b=\langle\xi,Q_b\xi\rangle+\langle\xi,a_b\rangle,\qquad
 \|Q_b\|_{\rm tr}\le\tau^{-N},\qquad
 \|a_b\|\le\tau^{-N}(1+\|X\|_{L^2(E_b)}),
\]
also for the scaled derivatives of the coefficients through order
$k$. Here $Q_b$ is self-adjoint and $E_b$ is the corresponding
coefficient neighborhood in old units. These neighborhoods have
bounded overlap. Keep $e^{x_b}$ as a compulsory factor when its
footprint meets $D'$. On the other pairs use $1+(e^{x_b}-1)$.

Let $u=\tau^{-N/10}$. For a selected ordinary pair use
$|e^{x_b}-1|\le u\exp(2|x_b|/u)$, by the mean value bound.
For all pairs use
\[
 |x_b|\le
 \langle\xi,|Q_b|\xi\rangle+
 \tfrac12\tau^{-N/3}|\langle\xi,a_b/\|a_b\|\rangle|^2+
 \tfrac12\tau^{N/3}\|a_b\|^2 ,
\]
omitting the middle term when $a_b=0$. Even with multiplier
$2/u$, the additional positive operator per pair has trace
$O(\tau^{-N/5})$. Its support in the white coordinates stays in
the same pair, including after taking $|Q_b|$. Thus the sum has
operator norm $O(\tau^{-N/5})$ by bounded overlap, uniformly in
the number of pairs. The deterministic terms on ordinary pairs
cost $o(1)$ each. On compulsory pairs their sum is bounded by
$\frac12\tau^{-2}\|X\|_{L^2(D')}^2+C_*L^C m'$, by overlap and
the exterior tests. The number of compulsory pairs is $O(C_*m')$.

Consequently the total positive quadratic, written as
$\langle\xi,H\xi\rangle/2$, has $\|H\|\le1-cr/2$. If $n_b$
ordinary pairs have been selected, the trace bound and the chord
estimate of Section~\ref{sec:marked} give
\[
 \mathbb E_\xi e^{\langle\xi,H\xi\rangle/2}
 \le \exp\{C_*L^C(1+|\log r|)(m+m')+o(1)n_b\}.
\]
The tilted covariance $(I-H)^{-1}$ has norm at most $C/r$.
A differentiated $e^{x_b}-1$ contains at least one differentiated
$x_b$. Its moments under this covariance on an ordinary pair
are $O(C_* L^C\tau^{-N})$ by the coefficient estimates, which
preserves the factor $u$ there. This uses fixed testing directions
and all fixed moment orders. A trace-class quadratic is bounded
in these moments by a constant times its trace norm times the
covariance norm, by diagonalizing its absolute value.

\paragraph{Differentiation and the remaining penalty.}
Differentiate the original expressions before introducing any
majorant. Each product has at most $k$ differentiated factors.
For a marked coefficient use $A(W_a,D_a)$ above, multiplying
by the scaled norms of the directions in $Y$. The old cutoffs
and the nonlinear residual rows are used on their passing
domains whenever their derivatives are evaluated. The compact
shift and its derivatives grow at most linearly with the local
norm of $X$ by \eqref{eq:rr-shift}. The other differentiated
expressions are bounded by fixed polynomials in the norms of
the smoothed Gaussian inputs, the local norms of $X$, and the
scale parameters. Indeed the bare action evaluated at $f$ is
quadratic, and differentiation of the other exponentials leaves
the same exponent times products of derivatives of its argument.
The variable axes are smooth on all the tested patches. For
the Gaussian images use the localized Hilbert--Schmidt bounds
under the tilted covariance. Taking a maximum over all sites
of a support costs a fixed polynomial in its size.

Outside $D'$ the required $X$ norms are controlled by the exterior
tests. Inside $D'$ one has for any fixed $q$
\[
 (1+\|X\|_{L^2(D')})^q
 e^{-\tau^{-2}\|X\|_{L^2(D')}^2/2}\le C_q(1+\tau)^q.
\]
Thus, besides the $A(W_a,D_a)$, the ordinary bracket factors
$a_U$, a factor $2u$ per selected ordinary error pair, and fixed
polynomials in the summed sizes and multiplicities, the integrated
bounds through order $k$ for $m+m'>0$ carry the factor
\begin{equation}\label{eq:charges}
 \exp\left\{-c_* \tau\rho^2 L^{-2}m
      +C_*L^C m'-2\alpha_{j+1}\tau'P'_{D'}(X)\right\}.
\end{equation}
Here we reduced the excursion gain and increased the polynomial
in the marked cost. The trace losses and fixed powers of $\tau$
are absorbed since $\tau\rho^2=\tau^{0.04}$ and $\kappa$ is small.
This still leaves twice the desired penalty for the change of orbit.
For $m=m'=0$ use the preceding regular estimates for the brackets
and the pair estimates above. No polynomial loss in $\tau$ is
needed in that case.

To justify differentiation under the integral, first work at
fixed volume on a small open neighborhood of a given exterior
input. Linear Gaussian tests, Gaussian images and quadratic
errors are continuous in every finite $L^p$ in the vector,
Hilbert--Schmidt and trace norms respectively, also for their
stated derivatives. The margin $\|H\|\le1-cr/2$ permits multiplying
the exponent by $1+c'r$ for a sufficiently small $c'>0$. The
polynomial moment bounds still hold locally. Hence products and
their derivatives have a uniform integrability margin for fixed
directions in the unit ball. The smooth cutoff extensions allow
the fundamental theorem of calculus along any line of profiles.
For this argument the Gaussian images have absolutely continuous
versions along the line through derivative order $k-1$, obtained
by integrating their next $L^p$ derivatives and using Fubini.

At the top order, changes of the random argument inside an old
derivative converge in probability in the multilinear norm by
continuity of that derivative and the cutoff extension. Changes
of the testing directions induced by the Gaussian maps converge
in $L^p$, uniformly over deterministic unit test directions, by
continuity of the coefficient derivatives in the indicated norms.
Together with uniform integrability these facts imply continuity
of the integrated derivatives in multilinear norm. Equivalently
one can test along any sequence of input increments tending to
zero and any corresponding sequence of unit directions. This
establishes Fr\'echet differentiability through order $k$, taking
the supremum over directions outside the expectation.

\subsection{Reblocking and summation}
A connected support of $n$ old blocks, together with dependence
neighborhoods of radius at most $cL b_{j+1}$ in old units, lies
in a connected next support of size at most
\begin{equation}\label{eq:reblock}
 C(1+n b_j/(L b_{j+1})).
\end{equation}
Traverse a doubled spanning tree of old blocks and divide the
walk into pieces of length $Lb_{j+1}$. Each enlarged piece meets
only a bounded number of next blocks. The bound holds on a torus
by following the same walk across its seams. The old superblocks,
tests, rows and compact inverse and whitening computations all
fit this radius by the choice of $b_{j+1}$. For each occurrence
of a label take the same upper bound on its footprint, filling
in all potential stencils, even on branches where one evaluation
is absent. The determining neighborhoods of prescribed marks
are counted separately. Trace paths use \eqref{eq:rr-det}.

Fix an output exponent $A$ and first take $D'=\varnothing$.
A footprint containing a given new block has an old site within
a fixed enlargement of that block. Thus rooting an ordinary
bracket there costs at most $C_*L^3$ old sites, including for the
continuous row integrated on one old block. For every fixed $q$,
\[
 \sup_I\sum_{U:\,F(U)\ni I}
 e^{A|F(U)|}(1+m_U)^q a_U\le C_*L^3\eta ,
\]
where $F(U)$ is the enlarged footprint. Indeed by \eqref{eq:reblock}
the exponential and the polynomial together use less than the
available old exponential weight for large starting scale. The
bound for a component consisting of a single such bracket after
integration is instead
\[
 C_*L^3\eta\left[L^C\tau^{-0.02}+L^{4a}\varpi^k\right]
\]
by \eqref{eq:singleton}. Ordinary completion pairs cost $O(u)$
at a site since their incidence count is bounded.

For a marked label $(W,D)$ with $|W|=n$, \eqref{eq:RGmarked}
bounds $A(W,D)$ by $\exp(-A_0 n+\tau^{0.003}|D|)$. At a given
old site there are at most $C_1^n$ possible connected sets $W$,
by a doubled tree walk in the bounded degree graph, and $2^n$
choices of $D$. Choose $A_0$ larger than $\log(2C_1)$ with
fixed slack. The first term of \eqref{eq:charges} absorbs
$\tau^{0.003}|D|$ and still leaves a fixed fraction of its
saving per marked block. This yields a summable exponential
tail in $n$ even after the new support weight and any fixed
polynomial in $n$. Each additional excursion has a bounded new
footprint and the same saving per ordinary block. Thus the
rooted sum of these exceptional labels is smaller than every
fixed power of $\tau^{-1}$.

\paragraph{Connected families.}
Let $a_F$ denote the resulting nonnegative majorant for an
elementary label of footprint $F$, including $e^{A|F|}$ but
using the ordinary bound before improving a singleton. Sums over
$F$ include all labels on that footprint. Marking choices enter
only via the selected old labels and compulsory marks. The
bounds for the other labels are uniform in those choices.
First bound the number of old cells on all stencils by
$C_*L^C$ times the summed sizes of the original labels and
their multiplicities. For ordinary brackets only the old test
neighborhoods enter the moment maxima, at polynomial cost in
$1+h_j$ independent of $L$.
Fixed powers of the summed sizes and multiplicities can be
absorbed in an extra fixed exponential in the number of
factors and polynomial weights in their old sizes. For instance
$(1+\sum n_i)^q\le\prod_i(1+n_i)^q$. Allow two additional units
in the output exponent. We have
\[
 \sup_I\sum_{F\ni I}a_F e^{2|F|}\le s=C_*L^3\eta\ll1 .
\]
The cost $C_* L^C$ for differentiated factors in an entire
multiple product is kept outside this bound.

To sum by intersection start at $b_F^{(0)}=0$ and iterate
\[
 b_F^{(t+1)}=a_F\exp\left(\sum_{G:\,G\cap F\ne\varnothing}
                                    b_G^{(t)}\right).
\]
The bound $\sup_I\sum_{F\ni I} b_F^{(t)}\le 2s$ is preserved
because the exponent is at most $2s|F|$. The recursion sums
rooted trees, with the factorial for permuting the children
of each vertex. For distinct labels the permutations cancel
this factorial. Every connected choice has a spanning tree,
so the sum bounds the required families even after dropping
incompatibilities. With at least two labels use
$e^{2s|F|}-1\le2s|F|e^{2s|F|}$ at the first root. This gives
$O(s^2)$ at a site, hence $C_*L^C\eta^2$ after the derivative
costs. Families with an excursion retain a factor smaller than
any fixed power of $\tau^{-1}$, by extracting half the saving
at one such label before this estimate. No independence within
the family has been used.

Now fix $D'\ne\varnothing$ and consider families in which every
component meets a compulsory footprint. Their union of compulsory
footprints $P$ has size at most $C_*|D'|$. The choices attached
to $P$ cost at most $\exp(2s|P|)$ by treating it as one root.
This counts attachments joining several prescribed superblocks
as well. The retained cutoffs are determined by the marks and
old labels. The remaining compulsory costs, including their
support weights, are bounded by $\exp(C_*L^C|D'|)$ in addition
to the penalty in \eqref{eq:charges}. Here the deterministic
boundary terms are the local differences of
Section~\ref{sec:rg-close}. The original positive quadratic on
$D'$ has already been used in \eqref{eq:markedmain}. Any
optional small deterministic terms through $D'$ use their
full footprints and the same tree estimate, or the product
bound $\prod(1+a_F)\le\exp(\sum a_F)$ over terms incident to
$D'$. All these estimates allow an additional fixed output
exponent.

\subsection{Taking the logarithm only on regular supports}
Group the selected labels into intersection components. Disjoint
components use independent white inputs. The component identity
above gives a gas of disjoint supports after integration, summing
weights when several choices give the same decorated support.
Every component free of prescribed marks has the same weight
as in the all-regular calculation.

For a fixed family of distinguished components with union $W$,
the remaining gas contains exactly the regular supports disjoint
from $W$. By Lemma~\ref{lem:polymers} the logarithm
contains precisely the regular clusters avoiding $W$.
The improved singleton estimate and the bound for families
of two or more labels give a rooted norm smaller than $\eta'$
by a power of $L$, as checked in Section~\ref{sec:rg-close}.
The fixed extra unit of support exponent in the lemma is
available by \eqref{eq:reblock}.

We want the regular logarithm on supports disjoint from $D'$.
As in Section~\ref{sec:pure-delete}, subtract in the exponent
the clusters missing $D'$ but meeting the original $W$.
Expand this correction, joining each occurrence to all
distinguished components it meets and merging intersections.
Section~\ref{sec:rg-close} verifies the product identity.
For a rooted cluster bound $s_1$ including the output weight,
the absolute cost is at most $\exp(s_1|W|)$, absorbed by the
extra support exponent.

Denote the resulting preliminary marked weights by
$K^{\rm pre}_{j+1}$. For a specified nonempty $D'$ we can bound
the one-component sum by all families with these marks. Every
majorant above holds uniformly on its local domain before summing.
Consequently
\[
 \sum_{W\supseteq D'}e^{A|W|}
 \sup_X\left[
 e^{2\alpha_{j+1}\tau'P'_{D'}(X)}
 \|K^{\rm pre}_{j+1}(W,D';\cdot)\|_{k,\rho';X}\right]
 \le \exp\{C_*L^C|D'|\}.
\]
The coefficient $C_*L^C$ is $o((\tau')^{0.003})$ for sufficiently
small $\kappa$. The exponent $A$ can be chosen large enough
for the subsequent normalization, since each summation needed
only a fixed surplus supplied by \eqref{eq:reblock} and
\eqref{eq:rr-det}. The support rules can be centered and inversion
symmetric. The orderings in the tree estimates have no role
in defining the coefficients.

\section{Recentering and the homogeneous response}
\label{sec:rg-jets}
We normalize a preliminary representation. The homogeneous
pressure determines a stationary orbit. Its full second variation
at this orbit determines the change to the positive rows. We need
rotation covariance only for the physical pressure. The auxiliary
grid has no such symmetry.

Use the \emph{output} units in this section. Thus $\tau,\rho,\eta,d$
stand for the parameters at the stage being normalized,
$d=\eta/(\tau\rho^2)$, $A$ is the unit-scale radial smoothing there,
and $L_-$ is the ratio of the preceding step. Put
\[
 x(\xi)=1-\widehat A(\xi)^2,\qquad
 D_n(\xi)=\Pi_N+x(\xi)\Pi_T .
\]
The normal and tangent spaces refer to the orbit in use at axis $n$. In particular $x(\xi)\asymp\min(1,|\xi|^2)$.
Here $C_*$ denotes polynomial bounds in $1+h$, with $b=b_j$ and
$h=h_j$. We use the preliminary bound $\omega\eta$ at support
exponent $A_1$, where $\omega=L_-^{-0.03}$, or
$\omega=\tau^{-\nu}$ initially with $0<\nu\le0.03$. The fixed
exponent $A_1$ will be chosen sufficiently large in terms of $A_0$
and $k$. Recall that $d=\tau^{-\gamma}$ with $\gamma=0.05$,
$\rho=\tau^{-a}$ with $a=0.48$, and $L_-\le\tau^\kappa$.
For estimates involving the width of the initial smoothing
put $L_-=1$ at stage zero.

\begin{lemma}[Normalization]\label{lem:normalize}
In a preliminary representation one can choose the stationary
orbit, bulk constant and local rows so that the regular residual
has zero density and first variation on the orbit and satisfies
the Hessian bound of Section~\ref{sec:statement}. The shift of
the coefficient vector is at most $C_*\omega d\rho$. The change
of center uses at most half the coefficient of the preliminary
marked penalty.
\end{lemma}

We prove the lemma in this section. First we locate a stationary
orbit using only constant inputs. We then test the Hessian on
plane waves and factor the required correction through the
normal component and the local differences. The bookkeeping
for terms crossing the prescribed boundary is given in
Section~\ref{sec:rg-close}.

\subsection{Recovering the physical symmetry}
Fix a finite stage. In physical coordinates the exact weight has
the form
\[
 F(X)=\log\int\exp\{u(X,P_{\rm src}\mathsf C_\delta)
            -u\|P_{\rm pen}\mathsf C_\delta\|^2/2\}\,d\mu_{\rm phys}
              -u\|X\|^2/2 .
\]
Here $P_{\rm src}=\mathsf P_{j-1}(\chi_{\rm src}*)$ and
$P_{\rm pen}=\mathsf P_j(\chi_{\rm src}*)$ are finite products of radial
smoothings, $s=s_j$ is the current length and $\tau=u s^3$.
In the following $F$ takes inputs in rescaled coordinates, so that
its homogeneous Hessian divided by $-\tau$ is an operator on rescaled
$L^2$.

For a constant tensor $m$ in the regular tube, a real tensor $v$,
a wave vector $\xi$ and small real $t$, put
\[
 p(m,v,\xi,t)=\lim_{S\to\infty}\frac1{S^3}
       \int_0^{2\pi}F_S\big(m+t v\cos(\xi\cdot x+\theta)\big)
                                          \frac{d\theta}{2\pi}.
\]
We justify the limit for large commensurate tori, either restricting
the field to the cube before periodization or using reciprocal
vectors $\xi_S\to\xi$. At this fixed stage the source and penalty
are integrals of bounded local functions with finite range. Their
bounds are uniform in phase and frequency for bounded $m,v,t$.
Let $p_D^{\rm free}$ be the corresponding phase average per volume
on a free cube of side $D$, using an empty exterior. For $D$ larger
than twice the ranges, subdivision into such cubes gives
\[
 \left|S^{-3}\!\int_0^{2\pi}
 F_S\big(m+tv\cos(\xi_S\cdot x+\theta)\big)\,\frac{d\theta}{2\pi}
    -p_D^{\rm free}(m,v,\xi_S,t)\right|
 \le C_{j,\delta}\big(D^{-1}+D/S\big).
\]
For the upper bound, replace the field integrals on admissible
configurations by decoupled ones, then drop exclusions across cuts.
The field error lies in collars of fixed width. For the lower bound
require empty collars wider than the interaction range. Their log
cost is at most a constant times their volume, by dropping exclusions
on the collars and bounding their partition functions by those of
the ideal gas times the field bound on the enlarged collars.
Untiled parts at the outer boundary cost $O_{j,\delta}(DS^2)$ by
the same argument. Phase averaging removes each cube's position
from its contribution.

The free pressure at fixed $D$ is continuous in frequency by bounded
convergence. Taking $S\to\infty$ first bounds the difference between
the upper and lower limits by $2C_{j,\delta}/D$ for every large $D$.
The argument also applies to rotated outer cubes and to fixed
$\xi_S=\xi$ without periodic matching at the faces. Thus all these
choices give the same limit.

Let $\mathcal U$ denote the tensor action induced by $U\in O(3)$.
The physical interaction, penalties and source smoothing respect
simultaneous spatial and tensor rotations. Consequently
\[
 p(\mathcal U m,\mathcal U v,U\xi,t)=p(m,v,\xi,t).
\]
At $t=0$ this gives invariance of the homogeneous pressure
$p_0(m)$, while the first $t$ derivative vanishes by phase
averaging. We justify differentiation in both $m$ and $t$ on
a smaller regular tube. The preliminary expansion with no marks
bounds derivatives through order three after division by volume,
uniformly in the period at fixed stage. For the activities use the
summed norm, and for the rows use \eqref{eq:rr-eval} on each
patch. Difference quotients of orders one and two then have
uniform $O(|\Delta t|)$ errors, also with tensor increments in
$m$. They give convergence of the derivatives and differentiability
of the limit, by taking the period to infinity before shrinking
the increment. In particular $\nabla p_0$ is covariant.

On every torus the full Hessian at constant
input is translation invariant, real and invariant under inversion
of positions with marks fixed. Thus its symbol is real symmetric
and even. For reciprocal $\xi_S$ the phase average of its quadratic
form on the test divided by volume is
$v^{\mathsf T}\widehat F_S''(m;\xi_S)v/2$, including at $\xi_S=0$.
It follows by polarization that the limiting normalized symbol
$H_m$ of the physical negative pressure exists and
\begin{align}
 v^{\mathsf T}H_m(\xi)v&=-2\tau^{-1}\partial_t^2p(m,v,\xi,0),
       \notag\\
 H_{\mathcal U m}(\xi)&=\mathcal U H_m(U^{\mathsf T}\xi)\mathcal U^* .
 \label{eq:jet-cov}
\end{align}
The convergence holds for every sequence of reciprocal approximants,
so the limit is continuous in $\xi$ by a diagonal argument. At zero
frequency $\tau H_m(0)=-p_0''(m)$, since the phase average of
$\cos^2\theta$ is $1/2$. We have used no uniqueness hypothesis
for the observed fluid.

\subsection{Stationarity and transport of the rows}
In this subsection write $\mathbf a^0$ for the preliminary coefficient
and $m^0(n)=m_{\mathbf a^0}(n)$. Write $R^0_n,J^0_n$ for the
preliminary row and reconstruction, and $D^0_n$ for the comparison
symbol in its tangent and normal spaces. In particular
$cD^0_n\le (R^0_n)^*R^0_n\le C D^0_n$. At the reference axis
every vector in $E_\circ$ is normal to the orbit. Indeed the
stabilizer acts on the tangent plane by the usual two-dimensional
rotation action, which has no fixed vector, and orthogonal tangent
projection commutes with this action.

Restrict the homogeneous negative pressure per volume divided by
$\tau$ to $E_\circ$ near $\mathbf a^0$. The selector
\eqref{eq:rg-retraction} is constant on this slice at $n_\circ$.
Thus, apart from a constant, the preliminary row term is exactly
\[
 \tfrac12 \left|\widehat {R^0_{n_\circ}}(0)
                          (v-\mathbf a^0)\right|^2,
     \qquad v\in E_\circ .
\]
Its Hessian is bounded below by $cI$. The remaining first and
second derivatives are bounded by $C_*\omega d\rho$ and $C_*\omega d$,
respectively, from the local norms on constant tests. For large
$\tau$ the restricted function is strictly convex. Its outward
derivative is positive on the sphere of radius a sufficiently large
constant times $C_*\omega d\rho$ about $\mathbf a^0$. The sphere
lies inside the regular tube. The unique interior minimum
$\mathbf a^1$ is stationary in the full space, since by physical
symmetry the full gradient there is stabilizer-fixed. Rotating gives
the stationary orbit
\[
 m(n)=m_{\mathbf a^1}(n),\qquad
 \Delta=|\mathbf a^1-\mathbf a^0|\le C_*\omega d\rho.
\]
Set the new constant per volume equal to $p_0(m(n))$, independent
of $n$. For a compactly supported test $f$, the finite-torus
derivative $D F_S(m(n))[f]$ equals the gradient of the homogeneous
pressure per volume paired with $\int f$, by translation invariance.
It tends to zero. Local convergence of the first variation follows
directly from the activity tails. Differentiating
the zero gradient along the new orbit shows that the physical symbol
$\mathcal H_n=H_{m(n)}$ kills its constant tangents. For every
tensor $v$ and infinitesimal rotation generator $\Omega$
in the tensor representation,
\[
 v^{\mathsf T}\mathcal H_n(0)\Omega m(n)
    =-\tau^{-1}\left.\frac d{dt}
     \langle v,\nabla p_0(e^{t\Omega}m(n))\rangle\right|_{t=0}=0 .
\]
This includes the mixed normal and tangent entries.

The tangent planes can change with the orbit coefficients. Denote
the two pairs of orthogonal projectors by $\Pi^i_T,\Pi^i_N$,
$i=0,1$, at the common axis $n$. Take the orthogonal polar factor
\[
 Z_n=\Pi_T^0\Pi_T^1+\Pi_N^0\Pi_N^1,\qquad
 U_n=Z_n(Z_n^*Z_n)^{-1/2}.
\]
The factors $Z_n,U_n$ differ from the identity by $O(\Delta)$,
including in all fixed positive derivative orders. This follows
from smooth dependence of the projectors and of the positive square
root near $I$. Since $Z_n^*Z_n$ commutes with $\Pi_T^1$, $U_n$
takes the new tangent and normal spaces isometrically onto the old.
In co-rotating frames $U_n$ is constant in $n$ by equivariance.
Let $U_n^\oplus$ act on both channels of $\mathcal D_n$, on each
displacement component without changing that label. Set
\begin{equation}\label{eq:rg-transport}
 R_{0,n}=R^0_n U_n,\qquad J_{0,n}=(U_n^\oplus)^*J^0_n,\qquad
 H_n^0=R_{0,n}^*R_{0,n}.
\end{equation}
The old difference map applied to $U_n X$ is $U_n^\oplus$ times
the new one applied to $X$, including its normal channel. Thus
$J_{0,n}R_{0,n}=\mathcal D_n$ for the new orbit. Both the
homogeneous comparison constants and the co-rotating derivative
bounds hold with unchanged constants on the new spaces. Propagation,
translations and inversion are preserved. All references to $R_{0,n}$
and $H_n^0$ below use these transported operators.

Write $c^0,c^1$ for the old and new constants per volume and
$\mathcal E_i^0,\mathcal E_i^1$ for the corresponding squared
rows. At every unmarked center add
\[
       b^3(c^0-c^1)+\tfrac12\tau(\mathcal E_i^1-\mathcal E_i^0)
\]
to the residual. At a marked center include only $b^3(c^0-c^1)$
in the marked exponent. This preserves the exact weight.
The axis $n(x)$ in each row is identical before
and after the change. For this fixed row axis the input difference
in the old operator is
\[
 (U_n-I)(X-m^0(n))+U_n(m^0(n)-m(n)).
\]
In the first term the operator difference has norm $O(\Delta)$
and the deviation has norm $C_*\rho$ on the row patch. The
second term is a subtracted constant of size $O(\Delta)$ with
all fixed axis derivatives of the same order. Every scaled profile
derivative of the smooth selector has a factor $\rho$. Applying
\eqref{eq:rr-eval} with its two reserved axis derivatives, the local
scaled norm of the output difference is at most $C_*\Delta$ through
order $k$. Both outputs have norm $C_*\rho$. Hence the squared-row
change at a block including its multiplier costs at most
\[
 C_*\tau(\rho\Delta+\Delta^2)\le C_*\omega\eta .
\]
The support fits a bounded number of blocks since the preliminary
row has range $O(b)$. The change of constant costs $C_*\omega\eta$
per block by evaluating the preliminary expansion at the new orbit.
For the penalties let $P_D^0,P_D^1$ use the respective orbits.
Test at the old minimizing line in each core block to obtain
\[
  P_D^0(X)\ge\tfrac12P_D^1(X)-b^3|D|\Delta^2 .
\]
The reserve $2\alpha_j$ therefore gives the desired $\alpha_j$,
at logarithmic cost $C_*\tau\Delta^2\le C_*\omega^2d\eta$ per
marked block, uniformly even for unbounded inputs.

\subsection{Operator tails and axis derivatives}
At the new constant $m(n)$ the first variation of the row
\emph{output} is $R_{0,n}$ itself. The derivative of the center
is a constant tangent throughout each individual row and is killed,
while a differentiated operator acts on zero. Thus the Hessian of
half the integrated square is $H_n^0$.

Let $E_n$ be the bulk Hessian of the recentered residual divided by
$-\tau$. Its block from $B_l$ to $B_i$, where $B_i$ is the block
of index $i$, satisfies
\[
   \|(E_n)_{il}\|_{2\to2}\le C_*\omega d\,e^{-A_1 |i-l|_\infty}.
\]
Indeed a connected activity meeting both blocks contains at least
$1+|i-l|_\infty$ blocks. Take two unit $L^2$ tests in
\eqref{eq:RGreg} with its preliminary margins and use
$\eta/(\tau\rho^2)=d$. The compact changes above obey the
same bound with a constant depending on $A_1$. These estimates
also hold on tori for the periodic block distance. The block sums
converge in operator norm for each fixed pair of blocks as the
period grows, by lifting bounded supports and summing the tails.

On every torus the normalized residual Hessian at $m(n)$ is the
difference of the physical Hessian and $H_n^0$, both translation
invariant. Testing on compactly supported functions and passing to
the limit shows that $E_n$ commutes with all translations.
It is real, self-adjoint and even. For
$g_{\xi,v}(x)=e^{i\xi\cdot x}v$ the multiplier is given by
\[
 u^{\mathsf T} E_n(\xi)v
  = b^{-3}\sum_l \int_{B_0}
       e^{-i\xi\cdot x}u^{\mathsf T}
       \big((E_n)_{0l}[g_{\xi,v}|_{B_l}]\big)(x)\,dx .
\]
Indeed the corresponding torus identity holds at every reciprocal
frequency. Along reciprocal approximants with real limit $\xi$,
the block estimates allow passage to the limit on any fixed output
block, even before testing the output. Hence the plane wave has
output $e^{i\xi\cdot x}(\mathcal H_n(\xi)-H_n^0(\xi))v$.
Superposition against integrable Fourier transforms identifies the
$L^2$ multiplier $E_n(\xi)=\mathcal H_n(\xi)-H_n^0(\xi)$.
The displayed sum converges analytically in a strip, since the
exponential factors together cost at most
$\exp(C b|\operatorname{Im}\xi|(1+|l|_\infty))$. In particular
\begin{equation}\label{eq:jet-strip}
 \sup_{|\operatorname{Im}\xi|\le c'/b}\|E_n(\xi)\|\le C_*\omega d .
\end{equation}
This argument requires only operator bounds on blocks.

We have $E_n(0)\Pi_T=0$. Evenness and Cauchy estimates give
$\|E_n(\xi)\Pi_T\|\le C_*\omega d\min(1,b^2|\xi|^2)$.
By symmetry this controls the mixed blocks as well, so
\[
 -C_*\omega d D_n\le E_n\le C_*\omega d D_n
\]
with the factor $b^2$ included in $C_*$. These relative errors
are summable in the hierarchy.
For a bounded translation-invariant operator of range at most
$h$, each symbol derivative of fixed order $p$ is bounded by
$C_p h^p$ times its operator norm. Indeed multiplying its kernel
by a smooth cutoff equal to one on a neighborhood of the support
leaves it unchanged. In Fourier space this convolves the symbol
with a function of $L^1$ norm $O(1)$ whose derivatives have
$L^1$ norms $O_p(h^p)$ by scaling. Apply this to $H_n^0$ and
combine with \eqref{eq:jet-strip} to get the same $C_p h^p$
bound for $\mathcal H_n$.

There is a high-frequency issue in using \eqref{eq:jet-cov}.
An axis derivative by rotation costs a factor of $|\xi|$ on the
frequency derivative. The source smoothing resolves this issue.
In current units write $\mathsf C(x)=\mathsf C_\delta(sx)$
and use its unnormalized torus Fourier integral. At the constant
source, for torus volume $V=S^3$, define the positive matrix
spectral measure
\[
 \mathcal C_S(\xi)=V^{-1}\operatorname{Cov}
   (\widehat{\mathsf C}(\xi),\overline{\widehat{\mathsf C}(\xi)}),
 \qquad
 \Sigma_S=V^{-1}\sum_\xi\mathcal C_S(\xi)\delta_\xi ,
\]
with the covariance pairing taken bilinearly. Parseval and the
uniform bound give
\begin{equation}\label{eq:jet-pack}
 \operatorname{Tr}\Sigma_S(\mathbb R^3)
   =V^{-1}\mathbb E\|\mathsf C-\mathbb E\mathsf C\|_2^2\le C .
\end{equation}

Write $\mathcal H_{n,S}$ for the corresponding physical finite-volume symbol.
Exactly $I-\mathcal H_{n,S}(\xi)=\tau |\widehat P_{\rm src}(\xi)|^2
\mathcal C_S(\xi)$. In current units the last factor of $P_{\rm src}$
has radius comparable to $1/L_-$, or a fixed radius initially from $\chi_{\rm src}$, with $L_-=1$ for this initial estimate.
Earlier factors have multiplier of modulus at most one.
Convergence of the physical symbols along every reciprocal
approximant is uniform on compact sets of reciprocal points by
subsequence compactness and continuity of the limit. Thus
\eqref{eq:jet-pack} and the Fourier Riemann sums, of mesh
$2\pi/S$, give
\[
 I-\mathcal H_n(\xi)\ge0,\qquad
 \int_{|\xi-\xi_0|\le1/2}\operatorname{Tr}(I-\mathcal H_n(\xi))\,d\xi
     \le C_N\tau(1+|\xi_0|/L_-)^{-N}
\]
for every $N$. The first derivative bound and positivity imply
\begin{equation}\label{eq:jet-fast}
 \|I-\mathcal H_n(\xi)\|\le C_N h^C\tau^C(1+|\xi|/L_-)^{-N}
\end{equation}
with a fixed exponent $C$ independent of $N$. Indeed the trace
is uniformly bounded and Lipschitz with constant $C h$.
A value $d_0>0$ forces trace at least $d_0/2$ on a ball of
radius $c d_0/h\le1/2$. Integrating bounds $d_0^4/h^3$ by
the preceding right hand side. Increase $N$ before taking
fourth roots.

In particular for every fixed $p$ and $\sigma>0$, taking the
hierarchy exponent $\kappa$ sufficiently small ensures
\begin{equation}\label{eq:jet-weight}
 \sup_\xi (1+|\xi|)^p\|\partial_\xi^p(\mathcal H_n(\xi)-I)\|
      \le C_*\tau^\sigma .
\end{equation}
Choose ${\delta_{\rm f}}>0$ with $p{\delta_{\rm f}}<\sigma$, then
$\kappa<{\delta_{\rm f}}/2$. Up to $|\xi|=\tau^{\delta_{\rm f}}$ use the uniform
derivatives. Beyond this point \eqref{eq:jet-fast} gives decay
faster than any required fixed powers of $\tau$ and $|\xi|$.
For derivatives of order $p$ use a Taylor stencil in each
direction on a unit neighborhood. If the function there has norm
$M\le1$ and its derivative of order $p+1$ has bound $B\ge1$,
a stencil of spacing $c_p(M/B)^{1/(p+1)}$ costs
$O_p(M^{1/(p+1)}B^{p/(p+1)})$. This proves
\eqref{eq:jet-weight} by increasing $N$ in \eqref{eq:jet-fast}
and polarizing.

In a chart choose $U(n)n_\circ=n$. By \eqref{eq:jet-cov}, the
co-rotating symbol is just $\mathcal H_{n_\circ}(U(n)^{\mathsf T}\xi)$.
Each axis derivative brings at most one factor $|\xi|$ per
frequency derivative. Use \eqref{eq:jet-weight} through order
$k+4$ with one fixed $0<\sigma<a-\gamma-0.03$, choosing $\kappa$
for all these orders. The extra order ensures continuity through
$k+3$ in multiplier norm by the mean value estimate. In particular
\[
  \|\partial_n^p\mathcal H_n\|\le C_*\tau^\sigma,\qquad
  \rho^p\|\partial_n^p\mathcal H_n\|\le C_*\omega d ,
       \qquad 1\le p\le k+3 .
\]
Only the second derivative of the physical pressure enters this
recovery of higher axis derivatives.
The argument uses a fixed finite atlas on the axis orbit,
without any global lift of a projective director.

The preliminary row bounds and the product rule give
$\rho^p\|\partial_n^p H_n^0\|\le C_*\omega d$ for
$1\le p\le k+2$. These are full operator norms. This estimate
needs no joint rotation covariance for the preliminary row.

\subsection{Splitting the signed correction by displacement}
A ball of radius $b\log\tau$ has order $(\log\tau)^3$ blocks.
Assigning it as a single support would cost too much in the
exponential norm. We split the correction into terms with narrow
connected supports.

Take a smooth partition of unity by translates
$\psi_z(x)=\psi(x/b-z)$, $z\in\mathbb Z^3$, where $\psi$
is supported on a fixed cube and is even. Group $z,-z$
as a single index. Let $E_{n,z}$ have kernel obtained from
$E_n$ by multiplying by the grouped partition function of
the displacement. The definition works for distribution kernels because
multiplication is an average of left and right modulations,
with total absolute weight bounded by a fixed Fourier $L^1$
norm. A pair of input and output blocks contributes only at
relative offsets within a fixed distance of $z$ or $-z$.
For $|z|$ measured in the maximum norm, the two-block estimate
and Schur's test give
\[
 \|E_{n,z}\|\le C_*\omega d e^{-A_1|z|}.
\]
Constants may depend on $A_1$. In this display use the block
bound directly from the support weight, before reducing the
exponent for the strip. Write $K_{n,z}$ for this operator
minus
\[
 \big(E_{n,z}(0)-\Pi_N E_{n,z}(0)\Pi_N\big)\,\Psi ,
\]
where the matrix is evaluated at zero frequency and $\Psi$
is a smooth compact radial averaging convolution of unit
mass and fixed radius. Each $K_{n,z}$ is symmetric, even,
kills constant tangents and has the same bound. The added
terms sum to zero because $E_n(0)\Pi_T=0$.

For $|z|$ beyond a fixed constant the preliminary compact
operator has no kernel there. Here we use that the preliminary
row and reconstruction have radius $O(b)$ before the present
correction. Consequently the unscaled derivatives of
$E_{n,z}$ through order $k+3$ are bounded by
$C_*\tau^\sigma$ by \eqref{eq:jet-weight} applied to the
physical symbol alone. Interpolating the small undifferentiated
norm with the real derivative one order higher gives
\[
 \rho^p\|\partial_n^p K_{n,z}\|
       \le C_*\omega d\, e^{-A_1|z|/(k+3)},
       \qquad 0\le p\le k+2 .
\]
Indeed evaluation at zero frequency is bounded by the operator
norm for these continuous multipliers, and $\Pi_N$ is constant
in the chosen frames. For $p\ge1$ the preceding stencil estimate
in the chart gives, before scaling, the bound
\[
 C_* (\omega d e^{-A_1|z|})^{1/(p+1)}
            (\tau^\sigma)^{p/(p+1)} .
\]
Multiplication by $\rho^p$ suffices since $\rho\tau^\sigma
\le\omega d$ and $\rho\le1$.
For bounded $|z|$ the assertion follows directly from the
scaled symbol estimates, with the constant depending on
the fixed cutoff in block units. All derivatives in this
construction can be taken in co-rotating frames.

Keep $|z|\le C_0\log\tau$ in the operator $K_n=\sum_z K_{n,z}$,
choosing $C_0$ so large that
\[
 \sup_i\sum_l (1+|i-l|_\infty)^4
      \|(E_n-K_n)_{il}\|_{2\to2}\le\tau^{-M_0}
\]
for a prescribed $M_0$. Indeed each omitted term only connects
offsets within a fixed distance of $0$ or $\pm z$ and costs
$C_*\omega d e^{-A_1|z|}$. The same choice works with any
fixed polynomial weight after increasing $C_0$. The omitted
terms remain in the exact regular interaction.

\subsection{A signed local factorization}
For each retained $z$ we construct a self-adjoint operator on
the output space of $\mathcal D_n$ satisfying
\begin{equation}\label{eq:jet-factor}
 K_{n,z}=\mathcal D_n^* C_{n,z}\mathcal D_n,\qquad
 \|C_{n,z}\|\le C(1+b(1+|z|))^C\|K_{n,z}\| .
\end{equation}
The same estimate applies to co-rotating derivatives. The
kernel support of $C_{n,z}$ lies at displacements within $C b$
of the line segment from $-b z$ to $b z$. Thus, even from an
entire output block, its input cells are contained in a connected
tube of at most $C(1+|z|)$ blocks.

Choose cubes $C_i$ of a fixed small side so that the difference
density of $\partial_A$ is bounded below on displacements between
points in equal or nearest-neighbor cubes. Split $X$ into the
cell mean $x_i$ and shape $w_i=X-x_i$ on each cube. The shapes
and nearest-neighbor mean differences are recovered by averaging
pointwise differences inside a cube or between neighboring cubes.
The resulting linear maps on the difference channel are bounded
by the density lower bound and Cauchy--Schwarz. Mean normals are
obtained directly from the first channel of $\mathcal D_n$.
These maps are bounded in squared sum over cubes by fixed overlap.

With $z$ fixed, denote the mean-to-mean block matrices of
$K_{n,z}$ including the fixed volume normalization by $K_l$.
They satisfy $K_l=K_{-l}=K_l^*$, and their sum annihilates
the tangent space. On finitely supported inputs use
\[
 \sum_{i,l}x_i^* K_l x_{i+l}
   =\sum_i x_i^*\Big(\sum_l K_l\Big)x_i
    -\frac12\sum_{i,l}(x_{i+l}-x_i)^*K_l(x_{i+l}-x_i).
\]
The first term uses only mean normals. In a mixed term
$\langle w_i,K_{n,z}\sum_l {\bf1}_{C_{i+l}}x_{i+l}\rangle$
one may subtract $\Pi_T x_i$ from all the means at once.
Indeed this subtracts a single constant tangent on the full
support of the row. The remaining means are
$\Pi_N x_i+(x_{i+l}-x_i)$. The term with two shapes already
uses only the difference channel.
Telescope every nonlocal mean
difference along a fixed nearest-neighbor path of length
$O(1+|l|)$ staying within bounded distance of the straight
segment, using the same translated path at every base cube.
Such paths are obtained by following the cubes traversed by
a segment and inserting nearest-neighbor steps at ties.
Each input block of $K_{n,z}$ has norm at most a fixed
multiple of the operator norm. There are polynomially many
offsets $l$ in $1+b(1+|z|)$ and each path costs only a
polynomial by the triangle inequality in the summed norm.
For the support claim, each pair of cubes in a term of the
telescoped form is within bounded distance of two points on
the same segment. Its displacement is therefore near a scalar
multiple, with scalar in $[-1,1]$, of the original displacement.
The latter is within $O(b)$ of $0$ or $\pm b z$. This proves the
tube bound. Polarization gives the required operator on the
full channel space, since the averages reconstructing means
and shapes were defined there.

Symmetrize the resulting operator, average over origins of the
fixed small grid, and average with its spatial inversion using
the natural action on the difference labels. The left side of
\eqref{eq:jet-factor} is unchanged, since it is translation
invariant and even. The norm and tube support bounds are
unchanged. The averages are weak integrals of bounded operators.
In co-rotating frames all operations are linear in the input
block matrices with the same bounds, since the normal projection
in those frames is fixed. Perform this construction in the bulk
before periodization. There is no need to average the tubes over
all spatial rotations, which would enlarge their supports.

\subsection{Correcting a duplicate of the row}
Put $C_n=\sum_z C_{n,z}$ over the retained offsets and take the
preliminary local reconstruction $J_{0,n}R_{0,n}=\mathcal D_n$.
One can take the reconstruction inversion equivariant by averaging
it with its inverted version, since the row and $\mathcal D_n$ are
equivariant and the reconstruction equation is linear.
Suppress the axis in the next formula. Define
\begin{equation}\label{eq:jet-duplicate}
 R=2^{-1/2}
       \begin{pmatrix} R_0\\ (I+J_0^* C J_0)R_0\end{pmatrix},
 \qquad
 J=\sqrt 2\begin{pmatrix}J_0&0\end{pmatrix}.
\end{equation}
We have $JR=\mathcal D_n$ exactly, and every resulting row kills
constant tangents. The homogeneous Hessian
change is
\[
 R^*R-H_n^0=K_n+
 \tfrac12\mathcal D_n^* C J_0 J_0^* C\mathcal D_n .
\]
Since $\mathcal D_n^*\mathcal D_n$ has symbol
$\Pi_N+xI\le2D_n$, the last term is bounded above by
$C_*\omega^2d^2 D_n$ in symbol order. It has range $O(b\log\tau)$, and hence its sum
of block norms with fourth moments is at most
$C_*\omega^2d^2$. Choose the constant in $h=C b\log\tau$ large
enough for the retained offsets and the fixed-range compositions.
The residual Hessian divided by $-\tau$ is now
\[
 E_n-K_n-\tfrac12\mathcal D_n^* C J_0 J_0^* C\mathcal D_n .
\]
Its fourth moment bound after restoring the multiplier and
using scaled tests is therefore
\[
 C_*\tau\rho^2(\omega^2d^2+\tau^{-M_0})
       =C_*\eta(\omega^2d+\tau^{-M_0}/d)
       =o(\eta L^{-4}),
\]
by $4\kappa<\gamma$ and $M_0>\gamma+4\kappa$.
The comparison \eqref{eq:RGlow} persists with a summable error
of size $C_*\omega d$, since
$K_n=\mathcal D_n^*C\mathcal D_n$ and
$\|C\|\le C_*\omega d$.

On a regular field, insert the squared-row difference with the
compensating sign into the regular exponent. At a row center
$x$ all operators in \eqref{eq:jet-duplicate} use the same
frozen axis $n(x)$ throughout the row, and all act on $X-m(x)$.
Write $u(x)$ for the original centered output of $R_0$ and
$w_z(x)$ for that of $J_0^* C_{n,z}\mathcal D_n$, evaluated
with this same convention. The compensating exponent on a
block $i$ of row centers is exactly
\[
 \frac{\tau}{2}\int_i
 \left(\sum_z\langle u(x),w_z(x)\rangle+
        \frac12\sum_{z,z'}\langle w_z(x),w_{z'}(x)\rangle\right)\,dx .
\]
Each $w_z$ uses the preceding tube enlarged by a bounded number
of blocks. A union of their tubes and the local
averaging supports is connected, contains $i$ and uses at most
$C_{\rm t}(1+|z|+|z'|)$ blocks, with $z'=0$ for single-offset
terms. The constant $C_{\rm t}$ depends only on the fixed tube
construction and the preliminary range constant $C_{\rm p}$.
The operator estimates including derivatives give the scaled
norm per such term bounded by
\[
 C_*\tau\rho^2\omega d\,
       \exp\{-A_1(|z|+|z'|)/(k+3)\}.
\]
Here the input has $L^2$ norm at most $C_*\rho$ on the
support relative to a constant axis of the regular patch.
Every differentiated center has the corresponding scaled
bound, as do frame rotations on unrestricted inputs. For
evaluation at the varying $n(x)$ use the two-dimensional
axis Sobolev estimate with two further scaled derivatives on
a chart of radius $C_*\rho$. The evaluation acts on a fixed input relative to a reference
constant, plus the smooth center difference on that patch. The
$W^{2,2}$ embedding in two parameters gives continuity of the
pointwise representative, also for the top derivatives used
in evaluation. Thus composition with the smooth projected axis
and differentiation through order $k$ are justified by the same
local norm bounds. Polynomial factors in the range and in the
chart enlargement are included in $C_*$. Since
$J_0R_0=\mathcal D_n$ identically, the small factor in this
argument is always from $C_{n,z}$ or one of its derivatives.

Take $A_1$ sufficiently large before starting the calculation,
depending only on $A_0$, the derivative order and the absolute
constants in the support count. The number of possible
centers with a specified pair of offsets and a prescribed
block in the support is polynomial in $1+|z|+|z'|$.
Summing with the weight $e^{A_0|U|}$ gives total rooted
cost at most $C_*\omega\eta$. Together with the cost of
recentering, this is smaller than the allowed $\eta$.
For the support sum it suffices to take
$A_1/(k+3)>C_{\rm t}A_0+1$, increasing $A_0$ in this choice
by any fixed margin needed for the marked summation.

These operations preserve the exact identity on a torus.
One inserts the bulk rows, periodized, and adds back their
actual squared differences. Any pre-existing wrapping activities
remain present. For a prescribed marked set only centers
outside that set are changed. A compensating regular term
whose support meets the marked set is restored there by
expanding $e^V=1+(e^V-1)$ in the marked factor. For this
rule the term reads only the marking inside its support,
and all inputs in the term are regular on the enlarged patch
of its unmarked center. Its differentiated cost is controlled
by the same rooted bound by submultiplicativity. Contributions
centered at a missing block are omitted on both sides.
The changed constant density at a marked block costs
$C_*\omega\eta$ as above. The component summation in Section~\ref{sec:rg-close}
uses the larger preliminary support exponent and costs at most
$\exp(C|D|)$ after the penalties and preliminary allowances have
been factored out. No regularity test is needed in the interior
of the marked region.

\subsection{Bounds on the inherited row and reconstruction}
We specify the size estimates used for the preliminary object.
Here only, put subscripts $-$ on preceding parameters and
operators, write $r=r_-$ and retain $L_-$ for the scale ratio.
Since $0.03<a-\gamma$, it suffices to gain $L_-^{-(a-\gamma)}$.
Rescaling the preceding co-rotating estimates to the current
tests gives, for $1\le l\le k+2$,
\[
 C_*d_- (\rho/\rho_-)^l
        L_-^{a(l-k+2)_+}
       \le C_* d_- L_-^{-a}
       \le C_* d L_-^{-(a-\gamma)}.
\]
In this formula $d/d_-\asymp L_-^{-\gamma}$.
In particular, the homogeneous row derivative estimate
\eqref{eq:rr-rowaxis} gives the strict saving for the preliminary
row before the signed alternating change. The minimizer is
normalized by $1/\sqrt r$ there. Testing the differentiated normal
equation in the precision form, as in
Section~\ref{subsec:rr-reconstruct}, is what prevents any
additional factor $L_-$. The same section gives compact
translation-invariant, inversion-covariant truncations,
adjusted to preserve constant tangents.

The local left reconstruction in \eqref{eq:rr-J} uses only
the bare differences and the untouched old row. Its range
is $C+C h_-/L_-$ in current units. Its norm is bounded by
$C\epsilon_-^{-1/2}+C\sqrt r\|J_-\|$ before duplications,
and its positive-order derivative has only the old derivative
with that $\sqrt r$ factor in co-rotating frames. Each
duplication, including the one in \eqref{eq:jet-duplicate},
increases these bounds by at most $\sqrt2$ and does not
increase the reconstruction range. With at most two such
operations the $\sqrt r$ coefficient controls the iteration
of the undifferentiated bound as well.

The additional transport \eqref{eq:rg-transport} is an isometry
constant in these frames. It preserves the same reconstruction norm
and derivative estimates irrespective of the number of changes of
orbit.

For the alternating correction \eqref{eq:rr-dup}, use the
notation of Section~\ref{subsec:rr-alt}. On the output space of
the provisional row $R'_{0,n}$ the operator $D_n^\flat$ has norm
at most $C_*d_-$, and
\[
 (R'_{0,n})^*D_n^\flat R'_{0,n}=K_n^* C_n K_n=0
\]
at fixed axis. The contribution to the homogeneous Hessian is
therefore quadratic, bounded by $C_*d_-^2 D_n$ in current units.
The positive-order scaled derivatives of the changed row satisfy
the bound $C_*d_- L_-^{-a}$ relative to $\mathcal D_n$ by the
estimates following \eqref{eq:rr-dup}. This suffices for the
preliminary derivative estimates even though the undifferentiated
row change can be of order $d_-$.

Finally the added row term in \eqref{eq:jet-duplicate} is
$J_0^* C\mathcal D_n/\sqrt2$. Its scaled derivatives of every
required order obey $C_*\omega d$ on the difference and normal
norm, by the derivative estimates on $J_0,C$ and the fact that
$\mathcal D_n$ is constant in the transported input and output
frames. This gives the required row bounds with a strict
saving at each new stage. At each stationary constant the new
squared rows and their first variations vanish. The bulk
pressure per volume there was extracted as $c_j$. Thus the
residual has zero density and zero first variation. Its
second variation uses the frozen rows by the same tangent
annihilation argument as for $H_n^0$,
and its Hessian has precisely the small error estimated above.
This proves Lemma~\ref{lem:normalize}.

\section{Matching the steps}\label{sec:rg-close}

\subsection{Exterior centers and terms through the boundary}
In \eqref{eq:RGrep} a positive row is selected by its center
and a regular activity by its full support. At a boundary of
$D'$ the two choices can differ by a cost of order
$\tau'(\rho')^2$ per block, above the marked allowance.
We describe the precise allocation before normalization.

Use grids with a common vertex origin. In physical units every
next block side is a multiple of the preceding superblock side.
Thus an exterior next block $C$ is tiled by entire old superblocks.
The rules below respect translations by the appropriate mesh
and inversion.

\begin{enumerate}
\item Split the bare square densities at $v=f$ and the frozen squares
there by their output centers. On $D'$ keep exactly $Q^0_{D'}$ of
the marked estimate. For $C$ outside $D'$ use the comparison to the
compact row on $C$ from Section~\ref{subsec:rr-detcompare}, with its
actual error as a local activity. Subtract the deterministic value
of the active square difference in \eqref{eq:brack} precisely at old
centers in these exterior blocks, adding it back to the deterministic
comparison. The sign is the original negative sign of the actual
square. The additional cost is bounded by the last assertion of
\eqref{eq:rr-detcost} on each such $C$. The omission rule at a
selected old mark is still exactly the one in \eqref{eq:brack}.
On centers in $D'$ take no deterministic subtraction. The inactive
fraction is kept as $E^{\rm rem}$ with its negative sign.
\item For old $V_U$ with $|U|\le C_5\log\tau$, put
$t_U=|U\setminus D'|/|U|$, counting old blocks. In the bracket
subtract $t_U V_U(Y^0)$ and in the deterministic exponent add
the same term. When $t_U>0$, the full stencil with all data
in its local response lies in the regular plateau of an
exterior block. The expression is well defined regardless of
old excursions. The deterministic terms are exactly the $F_i$
of Section~\ref{subsec:rr-slow} for $i$ in exterior blocks,
including their weights $1/|U|$. A bracket with $0<t_U<1$ has an
imposed mark in its footprint. It needs only the uniform bound,
since it will be attached to a distinguished component.
\item For longer supports subtract the full deterministic
value if all old sites in $U$ are outside $D'$, and subtract
zero otherwise. In the first case each of its sites has a
regular neighborhood for the response. A common axis for the
entire long support is unnecessary. In the second case the
bracket itself meets a distinguished component. When no old mark
occurs on $U$, the extended random value agrees with the true
value on the original cutoff domain. This implements the long
tail bound without evaluating $Y^0$ on an irregular site.
\item For the redistribution \eqref{eq:rr-counter}, let $\delta_i$
indicate that old block $i$ is exterior. With $t_i$ denoting
the field of that formula, the correction to add back is exactly
\begin{align*}
 \sum_i\delta_i(F_i-F_i^\sharp)
   ={}&\sum_{i,e}(\delta_i-\delta_{i+e})P_e(m_{i+e})[t_{i+e}]\\
   &+\tfrac14\sum_{i,e}(\delta_i-\delta_{i+e})
     \big(P_e(m_i)+P_e(m_{i+e})\big)[\Delta_e m_i].
\end{align*}
Indeed the first line uses $\sum_e P_e=0$ at a fixed endpoint.
In the second, reversal of the pair negates the summand before
the indicators. Only crossing pairs need to be evaluated, and
both endpoints lie in the regular collar.

For the alternating correction let $e_i$ now indicate exterior
\emph{next} blocks. The difference between the two allocations
of the quadratic in Section~\ref{subsec:rr-alt} is a sum over
$i,l$ of
\[
 e_i e_l\big(P_{il}(n_i)-P_{il}(n_l)\big)
 +e_i(1-e_l)P_{il}(n_i)-(1-e_i)e_l P_{il}(n_l).
\]
Multiply by $-\tau'/2$ in the exponent, evaluating each term
only when its indicator is one. The operator $L_n^\flat$ has
range $O((1+h_j)/L)$ in next units. Hence only boundedly many
offsets occur, and the full input stencils of the unmatched
terms lie in the regular collar. The unmatched cost per incident
marked block here is at most $C_*\eta L^{1-2a}$, and that of
the old redistribution is at most $C_*L^C\eta$. The matched
terms are included in \eqref{eq:rr-total}. The resulting
exterior squares are precisely those of \eqref{eq:rr-dup}.
\item For the Jacobian take the same constant density on the
whole domain, subtracting it also in the trace comparison on
marked blocks. The latter comparisons cost $C_*L^C$ per
marked block. Small trace series terms touching the marked
set are attached by their path supports, using the actual
masked operators. These satisfy the same path bounds by
\eqref{eq:rr-det}. Include dependence on the marking in
coefficients near the mask transition by joining the component
to the prescribed support with the transition neighborhood.
The mask is one on the whole dependence neighborhood of every
exterior center of the compact rules. Thus if $c_{\rm tr}$ is
the chosen constant Jacobian density per unit old volume, the
preliminary constant per unit new volume is
$L^3(c_j+c_{\rm tr})$.
\end{enumerate}

Each deterministic regular remainder in this list has an assigned
connected footprint. Include in the regular exponent all the usual
ones disjoint from $D'$ and restore a present one touching $D'$ by
$1+(e^V-1)$ attached to the prescribed support. Omit an absent one
only when an indicator in the rule excluded it. That indicator
then lies in its support and is marked. This procedure also works
for the recentering terms of Section~\ref{sec:rg-jets} at the
end of the step. New positive rows are selected by their centers
throughout. Regular activities in the exponent at the end are
selected by the full support, as in \eqref{eq:RGrep}.

Determining the clipped distance at a marked site may require
information on other marks. Include the whole determining
neighborhood of every prescribed site and merge intersecting ones.
Include all further dependence radii of compact coefficients
using those sites, with the same convention. All this costs
$C_*|D'|$ blocks. Outside this enlarged set the regular rules
are the same as in the absence of imposed marks. If an extended
stencil, long path, old support, or selected bracket reaches this
enlargement, it is in the component of that set. Choices on
disjoint footprints are independent choices. This gives the
family rule used in Section~\ref{sec:rg-polymer}, even for two
adjacent imposed superblocks.

For a fixed disjoint family of distinguished supports with union $W$
covering $D'$, the logarithm of the gas on the leftover sites
contains exactly the clusters missing $W$. After extracting the
regular exponent on sites missing $D'$, the compensating factor is
\[
 \exp\left\{-\!\!\sum_{\substack{\mathcal C:
        U(\mathcal C)\cap D'=\varnothing\\
        U(\mathcal C)\cap W\ne\varnothing}}
           w(\mathcal C)\right\}.
\]
Here $w(\mathcal C)$ includes its connected coefficient and
$U(\mathcal C)$ is its union of footprints. In particular a cluster
meeting two supports is selected only once in the sum. When
expanding this exponential, the attachment test uses $W$ before
any of these attachments. Two new occurrences that overlap are
put in the same final component, whether or not they touch the
same member of $W$. Conversely disjoint final components specify
disjoint original families. The factorials split by the
multinomial formula. This proves the product identity for
distinguished weights, with the restriction to the same selected
marks inside each component. The bound after summing over the
attachments was given in Section~\ref{sec:rg-polymer}.

For instance a cluster of weight $w$ meeting two original
supports of weights $k_1,k_2$ contributes $-k_1k_2 w$ for one
occurrence and $k_1 k_2(-w)^l/l!$ for $l$ occurrences.
A cluster meeting only the added cluster and missing both
original supports stays in the logarithm of the available gas.

\paragraph{Merging after normalization.}
Changing the orbit and the homogeneous quadratic in
Section~\ref{sec:rg-jets} adds local terms at exterior centers
whose supports may meet $D'$. The change of orbit itself uses
one factor of two in the penalty. In fact, writing $P^0,P^1$
for the penalties before and after the shift $\Delta$, one has
\[
 2\alpha_{j+1}\tau' P^0_{D'}(X)\ge
 \alpha_{j+1}\tau' P^1_{D'}(X)-C_*\tau'\Delta^2|D'|.
\]
The last coefficient is $O(C_*\eta' d')$ by the shift bound.

To sum the preliminary disjoint components, fix $D'$ and take
its least uncovered block in any ordering. A component containing
this block has at most $C^n$ possible connected supports of size
$n$ and at most $2^n$ choices of its prescribed subset. Factor
out the marked allowance and the physical penalty. Both add in
the exponent since the prescribed superblocks partition $D'$.
The surplus of the preliminary support exponent over $A_0$
sums the choices at this block, leaving the output weight.
Repeat at the next uncovered block. There are at most $|D'|$
repetitions and their cost is at most $\exp(C|D'|)$. Every
additional compensation from normalization meets $D'$ and
its rooted sum is small by Section~\ref{sec:rg-jets}. The same
product bound as for the earlier attachments thus sums these
choices with the output weight. Group overlapping supports,
including all marks they meet. This proves \eqref{eq:RGmarked}
after normalization without a factorial in the number of marks.

\paragraph{The domain of a single component.}
The local estimates can be tested without a global extension
satisfying the unmarked hypotheses everywhere. To see this, fix
one component and consider data meeting just the unmarked tests
needed in its support. In a compact expression evaluated on these
data, each read output of $\mathcal R$ with nonzero mask lies
within the tested neighborhood of an exterior site. If the
output is inside $D'$, include such exterior sites themselves
in the compulsory footprint by using the full determining
neighborhood. Its radius is polynomial in next units. Whenever
two such outputs are at distance $O(h_j)$ in old coordinates the
projection uses the same given profile on their overlapping
averaging patches. Those patches lie in a common larger regular
test by the prescribed margins. In particular the variable-row
norm proof by localization to $h_j$-boxes applies to this subset
of outputs, with the others set to zero. One may therefore extend
the bounded row by zero outside every use of it in the component
and construct the full precision there. The estimates for the
precision, its inverse, the compact whitening and the integrated
trace majorants require no smoothness of this extension. They are
unchanged on the designated local computations because the entire
dependence neighborhoods were recorded. In particular, when a long
$U$ uses several such patches, keep a single copy of $X$ on
their union, including the neighborhoods required for the old
tests. With unread rows set to zero as above, the compact rule
then gives one $Y^0$ on this union. Extend $X$ arbitrarily
outside the recorded input. This realizes all local arguments
of $V_U$ simultaneously. To \emph{estimate} the resulting
deterministic means and gradients use a separate extension
on each patch as in Section~\ref{subsec:rr-mask}. Keep the smooth
mask of the prescribed geometry, put the comparison axis outside
the enlarged regular patch and extend the deviation of $X$ by
zero. This gives the local bounds for the same compact quantities.
In the interior with no tested axes the masked row is zero. The
simultaneous inequalities of Section~\ref{sec:marked} use the
actual values on the recorded patches and the resulting uniform
local bounds, with no need to identify these different extensions.

When a component is used at the next stage all the unmarked
superblocks that meet its old support carry their original
unexpanded cutoffs. Thus its own domain has been enforced even
if other superblocks outside the component fail their tests.
A block whose test is needed only to guarantee an estimate enters
that domain. A test whose numerical value occurs in a factor
instead contributes all of its inputs to the factor's footprint.
In particular the large next-scale regularity test is never
included as an input to every regular activity.

\subsection{Bulk conventions and parameters}
We make the period requirement explicit. In addition to the
initial restriction, require a commensurate torus whose side
at each output scale $i$ exceeds $C(1+h_i)^C$ in that scale's
units. A fixed polynomial suffices. It covers the compact rules,
the superblocks and their test enlargements, the short stencils
cut at $C_5\log\tau_{i-1}$ old blocks, and the signed correction
at scale $i$. The input to an integration with ratio $L_{i-1}$
therefore accommodates its $O(L_{i-1})$ propagation lengths
times the required polynomials. No lower bound involving the
\emph{following} ratio $L_i$ is needed to use the representation
at scale $i$. The grid sizes are nested, and this condition for
earlier scales follows from the same one at the last scale by
monotonicity of $h_i$. Temporary grids averaged over their origins
use the local periodization of Section~\ref{subsec:rr-loc}.

To check bulk consistency, use the input convention in
Section~\ref{sec:statement}. Each compact computation on a
consistently lifted footprint agrees with the same computation
on the cover. For connected expansions lift along a spanning
tree of intersections. If lifting is inconsistent, a closed
walk in the recorded support has nonzero period displacement.
This includes a path that returns to a different translate of
an earlier site. For a consistently lifted union, the old labels,
intersections, omission rules and Gaussian covariance on the
recorded white cells are the same as on the cover. Conversely if
a connected bulk record acquires an extra intersection under
projection, its support contains a path between two identified
sites. Thus differences
due to these identifications occur only on wrapping supports.
A local coefficient is averaged over priorities or grid origins
with the same law on each lift.

At each reblocking retain every block met by the recorded
connected footprint. A walk with nonzero period displacement
meets every layer in some coordinate after projection onto
\emph{each} coarser grid. This property survives unions and
the addition of local compensations for bulk coefficients.
Consequently the exponential support weights suppress the
wrapping terms as the period grows at fixed stage, with the
same statement for derivatives. This justifies using the bulk
identities for local sums and retaining the actual wrapping
terms in the finite-volume identity.

\paragraph{Uniform geometry.}
The sequence
$\log\tau_j$ grows at least by a factor $1+\kappa/3$ and at
most by $1+2\kappa$ once $\tau_0$ is sufficiently large.
The product defining $b_j$ gives
$\log(1+h_j)\le C(1+j+\log\log\tau_0)^2$.
Take $p>3$ sufficiently large so that
$h_j(\log\tau_j)^2=o(b_{j+1})$ including all fixed
multiplicative constants, and round dyadically. The new
reconstruction has bounded radius in new units plus
$O(h_j/L_j)$, and the new preliminary row has radius
$O(1+h_j(\log\tau_j)^2)$ before the long signed correction.
The final correction needs only $O(b_{j+1}\log\tau_{j+1})$.
Choose the fixed coefficient of $h_j$ to contain these ranges.
Take superblock sides a polynomial larger than $h_j$, and the
regularity test radius a polynomial still larger, covering the
transition width and propagation margins of
Section~\ref{sec:marked}. Polynomials in old test radii are
$o(L_j^\upsilon)$ for every fixed $\upsilon>0$ uniformly as
$\tau_0$ increases. This permits a fixed ordering of these choices.
In particular the polynomial $P_0$ in the transition width
only needs to dominate the local operator and commutator estimates
involving $h_j$ and the coefficient bounds, before counting
any regularity tests.

Choose fixed exponential weights in reverse order. Start with
$A_0$ larger than the counting loss for connected labeled sets.
Fix a preliminary range multiple $C_{\rm p}$ as in
Section~\ref{sec:statement}. The output ranges before the
signed displacement correction are $o(b_{j+1})$, so any fixed
multiple adequate at the initial step suffices thereafter.
Use an exponent $A_1$ large enough for the signed displacement
decomposition, and an intermediate one sufficiently larger
for the finitely many preliminary summations. A connected old
set has the compression \eqref{eq:reblock}. Thus a fixed
fraction of its input exponent supplies every required
intermediate exponent once $\tau_0$ is large. The analytic
disk in \eqref{eq:rr-det} and the initial block size can be
chosen for the same exponents. The rule does not increase
the required input exponent with the number of iterations.

\paragraph{A check of the powers in the Gaussian estimates.}
We give more explicit bounds on the terms for which several
volume or derivative losses coincide. Here $\varpi=\rho'/\rho$,
and in this paragraph $C_*$ also absorbs fixed powers of
$\log\tau$. Put $\Delta=d\varpi+\rho'$. Equation
\eqref{eq:rr-rowchange} bounds every positive-order derivative
through order $k$ of the masked row, in the new profile scaling
and on the full input norm, by $C_*\Delta$. The same holds
for the derivatives of $M$, and $C_*\Delta=o(r)$. At order
$\ell\ge1$ a term in the derivative of $M^{-1/2}$ with $m$
differentiated factors has norm at most
\[
 C_*\int_0^\infty \frac{t^{-1/2}}{r+t}
                  \left(\frac{\Delta}{r+t}\right)^m\,dt
       \le C_* L(\Delta/r)^m,\qquad 1\le m\le\ell .
\]
This is the scalar integral formula for the inverse square
root applied by spectral calculus and differentiated at
positive precision. By the compact approximation the bound
$C_*L$ suffices for $W$ through order $k$, including its value.
On a single old unit cell the corresponding localized
Hilbert--Schmidt norm for $TW$ is at most $C_*L$.
On the enlargement $H$ of Section~\ref{sec:marked}, of volume
at most $C_*L^3(m+m')$ with the counts of \eqref{eq:charges},
this gives
a trace bound $C_* L^5(m+m')$ on the positive form used for
restoration. The log of its Gaussian integral costs at most
$C_*L^5(1+|\log r|)(m+m')$ by the spectral margin of
Section~\ref{sec:marked}.

In \eqref{eq:singleton} a noise increment or differentiated
noise increment on such a unit cell therefore costs
$C_* L\tau^{-0.02}$ in old scaled units in every fixed moment.
As $L\tau^{-0.02}=o(1)$, a product containing several noise
increments needs to retain this cost only once. At most $k$
factors receive derivatives. The old derivative losses cost at
most $L^{4a}=L^{1.92}$ for total order at most $k$. For a
singleton, if the chain rule has several factors, use the
difference estimate on just one factor of order at most $k-1$.
The combined order can then reach $k+1$, but each of the two
or more positive orders is at most $k$, so
$\sum_i(\ell_i-k+4)_+\le4$ still holds. In order zero the
mean value estimate costs just one derivative. These bounds
allow polynomial losses in the number of old sites. The support
norm absorbs these polynomials, and the number of possible
old centers per new block is $C_*L^3$. Thus, excluding the
arbitrarily small completion errors, one may use
\[
 C_*\eta\big[L^{5.92}\tau^{-0.02}+L^{-2.76}\big]
 \quad\text{and}\quad C_*L^{7.92}\eta^2
\]
for isolated and connected multiple regular brackets,
respectively. The second exponent is $2\cdot3+1.92$,
using the rooted sum for all further attachments.
The first negative exponent is $3+1.92-16a$.
For the deterministic transport the term that uses the
extra cancellation is $\eta L^{1-3a}=\eta L^{-0.44}$.
In comparison $\omega'\eta'\asymp\eta L^{-0.04}$.

\paragraph{Choice of the scale ratio.}
For a regular step before normalization, the deterministic
remainder \eqref{eq:rr-total} and thermal sums are bounded by
\begin{align*}
 &C_* \eta\big[
   L^{1-3a}+L^{-2a}+L^{3-a(k-2)}+L^{3-a(k-4)}
 \big]\\
 &\qquad+ C_*L^C\big[d+\rho'+\tau(\rho')^3+\eta^2
            +\eta\tau^{-0.02}\big]
 +C_*\tau' d^2(\rho')^2+O(\tau^{-N_0}).
\end{align*}
The largest exponent in the first bracket is $-0.44$,
strictly below $-0.04$. The second bracket is $O(\tau^{-0.02})$,
and $\tau'd^2(\rho')^2=O(\tau^{-0.06}L^{0.04})$. In particular
all terms allowing unspecified powers of $L$ have a strict
saving in $\tau$.

Here is one order for fixing the constants. Use the finite
orders through $k+4$ in \eqref{eq:jet-weight}, choosing
$0<\sigma<a-0.05-0.03$ and
$0<\delta_{\rm f}<\sigma/(k+4)$. Fix the support exponents,
the geometry above and the required accuracy powers, taking
the latter large enough that the final truncation errors are
$O(\tau^{-2})$ or smaller. In the compact approximations increasing
an accuracy changes the constants in the logarithmic ranges.
It requires no new derivative orders. Let $C_0\ge10$ exceed
all fixed exponents in the polynomial losses in $L$ in the
one-step estimates, including the losses after comparison with
their targets. These exponents come from volume counts, fixed
orders of differentiation and powers of $r^{-1}$, independently
of $\kappa$. Take
\[
 0<\kappa<\min\{\delta_{\rm f}/2,\,0.001/(C_0+2)\}.
\]
In particular $C_*L^{C_0}=o(\tau^{0.001})$ uniformly in the
stage as $\tau_0$ increases. The displayed regular estimate is
then $o(\eta'L^{-0.03})$. The marked cost is
$o((\tau')^{0.003})$ per prescribed block, and
$c_*\tau^{0.04}L^{-2}$ dominates both $\tau^{0.003}$ and
$(\tau')^{0.003}$. Any further decrease of $\kappa$ is allowed
upon increasing the starting scale.

\paragraph{Closing the induction.}
The normalization costs are absorbed by the strict margins just
described. For the Hessian moments one may demand a bound
$\eta L^{-4}$ without any growing inherited constant, using the
spare power in the last discrepancy of
Section~\ref{sec:rg-jets}. The positive-order axis derivative
bounds have a strict power saving as well. Fix a polynomial
upper bound for the reconstruction norm from \eqref{eq:rr-J}
with both duplications. The old norm there is multiplied by
$O(\sqrt r)$, so the polynomial degree is fixed once. The
lower bound on $\alpha_{j+1}$ is chosen as in
\eqref{eq:markcoarse}, with the factor $r$ on the old penalty.
Concretely, if $c_1/64\ge c(1+h_j)^{-q}$ in the proof of
\eqref{eq:markedmain}, take $\alpha_i=c'(1+h_i)^{-q'}$ for all
$i$, with $q'\ge q$ and $c'\le c$ also accommodating the
initial bound. Then $r_j=o(\alpha_j)$ and the choice at the
next stage is admissible by monotonicity of $h_j$. The relative
perturbations of the comparison constants in
\eqref{eq:RGlow} can be taken summable, since
\[
 \sum_{j\ge0}\big[\epsilon_j+r_j+C_*d_j\big]\longrightarrow0
             \quad(\tau_0\to\infty).
\]
Take initial comparison constants with a fixed margin in the
scalar bounds of Section~\ref{subsec:rr-frozen}. The chosen
starting scale also gives
$\sum_{j\ge0}C_*d_j\rho_j$ smaller than the fixed margin of the
preliminary coefficient vector inside the compact set where
$q(\mathbf a)>c$. The upper bound on $L$ is used when absorbing polynomial losses
into a spare power of $\tau$. Its lower bound suffices both for
the stated growth of $\log\tau$ and for every strict saving in
powers of $L$. In particular the preliminary factor $\omega$
at a noninitial stage is at most a fixed negative power of
the current $\tau$ even when the next ratio is chosen anew.

Starting with the assumed preliminary representation, the
normalization of Section~\ref{sec:rg-jets} gives the first regular
and marked bounds.

Given these bounds, use \eqref{eq:RGidentity} with the regular
calculation of Section~\ref{sec:rg-regular} and the marked estimate
of Section~\ref{sec:marked}. The expansion of
Section~\ref{sec:rg-polymer} and the allocation above give
\eqref{eq:RGrep} at the next scale with preliminary margins.
Normalize again with Section~\ref{sec:rg-jets}. The summable
changes just checked leave a nonzero limiting quadrupole component.
Section~\ref{subsec:rg-removal} now gives the zero-field state
at the original fixed diameter. This proves Proposition~\ref{prop:rg}.

\section{Removal of the auxiliary field in the hard gas}
\label{sec:pure-conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:pure}]
Fix $\lambda$ in the range of Proposition~\ref{prop:pure-orbit}.
Choose the constants in the order of Section~\ref{sec:pure-delete}.
In particular the observation range and smoothing radii are fixed
before imposing the upper bound on $\delta$. In $E_\circ$ take a
compact neighborhood of $\mathcal B f_{n_\circ}$ on which
$q>\beta_\lambda/2$. Apply Proposition~\ref{prop:pure-initial}
and then Proposition~\ref{prop:rg}. For each sufficiently small
positive $\delta$ these give a stationary Gibbs state $\mu$ with
\[
 \mathbb E_\mu\mathfrak q\mathsf B(0)=q(\mathbf a_\infty)Q(n_\circ).
\]
The Gibbs equations here are those of the original rods by
Section~\ref{subsec:rg-removal}, where $\delta$ is held fixed.

We record the rate. The initial shift is at most
$C_*\tau_0^{-0.56}$ since $\nu=0.03$. For $j\ge1$ use
$C_*\tau_j^{-0.53}$. Put $g=1+\kappa/3$. Since
$\log\tau_j\ge g^j\log\tau_0$ and
$\log C_*\le C(1+j+\log\log\tau_0)^2$, for all large $\tau_0$
and every $j\ge1$ we have
\[
 C_*\tau_j^{-0.53}
    \le \tau_0^{-0.53}\tau_0^{-0.26(g^j-1)} .
\]
Indeed $(1+j)^2/(g^j-1)$ is bounded at fixed $g>1$.
The right side is summable since $g^j-1\ge j(g-1)$.
By linearity of $q$ and $\tau_0=s_0^3/\delta$, this proves
$|q(\mathbf a_\infty)-\beta_\lambda|\le C_\lambda\delta^{0.53}$.

By stationarity the tensor intensity satisfies
$\delta\,\mathbb E_\mu M(dx)=T\,dx$ for a constant traceless
symmetric matrix $T$. Equation~\eqref{eq:pure-delete-physical}
gives
\[
  |T-q(\mathbf a_\infty)Q(n_\circ)|\le C_\lambda e^{-c/\delta}.
\]
Average $\mu$ over the compact group fixing $n_\circ$.
Both stationarity and the Gibbs equations are preserved. At the
level of the intensity this is orthogonal projection onto the
span of $Q(n_\circ)$, so the resulting coefficient is
$a_{\lambda,\delta}=\beta_\lambda+O_\lambda(\delta^{0.53})$.
Rotate this state to each line $n$.

For small $\delta$ the coefficient is positive. By
Section~\ref{subsec:rg-clip} some translation-ergodic Gibbs
component has nonzero mean tensor. Rotation preserves translation
ergodicity, since rotations conjugate the translation group to
itself. The orbit of a nonzero traceless symmetric matrix under
$SO(3)$ is connected and contains more than one point, hence
is uncountable. Distinct tensor means give distinct states.
\end{proof}

\ifapplications
\clearpage
\section{Consequences for every stationary state}
\label{sec:pure-allstates}

Stationarity and ergodicity refer to translations. Throughout this
section $\mathsf B$ can be any observation satisfying the hypotheses
of Proposition~\ref{prop:rg}. For a stationary physical Gibbs state
$\mu$ write $\mathcal I$ for its invariant sigma field. Define the
trace spectral measure by
\[
 \mathbb E_\mu\langle\mathsf B(0),\mathsf B(x)\rangle
     =\int e^{ip\cdot x}\,d\sigma_{\mathsf B}(p),
\]
in physical coordinates. This is a finite positive measure, since
the left side is positive definite and continuous by boundedness
and the final convolution. It is the sum of the spectral measures
of the coordinates under the unitary translation action
\cite[Theorem~6.3.4]{Neeb}. The action is strongly continuous
on their cyclic subspaces by continuity of these correlations.

\begin{proposition}\label{prop:stationary-orbit}
For every stationary physical Gibbs state,
\begin{equation}\label{eq:pure-every}
 \mathbb E_\mu[\mathsf B(0)\mid\mathcal I]
   \in\mathcal M_\infty
    =\{m_{\mathbf a_\infty}(n):n\in\mathbb {RP}^2\}
                      \qquad\text{almost surely}.
\end{equation}
The atom of $\sigma_{\mathsf B}$ at zero is the squared
$L^2(\mu)$ norm of this conditional mean. At nonzero momenta,
\begin{equation}\label{eq:pure-sharp}
 \sigma_{\mathsf B}\{p:0<|p|\le q\}
     \le C\,\frac{\delta q}{s_0^2},
                         \qquad 0<q\le q_0(\delta).
\end{equation}
\end{proposition}

\subsection{A finite-volume bound for arbitrary inputs}

Fix a stage $j$ and a sufficiently large commensurate torus of
side $K$ and volume $V=K^3$ in current units. Write $\tau=\tau_j$,
$\rho=\rho_j$, $A=Q_{j-1}$ and $D_A(X)=\|X\|^2-\|AX\|^2$.
For the unit cubes $i$ of this grid put
\[
 p_i(X)=\inf_{m\in\mathcal M_j}\|X-m\|_{L^2(i)} .
\]
For every $X\in L^2$ we have
\begin{equation}\label{eq:pure-sharp-upper}
 F_j(X)\le c_jV+CV+\tfrac18\tau D_A(X).
\end{equation}
In fact, with $c_*$ bounded below by a fixed inverse polynomial
in $1+h_j$, we have
\begin{equation}\label{eq:pa-finite-sharp}
 F_j(X)\le c_jV+CV+\tfrac18\tau D_A(X)
                       -c_*\tau\sum_i p_i(X)^2 .
\end{equation}
The coefficient of $D_A$ leaves room for a Gaussian exponential
moment. The last term controls the constant mode.

For an allowed marking $D$, let $E_{\rm reg}$ be the sum of
$\mathcal E_l(X)$ over unmarked ordinary blocks $l$. From
\eqref{eq:RGrep}--\eqref{eq:RGmarked},
\begin{equation}\label{eq:stat-marked-upper}
 F_j(X)\le c_jV+\eta V+C\tau^{0.003}|D|
               -\tfrac12\tau E_{\rm reg}-\alpha_j\tau P_D(X).
\end{equation}
Here $|D|$ counts ordinary blocks. Indeed take absolute values,
extract the allowances and penalties, and start at the first
uncovered marked block in a fixed order. There are at most $C^l$
connected supports of size $l$ through it by a doubled tree
walk, and at most $2^l$ marked subsets. The weight $e^{-A_0l}$
makes this sum bounded. Repeating at most $|D|$ times costs
$e^{C|D|}$.

Choose $D$ to consist of the superblocks having at least one
failed regularity test. We show that
\begin{equation}\label{eq:stat-oscillation}
 \rho^2|D|+\sum_i p_i(X)^2
      \le C_*\big(D_A(X)+P_D(X)+E_{\rm reg}\big).
\end{equation}
We use a local variance estimate. For a cube $U$ of side at
least one and a unit cube $i\subset U$, write $v_i$ for the
average of $X$ on $i$. Then
\[
 \|X-v_i\|_{L^2(U)}^2\le C(1+\operatorname{diam}U)^C
         \int_{U\times U} A^2(x-y)|X(x)-X(y)|^2\,dx\,dy .
\]
For the average on $U$ this follows by partitioning into
equal small cubes of fixed side up to a factor two. On pairs
in the same or adjacent cubes the kernel $A^2$ has a positive
lower bound. This controls the within-cube variances and the
squared differences of adjacent averages. Telescoping along
grid paths and summing over all pairs costs only a polynomial.
Replacing the average on $U$ by $v_i$ costs at most a further
factor $2(1+|U|)$ by Jensen's inequality. On patches of
polynomial size and overlap the right sides sum to at most
$C_*D_A(X)$.

For each marked superblock $S$ take a cube $U$ containing
$S$ and all its test neighborhoods. Select one ordinary block
$l$ in its core and a minimizing constant $m$ for that block.
With $i\subset l$ a unit cube,
\[
 \|X-m\|_{L^2(U)}^2\le 2\|X-v_i\|_{L^2(U)}^2
                     +2|U|\,\|X-m\|_{L^2(l)}^2 .
\]
The left side dominates the sum of $p_i^2$ in $S$ and exceeds
$\rho^2$ by the failed test. Each $S$ has polynomially many
blocks. Summation proves the marked part of
\eqref{eq:stat-oscillation}.

For $i$ in an unmarked block take $U$ to cover the row inputs
and averaging neighborhoods for all $x\in i$. Let $m(x)=m_j(n(x))$
be the row center. The passing test supplies a common comparison
axis. The bounded smooth averaging kernel and the smooth retraction
give $|v_i-m(x)|\le C_*\rho$. More precisely, because the
retraction fixes every orbit point and the averaging kernel has
mass one, comparison to a nearest orbit point of $v_i$ gives
\[
 |v_i-m(x)|\le C\big(\operatorname{dist}(v_i,\mathcal M_j)
                         +\|X-v_i\|_{L^2(U)}\big).
\]
The normal graph of the orbit at $m(x)$ gives
\[
 \operatorname{dist}(v_i,\mathcal M_j)
   \le |\Pi_{N,n(x)}(v_i-m(x))|+C|v_i-m(x)|^2 .
\]
By \eqref{eq:RGlow} at zero frequency, the first term is at
most $C|\widehat R_{n(x)}(0)(v_i-m(x))|$. The latter output
is the actual centered row minus the row applied to $X-v_i$.
For this last input,
\[
 \|[R_{n(x)}(X-v_i)](x)\|_{L^2(i)}
                  \le C_*\|X-v_i\|_{L^2(U)} .
\]
Indeed cut the input to $U$ by finite range and apply
\eqref{eq:rr-eval} in a chart of radius $C_*\rho$ about the
comparison axis. The two scaled derivatives are bounded by
\eqref{eq:RGaxis} and smooth frame changes. Thus after taking
$L^2(i)$ norms we can absorb the multiple $C_*\rho$ of the
distance arising from the quadratic error. Using
$p_i^2=\|X-v_i\|_{L^2(i)}^2+\operatorname{dist}(v_i,\mathcal M_j)^2$
and summing proves \eqref{eq:stat-oscillation}.

To finish, denote the constant in \eqref{eq:stat-oscillation}
by $C_j$. Choose $c_*=\min(1/8,\alpha_j)/(2C_j)$.
Since $\tau^{0.003}/(\tau\rho^2)=\tau^{-0.037}$ and
$1/\alpha_j,C_j$ are polynomially bounded, we have
$C\tau^{0.003}\le c_*\tau\rho^2$. Thus
\[
 C\tau^{0.003}|D|+c_*\tau\sum_i p_i^2
 \le \tfrac18\tau D_A+\alpha_j\tau P_D+\tfrac12\tau E_{\rm reg}.
\]
Inserting this in \eqref{eq:stat-marked-upper} proves
\eqref{eq:pa-finite-sharp}.

\subsection{A Gaussian comparison and the zero mode}

Put $H=\mathsf P_j\mathsf B$ and $Y=AH$ in current coordinates.
Under the physical torus law, given the rods let
\[
 v=(1-\xi)H+\sqrt{(1-\xi)/\tau}\,w,\qquad X=Av,
                    \qquad \xi=1/\tau ,
\]
where $w$ is standard white noise independent of the rods.
The reduction in variance makes the constant mode integrable.
Relative to the centered white law $\gamma_\xi$ with covariance
$(1-\xi)I/\tau$, the conditional density of $v$ is
\[
       \exp\{\tau(v,H)-(1-\xi)\tau\|H\|^2/2\}.
\]
This follows from finite-mode Gaussian shifts by mean-square
convergence of the densities for each $H\in L^2$. The linear
term is $\tau(X,\mathsf P_{j-1}\mathsf B)$. Since
$\xi\tau\|H\|^2\le CV$, \eqref{eq:observation} gives, for
$T(X)=\tau D_A(X)/8+c_*\tau\sum_i p_i(X)^2$,
\begin{align*}
 Z_{\rm phys}\,\mathbb E e^{T(X)}
 &\le e^{CV}\int e^{F_j(Av)+\tau\|Av\|^2/2+T(Av)}
                                                \,d\gamma_\xi(v)\\
 &\le e^{c_jV+CV}
     \det\!\left[I-(1-\xi)A^2\big(I+(I-A^2)/2\big)\right]^{-\dim E/2}.
\end{align*}
The second line uses \eqref{eq:pa-finite-sharp}, with the
determinant on scalar spatial modes. If $a$ is the Fourier
transform of the unit bump, the symbol in brackets is
$\xi+(1-\xi)(1-a^2)(1-a^2/2)$. At zero its negative logarithm
is $\log\tau$. At the other frequencies $p\in(2\pi/K)\mathbb Z^3$
this logarithm is bounded by $C(1+|\log |p||)$ for $|p|\le1$
and by $C(1+|p|)^{-5}$ otherwise. This uses the nondegenerate
covariance, $|a(p)|<1$ off zero and rapid decay. Summation on
dyadic shells costs $CV$, since a ball of radius $r$ contains
at most $C(Kr)^3$ nonzero frequencies. At a constant orbit
input the physical modifying exponent is nonpositive and the
rows vanish. Consequently
\[
 \log Z_{\rm phys}\ge F_j(m_j(n))\ge c_jV-\eta V,\qquad
 \log\mathbb E e^{T(X)}\le CV+C\log\tau .
\]
Also $\liminf_{V\to\infty}V^{-1}\log Z_{\rm phys}\ge c_j$
by the zero bulk constant density of the regular remainder.

At fixed stage embed an interior cube of a stationary state in
this torus, with a vacant collar wider than the hard interaction
range. Conditional on the exterior, the resulting rod law has
density at most $\exp(C_{j,\delta}V^{2/3})$ relative to the
hard torus law. Indeed its conditional partition is at least
the free partition obtained by leaving a further inner strip
of the interaction range vacant. The torus partition is bounded
by this free partition times the ideal gas partition on the two
strips. The same comparison holds with the identical conditional
white law. By Jensen's inequality,
\[
 \limsup_{V\to\infty}V^{-1}\mathbb E
          \left[D_A(X)+c_*\sum_i p_i(X)^2\right]\le C/\tau .
\]
Moreover $\mathbb E\|X-Y\|^2\le CV/\tau$ by boundedness and
$\operatorname{Tr} A^2\le CV$. Apply the squared triangle
inequality to the difference seminorm and each distance. Off
a boundary layer of fixed width at this stage, $Y$ agrees
with the field of the infinite configuration. Since
$\int_i\operatorname{dist}(Y(x),\mathcal M_j)^2\,dx\le p_i(Y)^2$
and $D_A(Y)$ is an integral of pair differences, stationarity gives
\begin{equation}\label{eq:stat-Y}
 \mathbb E_\mu\operatorname{dist}(Y(0),\mathcal M_j)^2\le C_*/\tau,
 \qquad
 \int (1-a(s_jp)^2)|\widehat G_j(p)|^2\,d\sigma_{\mathsf B}(p)
                          \le C/\tau ,
\end{equation}
where $p$ is physical momentum and
$\widehat G_j(p)=a(s_jp)\prod_{l=0}^j a(s_lp)$ is the multiplier
taking $\mathsf B$ to $Y$.

By the spectral theorem, the projection onto invariant variables
is the projection at momentum zero. Since $\widehat G_j$ is
bounded by one and converges pointwise to $\mathbf1_{\{0\}}$,
$Y(0)$ converges in mean square to
$\mathbb E_\mu[\mathsf B(0)\mid\mathcal I]$. The orbits converge
in Hausdorff distance and $C_*/\tau\to0$. This proves
\eqref{eq:pure-every} and the assertion about the atom.

\subsection{The integrated infrared estimate}

On $|p|\le c/s_j$ take $c$ so small that all factors of
$\widehat G_j$ lie in $[0,1]$ and their product is bounded
away from zero. Indeed the sum of the deficits from one is
at most $C|p|^2\sum_{l=0}^j s_l^2\le C'c^2$. On the annulus
$c/(2s_j)<|p|\le c/s_j$ the difference multiplier also has
a positive lower bound. By \eqref{eq:stat-Y} this annulus
has mass at most $C/\tau_j$, uniformly in the choice of the
scale ratios.

\paragraph{Reaching all sufficiently large dyadic lengths.}
Since the observation scales are auxiliary, we may run
different sequences for different annuli. Put $B_0=\log_2\tau_0$ and $s_j=2^n s_0$. Uniformly
in the choice of the ratios of Section~\ref{sec:statement},
$\log_2\tau_j=B_0+n+O(1)$ since $\sum_i\epsilon_i$ is uniformly
small. Thus any integer
\[
      0.6\kappa(B_0+n)\le \ell\le 0.9\kappa(B_0+n)
\]
is admissible for $\log_2 L_j$ for sufficiently large $B_0$.
At a given depth, the attainable $n$ for this restricted choice
form an interval of integers. This follows by induction, since
the successor intervals for consecutive $n$ overlap once
$\kappa B_0$ is large. The lower endpoint plus $B_0$ grows
by a factor at most $1+0.62\kappa$ at each step. The upper
endpoint plus $B_0$ grows by at least $1+0.88\kappa$.
Consequently, from some depth onward even the intervals for
successive depths overlap, and every sufficiently large integer
is reached.

The physical field $\mathsf B$ and its spectral measure are independent
of these choices. Summing the annulus bound over successive
dyadic lengths, with $\tau_j\asymp \delta^{-1} s_0^2s_j$, proves
\eqref{eq:pure-sharp}. This completes the proof of
Proposition~\ref{prop:stationary-orbit}.

\paragraph{Variance at the actual observation scales.}
For every ergodic stationary Gibbs state with
$\mathbb E_\mu\mathsf B(0)=m_{\mathbf a_\infty}(n)$, at the
fixed positive diameter we have
\begin{equation}\label{eq:pure-sharpvar}
 \mathbb E_\mu|\mathsf P_j\mathsf B(0)-m_j(n)|^2
                      \le C/\tau_j .
\end{equation}
This holds uniformly in the state and the allowed ratios for
$j$ above a threshold depending on $\delta$. At fixed $\delta$
one can enlarge the constant to cover the earlier stages.

In fact the mass at zero in the spectral measure of
$\mathsf B-\mathbb E_\mu\mathsf B$ is zero by ergodicity.
For this centered field the squared norm after $\mathsf P_j$
is at most
\[
 \int_{p\ne0}|a(s_jp)|^2\,d\sigma_{\mathsf B}(p)
       \le C\frac{\delta}{s_0^2s_j}+C_N(1+s_jq_0(\delta))^{-N}.
\]
The first bound keeps just the last factor in the product of
multipliers. Use \eqref{eq:pure-sharp} on the ball of radius
$1/s_j$ and on dyadic annuli out to $q_0(\delta)$, with
rapid decay on the annuli. For a final partial annulus use
the bound at $q_0(\delta)$. Outside that ball use bounded
total mass and rapid decay with any fixed $N>1$. At the
fixed diameter this proves a bound of order $1/\tau_j$.
Finally
\[
 |m_{\mathbf a_\infty}(n)-m_j(n)|
         \le \sum_{i\ge j} C(1+h_i)^Cd_i\rho_i
             =o(\tau_j^{-1/2}),
\]
since $d_i\rho_i=\tau_i^{-0.53}$ and $\log\tau_i$ grows
geometrically. The bound uses the coefficient change in Proposition~\ref{prop:rg}
with the preliminary factor bounded by one. This proves
\eqref{eq:pure-sharpvar}.

\section{A local perturbation at fixed director}\label{sec:pure-source}

To compare two states with the same director we need a
concentration estimate for spatial integrals of local tests.
The tests may vary with position and need have no symmetry.
We keep the constant, the orbit and the rows of the original
hard-rod observation throughout.

Fix $\delta$ as in Proposition~\ref{prop:pure-initial}. Write $S$
for the physical torus side, and $V_{\rm ph}=S^3$. Denote by
$\nu_{j,S,n}$ the probability on this torus obtained from the
physical hard law by multiplying by
\[
 \exp\big\{-\tfrac12u_j\|\mathsf P_j\mathsf B-m_j(n)\|^2\big\}
\]
and normalizing. All quantities in this formula are in physical
units. Since each convolution preserves constants, its log
partition relative to the unnormalized hard measure is
$F_j(m_j(n))$.
Write $g(x,\omega)$ for any jointly measurable real function
with $|g|\le1$ reading only particles within distance $R$ of
$x$ on the torus. Allow arbitrary dependence on $x$ and set
$G(\omega)=\int g(x,\omega)\,dx$. The radius $R$ is fixed
independently of the period and stage, but can be arbitrarily
large.

Choose
\[
 \theta_1=10^{-4}\kappa,\qquad \theta_0=\tfrac34\theta_1,\qquad
 B_j^*=\tau_j^{\theta_1},\qquad
 A_j^*=\tau_j^{-1/4},\qquad
 r_j^*=c_{\delta,R}\tau_j^{\theta_0}/s_j^3 .
\]
The coefficient $c_{\delta,R}>0$ can be decreased once at
initialization. Superscript stars distinguish the scalar bounds
and radius from the operators and ratios of the iteration.

\begin{proposition}\label{prop:pure-probe-mgf}
For $|t|\le r_j^*/2$, $t$ real, and all sufficiently large
commensurate tori,
\begin{equation}\label{eq:pure-mgf}
 V_{\rm ph}^{-1}
 \log\mathbb E_{\nu_{j,S,n}}
     \exp\{t(G-\mathbb E_{\nu_{j,S,n}}G)\}
   \ \le\ C s_j^{-3}B_j^*(t/r_j^*)^2 .
\end{equation}
It suffices that $S/s_j$ exceed a fixed power of $1+h_j$,
and $S$ exceed $C(1+R)$, with all grids fitting. The bound
holds uniformly over $g$ and $n$. The threshold on the initial
$\tau_0$ is independent of $R$.
\end{proposition}

We estimate the logarithm of the moment generating function
on the complex disk of radius $r_j^*$, keeping all field
arguments and Gaussian variables real. The entropy comparison
below uses $s_j^3r_j^*/\sqrt{B_j^*}\to\infty$.

\subsection{The perturbed representation}

Multiply $d\mu_{\rm phys}$ in \eqref{eq:observation} by $e^{tG}$.
Denote the resulting integral, including the factor
$\exp(-u_j\|X\|^2/2)$, by
$\mathcal Z_j(t,X)$, so $\mathcal Z_j(0,X)=e^{F_j(X)}$.
The identity \eqref{eq:RGidentity} holds for $\mathcal Z$
by absolute integrability, since $|G|\le V_{\rm ph}$. We claim the representation
\eqref{eq:RGrep} for it with the following changes only.
\begin{enumerate}
\item Add activities $P_{j,U}(t,X)$ on connected supports
to the regular activities, with $P_{j,U}(0,X)=0$. Write
$|P|_0$ for the supremum of the absolute value and $|P|_1$
for the supremum of just its first scaled field derivative on
the regular domain. Include $|t|\le r_j^*$ in these suprema.
Require
\begin{equation}\label{eq:pure-pt}
   \sup_i\sum_{U\ni i}e^{A_0|U|}|P_{j,U}|_l
            \le\begin{cases} B_j^* &l=0,\\ A_j^* &l=1.\end{cases}
\end{equation}
\item Replace $K_j$ by $K_j(t)$ with the same bound
\eqref{eq:RGmarked} through one scaled derivative, uniformly
on the disk with the supremum before summation. At zero the
marked coefficients equal the unperturbed ones.
\end{enumerate}
The new coefficients and their indicated derivatives are
holomorphic in $t$ in the open disk. Only the original
coefficients are subject to the symmetry and bulk jet conditions.

\subsection{Local factors in the initial expansion}
\label{subsec:local-factors}

The same estimate will also allow the observation itself to
vary in Section~\ref{sec:pure-more}. In \eqref{eq:pure-delete-rep}
leave the deleted configurations as integration variables and
insert $\prod_i(1+L_i)$ on the full configuration, with one
factor per ordinary initial block. Suppose each $L_i$ is a
local test with a connected assignment of at most $D_R=C(1+R)^3$
blocks containing $i$, every field input and every pose cell
that can affect it. Use the initial notation $\beta=\delta^{-1}$
and $E_i$ of Section~\ref{sec:pure-delete}. Suppose
\begin{equation}\label{eq:stat-local-factor}
 e^{-c'\beta E_i(X)}\|L_i\|_{k,\rho;X}\le u,\qquad
 u\,e^{C_1D_R}\le e^{-c_h\beta}
\end{equation}
uniformly over particle arguments, with $c'$ smaller than
half the coefficient of the high-field saving in
\eqref{eq:pure-delete-history}. Here $C_1$ can be fixed
independently of $R$ for any prescribed finite list of
support exponents. Then \eqref{eq:pure-delete-reg} and
\eqref{eq:pure-delete-mark} continue to hold, with decreased
positive exponents if needed.

Indeed, expand the product by selecting labels $i$. Group
intersecting assignments before integrating the deleted
configurations. A deleted component that can affect a test
intersects its assignment. Thus one can integrate each group
against its original deletion kernels and bound it by the test
suprema times \eqref{eq:pure-delete-small}, by positivity.
This holds also after differentiating the tests, since the
deletion kernels have no explicit field dependence. Keep
the union of the assignments for the histories on the
remaining particle arguments. All compatibility tests and
rare indicators are unchanged. The factor $e^{c'\beta E_i}$
is one on a regular block. On a marked block it is absorbed
by the compulsory label containing $i$, in the same component,
at most once per block.

For $l$ selected tests the total assigned size increases by
at most $D_Rl$. Thus \eqref{eq:pure-delete-history} becomes
\begin{align*}
 &(1+\beta+n+|D_1|+D_Rl)^C u^l\\
 &\quad{}\times
 \exp\left\{ C_{A'}(n+|D_1|+D_Rl)-c_h\beta n
              -(c-c')\beta\sum_{i\in D_1}E_i(X)\right\}.
\end{align*}
The polynomial covers differentiated kernels and the choices
of at most $k$ differentiated factors. Absorb the additional
polynomial in $1+D_Rl$ by increasing $C_1$. At a given
union $W$ there are at most $\binom{|W|}{l}$ choices of
the new labels. The binomial sum following
\eqref{eq:pure-delete-history} now has one extra possible
label per block and saving $e^{-c_h\beta(n+l)}$.
A component without compulsory labels has $n+l\ge1$.
This proves the assertion by the same regular logarithm
and marked attachments. The proof also works uniformly
on complex disks of analytic tests by absolute convergence.

\paragraph{Initial disk for the local source.}
For the present application, in physical coordinates take
\[
     L_i=\exp\left\{t\int_i g(x,\omega)\,dx\right\}-1 .
\]
These tests are independent of $X$. Extend them by zero
on locally inadmissible tuples if necessary. Since $b\ge1$,
the blocks covering the radius-$R$ enlargement of $i$ give
the required assignment. For $|t|b^3\le1$ we can use
$u=3|t|b^3$. Choose $c_{\delta,R}$ so that this inequality
and \eqref{eq:stat-local-factor} hold at $|t|=r_0^*$.
The regular logarithm differs from the original one by
exponentially small activities. At $t=0$ every term with
a selected test vanishes. Use the original grouping and
normalization on terms without such tests. This proves
\eqref{eq:pure-pt} and the marked estimate at stage zero.

\subsection{One step with the unperturbed quadratic data}

Abbreviate $B^*=B_j^*$, $A^*=A_j^*$, $r^*=r_j^*$ and
use primes for the next quantities. Restrict to $|t|\le(r^*)'$.
Let $b_U,a_U$ be the two old individual majorants in
\eqref{eq:pure-pt} multiplied by
\[
         \vartheta=(r^*)'/r^*
                =(1-\epsilon)^{\theta_0}L^{-3+\theta_0}.
\]
These are now valid majorants, by the Schwarz estimate for
a disk at zero applied separately to every value and first
derivative. We will use
\begin{align}
 C_*L^3\vartheta B^*&=o((B^*)'),\qquad
                   C_*L^3\vartheta B^*\le L^{0.001},
                  \label{eq:pure-probe-margins}\\
 C_* L^3\vartheta A^*(\varpi+L^C\tau^{-0.02})
             &=o((A^*)'). \notag
\end{align}
Here $\varpi=\rho'/\rho\asymp L^{-0.48}$. For the first
line use $C_*L^{\theta_0-\theta_1}=o(1)$ and
$B^*\le L^{2\theta_1/\kappa}=L^{0.0002}$. The ratio of
the left side of the second line to $(A^*)'$ is at most
$C_*L^{\theta_0+1/4}(L^{-0.48}+L^C\tau^{-0.02})$.
These bounds hold uniformly by first fixing $\kappa$ sufficiently
small, then taking $\tau_0$ sufficiently large. In particular
the power $\theta_1-\theta_0$ is fixed when absorbing $C_*$.

\paragraph{Extraction and cutoff extensions.}
Use the substitution, cutoffs and markings of
Sections~\ref{sec:marked}--\ref{sec:rg-polymer}. As there,
$D'$ is the prescribed new marking and $D$ the selected old
one. The new multiplication by
$\exp\{\sum_{U\cap D=\varnothing}P_{j,U}(t,Y)\}$ requires
the following allocation. For every $U$ consisting of old
blocks outside $D'$ extract $P_{j,U}(t,Y^0)$ into the
deterministic regular part. This rule also applies when
$U$ meets $D$. The inputs to $Y^0$ on $U$ are in the
regular plateau, with all the margins for
\eqref{eq:rr-Yinf} and \eqref{eq:rr-ysmooth}. There is
a comparison axis for each old block on its enlarged test
neighborhood. No common axis on a long support is required.
After reblocking the deterministic terms with footprints
missing $D'$ are new regular perturbations. Their value
and derivative sums at any required fixed support exponent
are at most
\[
     C_* L^3\vartheta B^*,\qquad C_*L^3\vartheta A^*\varpi .
\]
Indeed on each old unit cell the scaled derivative of $Y^0$
is bounded by $C_*\rho'$ and \eqref{eq:reblock} preserves
the exponential sums at the cost of counting the old cells
in a bounded enlargement of a new block. Some terms read a neighborhood
meeting $D'$ even though $U$ misses $D'$. For each such term
restore its exponential to the marked product as
$1+(\exp\{P_{j,U}(t,Y^0)\}-1)$ \emph{before} grouping terms
on identical new supports. Only a selected bracket records
the enlarged support. This order ensures that the individual
exponents to be expanded are small.

For the remaining factors use a loose cutoff $\Xi_U$ equal
to one on the original passing tests throughout $U$. Take
a product of single loose cutoffs on just the old blocks
of $U$, with the actual prescribed axes used there when
active. For example in the notation of Section~\ref{sec:marked}
use the test values $t_i/\rho^2$ with cutoff one up to
$1/16$ and zero from $1/4$ on. This extends a term by zero
before leaving the old regular domain. The old scaled first
derivatives of $\Xi_U$, including changes of prescribed
centers in units $\rho$, cost at most $C_*(1+|U|)^C$.

Write $P=P_{j,U}(t,Y)$, $P^0=P_{j,U}(t,Y^0)$,
$e=\mathbf1_{\{U\cap D=\varnothing\}}$ and
$e'=\mathbf1_{\{U\cap D'=\varnothing\}}$. Besides the
deterministic extraction $e'P^0$ use a bracket
$\exp(\Delta_U)-1$, where
\begin{equation}\label{eq:pure-probe-diff}
 \begin{array}{c|cc}
 \Delta_U & e'=1 & e'=0\\ \hline
 e=1 & \Xi_U(P-P^0) & \Xi_U P\\
 e=0 & -P^0 & 0
 \end{array}
\end{equation}
When an indicator is zero the corresponding evaluation is omitted.
On the original passing cutoffs $\Xi_U=1$ whenever $e=1$,
so $e'P^0+\Delta_U=eP$ before any cutoff expansion.

For $e=e'=1$ the cutoff multiplies the whole difference.
At a nonzero cutoff or its derivative every point on the
segment from $Y$ to $Y^0$ passes the old regularity tests
on $U$. Indeed the tests here use the prescribed axes on
the old active superblocks, the $L^2$ deviations of $Y$ are
at most $\rho/2$ on the test cubes, and the ones of $Y^0$
are $o(\rho)$ there. The latter follows by the unit-cell
estimate and the polynomial volumes of these cubes.
Consequently the value and first derivatives of
$\Xi_U(P-P^0)$ in the old scaled arguments,
including the centers in the cutoff, cost at most
$C_*(1+|U|)^C a_U$. For the value use the first derivative
along the segment. For the derivative use the product
rule and estimate the two differentiated terms separately.
The same upper bounds hold for the bracket, since the
individual values are small.

For either off-diagonal entry use $C_*(1+|U|)^C(a_U+b_U)$
in the old scaled arguments. Each selected bracket records $U$ and all
its dependencies, including the old marking read there.
An unselected bracket contributes one and reads no marking.
Where a compact coefficient depends on a boundary rule,
the prescribed support is enlarged as in
Section~\ref{sec:rg-close}.

\paragraph{Integrated costs.}
Away from prescribed and old marks, the value bound for a
bracket \eqref{eq:pure-probe-diff} also holds after integration.
For its first new scaled derivative use the chain rule.
On any of the relevant old test sets the deterministic
argument and prescribed axes vary by at most $C_*\rho'$
in the local norms. The random increment and its derivative
have each fixed Gaussian moment norm at most
$C_*L^C/\sqrt\tau$ locally by \eqref{eq:rr-white} and the
smoothing legs. Taking maxima on the support costs at most
a fixed polynomial in $1+|U|$, by summing the corresponding
moments. Hence the integrated derivative of one such bracket
has bound
\[
       C_*(1+|U|)^C a_U
                     \big(\varpi+L^C\tau^{-0.02}\big).
\]
There is just one first derivative, so no differentiability
beyond the first on the perturbation is used.

For the regular logarithm consider the terms that can differ
from their values at $t=0$. A term with no excursions must
contain a new bracket to differ at all. Its singleton bound
in the two norms, after summation at one new block, is at most
\[
 C_*L^3\vartheta A^*,\qquad
 C_*L^3\vartheta A^*(\varpi+L^C\tau^{-0.02}).
\]
For families with at least two factors and at least one new
bracket the corresponding bound, in either norm, is
\begin{equation}\label{eq:pure-probe-pair}
 C_* L^C \vartheta A^*(\eta+\vartheta A^*).
\end{equation}
Indeed, before using the singleton improvement, the old and
new elementary majorants have respective rooted bounds
$s_1=C_*L^C\eta$ and $s_2=C_*L^C\vartheta A^*$, with a
fixed spare exponential in support size. The first derivative
can hit any one factor. Its Gaussian moments and the sum over
its possible positions cost only polynomial factors, since
$\tau^{-1/2}/\rho=\tau^{-0.02}$. Divide each type of majorant
by its rooted bound and multiply both by a small fixed $z>0$.
The rooted sums of Section~\ref{sec:rg-polymer} are then bounded,
both for connected families and for clusters of these families
in the logarithm. Restoring the original factors in any term
with at least two entries, one new, costs at most
$s_2(s_1+s_2)/z^2$ since $s_1,s_2<z$. This proves
\eqref{eq:pure-probe-pair} even when the root is an old factor.
Dividing that bound by $(A^*)'$ gives at most
$C_*L^{C+1/4}\vartheta(\eta+\vartheta A^*)=o(1)$ for the
same choice of $\kappa$.

\paragraph{Terms meeting marks.}
Each bracket whose estimate uses $b_U$ meets the old
or imposed marking, or
is a restoration of an extracted deterministic term at an
imposed mark. An individual bracket remains small since
$C_*\vartheta B^*\le L^{-2.99}$ for large starting scale.
With any fixed extra support exponent their absolute sums
through all possible incidences are at most
\[
       C_* L^3\vartheta(B^*+A^*)(m+m')
\]
for given old and prescribed marks counted by $m,m'$ of
\eqref{eq:charges}. To see this, sum first over terms incident
to one site, using \eqref{eq:reblock} for each assigned
footprint. Each old site can be covered at the cost of one
new-block count, which is an overestimate for that case.
The selected terms may merge components. Summing their choices
after fixing the original marked supports costs at most
the exponential of this last display. Indeed each choice has
an incidence to an already specified support. Multiply the
bounds $1+\text{absolute weight}$ over eligible factors,
including each once. The regular descendants of these
choices cost an exponential in their added footprint sizes
by the rooted bound. This is covered by the extra support
exponent. To handle a factor joining several components, allocate
each selected incident factor to the first of its marked
neighbors in a fixed ordering. Enlarge that neighbor by its
allocated choices. In the absolute bound one can drop the
ordering restriction and allow every incident choice at that
neighbor. Each neighbor then has the preceding product bound
with just its own counts. Apply the rooted tree sum to the
enlarged sets. A summation
at a specified site of an enlarged old support is still
exponentially small. For example retain an extra factor
$e^{-c|W|}$ on its connected enlargement $W$, sum first
at one site of the original old support and then over this
site, using $|W|$ at least the distance to the specified site.
This proves the needed rooted version as well.

In particular the extra log cost is $O(L^{0.001})(m+m')$.
For the old marks $L^{0.001}=o(c_*\tau^{0.04}L^{-2})$.
For prescribed marks this cost is included in $C_*L^Cm'$
of \eqref{eq:charges} and is $o((\tau')^{0.003})$ per mark.
The other new brackets have small
ordinary sums and are treated exactly as regular brackets
in the exceptional integration. A first derivative in such a component costs only a polynomial,
as in Section~\ref{sec:rg-polymer}. The old bound for $K_j(t)$ is used before
integrating, with its full pointwise penalty. The additional
test factors do not affect either restoration of squares
or the excursion condition on a selected cutoff. The
Gaussian integrability margin and the treatment of unbounded
inputs in \eqref{eq:markedmain} therefore apply unchanged.
All terms with $m>0$ in the regular logarithm are bounded in
both norms by less than any fixed inverse power of $\tau$
after summation, since a fraction of the excursion saving
is available at a marked factor. This applies to the
unperturbed terms there as well.

Thus take as new perturbation on regular supports the
deterministic perturbation and the difference of the two
regular logarithms. The latter is obtained by the same
connected sums, with the unperturbed values subtracted.
The new regular value bound is $o((B^*)')$ and its scaled
first derivative bound is $o((A^*)')$, by
\eqref{eq:pure-probe-margins} and
\eqref{eq:pure-probe-pair}. All these bounds permit any
fixed output support exponent. The removal of clusters
meeting distinguished supports costs the exponential of
a small constant times their size as before. The potentially
large deterministic regular values were already extracted
on their own supports before taking the cluster logarithm.
The original changes of row, orbit and constant are made with
exactly their original compensations, independent of $t$.
At $t=0$ every new bracket vanishes and the old unperturbed
rules are recovered on each support. All operations commute
with analytic continuation in $t$ by the absolute majorants
on the disks, using the Gaussian margin for single
integrals. This proves the induction for \eqref{eq:pure-pt}
and the marked bound. The necessary period restriction at a
given stage is a fixed polynomial in $1+h_j$ in current units,
since compact rules use such enlargements and all grids are
nested. Long supports and winding terms carry
their actual footprints. Only the initial probe requires
the additional physical restriction on $S$ in the proposition.

\begin{proof}[Conclusion of Proposition~\ref{prop:pure-probe-mgf}]
At $X=m_j(n)$ take no marks. The sum of the regular perturbations
is an analytic logarithm of the moment generating function,
zero at $t=0$. Its modulus on the disk is at most
$V_{\rm ph}s_j^{-3}B_j^*$ by \eqref{eq:pure-pt}, since
the number of ordinary blocks is at most $V_{\rm ph}s_j^{-3}$.
The linear Taylor coefficient is $\mathbb E_{\nu_{j,S,n}}G$.
Cauchy's estimate bounds the sum from order two on by
$2V_{\rm ph}s_j^{-3}B_j^*(|t|/r_j^*)^2$ on the half disk,
which proves \eqref{eq:pure-mgf}.
\end{proof}

\section{Conditional mixing and the stationary phases}
\label{sec:pure-classes}

\begin{theorem}[Classification of stationary phases]
\label{thm:pure-class}
Fix the hard-rod observation of Proposition~\ref{prop:pure-initial}.
For every sufficiently small diameter in the regime of
Theorem~\ref{thm:pure} and each line $n$
there is exactly one stationary ergodic Gibbs state $\mu_n$
with
\[
       \mathbb E_{\mu_n}\mathsf B(0)=m_{\mathbf a_\infty}(n).
\]
It is extremal among all Gibbs states and invariant under the
full orthogonal stabilizer of the line. Its physical tensor
has exactly the mean in Theorem~\ref{thm:pure}.
All stationary Gibbs states, and all Gibbs states periodic
under a full-rank lattice of translations, are mixtures of
the $\mu_n$. In each $\mu_n$, bounded local observables are
mixing under translations.
\end{theorem}

We first work with any stationary ergodic Gibbs state $\mu$
with the indicated mean. Such states exist for at least one
axis by ergodic decomposition and \eqref{eq:pure-every},
and then for every axis by rotation. The test used in
Proposition~\ref{prop:pure-probe-mgf} may depend on exterior
data. We apply the bound at each fixed exterior before averaging
over those data.

\subsection{A comparison with fixed exterior}

Choose the physical period $S=S_j$ with
$s_j^4\le S\le2s_j^4$ and $S/s_j$ a power of two. As
$s_j\asymp_\delta\tau_j$, the ratio $S/s_j$ eventually
exceeds the grid sizes and the fixed powers in
Proposition~\ref{prop:pure-probe-mgf}, while $S$ exceeds
every fixed physical probe diameter. Let
$\Lambda$ be the inner cube of this torus with a vacant strip
of fixed width three at all faces. Given an admissible
infinite exterior $\xi$ of $\Lambda$, let $\mu^\xi$ be the
hard conditional law inside $\Lambda$, placed in the torus
with this strip vacant. It is supported on configurations
allowed by the periodic hard constraint. Write
$\nu=\nu_{j,S,n}$, and denote by $D(\cdot\mid\cdot)$ relative
entropy. Then
\begin{equation}\label{eq:pure-ent}
 D(\mu^\xi\mid\nu)
 \le C_\delta S^2+
       \frac{u_j}{2}\mathbb E_{\mu^\xi}
               \|\mathsf P_j\mathsf B-m_j(n)\|^2 .
\end{equation}
Indeed, on the conditional support the log density ratio
equals the penalty plus $\log(Z_\nu/Z_{\Lambda}^{\xi})$,
using unnormalized grand integrals. The numerator is at
most the hard torus partition. Vacating a second strip of
width three inside $\Lambda$ bounds the denominator below
by the free partition of the remaining cube. The ratio is
therefore at most the ideal gas partition in the two strips.

Averaging over $\xi$ under $\mu$ bounds the expected integral
of the square in the interior by $C S^3/\tau_j$ using
\eqref{eq:pure-sharpvar}. Indeed the physical range is
$O(1+s_j)$ and, off a collar of this width, the field evaluated
on the torus is the field of the original configuration.
In the collar use the uniform bound on $\mathsf B$.
Since $u_j/\tau_j=s_j^{-3}$ and
$u_j\asymp_\delta s_j^{-2}$, this gives
\begin{equation}\label{eq:pure-ent-av}
  S^{-3}\mathbb E_\mu D(\mu^\xi\mid\nu)
    \le C_\delta(S^{-1}+s_j^{-3}+u_j(1+s_j)/S)
    \le C_\delta s_j^{-3}.
\end{equation}

Fix a ball of radius $R$. On this ball take a countable class
$\mathcal C$ of real local functions, bounded in modulus by
one, determining total variation. For example take
$2\mathbf1_A-1$ on a countable generating algebra. Indeed
each Borel set can be approximated in the sum of any two
given probabilities by such algebra sets. For $f\in\mathcal C$
let $f_x$ read its translate about $x$. Let $\Lambda^-$ be the part of $\Lambda$
at distance greater than $R$ from its exterior. In the definition
of $G$ first choose the function $f=f(\xi,x)$ from a
finite initial segment of $\mathcal C$ maximizing the absolute
difference of the two expectations below, with ties broken
in the given order. Use
\[
 g(x,\omega)=\mathbf1_{\Lambda^-}(x)\,
    \operatorname{sign}\big(\mathbb E_{\mu^\xi} f_x-
                                    \mathbb E_\nu f_x\big)
                       f_x(\omega) .
\]
For this fixed exterior the sign is just a deterministic function
of position. These choices are measurable by the conditional
integral formula. Jensen's inequality applied to the density
ratio gives for $t>0$
\[
 t\int_{\Lambda^-} |\mathbb E_{\mu^\xi} f_x-
                                    \mathbb E_\nu f_x|\,dx
 \le D(\mu^\xi\mid\nu)+
       \log\mathbb E_\nu e^{t(G-\mathbb E_\nu G)} .
\]
Take $t=r_j^*/\sqrt{B_j^*}=c_{\delta,R}s_j^{-3}\tau_j^{\theta_1/4}$,
in the prescribed half disk for large $j$. Both terms on the
right are then bounded after exterior averaging by
$C_\delta S^3s_j^{-3}$, by \eqref{eq:pure-ent-av} and
\eqref{eq:pure-mgf}. Divide by $t|\Lambda^-|$, use stationarity
of $\nu$ on the torus and let the finite maxima increase to
the supremum by monotone convergence. With $\mathcal F_D$ the sigma field
generated by particles centered in $D$, the Gibbs equations give
\begin{equation}\label{eq:pure-mixint}
 \frac1{|\Lambda^-|}\int_{\Lambda^-}
 \mathbb E_\mu\sup_{f\in\mathcal C}\left|
      \mathbb E_\mu[f_x\mid\mathcal F_{\Lambda^c}]
           -\mathbb E_\nu f_0\right|\,dx
       \le C_{\delta,R}\tau_j^{-\theta_1/4}.
\end{equation}

\subsection{Uniqueness and extremality}

Jensen's inequality and stationarity in \eqref{eq:pure-mixint}
give
\[
 \sup_{f\in\mathcal C}|\mathbb E_\nu f_0-\mathbb E_\mu f_0|
      \le C_{\delta,R}\tau_j^{-\theta_1/4}.
\]
For fixed $n$ every candidate state has the same sequence of
comparison laws $\nu$. Since $R$ is arbitrary this proves
uniqueness.
For every $x\in\Lambda^-$ the ball of radius $2S$ at $x$
contains $\Lambda$. Conditional Jensen and translation
invariance therefore also give
\begin{equation}\label{eq:pure-mixtail}
 \mathbb E_\mu\sup_{f\in\mathcal C}\left|
     \mathbb E_\mu[f_0\mid\mathcal F_{B(0,2S)^c}]
                          -\mathbb E_\mu f_0\right|
       \le 2 C_{\delta,R}\tau_j^{-\theta_1/4} .
\end{equation}
Indeed one may replace the inner conditioning in
\eqref{eq:pure-mixint} by that on the smaller sigma field
outside this ball about each $x$, then the integrand is
independent of $x$. This is convergence of the conditional
law in mean total variation on the given ball. In particular
it gives mixing against all bounded
exterior tests of norm at most one as $S$ tends to infinity.
For $2S_j\le D<2S_{j+1}$ conditional Jensen again bounds
the left side with exterior radius $D$ by its value at $2S_j$.
Since $D\le4s_{j+1}^4\le C_\delta\tau_j^{4(1+\kappa)}$, this
gives $C_{\delta,R}D^{-\theta_1/(16(1+\kappa))}$ for all
sufficiently large $D$.

An event measurable outside each bounded region, modulo
null sets, is independent of every local observable by
\eqref{eq:pure-mixtail} and hence has probability zero
or one. Suppose $\nu'$ and $\mu$ are Gibbs states with
$h=d\nu'/d\mu$ bounded. In any bounded region $\Delta$,
their common conditional kernel $\gamma_\Delta$ gives, for
every bounded test $f$,
\[
 \mathbb E_\mu(h f)=\mathbb E_\mu(h\,\gamma_\Delta f)
    =\mathbb E_\mu\!\left[
        f\,\mathbb E_\mu(h\mid\mathcal F_{\Delta^c})\right].
\]
Thus $h$ is measurable outside every such region modulo
null sets. For the ergodic state above $h$ is constant.
Both terms of any nontrivial convex decomposition would
have bounded densities, proving extremality among all
Gibbs states.

\subsection{Stationary and periodic mixtures}

Uniqueness at fixed axis and covariance of the observation
give $U\mu_n=\mu_{Un}$ for $U\in O(3)$. In particular
$\mu_n$ is invariant under the stabilizer of $n$, and its
dependence on $n$ is measurable by choosing rotations in
local charts. By ergodic decomposition and \eqref{eq:pure-every},
every stationary Gibbs state is a mixture of the $\mu_n$.
All observed means in this mixture have the same norm.
If the barycenter is an orbit point, the variance of the
means about it is zero, and injectivity forces concentration
on its axis. This identifies the stationary state of
Section~\ref{subsec:rg-removal} and its stabilizer average
with $\mu_n$. Hence the physical tensor has the coefficient
$a_{\lambda,\delta}$ of Theorem~\ref{thm:pure}, with
$|a_{\lambda,\delta}-q(\mathbf a_\infty)|\le Ce^{-c/\delta}$
by \eqref{eq:pure-delete-physical}.

Suppose a Gibbs law $\pi$ is invariant under a full-rank
lattice. Average its translates over a fundamental cell
containing the origin in its interior, obtaining a stationary
Gibbs state $\bar\mu$. The normalized average over a smaller
ball about the origin is Gibbs and has bounded density relative
to $\bar\mu$. The common-kernel identity makes that density
measurable outside each integer cube modulo $\bar\mu$-null
sets. Its countably many exterior versions therefore agree
almost surely in almost every $\mu_n$ of the decomposition
of $\bar\mu$. By \eqref{eq:pure-mixtail} the density is
constant within each such phase. Thus each ball average is
itself a stationary mixture. As the ball shrinks to the origin,
these averages converge to $\pi$ on bounded continuous local
tests by continuity of translations in the vague topology.
These tests determine the law, so $\pi$ is stationary. This
proves Theorem~\ref{thm:pure-class}.

\subsection{Selection by a physical aligning field}
\label{sec:pure-fieldselect}

For a symmetric traceless matrix $B$ let $p(hB)$ be the
pressure per unit volume of the original hard gas with
$h\delta B:M(\Lambda)$ added to the exponent. Thus the
one-particle activity is multiplied by
$e^{h\delta u^{\mathsf T}Bu}$.

\begin{corollary}\label{cor:pure-select}
In the regime of Theorem~\ref{thm:pure-class},
\begin{align*}
 \lim_{h\downarrow0}\frac{p(hB)-p(0)}{h}
      &=a_{\lambda,\delta}\lambda_{\max}(B),\\
 \lim_{h\uparrow0}\frac{p(hB)-p(0)}{h}
      &=a_{\lambda,\delta}\lambda_{\min}(B).
\end{align*}
If the top eigenspace is a line $n$, then every family of
stationary Gibbs states at field $hB$ converges to $\mu_n$
as $h\downarrow0$, on bounded measurable local tests.
\end{corollary}

\begin{proof}
The pressure exists for growing cubes and is independent of
the exterior. For a fixed tiling by cubes of side $r$, bound
the partition from above by dropping the hard constraints
between tiles. For a lower bound leave a vacant boundary strip
of width three in each tile. The free tile partitions in these
two bounds differ in log by at most the ideal gas cost of
the strip, of order $r^2$. At fixed $r$ a partial layer of
tiles along the boundary has negligible cost in the volume
limit. Sending $r$ to infinity proves the assertions.
Stationary states $\nu_h$ exist by taking periodic limits
as in Section~\ref{subsec:rg-removal}.

For any such state set
$m_h=\delta\,\mathbb E_{\nu_h}M([0,1)^3)$. Conditional Jensen
on a cube, averaging its exterior in $\nu_h$ and taking the
volume limit, gives
\[
       p(tB)\ge p(hB)+(t-h) B:m_h .
\]
Apply it first at zero to the state on a maximizing line
and then with $t=0$ to a state at $h>0$. The positive secant
lies between $a_{\lambda,\delta}\lambda_{\max}(B)$ and $B:m_h$.
Along any sequence $h\downarrow0$ take a local weak-star
subsequential limit as in Section~\ref{subsec:rg-removal}.
For $|h|\le1$ the same local density bounds apply with a
bounded change in the activity. On each fixed box packing
bounds $M$ uniformly, so the conditional kernels converge
uniformly to the zero-field kernels and the means pass to the
limit. By Theorem~\ref{thm:pure-class}, the limiting contraction is an
average of $a_{\lambda,\delta}n^{\mathsf T}Bn$, hence at most
the lower bound on the secant. Equality forces every mixing
measure to be supported on lines in the top eigenspace.
For a simple top eigenvalue this proves convergence to
$\mu_n$. Replacing $B$ by $-B$ gives the other slope.
\end{proof}

\section{Adding a bounded equivariant field to the observation}
\label{sec:pure-more}

Section~\ref{sec:pure-source} changed the weight of the
particles with the observation fixed. Here we vary the observation
under the same physical hard gas law. This will let us measure
the contribution of every particle to the empirical quadrupole.

\begin{proposition}\label{prop:equivariant-field}
Fix the parameters, including the small positive diameter, as in
Proposition~\ref{prop:pure-initial}, with fixed spare margins in
the estimates. Let $G(x,\eta)$ be any measurable $E$-valued local
field with $|G|\le1$, covariant under translations and joint
orthogonal changes of positions and marks. Assume it reads only
particles in a ball of some finite radius $R$ about $x$. Use
the perturbed observation
\begin{equation}\label{eq:pure-probe}
 \mathsf C_{\delta,t}=m_{\rm raw}(\eta_{\rm g})+tG,
 \qquad \mathsf B_t=P\mathsf C_{\delta,t}.
\end{equation}
There is $t_*(R,\delta)>0$ for which the initial estimates and
the iteration still apply for every real $|t|\le t_*$. The preliminary
orbit, rows and reference gas are unchanged. The limiting
coefficients may change. Here the diameter is chosen \emph{before}
the test and its range. Only the size of $t$ and the lower cutoff
on torus sizes need depend on $R$.
\end{proposition}

\begin{proof}
In the notation of
Section~\ref{sec:pure-delete} set $\beta=\delta^{-1}$,
$m=m_{\rm raw}(\eta_{\rm g})$ and $Y=PX$. The additional exponent
in the physical integral splits over ordinary blocks $i$ as
\[
 T_i=\beta\int_i\left[
       tY\cdot G-t(QP m)\cdot(QP G)
                        -\tfrac12 t^2|QP G|^2\right]dx .
\]
In \eqref{eq:pure-delete-rep} keep the deleted particles as
integration variables within each selected component, and
insert $\prod_i(1+L_i)$ with $L_i=e^{T_i}-1$. Evaluate $G,m$
there on the full configuration including the deleted particles,
using the local deletion rule for $m$ regardless of the indicators.
On the support of the original product this is precisely the
desired exponent. Everywhere in the expansion one has the
uniform bound on $m$ from \eqref{eq:pure-delete-unif}.
Extend the tests by zero on incompatible local configurations.
The deletion rule and these extensions are measurable and
use only the prescribed local data.

Cover each $i$ and its enlargement by $R$ plus the fixed
ranges of the smoothing and deletion rules by a connected
assignment of $D_R\le C(1+R)^3$ blocks. This includes all
possible pose arguments and field inputs of $L_i$.
We check \eqref{eq:stat-local-factor} even at unbounded
inputs to marked blocks. For $E_i=\int_i(1-\chi_Y^2)|Y|^2$ one
has $\|Y\|_{L^2(i)}^2\le 4H^2 b^3+E_i$. On the scaled directions
of the local norm, $Y$ varies by a bounded amount pointwise.
Consequently $\|T_i\|_{k,\rho;X}\le C\beta |t|(1+b)^C
(1+E_i^{1/2})$ for $|t|\le1$. If $C\beta |t|(1+b)^C\le1$,
submultiplicativity and $e^x-1\le xe^x$ for $x\ge0$ give, for
any fixed $c'>0$,
\begin{equation}\label{eq:pure-probe-small}
 e^{-c'\beta E_i}\|L_i\|_{k,\rho;X}
            \le C_{c'}\beta |t|(1+b)^C=:u .
\end{equation}
Indeed $(1+y)e^{1+y-c'\beta y^2}$ is bounded independently
of $\beta\ge1$ for $y\ge0$. Choose $c'$ as in \eqref{eq:stat-local-factor}, then
$t_*(R,\delta)\le1$ small enough that
$u\exp(C_1D_R)\le e^{-c_h\beta}$ for $|t|\le t_*$.
Section~\ref{subsec:local-factors} gives
\eqref{eq:pure-delete-reg} and \eqref{eq:pure-delete-mark}
for the perturbed integral. Assignments spanning distance $R$
are introduced only when their small factors are selected.

The deterministic reference action, including its preliminary
orbit and rows, is unchanged. The new terms enter the initial
assembly through the deletion estimates alone. On tori of
side larger than $C(1+R)$ the individual assignments lift,
and wrapping unions carry their full footprints. Translation
and inversion covariance follow from the equivariance of $G$
and symmetric assignments. In the fixed-stage pressure comparison
of Section~\ref{sec:rg-jets} the boundary cost may depend on $R$,
since it disappears in the volume limit. The uniform estimates
\eqref{eq:jet-pack}--\eqref{eq:jet-fast} use only the common
bound on $\mathsf C_{\delta,t}$ and the source smoothing.
Thus the same starting threshold suffices in Proposition~\ref{prop:rg}.
\end{proof}

\section{The empirical quadrupole in a periodic cube}
\label{sec:pa-finite}

Use the original grand canonical hard gas without a modifying field
on the torus $\Lambda_S$ of physical side $S$. Denote its probability
law by $\mathbb P_S$. Put
\[
    \overline M_S=\frac{\delta}{S^3}M(\Lambda_S),\qquad
    \mathcal A=\{a_{\lambda,\delta}Q(n):n\in\mathbb {RP}^2\}.
\]

\begin{theorem}\label{thm:pa-finite}
For each fixed diameter in the regime of the preceding results,
after reducing the upper diameter threshold if necessary, there
is $c_\delta>0$ such that for every $\varepsilon>0$,
\begin{equation}\label{eq:pa-finite}
 \mathbb P_S\{\operatorname{dist}(\overline M_S,\mathcal A)>t\}
    \le \exp\{C_{\delta,\varepsilon} S^\varepsilon
                        -c_\delta S t^2\},\qquad t\ge0 ,
\end{equation}
for every sufficiently large real $S$. In particular every
fixed positive deviation has probability exponentially small
in the side of the cube.
\end{theorem}

\paragraph{Fitting the observation lengths.}
Allow $s_0$ to vary in $[s_*/2,s_*]$ for sufficiently small
$s_*>0$, keeping the molecular smoothing $P_0$, the crowded-ball
rule, the caps and the angular rank $N\ge2$ fixed. Here $P=Q$
has radius $s_0$. The initial estimates hold uniformly. The
small-radius conditions for the compensated kernel and the
local coercivity estimate use the upper endpoint. The lower
endpoint bounds inverse powers of the smoothing length and
rescaled fixed ranges. The initial block side and subdivision
relative to $s_0$ use the dyadic rounding of
Section~\ref{sec:pure-delete}, keeping the physical fine mesh
within the same fixed fractions of the deletion radius. Take
$\delta$ small enough that $(s_*/2)^3/\delta$ exceeds the
required lower threshold on $\tau_0$.

For each real $S$ put
\[
  N_S=\lceil\log_2(S/s_*)\rceil,\qquad s_0=S\,2^{-N_S},
  \qquad K=2^{\lceil(\log\log S)^3/\log 2\rceil}.
\]
Thus $s_0\in(s_*/2,s_*]$. Only the observation depends on this
choice. The physical torus and its hard gas law stay fixed.
The dyadic construction in Section~\ref{sec:pure-allstates}
applied to the integer $N_S-\log_2 K\to\infty$ gives a sequence
of ratios reaching $s_j=S/K$.
At fixed $\delta$ the starting logarithms lie in a bounded
interval above the required threshold, so the overlap of
successor intervals is uniform. Continue the run indefinitely
when using its limiting orbit. We have
\begin{equation}\label{eq:pa-sizes}
     V=K^3,\qquad
     \tau=\tau_j\asymp_\delta S/K,\qquad
     \tau K\asymp_\delta S ,
\end{equation}
with $V$ in current units. Since $j=O_\delta(1+\log\log S)$
and $\log(1+h_i)\le C(1+i+\log\log\tau_0)^2$, $K$ dominates
every fixed polynomial in $1+h_i$ through this stage, and
also $\log S$. For each $i\le j$, $S/s_i$ is a power of two
at least $K$. Hence each dyadic block and superblock side
divides the corresponding period. The small spatial cells
divide the initial block. All compact neighborhoods fit, since
their radii in the output units of each step, including the
normalization, are polynomial in $1+h_i$ by
Section~\ref{sec:rg-close}. We stop before integration at
ratio $L_j$. Bulk coefficients are inserted by exact
compensation, and winding terms retain their finite-volume
bounds. Finally $K^3\le C_\varepsilon S^\varepsilon$ for every
$\varepsilon>0$.

\paragraph{The mean of the observation.}
Use the conditional Gaussian comparison in
Section~\ref{sec:pure-allstates} with $\xi=1/\tau$.
Since $\log\tau=O(V)$, its finite-volume bound gives
\begin{equation}\label{eq:pa-global}
 \mathbb E\exp\left\{\tfrac18\tau D_A(X)+
                           c_*\tau\sum_i p_i(X)^2\right\}
                      \le \exp(CV).
\end{equation}

Write a bar for torus average. The multiplier $1-\widehat A^2$
is at least $c/K^2$ at nonzero frequencies, so
\[
 V\operatorname{dist}(\overline X,\mathcal M_j)^2
   \le 2\sum_i p_i(X)^2+2\|X-\overline X\|^2
   \le 2\sum_i p_i(X)^2+C K^2 D_A(X).
\]
Multiplying by $c\tau/K^2$ and using $K^{-2}=o(c_*)$ shows
that \eqref{eq:pa-global} controls the exponential of
$c\tau K\operatorname{dist}(\overline X,\mathcal M_j)^2$ for
a fixed small $c>0$. Conditionally on the rods,
\[
 \overline X=(1-\xi)\overline{\mathsf B}
                  +\sqrt{(1-\xi)/(\tau V)}\,Z
\]
with $Z$ a standard Gaussian vector. The orbit shift is at most
$C_*\tau^{-0.53}$ by the summable coefficient changes. Indeed
successive bounds decrease at least geometrically by the growth
of $\log\tau_i$ and the polynomial bound in $1+h_i$.
Since $K,C_*=\tau^{o(1)}$, the errors from changing the orbit
and the mean contribute at most
\[
 C\tau K\left(\xi^2+ C_*\tau^{-1.06}+|Z|^2/(\tau V)\right)
        \le C+ C |Z|^2/K^2 .
\]
Thus the squared triangle inequality and Cauchy--Schwarz,
decreasing the positive constant, give
\begin{equation}\label{eq:pa-mean}
 \mathbb E_S\exp\{c_\delta S
       \operatorname{dist}(\overline{\mathsf B},
                        \mathcal M_\infty)^2\}
      \le e^{CV}.
\end{equation}
Here $\mathcal M_\infty=\{m_{\mathbf a_\infty}(n)\}$
uses the limiting orbit for this observation.

\paragraph{Returning to all the particles.}
Embed a traceless symmetric matrix $H$ equivariantly into the
degree-four component of $E$ by
$\iota H=\operatorname{Sym}(H\otimes I)$, with the other
components zero. This is injective, as its polynomial is
$(v^{\mathsf T}Hv)|v|^2$, and $\mathfrak q\iota=0$.
Choose a fixed smooth radial probability density $\psi$ of
compact support. Apply \eqref{eq:pure-probe} with the additional
test $\delta\iota(\psi*M)$, bounded at fixed diameter by hard
packing. Absorb its bound in the probe coefficient, writing
the perturbed observation as
\[
        \mathsf B'=\mathsf B+
                       w P\big(\delta\iota(\psi*M)\big).
\]
One positive $w=w_\delta$ works for the entire interval
of $s_0$. Indeed the radius and test bound are fixed and
\eqref{eq:pure-probe-small} has uniform constants there,
with the physical block sides bounded at fixed $\delta$.
The averaged fields satisfy exactly
$\overline{\mathsf B'}-\overline{\mathsf B}
             =w\iota\overline M_S$.

For every ergodic state $\mu_n$ of Theorem~\ref{thm:pure-class},
the mean of $\mathsf B$ is independent of $s_0$ by stationarity
and the common retained field before the last convolution.
Write it as $m(n)$. The means of both observations exhaust
their limiting orbits by \eqref{eq:pure-every} and rotation.
The same axis labels both since their quadrupole projections
coincide. In particular their orbit parametrizations are
\[
       m(n),\qquad m'(n)=m(n)+w\iota(a_{\lambda,\delta}Q(n)).
\]
Choose nearest points $m(n),m'(n')$ to the two torus averages,
with respective distances $d_0,d_1$. The common projection
and its strictly positive orbit coefficient give
$|Q(n)-Q(n')|\le C(d_0+d_1)$. Smoothness of $m'$ on the
projective plane then gives $|m'(n)-m'(n')|\le C(d_0+d_1)$.
Subtract the two averages and use injectivity to get
\[
     \operatorname{dist}(\overline M_S,\mathcal A)
              \le C w^{-1}(d_0+d_1).
\]
Apply \eqref{eq:pa-mean} to both fields in the same hard
torus law. Cauchy--Schwarz and the exponential Markov
inequality prove \eqref{eq:pa-finite} by $V=K^3\le
C_\varepsilon S^\varepsilon$.

\section{Gaussian fluctuations at long wavelengths}
\label{sec:pure-clt}

How does the director fluctuate in a box of side $T$? The
quadratic calculation in Section~\ref{sec:pure-intro} predicts
fluctuations of order $T^{-1/2}$ in each of two directions.
We first study the bounded observation $\mathsf B$, then pass to
the tensor of the rods themselves.

Fix a translation-ergodic stationary Gibbs state with
$\mathbb E\mathsf B(0)=m_\infty(n)=m_{\mathbf a_\infty}(n)$,
as in \eqref{eq:pure-every}. Use a local lift of the line $n$
to the sphere. In this section $J_j$ denotes the tangent
\emph{isometry} at $m_j(n)$, distinct from the row reconstruction.
Define it, including its limiting version, by
\[
 J_j=\ell_j^{-1}D_n m_j:n^\perp\longrightarrow E,\qquad
 \ell_j=|D_n m_j[e]|,\quad |e|=1,\quad e\perp n,\qquad
 j=0,1,\ldots,\infty .
\]
By axial equivariance $\ell_j$ is independent of $e$. The orbit
bounds give uniform positive upper and lower bounds for it.
The sign of $J_j$ changes with the lift, which has no effect
on the covariance.

\begin{theorem}[Fluctuations of the observation]\label{thm:pure-clt}
There is a symmetric matrix $K_n(p)$ on $n^\perp$
depending quadratically on $p\in\mathbb R^3$, with bounds
$c_\delta |p|^2 I\le K_n(p)\le C_\delta |p|^2 I$,
such that at fixed sufficiently small positive diameter the
random linear functionals
\begin{equation}\label{eq:pure-clt-field}
 Z_T(\varphi)=\sqrt T\int_{\mathbb R^3}
        \varphi(x)\cdot\big(\mathsf B(Tx)-m_\infty(n)\big)\,dx
\end{equation}
converge as $T\to\infty$, on every finite set of real $E$-valued
Schwartz tests, to a centered Gaussian field. Its variance is
\begin{equation}\label{eq:pure-clt-cov}
 \int_{\mathbb R^3}\widehat\varphi(p)^*\,
         J_\infty K_n(p)^{-1}J_\infty^*\,
         \widehat\varphi(p)\,\frac{dp}{(2\pi)^3}.
\end{equation}
The second moments converge as well. For the observation of
Proposition~\ref{prop:pure-initial}, with the same fixed choices
of smoothings and angular rank as $\delta$ decreases,
\begin{equation}\label{eq:pure-clt-thin}
    \lim_{\delta\downarrow0}\delta K_n(p)
         =s_0^2\,\mathcal K^{\rm bare}_n(p).
\end{equation}
Here write $H^{\rm bare}_0$ for the integrated homogeneous
symbol of \eqref{eq:pr-rows} in initial length units, using the
untruncated response at axis $n$, $V_n$, in place of $V_n^b$. With $A$ the
common unit-length smoothing and $J_{\rm bare}=\ell_{\rm bare}^{-1}
D_n m_n$ the isometry for the preliminary orbit $m_n=\mathcal B f_n$,
\begin{equation}\label{eq:pure-clt-bare}
 \mathcal K^{\rm bare}_n(p)=
  \frac12 J_{\rm bare}^*
   \left.\frac{d^2}{dt^2}
     \left[I-\widehat A(tp)^2(I-H^{\rm bare}_0(tp))\right]
            \right|_{t=0} J_{\rm bare}.
\end{equation}
Equivalently $J_{\rm bare}=\lim_{\delta\downarrow0}J_\infty$.
\end{theorem}

We use $\widehat f(p)=\int e^{-ip\cdot x}f(x)\,dx$.
The proof first obtains a limit for the filtered field
$\mathsf P_j\mathsf B$. On the exceptional parts of a trial
profile the comparison Gaussian is allowed to lose rows of
its precision. We control the cost in relative entropy and
then use spatially averaged tests insensitive to the constant
mode. The spectral estimate \eqref{eq:pure-sharp} will restore
all other modes, including frequencies arbitrarily close to zero.

\subsection{The limiting symbol}
\label{subsec:pure-clt-symbol}

All symbols here use the length units at their own stage. Fix
the line $n$. Write $H_j(p)=R_n(p)^*R_n(p)$ at stage $j$ and set
\[
 a(p)=\widehat A(p),\quad d_A(p)=1-a(p)^2,\quad
 S_j(p)=I-a(p)^2(I-H_j(p)),\quad
 \mathcal K_j(p)=\frac12 J_j^*
          \left.\frac{d^2}{dt^2}S_j(tp)\right|_{t=0}J_j .
\]
Here $\mathcal K_j(p)$ is a matrix on the director plane.
By \eqref{eq:RGlow} and the second moment of the bump,
\[
 c|p|^2 I\le\mathcal K_j(p)\le C|p|^2 I.
\]
Also $S_j(p)\ge d_A(p) I$, its normal block is uniformly
positive near zero, and its mixed blocks vanish at zero.
Derivatives through order four of $H_j$ in momentum have
bounds $C_*$ by finite propagation and the smooth cutoff
argument of Section~\ref{sec:rg-jets}.

Write $H'_{\rm cl}$ for the exact frozen output of
\eqref{eq:rr-map}, in new coordinates, and set
$S'_{\rm cl}(p)=I-a(p)^2(I-H'_{\rm cl}(p))$.
Then for $p\ne0$,
\begin{equation}\label{eq:pure-clt-recur}
 (S'_{\rm cl}(p))^{-1}-I
       =r\,a(p)^2\big[S_j(p/L)^{-1}-I\big].
\end{equation}
Indeed the old denominator in \eqref{eq:rr-map} is
$S_j(p/L)+r\,a(p)^2(I-S_j(p/L))$. The remaining numerator
in $I-H'_{\rm cl}$ is $r(I-S_j(p/L))$ and all factors
commute.

For any fixed $p\ne0$, expansion of the blocks at zero gives
\[
 \lim_{t\to0} t^2 S_j(tp)^{-1}
                      = J_j\mathcal K_j(p)^{-1}J_j^* .
\]
To check this use the orthogonal splitting at $m_j(n)$ and
isometric coordinates on the tangent part. The normal block is
boundedly invertible, the mixed ones are $O(C_*t^2)$, and the
tangent block equals $t^2\mathcal K_j(p)+O(C_*t^4)$ by evenness.
The Schur complement has the same expansion. In particular the
limit formula has an $O(C_*t^2)$ error for fixed $p$ once
$C_*t^2$ is sufficiently small, with polynomial constants allowed
to increase. It applies in particular to $t=L_j^{-1}$ as
$j\to\infty$. At the exact frozen output the constant tangents
are unchanged. Applying this formula to both sides of
\eqref{eq:pure-clt-recur} at $tp$ and taking $t\to0$ shows that
the new tangent coefficient, in the old isometry, is
$\mathcal K_j(p)/(1-\epsilon_j)$.

Here are the errors between the frozen and actual outputs.
Compact truncation of the frozen row changes its homogeneous
symbol by an arbitrarily small inverse power of $\tau_j$ through
two momentum derivatives, as proved after \eqref{eq:rr-S}
in the reconstruction step. The alternating change
\eqref{eq:rr-dup} has integrated norm $O(C_*d_j^2)$, since the
linear cross term vanishes at constant axis. The final signed
change \eqref{eq:jet-duplicate} has norm $O(C_*d_{j+1})$.
For the last two changes two derivatives cost at most a further
fixed polynomial in $1+h_{j+1}$ since their propagated radii
are bounded by a fixed multiple of $h_{j+1}$. All of these
polynomials are within the one-step $C_*$ convention. Transport
\eqref{eq:rg-transport} conjugates the symbol by an isometry
differing from the identity by $O(|\mathbf a_{j+1}-\mathbf a_j|)$.
The two tangent isometries differ by at most a constant times
the same quantity. Using the bounds on these shifts and
$d_{j+1}\le d_j$ gives
\begin{align}
 \sup_p\|H_{j+1}(p)-H'_{\rm cl}(p)\|&\le C_*d_j,\notag\\
 \left\|\mathcal K_{j+1}(p)
         -(1-\epsilon_j)^{-1}\mathcal K_j(p)\right\|
       &\le C_*d_j |p|^2 .
                    \label{eq:pure-clt-errs}
\end{align}
The same estimates at stage zero compare to
\eqref{eq:pure-clt-bare}, omitting the scale change and using
the exponential moment bound on the row error in
\eqref{eq:pr-compact}.

Let
\[
 \Phi_j=\prod_{i<j}(1-\epsilon_i),\qquad
 \tau_j=\delta^{-1}s_0^2 s_j\Phi_j,\qquad
 \Phi_\infty=\lim_j\Phi_j>0.
\]
By \eqref{eq:pure-clt-errs}, $\Phi_j\mathcal K_j$ converges
in coefficient norm. Put
\begin{equation}\label{eq:pure-clt-def}
 \mathcal K_\infty=\lim_j\mathcal K_j,\qquad
 K_n(p)=\delta^{-1}s_0^2\Phi_\infty\mathcal K_\infty(p).
\end{equation}
The limits are for an initial choice of the entire scale sequence.
The positive bounds on $\mathcal K_j$ pass to the limit.
Since $\sum_j C_*d_j\to0$ as $\delta\downarrow0$, this proves
\eqref{eq:pure-clt-thin}. The summable coefficient changes also
give the asserted convergence of $J_\infty$ to $J_{\rm bare}$
as $\delta$ decreases. Equations \eqref{eq:pure-clt-recur} and
\eqref{eq:pure-clt-errs} give, at every fixed $p\ne0$,
\begin{equation}\label{eq:pure-clt-inv}
  S_j(p)^{-1}-I\ \longrightarrow\
        a(p)^2 J_\infty\mathcal K_\infty(p)^{-1} J_\infty^* .
\end{equation}
Indeed put $t=1/L$ in the Schur estimate on the preceding
scale, use $rL^2=1-\epsilon_j$ in the step starting at $j$,
and use the common lower bound $d_A(p)I$ in comparing the
two output inverses.

These convergence estimates have a uniform version. Start with
a fixed sequence and allow a change in all ratios after an
initial segment of length $k$. Keep the compact rules and
choices common through that segment. The per-step estimates
above are uniform in every subsequent allowed ratio. The sum
of the bounds for increments of $\Phi_j\mathcal K_j$, $\Phi_j$
and $J_j$ after this segment tends to zero as $k\to\infty$
uniformly over such changes. Thus \eqref{eq:pure-clt-inv}
holds with the original limits along stages tending to infinity
on runs sharing initial segments of lengths tending to infinity.
Only finitely many ratios are needed for every fixed construction
through any prescribed stage. One may retain one extra common
ratio for estimates using the following ratio. The same
conventions apply to $m_j(n)$. In fact for every run the
ergodic state under consideration has the same limiting
$m_\infty(n)$, since \eqref{eq:pure-every} always gives its actual
observation mean and the quadrupole projection determines the axis.

\subsection{The normalization at an arbitrary scale}
\label{subsec:pure-clt-norm}

Fix the stage $j$, abbreviating $\tau=\tau_j$ and $m=m_j(n)$,
and write $V$ for the torus volume in current coordinates.
Let $Z_{\rm phys}$ be the unmodified grand partition function.
All volume limits below are first at fixed stage on sufficiently
large commensurate tori. The notation $o_j(1)$ denotes an
error vanishing as $j\to\infty$, uniform also for the runs of the
preceding paragraph. In fact the following stronger estimate is
useful. Uniformly in $n$ put
\[
  a_j^{\rm G}(n)=-\frac12\int\log\det S_j(p)\,\frac{dp}{(2\pi)^3}.
\]
Then, with $p(0)$ the physical pressure,
\begin{equation}\label{eq:pure-clt-pressure}
 \lim_{V\to\infty} V^{-1}\log Z_{\rm phys}
    =p(0)s_j^3=c_j+a_j^{\rm G}(n)+O(\tau_j^{-0.009}).
\end{equation}
For the fluctuation theorem we only need a lower bound with
a vanishing error. The stated power will also give estimates
at the first scale as the diameter decreases.

First $0\le p(0)s_j^3-c_j\le C$. The lower bound follows at
the constant input. For the upper bound use
\eqref{eq:pure-sharp-upper} in the Gaussian comparison of
Section~\ref{sec:pure-allstates} with $\xi=1/\tau_j$. The
extra exponential on the left of that comparison is at least
one, and the logarithmic determinant divided by volume is
uniformly bounded. Also $|a_j^{\rm G}|\le C$, since $S_j\ge
d_A I$, its difference from the identity is $O(a^2)$, and
$a(p)^2/d_A(p)$ is integrable in dimension three.

Write $r=r_j$, $L=L_j$ and
\[
       M_j(p)=S_j(p)+r a(Lp)^2(I-S_j(p)).
\]
We claim
\begin{equation}\label{eq:pr-press-inc}
 \frac{c_{j+1}}{L^3}
     =c_j-\frac12\int\log\det M_j(p)\,\frac{dp}{(2\pi)^3}
                         +O(C_*\eta_j).
\end{equation}
In the preliminary calculation of $F_{j+1}(m)$ the new
positive rows vanish. The regular remainder costs at most
$C_*\eta_{j+1}$ per new unit volume by \eqref{eq:rr-total}
and the thermal bounds. Normalizing at the new stationary
orbit has that cost as well by Section~\ref{sec:rg-jets}.
The Gaussian Jacobian in \eqref{eq:rr-det}--\eqref{eq:rr-trace}
is therefore the only contribution of larger order to the
pressure increment. At the frozen axis the precision on the
white space is $I-T^*(I-H_j)T$. The determinant on the
tensor space is $\det M_j$ by equality of the nonzero spectra
in the two orders of the product. Replacing the physical Hessian
in the common trace density by this frozen coefficient costs
$O(C_*r^{-1}d_j)$ per old volume, by the comparison following
\eqref{eq:rr-trace}. This is $O(C_*\eta_j)$ for the chosen
$\kappa$. The finite-volume sum converges to the integral since
$r>0$ is fixed at this step and the integrand is continuous and
rapidly decaying. This proves \eqref{eq:pr-press-inc}.

The identity behind \eqref{eq:pure-clt-recur} gives exactly
\[
              S_j(p)=M_j(p) S'_{\rm cl}(Lp).
\]
After changing variables in the integral of the second logarithm
of the determinant, replace $S'_{\rm cl}$ by $S_{j+1}$.
By \eqref{eq:pure-clt-errs}, both symbols dominate $d_A I$
and their difference has norm at most $C_* d_j a^2$.
The integrated absolute error is at most
$C_*d_j\int a^2/d_A$ by integrating along the matrix segment.
Consequently the discrepancy
$D_j=p(0)s_j^3-c_j-a_j^{\rm G}(n)$ satisfies
\[
             D_j=L_j^{-3} D_{j+1}+O(C_*\eta_j).
\]
The uniform bound on $D_j$, together with
$C_*\eta_j\le C\tau_j^{-0.009}$ and $L_j\ge2$, gives
\eqref{eq:pure-clt-pressure} by iteration. Keeping the second
determinant in this calculation avoids an error of order $r_j$
at small scale exponents.

\subsection{Comparison of the physical fluctuations with Gaussians}
\label{subsec:pure-clt-entropy}

On the torus draw rods with the unmodified law and set
\[
 w=\sqrt\tau(\mathsf P_j\mathsf B-m)+\xi,\qquad
 X=m+Aw/\sqrt\tau ,
\]
in current units, with an independent standard $E$-valued
white field $\xi$. The law of $w$ relative to the centered
white law $\gamma$ has density
\begin{equation}\label{eq:pure-clt-density}
 Z_{\rm phys}^{-1}\exp\{F_j(X)+\|Aw\|^2/2\}.
\end{equation}
Indeed expand the conditional Gaussian shift density at fixed
rods. The terms linear in $\mathsf P_j\mathsf B$ use
$(w,\mathsf P_j\mathsf B)=(Aw,\mathsf P_{j-1}\mathsf B)$.
The constant and linear terms from $\tau\|X\|^2/2$ cancel
those from shifting by $m$. This identity is justified by the
same finite-mode argument as in \eqref{eq:pure-every}.

For the state being studied, use the embedded cube with vacant
outer collar of that proof. Its rod law relative to the
unmodified torus law has density bounded by
$\exp(C_{j,\delta}V^{2/3})$. Take the same conditional Gaussian
and denote the resulting $w$-law by $\mathbb P$. Its density
relative to $\gamma$ is bounded above by
\eqref{eq:pure-clt-density} times this factor. We have
\begin{equation}\label{eq:pure-clt-second}
 \limsup_{V\to\infty}\frac1V\mathbb E_{\mathbb P}
                                   \|Aw\|^2\le C_\delta
\end{equation}
uniformly for large $j$, by \eqref{eq:pure-sharpvar}, Jensen
for $A$ and the trace per volume of $A^2$. The collar does
not affect the bound since all ranges are fixed in the volume
limit. The estimate \eqref{eq:pure-sharpvar} is uniform over
the chosen ratios here. Its proof uses the same fixed physical
spectral measure, the last unit bump and the uniform upper
bound on the coefficient tail.

Mark each superblock that has an ordinary block for which the
regularity test about the particular constant $m$ fails.
For example one may require on the entire test patch the
stronger bound $\|X-m\|_{L^2}\le\rho/2$.
Let $D=D(w)$ be the resulting union, $|D|$ its ordinary
block count and $v(D)$ its volume in current units.
A test patch has only polynomial overlap and the superblock
volume is polynomial in $1+h_j$. Hence \eqref{eq:pure-clt-second}
gives
\begin{equation}\label{eq:pure-clt-sparse}
 \limsup_{V\to\infty} V^{-1}\mathbb E_{\mathbb P}v(D)
       \le C_*/(\tau\rho^2)=C_*\tau^{-0.04},
\end{equation}
allowing dependence on the fixed diameter. The Shannon entropy
of $D$ divided by $V$ is $o_j(1)$ in the volume limit. Indeed
use subadditivity of entropy over ordinary blocks and concavity
of binary entropy at their mean marked fraction.

On each unmarked block freeze the positive row at axis $n$ and
replace the subtracted center by $m$. The error in the exponent
there is $O(C_*\eta)$, by the estimate in (M1) with prescribed
constant center. In detail the change of the operator on
$X-m$ has local norm $O(C_*(d+\rho)\rho)$ by the same
axis evaluation estimate on a chart of radius $O(C_*\rho)$,
and the changed center costs $O(C_*\rho^2)$ by tangent
annihilation. Multiply the output error by the two output
norms in the difference of squares, each $O(C_*\rho)$,
and by $\tau$. The regular residual costs at most $\eta$
per block. Using absolute bounds on the marked terms as in
\eqref{eq:stat-marked-upper} gives
\begin{equation}\label{eq:pure-clt-cost}
 F_j(X)\le c_j V+C_*\eta V+C\tau^{0.003}|D|
                   -\tfrac12\|\mathbf1_{D^c} R_n A w\|^2 .
\end{equation}

Set $\nu=\tau^{-0.005}$. On the white Hilbert space define
the positive precision
\begin{equation}\label{eq:pure-clt-prec}
 M_D=I-A^2+A R_n^*\mathbf1_{D^c} R_n A+\nu A^2,\qquad
 C_D=M_D^{-1}.
\end{equation}
Its lower bound is $I-A^2+\nu A^2\ge\nu I$.
The centered Gaussian $\Gamma_D$ of covariance $C_D$ has
density relative to $\gamma$ equal to
\[
 (\det M_D)^{1/2}
            \exp\{-\tfrac12(w,(M_D-I)w)\}.
\]
Only trace-class differences occur. This follows by
diagonalization, using $A$ Hilbert--Schmidt in finite volume
and strict positivity of the precision.
The trace norm of $M_\varnothing-M_D$ is at most $C v(D)$.
Indeed it is $\|\mathbf1_D R_n A\|_{\rm HS}^2$, and the
trace of this translated square per unit spatial volume
is bounded by
\[
 V^{-1}\sum_p |a(p)|^2\operatorname{Tr} H_j(p)\le C
\]
by the uniform symbol bound and smoothing. Therefore
\begin{align}
 0&\le\log\det M_\varnothing-\log\det M_D
                              \le C\nu^{-1}v(D),\notag\\
 0&\le C_D-C_\varnothing,\qquad
 \|C_D-C_\varnothing\|_{\rm tr}\le C\nu^{-2}v(D).
                          \label{eq:pure-clt-hole}
\end{align}
Use the derivative of the log determinant along the segment
and the inverse difference identity. Also
\begin{equation}\label{eq:pure-clt-det}
 \lim_{V\to\infty} V^{-1}\log\det M_\varnothing
    =\int\log\det S_j(p)\,\frac{dp}{(2\pi)^3}+O(\nu)
\end{equation}
by first taking Fourier sums for $S_j(p)+\nu a(p)^2I$,
then using the integrable bound $C\nu a(p)^2/d_A(p)$
on the difference of logarithms.

Let $\mathbb Q$ be the joint law obtained by drawing $D$
with its actual $\mathbb P$-marginal and then drawing a new
white-space field with law $\Gamma_D$. Write
$\widetilde{\mathbb P}$ for the actual joint law of $(D(w),w)$.
Then
\begin{equation}\label{eq:pure-clt-entropy}
 \limsup_{V\to\infty} V^{-1}
       D(\widetilde{\mathbb P}\mid\mathbb Q)=o_j(1).
\end{equation}
In fact the log density of $\widetilde{\mathbb P}$ relative
to this comparison law on its support is bounded by
\begin{align*}
 &-\log \mathbb P\{D(w)=D\}
   +C_{j,\delta}V^{2/3}+c_jV-\log Z_{\rm phys}
                    -\tfrac12\log\det M_D\\
 &\hspace{20mm} +C_*\eta V+C\tau^{0.003}|D|
                  +\tfrac\nu2\|Aw\|^2 .
\end{align*}
This follows by inserting \eqref{eq:pure-clt-cost} in the
density bound, with all unsuppressed quadratic terms canceling.
Take expectations and divide by $V$. The first term gives
the pattern entropy, and the next four are controlled by
\eqref{eq:pure-clt-pressure}, \eqref{eq:pure-clt-hole}
and \eqref{eq:pure-clt-det}. All remaining errors vanish by
\eqref{eq:pure-clt-second} and \eqref{eq:pure-clt-sparse}.
In particular both $\nu^{-2} C_*\tau^{-0.04}$ and
$\tau^{0.003} C_*\tau^{-0.04}$ tend to zero.

\subsection{Translated tests and second moments}
\label{subsec:pure-clt-tests}

We use one consequence of Talagrand's Gaussian transport
inequality \cite{Tal}. Let $F$ be a smoothing operator on the
torus with $b_F=\sup_D\|FC_DF^*\|<\infty$ and $FC_DF^*$ of
finite trace. Conditional on $D$, one can couple the actual
$Fw$ to a field $G_D$ of law $F_\#\Gamma_D$ so that
\begin{equation}\label{eq:pure-clt-transport}
 \mathbb E\|Fw-G_D\|_2^2
 \le 2b_F D(\widetilde{\mathbb P}\mid\mathbb Q).
\end{equation}
Indeed, in finitely many output coordinates the transport
inequality for a standard Gaussian, followed by multiplication
by the covariance square root, gives the bound with the
conditional relative entropy. Projection decreases relative
entropy by Jensen's inequality. Pass to the Hilbert space by
increasing finite-rank orthogonal projections. The projected
marginals converge weakly, hence the couplings are tight, and
the squared distance is lower semicontinuous. Averaging over
the common marginal of $D$ gives \eqref{eq:pure-clt-transport}.

Take a smooth compactly supported real $E$-valued test
$\varphi$ with $\int\varphi=0$. Periodize it and set
\[
 (Fw)(x)=(w,\varphi(\cdot-x)),\qquad B_f(w)=\int f((Fw)(x))\,dx.
\]
Since $|\widehat\varphi(p)|^2\le C_{\varphi,N}d_A(p)(1+|p|)^{-N}$
and $M_D\ge I-A^2+\nu A^2$, we have $b_F\le C_\varphi$ and
$\operatorname{Tr}(FC_DF^*)\le C_\varphi V$ uniformly in $\nu$.
By \eqref{eq:pure-clt-hole}, $G_D$ itself can be coupled to
$G_\varnothing$ by adding to the latter an independent Gaussian
of covariance $F(C_D-C_\varnothing)F^*$. The mean squared cost
given $D$ is at most $C_\varphi\nu^{-2}v(D)$. Combining the
two couplings by conditioning on $(D,G_D)$ gives
\[
 \limsup_{V\to\infty}V^{-1}\mathbb E
        \|Fw-G_\varnothing\|_2^2=o_j(1)
\]
by \eqref{eq:pure-clt-entropy} and \eqref{eq:pure-clt-sparse}.
Thus for $f(t)=\cos t,\sin t,t^2$ the expectations of
$V^{-1}B_f$ under $\mathbb P$ and $\Gamma_\varnothing$ differ
by $o_j(1)$ in the volume limit. For the square, apply
Cauchy--Schwarz to the product of the difference and the sum.

For each fixed $j$ the limit of $V^{-1}\mathbb E_{\mathbb P}B_f$
is the expectation of $f((w,\varphi))$ for
\[
 w(x)=\sqrt{\tau_j}\big((\mathsf P_j\mathsf B)(s_j x)-m_j(n)\big)
                                                     +\xi(x)
\]
in the infinite stationary state with independent white noise.
This uses stationarity away from the outer collar and bounded
second moments at fixed $j$ in the collar.
The $\Gamma_\varnothing$ limit uses the covariance multiplier
$(S_j+\nu a^2 I)^{-1}$. Thus by \eqref{eq:pure-clt-inv} its
variance tends as $j\to\infty$ to
\[
 \int \widehat\varphi(p)^*
   \left[I+a(p)^2J_\infty\mathcal K_\infty(p)^{-1}J_\infty^*\right]
      \widehat\varphi(p)\,\frac{dp}{(2\pi)^3}.
\]
Use the majorant $|\widehat\varphi(p)|^2/d_A(p)$ for dominated
convergence. Removing the independent white field divides
the characteristic function by $e^{-\|\varphi\|_2^2/2}$ and
subtracts $\|\varphi\|_2^2$ from the second moment.

We have proved convergence in law and in second moments for
the field
\begin{equation}\label{eq:pure-clt-filter}
 W_j(x)=\sqrt{\tau_j}\big((\mathsf P_j\mathsf B)(s_j x)
                                               -m_\infty(n)\big)
\end{equation}
tested against zero-integral compact smooth functions. Its
limit has Gaussian covariance symbol
$a(p)^2 J_\infty\mathcal K_\infty(p)^{-1}J_\infty^*$.
Here the replacement of $m_j$ by $m_\infty$ does not affect
these tests and would cost $o_j(1)$ at the indicated scaling
by the shift bound in the proof of \eqref{eq:pure-sharpvar}.
All characteristic function arguments apply to arbitrary real
multiples and linear combinations of the tests. All convergence
statements apply as well to the runs sharing increasingly long
initial segments described after \eqref{eq:pure-clt-inv}.

We extend this assertion to all Schwartz tests. The bounds
\eqref{eq:pure-sharp} and finiteness of the total spectral mass
give, with $C_\delta$ allowed to depend on the fixed diameter,
\[
 \sigma_{\mathsf B}\{0<|p|\le q\}\le C_\delta q
                  \qquad(q>0).
\]
In particular
\begin{equation}\label{eq:pure-clt-spectral}
 \mathbb E|Z_T(\varphi)|^2
   \le C_\delta
       \sup_p (1+|p|)^4|\widehat\varphi(p)|^2 .
\end{equation}
Use the centered spectral measure, with no atom at zero, on
the ball of radius $1/T$ and dyadic annuli beyond it.
The same estimate holds for the tests of $W_j$, since
$\tau_j/s_j$ is bounded at fixed diameter and
$|\widehat{\mathsf P_j}|\le1$. For
$\varphi_b(x)=b^{-3}\varphi(x/b)$, $b\ge1$, the right side
using the original $\varphi$ can be divided by $b$, by using
the ball of radius $1/(bT)$ instead. The limiting Gaussian
covariance satisfies the same bounds by the comparison to
$C|p|^{-2}$. For a compact smooth $\varphi$ subtract
$\varphi_b$ to obtain a zero-integral test and take $b\to\infty$.
Spatial cutoff then proves the result on the whole Schwartz
class by approximation. The estimate also permits replacing
a fixed test by any sequence converging to it in that class.

\subsection{Removal of the spatial filters}

Take first a real test with smooth Fourier transform supported
in $|p|\le R$, $R>0$. We use the freedom of the auxiliary ratios,
while retaining increasingly long initial segments of the run
defining \eqref{eq:pure-clt-def}. For any fixed such segment,
the proof of \eqref{eq:pure-sharp} using attainable dyadic
lengths applies again with the final scale of the segment as
starting point. In particular every sufficiently large dyadic
multiple of $s_0$ can be reached by an allowed continuation.

Take $c>0$ so small that $a(p)\ge1/2$ on $|p|\le 2c$.
For every sufficiently large dilation $T$ choose one of the
attainable lengths $s_j$ with
\[
              \frac{c}{2R}\le\frac{s_j}{T}\le\frac{c}{R}.
\]
This interval contains a dyadic multiple of $s_0$. By increasing
the thresholds for $T$ successively for longer fixed initial
segments, their common lengths can be chosen tending to infinity.
Pass to a subsequence on which $b_j'=T/s_j\to b>0$, using
$b_j'$ only for this ratio in this paragraph. In current
coordinates put
\[
 p_j(\xi)=\prod_{i=0}^j a\big((s_i/s_j)\xi\big),\qquad
 \widehat\psi_j(\xi)=
     \widehat\varphi(b_j'\xi)/p_j(\xi),\qquad |\xi|\le 2c ,
\]
extending by zero outside this ball. This is well defined
for all large $j$. In fact $p_j\to a$ with every fixed
derivative on the ball. The product excluding its last factor
is the transform of a probability with support of radius
$O(s_{j-1}/s_j)$, tending to zero. Thus the tests converge in
the Schwartz space to $\psi$ with transform
$\widehat\varphi(b\xi)/a(\xi)$ on the same ball and zero
outside. In particular the division here causes no problem
at remote zeros of a smoothing multiplier.

The exact test identity is
\[
 Z_T(\varphi)=\sqrt{T/\tau_j}\int\psi_j(x)\cdot W_j(x)\,dx .
\]
It follows by moving the symmetric convolution to the test,
then scaling spatial coordinates. Using \eqref{eq:pure-clt-filter}
and $T/\tau_j\to b\delta/(s_0^2\Phi_\infty)$, the limiting
variance on this subsequence is
\[
 \frac{b\delta}{s_0^2\Phi_\infty}
  \int \widehat\varphi(b\xi)^*J_\infty
          \mathcal K_\infty(\xi)^{-1}J_\infty^*
           \widehat\varphi(b\xi)\,\frac{d\xi}{(2\pi)^3}.
\]
Changing variables $p=b\xi$ and using quadratic homogeneity
gives exactly \eqref{eq:pure-clt-cov}, independently of $b$.
The same argument gives the corresponding Gaussian law.
Every sequence of dilations tending to infinity admits this
subsequence argument. The limit therefore holds without a
restriction on the dilations. Finally approximate by compact
Fourier cutoffs using \eqref{eq:pure-clt-spectral} and the
corresponding bound for \eqref{eq:pure-clt-cov}. Apply the
result to all real linear combinations and polarize second
moments. This proves Theorem~\ref{thm:pure-clt}.

\subsection{A common angular Gaussian field for local observables}
\label{subsec:pw-transfer}

Use the full tensor space $E_N$ in
Section~\ref{sec:pure-delete}, with $N\ge2$. This choice
is available throughout the proof. In particular its second
and fourth degree coordinates may be varied independently.
Let $\mu$ be a stationary ergodic Gibbs state and $n$ the
axis of its observed mean. Write $m_\infty(n)$ for that mean
and use the positive number $\ell_\infty$ for which
$D_n m_\infty/\ell_\infty$ is the tangent isometry $J_\infty$.
Use $K_n(p)$ in the normalization of Theorem~\ref{thm:pure-clt}.
Write $\Theta$ for the centered Gaussian field on tests
with values in $n^\perp$ with covariance symbol
\begin{equation}\label{eq:pw-theta}
             \big[\ell_\infty^2 K_n(p)\big]^{-1}.
\end{equation}
Thus $\Theta$ measures infinitesimal rotations in angular
units. A representative of $n$ fixes the sign convention for
angular vectors.

\begin{corollary}\label{cor:pw-transfer}
At fixed diameter take any finite collection of bounded local
equivariant fields $G$ as in \eqref{eq:pure-probe}, allowing
arbitrary finite bounds and finite ranges. Each mean
$\mathbb E_\mu G(0)$ has the form $m_G(n)$ with $m_G$ a
smooth equivariant orbit map. The rescaled fields
\[
     \sqrt T\,[G(Tx)-m_G(n)]
\]
converge jointly on Schwartz tests as $T\to\infty$
to $D_n m_G\,\Theta(x)$ with the \emph{same} $\Theta$ for
every field. In particular a scalar invariant local observable
has zero limit at this normalization. The statement is for
convergence in law and second moments.
\end{corollary}

\begin{proof}
First take a test $H$ with $\mathfrak q H=0$, where $\mathfrak q$
is the traceless projection of the degree-two component. Fix
a nonzero $t$ permitted in \eqref{eq:pure-probe}, rescaling $H$
if needed. The observed means $m_{\infty,t}$ and $m_\infty$
in the same physical state lie on their respective limiting
orbits by \eqref{eq:pure-every}. Their $\mathfrak q$ projections
coincide, so the axes agree. At the chosen axis
\[
       \mathbb E_\mu H(0)=m_H(n)
          =\big(m_{\infty,t}(n)-m_\infty(n)\big)/t .
\]
This defines a smooth equivariant map on all lines. Since the
projections agree at one axis and the orbit maps are equivariant,
they agree as maps on all lines. Use the common linear readout
\[
      D:E_N\longrightarrow n^\perp,\qquad
      Dv=\frac{1}{q(\mathbf a_\infty)}
                  (I-nn^{\mathsf T})(\mathfrak q v)n .
\]
Then $D D_n m_\infty=D D_n m_{\infty,t}=I$ on $n^\perp$,
by differentiating $Q(n)$. Also $D\mathsf B_t=D\mathsf B$
pointwise on the same configuration, where $\mathsf B=\mathsf B_0$.

For a stationary field $Z$ write
$Z^{[T]}(x)=\sqrt T\,[Z(Tx)-\mathbb E_\mu Z(0)]$.
Theorem~\ref{thm:pure-clt} gives
\[
 D\mathsf B^{[T]}\ \Longrightarrow\ \Theta,\qquad
 (I-D_n m_\infty D)\mathsf B^{[T]}\longrightarrow0
                        \quad\text{in mean square on tests}.
\]
Indeed $D J_\infty=I/\ell_\infty$ and the second map kills
the whole range of $J_\infty$. Apply the same theorem to
$\mathsf B_t$ to obtain
$(I-D_n m_{\infty,t}D)\mathsf B_t^{[T]}\to0$ in mean square.
Only the tangent range of this second limit is needed. Subtract
the two vanishing terms on the common physical probability
space and divide by $t$ to get
\[
       (P H)^{[T]}- D_n m_H\, D\mathsf B^{[T]}
             \longrightarrow0\quad\text{in mean square on tests}.
\]
Here $P$ is the fixed physical smoothing. Removing it costs
at most
\[
  T^{-1/2}\,\|H\|_\infty\,\|\nabla\phi\|_1
                         \int |z| P(z)\,dz
\]
on a test $\phi$, by moving the convolution onto the test.

For general $G$ subtract the degree-two inclusion of
$\mathfrak qG$, leaving a field in the kernel of $\mathfrak q$.
Encode the subtracted part instead in the degree-four component
by sending a traceless symmetric $v$ to
$\operatorname{Sym}(v\otimes I)$, with zero in all other
components. This is an equivariant injection, since its
quartic polynomial is $(x^{\mathsf T}v x)|x|^2$.
Apply the preceding argument to both fields, undo the fixed
injection and add. Each centered rescaled test differs from
a linear test on $D\mathsf B^{[T]}$ by a term tending to zero
in $L^2$. This also proves joint convergence, including mixed
second moments, for all the stated fields.
\end{proof}

\subsection{Fluctuations of the actual quadrupole measure}
\label{subsec:pw-particle}

In the regime of Theorem~\ref{thm:pure}, for a real traceless
symmetric matrix-valued Schwartz test $\phi$ define
\[
 \mathcal Y_T(\phi)=\sqrt T\left[
  \frac{\delta}{T^3}\sum_{(x,u)\in\eta}\phi(x/T):Q(u)
        -a_{\lambda,\delta}\int\phi(y):Q(n)\,dy\right],
 \qquad J_{\rm q}h=a_{\lambda,\delta}
            (nh^{\mathsf T}+hn^{\mathsf T}).
\]
Then in the ergodic state $\mu_n$, at fixed positive diameter,
these variables converge jointly
on any finite family of tests in law and second moments to
centered Gaussian variables. The limiting variance is
\begin{equation}\label{eq:pw-particle}
 \int_{\mathbb R^3}\!
 \left\langle J_{\rm q}^*\widehat\phi(p),
        [\ell_\infty^2 K_n(p)]^{-1}
                    J_{\rm q}^*\widehat\phi(p)\right\rangle
                            \frac{dp}{(2\pi)^3}.
\end{equation}
The bracket uses the Hermitian extension.

In fact take $G(x)=\delta\sum_{(y,u)\in\eta}\psi(x-y)Q(u)$
in the second degree, with $\psi$ a fixed smooth compactly
supported radial probability density. At fixed diameter this
is bounded by packing, with a bound allowed to depend on
$\delta$. Its mean is the scaled quadrupole per unit volume
by stationarity. Corollary~\ref{cor:pw-transfer} shows directly
that this mean is a single equivariant orbit, necessarily
$a_{\lambda,\delta}Q(n)$, and \eqref{eq:pure-delete-physical}
gives positivity and the stated thin-rod limit of the coefficient.
Its angular derivative is $J_{\rm q}$. Finally, removing
$\psi$ from the rescaled pairing costs $O_{\delta,\phi}(T^{-1/2})$
uniformly on hard configurations. Indeed the error per pose
in the unscaled test is at most
$C_{\phi,\psi}T^{-1}(1+|y|/T)^{-5}$ for $T\ge1$, and the
sum of the decay factors is at most $C_\delta T^3$ by the
unit-cube packing bound. This proves \eqref{eq:pw-particle}
for the unmodified physical point measure.

\subsection{Measuring the director in a large cube}
\label{subsec:pr-window}

The following gives a criterion for order in terms of rods
centered in an ordinary cube, without any smoothing of the
data at its faces. The cube is cut from an infinite-volume state.
Write $D=[-1/2,1/2)^3$ and put
\[
   T_R=\frac{\delta}{R^3}M(RD),\qquad
   \widehat n_R=\text{a top eigenline of }T_R .
\]
As usual the choice at ties is measurable. Let $Z_D$ be a
centered Gaussian vector on $n^\perp$ with covariance
\[
       \int |\widehat{\mathbf 1}_D(p)|^2
                     [\ell_\infty^2 K_n(p)]^{-1}\frac{dp}{(2\pi)^3}.
\]
This is finite and positive definite. At zero use integrability
of $|p|^{-2}$ in three dimensions, and at infinity use Parseval.

\begin{corollary}\label{cor:pr-window}
In the ergodic state $\mu_n$ of Theorem~\ref{thm:pure-class},
at fixed positive diameter, jointly in law and second moments,
\begin{align*}
 \sqrt R\,(T_R-a_{\lambda,\delta}Q(n))&\ \longrightarrow\ J_{\rm q} Z_D ,\\
 \sqrt R\,(\widehat n_R-n)&\ \longrightarrow\ Z_D ,
\end{align*}
where representatives in the second line are chosen to have
nonnegative scalar product with a fixed representative of $n$.
For the rotation-invariant mixture
$\mu_{\rm sym}=\int\mu_n\,d\sigma(n)$ the mean of $T_R$ is zero and
\[
       \lim_{R\to\infty}\mathbb E_{\mu_{\rm sym}}|T_R|^2
           =\tfrac23 a_{\lambda,\delta}^2>0 .
\]
The last limit already follows from the mean ergodic theorem
and the means of the phases.
\end{corollary}

\begin{proof}
Use the stationary smoothed physical tensor field $G$
in the proof of \eqref{eq:pw-particle} and let $\nu$ be
the trace of its centered spectral measure. Testing its
second-moment convergence against a scalar Schwartz function
whose Fourier transform is bounded below by one on the unit
ball, in each tensor coordinate, gives
\[
       R\,\nu(\{|p|\le1/R\})\le C_\delta
\]
for all large $R$. Indeed the squared test multiplier in that
variance is $R|\widehat\phi(Rp)|^2$. By finiteness of $\nu$
we may use the bound for all $R>0$ with a changed constant.
Use a smooth nonnegative compactly supported mollifier of
unit integral at width $s$ to approximate $\mathbf1_D$.
The difference of test multipliers before squaring, in the
rescaled momentum $q=Rp$ and apart from $\sqrt R$, is
bounded by
\[
              C(1+|q|)^{-1}\min(1,s|q|),
\]
by the product formula for the cube transform, using its
largest coordinate. The variance of the difference is at most
$C_\delta s$ for $0<s<1$. Indeed on $|q|\le1/s$ the squared
bound is $Cs^2$ and the rescaled mass is $O_\delta(1/s)$.
On the annuli $2^j/s<|q|\le 2^{j+1}/s$ use the squared bound
$Cs^2 2^{-2j}$ and mass $O_\delta(2^j/s)$. The Fourier variance
formula for these tests follows by Fubini from the covariance
formula since the functions are integrable. The limiting
Gaussian obeys the same approximation by its displayed
symbol. Taking first $R\to\infty$ and then $s\downarrow0$
proves the tensor claim with physical smoothing retained.
Removing it affects only rods in a fixed-width collar of
the six faces. By packing there are $O_\delta(R^2)$ such
rods, so the error on the fluctuation scale is
$O_\delta(R^{-1/2})$.

For the axis, the first variation at $a_{\lambda,\delta}Q(n)$
is $v\mapsto (I-nn^{\mathsf T})vn/a_{\lambda,\delta}$.
It is a left inverse of $J_{\rm q}$. The error divided by
$|T_R-a_{\lambda,\delta}Q(n)|$ tends to zero in probability
and is bounded globally by the eigenvalue gap at the center,
with a larger constant outside a fixed neighborhood. The
squared norms in the first line of the corollary are uniformly
integrable as $R\to\infty$ by convergence in law and of
second moments. This gives the second line with the same
Gaussian vector. For the mixture use $|Q(n)|^2=2/3$ and
the uniform bound at fixed diameter from packing.
\end{proof}

\subsection{Identification of the director elastic constants}
\label{subsec:pure-frank}

The normalization of the two tangent coordinates matters in
comparing the limiting precision to the Onsager functional.
For the physical calculation of the elastic constants of
rod nematics see \cite{Straley,Odijk}.
Use the notation of Theorem~\ref{thm:pure-clt}, with $J_\infty$
an isometry from $n^\perp$ and
$D_n m_\infty=\ell_\infty J_\infty$. The precision symbol for
a director displacement $b\in n^\perp$, measured in radians, is
$\ell_\infty^2 K_n(p)$. The following is a statement about
this quadratic fluctuation symbol.

\begin{proposition}\label{prop:pure-frank}
In the limit of \eqref{eq:pure-clt-thin}, uniformly for unit
$p$ and unit $b\perp n$,
\begin{align}
 \lim_{\delta\downarrow0}\delta\ell_\infty^2
                 \langle b,K_n(p)b\rangle
   &=\frac1{12}\int (p\cdot u)^2
             \frac{(D_b f_n(u))^2}{f_n(u)}\,d\sigma(u)
                  \label{eq:pf-thin}\\
   &=k_1(p\cdot b)^2+k_2\big(n\cdot(p\times b)\big)^2
                       +k_3(p\cdot n)^2|b|^2 .\notag
\end{align}
These are the splay, twist and bend terms of the linearized
Oseen--Frank energy \cite{Frank}, in the convention with prefactor $1/2$
in the energy. For $f_n(u)=F(u\cdot n)$ the coefficients are
\begin{align}
    k_1&=3k_2,\qquad
    k_2=\frac1{96}\int_0^1(1-z^2)^2\frac{F'(z)^2}{F(z)}\,dz ,
      \notag\\
    k_3&=\frac1{24}\int_0^1 z^2(1-z^2)
                                \frac{F'(z)^2}{F(z)}\,dz .
            \label{eq:pf-coeff}
\end{align}
All three are positive. In particular the right side of
\eqref{eq:pf-thin} is independent of the feature truncation,
deletion threshold and smoothings used to prove the estimates.
The equality $k_1=3k_2$ refers to the thin-rod limit.
\end{proposition}

\begin{proof}
Use a physical wave vector $k$, corresponding to $\xi=s_0 k$
in initial length units. Write $A=P=Q$ and let
$\widehat A_{\rm ph}(k)$ denote the multiplier in physical units.
Put
\[
 \mathcal U(k)=\widehat P_0(k)\widehat A_{\rm ph}(k)
                       \mathcal B S_k,\qquad
 \mathcal H(k)=M_{1/f_n}+S_k B S_k,\qquad
 \mathcal W(k)=\mathcal H(k)+
              \widehat A_{\rm ph}(k)^2\mathcal U(k)^*\mathcal U(k).
\]
Here $B(u,v)=2|u\times v|$, $S_k$ is the segment multiplier and
$\mathcal B h=\int b_N h\,d\sigma$. By the reference bound
$\mathcal W(k)$ has a uniformly bounded inverse. At a homogeneous
source $m_n=\mathcal B f_n$ the linearized deterministic
response in \eqref{eq:pr-Z} is
$\mathcal W(k)^{-1}\mathcal U(k)^*$. The untruncated row
Hessian in initial coordinates therefore equals
\[
 H_0^{\rm bare}(s_0 k)=
           I-\mathcal U(k)\mathcal W(k)^{-1}\mathcal U(k)^* .
\]
Indeed in \eqref{eq:pr-action} the cutoff is inactive near
the constant and the first two terms of the integrated
field cost before subtracting the optimized pressure sum to
$\|X\|^2/2$. Differentiating the optimized pressure gives
$\mathcal U r_X$ by stationarity. Alternatively, the same
quadratic follows by substituting the untruncated response
in \eqref{eq:pr-rows} and integrating the patch form.

For any tensor $v$ it follows by completion of the square that
\begin{align*}
 &\langle v,[I-\widehat A_{\rm ph}(k)^2
                   (I-H_0^{\rm bare}(s_0 k))]v\rangle\\
 &\quad=\inf_h\left\{\langle h,\mathcal H(k)h\rangle+
               |v-\widehat A_{\rm ph}(k)\mathcal U(k)h|^2\right\}.
\end{align*}
Take $h_0=D_b f_n$, $v=D_b m_n=\mathcal B h_0$. At zero
frequency the minimizing $h$ is $h_0$, since
$\mathcal H(0)h_0=0$. The minimizing argument at $k$ is
$\widehat A_{\rm ph}(k)\mathcal W(k)^{-1}\mathcal U(k)^*v
=h_0+O(|k|^2|b|)$ by evenness and smoothness. Evaluating at
$h_0$ therefore changes the value by $O(|k|^4|b|^2)$.
The matching square at $h_0$ is of that same smaller order.

By the calculation after \eqref{eq:pure-wave},
\[
 \langle h_0,\mathcal H(k)h_0\rangle
     =\frac1{12}\int(k\cdot u)^2\,h_0(u)^2/f_n(u)\,d\sigma(u)
                         +O(|k|^4|b|^2).
\]
The factor $s_0^2$ in \eqref{eq:pure-clt-thin} converts the
coefficient in $\xi$ to that in $k$. The isometric tangent
input there is $v/\ell_{\rm bare}$ with $\ell_{\rm bare}=|D_b m_n|$ for unit
$b$, and $\ell_\infty/\ell_{\rm bare}\to1$ by the orbit estimates.
This proves \eqref{eq:pf-thin}. Finally
$h_0(u)=F'(u\cdot n)(u\cdot b)$. Given $z=u\cdot n$,
azimuthal integration has second moment $1/2$ for a unit
transverse coordinate and fourth moments $3/8,1/8$ for
its fourth power and the product of the two squares.
The odd transverse cross terms vanish. Using the even
lift gives \eqref{eq:pf-coeff}. Since $F$ is nonconstant
and smooth, the two integrals are strictly positive.
\end{proof}

\paragraph{Then increasing the scaled activity.}
Take the diameter limit first at each fixed $\lambda$.
In terms of the unique centered planar minimizer $q$ of
\eqref{eq:pure-plane}, as $\lambda\to\infty$,
\begin{align}
 \lambda^{-1/3} k_2&\longrightarrow
       \frac1{96}\int_{\mathbb R^2}|x|^2
                   |\nabla\log q(x)|^2 q(x)\,dx,\notag\\
 \lambda^{-1} k_3&\longrightarrow
       \frac1{24}\int_{\mathbb R^2}
                   |\nabla\log q(x)|^2 q(x)\,dx .
                 \label{eq:pf-large}
\end{align}
Both constants are finite and positive, so the bend coefficient
grows faster than the splay and twist coefficients.

Indeed, with $t=\lambda^{1/3}$, $r=|x|$, $u_t,q_t,W_t$ as in
\eqref{eq:pure-rescale}, put
$g_t(x)=\log F(\cos(r/t))$. By \eqref{eq:pure-EL},
\[
 \nabla g_t(x)=-2\int_{E_t}\nabla_x W_t(x,y)q_t(y)\,dy
                   \longrightarrow \nabla\log q(x).
\]
The derivatives of $W_t$ are bounded in norm by one since
$u_t$ has differential norm at most $1/t$ and the projective
distance is Lipschitz with constant one in spherical distance.
For fixed $x\ne y$ the derivatives converge to those of
$|x-y|$ by the local smooth expansion. Thus dominated
convergence applies using $q_t\le C e^{-c|y|}$, and the
left side is uniformly bounded. In \eqref{eq:pf-coeff} the
measure $F(z)\,dz$ becomes $t q_t(x)\,dx$ for radial
integrands. The two scaled integrals are consequently
\[
 \frac1{96}\int_{E_t}(t\sin(r/t))^2|\nabla g_t|^2 q_t\,dx ,
 \qquad
 \frac1{24}\int_{E_t}\cos^2(r/t)|\nabla g_t|^2 q_t\,dx .
\]
A second application of dominated convergence proves
\eqref{eq:pf-large}, with positivity by nonconstancy of $q$.

\section{Which directions occur in a periodic cube?}
\label{sec:pr-direction}

The order parameter in Theorem~\ref{thm:pa-finite} is close to
a prolate orbit. The distribution \emph{along} that orbit is a
more sensitive test of the long wavelengths. The following
calculation gives both the direction law and the leading factor
in the periodic partition function. Fix the diameter throughout.
Write
\[
        \mathscr H_n(p)=\ell_\infty^2 K_n(p)
\]
for the physical angular precision in \eqref{eq:pw-theta}.
Determinants of this symbol use the ordinary Euclidean area
in the two-dimensional plane $n^\perp$. Put $dA(n)$ for
area on the round projective plane, of total mass $2\pi$.

For a smooth function on the punctured three-dimensional space
of the form $g(x)=g_0(x/|x|)+b\log|x|$, set
\begin{equation}\label{eq:pr-discrepancy}
 \mathscr D(g)=\lim_{R\to\infty}
 \left[\sum_{m\in\mathbb Z^3\setminus\{0\}}g(m)\chi(m/R)
       -\int_{\mathbb R^3}g(x)\chi(x/R)\,dx\right],
\end{equation}
where $\chi$ is smooth, compactly supported and one near zero.
This is the lattice error with the origin omitted. Its existence
and independence of the cutoff are verified below. For
related determinant asymptotics on growing discrete tori
see \cite{CJK}.

\begin{theorem}\label{thm:pr-direction}
In the regime of Theorem~\ref{thm:pa-finite} define
\begin{equation}\label{eq:pr-angle}
    w(n)=\exp\{-\tfrac12\mathscr D(\log\det\mathscr H_n)\}.
\end{equation}
For the physical grand partition function $Z_S$ on the cubic
torus and the infinite-volume pressure $p(0)$,
\[
           \lim_{S\to\infty}\frac{Z_S}{S e^{p(0)S^3}}
                    =2\pi\int_{\mathbb {RP}^2}w(n)\,dA(n).
\]
Under $\mathbb P_S$, the tensor $\overline M_S$ converges in law
to $a_{\lambda,\delta}Q(n)$ with axis distributed according to
$w(n)dA(n)/\int w\,dA$. The periodic measures on bounded
measurable local tests converge to the corresponding mixture
of $\mu_n$.
\end{theorem}

This assertion concerns cubes with periodic identifications along
the specified coordinate vectors. A continuum model invariant
under joint rotations in infinite space need only have cubic
symmetry in this geometry. The factor $S$ comes from integrating
the two constant rotations and from leaving their eigenvalues
out of a three-dimensional determinant.

\subsection{Reduction to one Gaussian integral}

Use the parameters of \eqref{eq:pa-sizes}, and abbreviate
$K=S/s_j$, $V=K^3$, $\tau=\tau_j$, $\rho=\rho_j$.
We reserve the subscript in $K_n(p)$ for the precision of
Theorem~\ref{thm:pure-clt}. Take the original observation
$\mathsf B$. On an extension of the periodic physical probability
space take
\[
 v=\mathsf P_j\mathsf B+\tau^{-1/2}\xi,\qquad X=Av
\]
with independent standard white noise in current coordinates.
Use $\overline v$ for its constant average. Given a test of $v$,
its expectation times $Z_S$ is the integral of that test against
\begin{equation}\label{eq:pr-full}
   \exp\{F_j(Av)+\tfrac\tau2\|Av\|^2\}\,d\gamma_\tau(v)
\end{equation}
where $\gamma_\tau$ is centered white noise of covariance
$\tau^{-1}I$. This is the exact shift identity used in
\eqref{eq:pure-clt-density}, now without centering at a director.

For this joint law
\begin{equation}\label{eq:pr-whole}
  \mathbb E\inf_{n}\|X-m_j(n)\|^2
       \le C_\delta C_* K^5/\tau=o(\rho^2).
\end{equation}
Indeed start with the variance-reduced version of $v$ in
\eqref{eq:pa-global}. Jensen there gives a bound $CV/\tau$
on the expected difference energy and $C_*V/\tau$ on the
sum of squared unit-cube distances. The nonconstant part
of $X$ costs a further factor $C K^2$ by the Fourier gap on
the torus. The distance of its mean to the orbit times square
root volume is bounded by the sum of its nonconstant norm and
the square root of the unit-cube cost. Use the same rods and
white noise to undo the variance reduction. The expected
squared error after applying $A$ is $O(V/\tau^2)$ by boundedness
of the observation and the Hilbert--Schmidt norm of $A$.
All powers of $K$ and $C_*$ are subpolynomial in $\tau$.

We can thus restrict \eqref{eq:pr-full} to
$\inf_n\|X-m_j(n)\|<\rho/4$, with relative loss $o(1)$.
In this tube the minimizing axis $n$ is the unique nearest
orbit axis to $\overline v=\overline X$, and every regularity
test passes at this same constant. All moments below involving
this axis outside the tube can use an arbitrary measurable
default line. In the tube,
\begin{equation}\label{eq:pr-last}
 F_j(X)=c_j V-\tfrac\tau2\|R_n(X-m_j(n))\|^2+o(1)
\end{equation}
uniformly, with the frozen row at this stage.
Indeed the comparison used for \eqref{eq:pure-clt-cost}
now gives an absolute error at most $C_*V\eta=o(1)$ with no
marked terms. This is why the final observation scale can
be chosen a subpolynomial factor below the physical box size.

Set $H_{j,n}(p)=R_n(p)^*R_n(p)$, $S_{j,n}(p)=
 I-a(p)^2(I-H_{j,n}(p))$ as in Section~\ref{subsec:pure-clt-symbol},
and use
\[
 L_{j,n}=\log\det\nolimits_N H_{j,n}(0),\qquad
 f_{j,n}(p)=\log\det S_{j,n}(p)\quad(p\ne0).
\]
The first determinant is on the normal space. The white law
in \eqref{eq:pr-full} gives the average coordinate $y=\overline v$
density $(\tau V/(2\pi))^{\dim E/2}\exp(-\tau V|y|^2/2)$.
Its exponential cancels the constant part of the positive
square. Use normal coordinates $y=m_j(n)+z$. The Lebesgue
element there is
$\ell_j^2(1+O(|z|))\,dA(n)\,dz$ with $z$ normal, since the
two singular values of $D_nm_j$ are $\ell_j$. The estimate
is uniform by smoothness of the compact family of embeddings.

The normal integral in \eqref{eq:pr-last} gives the factor
$(2\pi/(\tau V))^{(\dim E-2)/2}e^{-L_{j,n}/2}$.
The remaining Fourier variables have positive precision
$\tau S_{j,n}(p)$ and give a determinant ratio with the white
reference, with both signs of the nonzero frequencies counted.
We can extend both Gaussian integrals to their full domains
with uniformly vanishing relative error. In fact the full
Gaussian has
\[
 \mathbb E\|X-m_j(n)\|^2\le \frac C\tau
 \left[1+\sum_{p\in (2\pi/K)\mathbb Z^3\setminus\{0\}}
                  \frac{a(p)^2}{1-a(p)^2}\right]
            \le C V/\tau=o(\rho^2).
\]
Here use the normal gap and the three-dimensional sum of the
inverse squared wave numbers near the origin. The same estimate
and tube radius justify dropping the Jacobian error.
Consequently the mass in the tube at axis $n$, before normalization
by $Z_S$, has density relative to $dA$ given uniformly by
\begin{equation}\label{eq:pr-dirfactor}
 (1+o(1))\,e^{c_j V}\frac{\tau V\ell_j^2}{2\pi}
    \exp\left\{-\tfrac12\left[
       L_{j,n}+\sum_{p\in(2\pi/K)\mathbb Z^3\setminus\{0\}}
                                      f_{j,n}(p)\right]\right\}.
\end{equation}

By \eqref{eq:pure-clt-pressure} the extensive term satisfies
\begin{equation}\label{eq:pr-bulk}
 c_j V-\frac V2\int f_{j,n}(p)\frac{dp}{(2\pi)^3}
      =p(0)S^3+O(V\tau_j^{-0.009})=p(0)S^3+o(1)
\end{equation}
uniformly in $n$.

\subsection{The lattice error}

For clarity write $\Delta=2\pi/K$ for the reciprocal spacing.
For the cutoff error in \eqref{eq:pr-discrepancy}, compare the
expressions at radii $R,R'$ with $R\le R'\le 2R$. The difference
of the two tests is smooth on an annulus of radii comparable to
$R$. Its fourth derivatives have $L^1$ norms at most
$C(1+\log R)/R$ for $R\ge 2$. Poisson summation and
$\sum_{m\ne0}|m|^{-4}<\infty$ give the same bound on the
difference of the errors. Summing on doubled radii proves
convergence. Comparing different cutoffs on such annuli proves
independence, with the same rate. In particular the error is
a continuous linear functional under $C^4$ convergence of the
angular part and convergence of $b$. Also $\mathscr D(1)=-1$
by the full Poisson formula and omission of the origin.
If $g$ is as in \eqref{eq:pr-discrepancy}, this gives
\begin{align}
 &\sum_{m\ne0}\chi(\Delta m)g(\Delta m)-
                \Delta^{-3}\int\chi(p)g(p)\,dp \notag\\
 &\qquad=\mathscr D(g)-b\log\Delta+o(1).
                                      \label{eq:pr-logsum}
\end{align}
Indeed scale both arguments to the unit lattice and add the
constant $b\log\Delta$, whose cutoff discrepancy equals its
negative up to rapidly decaying errors. The limit is uniform
under bounded $C^4$ norms and bounded $b$.

Apply \eqref{eq:pr-logsum} to
$g(p)=L_{j,n}+\log\det\mathcal K_{j,n}(p)$, where the
matrix $\mathcal K_{j,n}$ is $\mathcal K_j$ of
Section~\ref{subsec:pure-clt-symbol} at the indicated axis.
Its quadratic bounds are uniform, the angular parts are
bounded in $C^4$, and $b=4$. We claim that the remainder
\[
          f_{j,n}(p)-\chi(p) g(p)
\]
extends continuously by zero at $p=0$ with $L^1$ derivatives
through order four bounded by $C_*$. Here and below these
derivatives are in momentum. To see this, near zero split
$S_{j,n}$ into tangent and normal coordinates. At $p=t e$,
$|e|=1$, the normal block equals the zero-frequency normal block
plus $O(C_*t^2)$ and the mixed block is $O(C_*t^2)$. The tangent
Schur complement divided by $t^2$ is
$\mathcal K_{j,n}(e)+O(C_*t^2)$. These Taylor expansions hold
with smooth even remainders in $t$, with derivatives of every
required fixed order in $t,e$ bounded by $C_*$, by the symbol
bounds and the normal gap. The divided Schur complement stays
uniformly positive by the lower form bound. Thus the remainder
in the logarithm is $t^2$ times a smooth function with the same
bounds in polar variables. In Cartesian derivatives of order
$l\le4$ it is $O(C_*|p|^{2-l})$. These bounds are integrable
and give the distributional derivatives as well, by the vanishing
boundary terms on small spheres. Away from zero the lower bound
by $d_A$ and the rapid decay of $a$ give the required estimates.
Poisson summation for this continuous remainder has error
$O(C_*\Delta)=o(1)$ after the factor $\Delta^{-3}$. For
instance periodize on the reciprocal mesh and use absolute
summability of the Fourier series by the fourth derivative
bound. It follows that
\begin{align}
 L_{j,n}+\sum_{p\in\Delta\mathbb Z^3\setminus\{0\}} f_{j,n}(p)
   - V\int f_{j,n}(p)\frac{dp}{(2\pi)^3}
   =\mathscr D(\log\det\mathcal K_{j,n})-4\log\Delta+o(1).
                                                    \label{eq:pr-lastdisc}
\end{align}
The normal determinant has canceled against the omitted
normal term at the origin.

\subsection{Passing to the angular law}

The physical symbol $\mathscr H_n$ is the same for all the
choices of $s_0$ and of the scale ratios used in
\eqref{eq:pa-sizes}. Indeed \eqref{eq:pw-particle} holds for
each fixed infinite run on the same state $\mu_n$ and for the
same physical variable. The matrix $J_{\rm q}$ is injective
and hence $J_{\rm q}^*$ is onto. Testing in Fourier space away
from the origin and polarizing identifies the continuous
inverse angular symbol uniquely. The state used is common to
the runs since the physical order parameter determines its
axis by Theorem~\ref{thm:pure-class}. This reasoning needs no
uniformity in the approach to a central limit for different
runs.

The tail estimates of \eqref{eq:pure-clt-errs} are uniform
over the runs here, including $s_0$ in the compact interval.
For $j$ chosen by \eqref{eq:pa-sizes} we therefore have
\[
       \frac{\tau}{s_j}\ell_j^2\mathcal K_{j,n}(p)
                       =\mathscr H_n(p)+o(1)|p|^2 .
\]
Indeed $\tau/s_j=\delta^{-1}s_0^2\Phi_j$, and the remaining
changes of $\Phi_j\mathcal K_{j,n}$ and $\ell_j$ are bounded
by the sums from this stage onward, tending uniformly to zero.
The convergence of the quadratic coefficients implies
convergence of the angular logarithmic determinants in
$C^4$, by their uniform lower bound. Since
$\mathscr D(1)=-1$, we obtain
\[
 \mathscr D(\log\det\mathcal K_{j,n})=
 \mathscr D(\log\det\mathscr H_n)+
         2\log\big((\tau/s_j)\ell_j^2\big)+o(1).
\]
Insert \eqref{eq:pr-bulk} and \eqref{eq:pr-lastdisc} into
\eqref{eq:pr-dirfactor}. The scalar factor left after removing
$e^{p(0)S^3}w(n)$ is asymptotic to
\[
              \frac{\tau V\ell_j^2}{2\pi}
                  \frac{\Delta^2}{(\tau/s_j)\ell_j^2}
                              =2\pi S .
\]
This proves the partition function formula and the claimed
limiting law for the auxiliary nearest axis.

That axis also describes the physical empirical tensor.
Indeed $\overline X-\overline{\mathsf B}\to0$ in probability
by the white shift, and the orbit shifts vanish.
The positive rank-two projection fixes the axis up to a
vanishing distance. The final comparison in the proof of
Theorem~\ref{thm:pa-finite}, using the second observation,
shows $\overline M_S-a_{\lambda,\delta}Q(n)\to0$ in
probability for that random axis. This proves the empirical
claim.

Finally take any subsequential limit of the torus measures
jointly with $\overline M_S$, on local configurations and
this bounded tensor. By hard packing and the local density
bounds of Section~\ref{subsec:rg-removal} this can be done
using a countable dense set of continuous functions of the
tensor and local weak-star convergence of the resulting
weighted marginals. More explicitly, weak convergence in
distribution on local point configurations and the tensor
gives the joint law by tightness. Local tests can then be
approximated in $L^1$ of the common finite-box Poisson
reference, with the fixed-box density bounds, after choosing
boxes with null boundary probabilities. The conditional law
given the limit tensor is stationary and Gibbs for almost
every tensor. Indeed the tensor is invariant under translations
on the torus, and any replacement in a bounded region changes
it by $O_\delta(S^{-3})$ with the constant depending on the
region. Test translation invariance and the Gibbs equations
against continuous functions of this tensor and pass to the
limit. A countable determining family of local tests and
rational translations suffices, by continuity of translations
on configuration space. By stationarity the conditional mean
of $\delta M([0,1)^3)$ is also the limiting tensor, since
against a function of the global tensor one may average that
local observable over all translations. Thus by
Theorem~\ref{thm:pure-class} the conditional law is a mixture
with barycenter on the prolate orbit itself. All vectors of
that orbit have the same norm. Equality in the squared-norm
convexity bound forces the single state $\mu_n$ for the
specified axis. This proves the last assertion of
Theorem~\ref{thm:pr-direction}.

\subsection{Preferred directions in the periodic cube}
\label{subsec:pa-cubic}

\begin{corollary}\label{cor:pa-cubic}
For all sufficiently small positive diameters at fixed $\lambda$
in the stated range, the limiting angular density in
Theorem~\ref{thm:pr-direction} has its global maxima exactly
at the three coordinate lines of the cube.
\end{corollary}

\begin{proof}
At fixed positive diameter the quadratic symbol
$\mathscr H_n(p)=\ell_\infty^2 K_n(p)$ is covariant under
simultaneous orthogonal transformations. This follows also
by rotating the covariance of Theorem~\ref{thm:pure-clt},
using $U\mu_n=\mu_{Un}$ and equivariance of the tangent
isometries up to the choice of lift. The resulting equality
of matrix functions holds off zero by continuity.
Write $p_\perp=p-(p\cdot n)n$. Reflection in the plane
spanned by $n,p$ makes $\mathscr H_n(p)$ diagonal in the
directions parallel and perpendicular to $p_\perp$ in $n^\perp$
when $p_\perp\ne0$. Reflection across $n^\perp$ excludes mixed
terms between $p\cdot n$ and $p_\perp$. Rotations about $n$
give a common coefficient on the axis. Thus the eigenvalues
are
\[
 k_l^{(\delta)} |p_\perp|^2+
 k_3^{(\delta)} (p\cdot n)^2,\qquad l=1,2 ,
\]
including by continuity the case $p_\perp=0$. The three
coefficients are positive and independent of $n$. They cannot
all coincide for sufficiently small $\delta$, since
\eqref{eq:pf-thin}--\eqref{eq:pf-coeff} give
$k_1^{(\delta)}/k_2^{(\delta)}\to3$.

Let $e$ be the first coordinate vector. By \eqref{eq:pr-angle}
the difference of the log densities at $n$ and $e$ is
\[
 -\tfrac12\mathscr D
     \left(\log\frac{\det\mathscr H_n}{\det\mathscr H_e}\right).
\]
It suffices to compare each branch separately. For
$\alpha=k_3^{(\delta)}/k_l^{(\delta)}-1>-1$ put
\[
 q_n(x)=|x|^2+\alpha(n\cdot x)^2,\qquad
 \Theta_n(t)=\sum_{m\in\mathbb Z^3} e^{-t q_n(m)} .
\]
We claim
\begin{equation}\label{eq:pa-theta}
 \mathscr D\big(\log(q_n/q_e)\big)
     =\int_0^\infty\big(\Theta_e(t)-\Theta_n(t)\big)\frac{dt}{t}.
\end{equation}
Indeed let $f=\log(q_n/q_e)$ and define
\[
 g(x)=\int_1^\infty
              \big(e^{-t q_e(x)}-e^{-t q_n(x)}\big)\frac{dt}{t}.
\]
For $x\ne0$ the integral over $(0,\infty)$ equals $f(x)$,
by integrating a derivative with respect to the quadratic
value. Thus for any smooth compactly supported radial cutoff
$\chi$ equal to one near zero, $g-f\chi$ extends to a
Schwartz function vanishing at zero. Near zero the difference
is minus the integral from zero to one, smooth by expansion
of the exponentials. The discrepancy of this Schwartz function
dilated by $R$ tends to zero by Poisson summation. Both $\int g$
and $\int f\chi$ vanish by rotation. In \eqref{eq:pr-discrepancy},
substituting $g(m/R)$ for $f(m)\chi(m/R)$ therefore gives the
right side of \eqref{eq:pa-theta} with lower limit $R^{-2}$,
using homogeneity of $f$. The term $m=0$ cancels. The integral
converges exponentially at infinity and at zero by Poisson
summation of the Gaussians, whose leading terms agree since
the two quadratic forms have the same determinant.

For $t>0$ put $\theta(t)=\sum_{a\in\mathbb Z}e^{-t a^2}$.
We use the strict convexity of $u\mapsto\log\theta(e^u)$
proved in \cite{FS}. The normalization of the argument of
$\theta$ there only translates $u$.

Complete the squares in $q_n$ in coordinate order. Its pivots
are ratios of successive leading principal minors,
\[
 d_i=\frac{1+\alpha\sum_{k\le i}n_k^2}
           {1+\alpha\sum_{k<i}n_k^2},\qquad i=1,2,3 .
\]
For each real shift $b$, Poisson summation gives
$\sum_{a\in\mathbb Z}e^{-t(a+b)^2}\le\theta(t)$ since the
Fourier coefficients are nonnegative. Sum successively over
the integer coordinates, bounding each shifted sum by the
centered one. This yields
\[
 \Theta_n(t)\le\prod_i\theta(t d_i)
                \le \theta(t)^2\theta(t(1+\alpha))
                =\Theta_e(t).
\]
For the second inequality use strict convexity. The numbers
$\log d_i$ have a common weak sign and sum to
$\log(1+\alpha)$. For $\alpha\ne0$ apply the chord bound on
the interval with endpoints zero and this sum to
$u\mapsto\log\theta(t e^u)$, then add. The inequality is strict
if at least two coordinates of $n$ are nonzero. For $\alpha=0$
there is equality. At least one branch has $\alpha\ne0$.
Equation~\eqref{eq:pa-theta} now gives strict preference
for $e$ over every noncoordinate line. The three coordinate
lines are equivalent by permutation.
\end{proof}

\section{An implication for two independent copies}
\label{sec:pr-two}

We revisit the overlap graph of \cite{swap}, motivated by cluster
swapping \cite{Sheff}. The two copies are independent. In a
periodic cube each has the original hard gas law $\mathbb P_S$.
The graph joins rods with overlapping interiors, with no edges
within a copy. Color the copies red and blue. A rod $i$ has sign
$\sigma_i=+1$ in the red copy and $-1$ in the blue copy. For
every component $C$ put
\[
       D_C=\frac{\delta}{S^3}\sum_{i\in C}\sigma_i Q(u_i).
\]
Denote the two empirical tensors by $T_1,T_2$.

\begin{corollary}\label{cor:pr-two}
With probability tending to one, there is a single component
carrying the tensor difference to vanishing error. More precisely
choose $C_*$ maximizing $|D_C|$ by a tie rule independent of the
coloring. Use zero if the graph is empty. Then
\[
 \mathbb E\left[
    |D_{C_*}-(T_1-T_2)|^2+\sum_{C\ne C_*}|D_C|^2\right]\to0 .
\]
In particular $|D_{C_*}|$ converges in distribution to
$a_{\lambda,\delta}|Q(n_1)-Q(n_2)|$ for two independent axes
with the law of Theorem~\ref{thm:pr-direction}. The limiting
variable is strictly positive almost surely.
\end{corollary}

\begin{proof}
Condition on the uncolored configuration $\mathcal U$.
In each component either proper bipartition is equally likely,
independently over the components. This follows by expanding the
grand integrals and assigning the points to the two copies at
equal activity. Choose one bipartition per component measurably
and denote its tensor difference by $d_C$. Then
$D_C=\varepsilon_C d_C$ with independent uniform signs given
$\mathcal U$. The sum $T_+=T_1+T_2$ is determined by
$\mathcal U$.

On the prolate orbit, $T_+$ determines the two tensors up to
interchange whenever their axes are distinct and nonorthogonal.
In fact adding $2I/3$ to $T_+/a_{\lambda,\delta}$ gives
$n_1n_1^{\mathsf T}+n_2n_2^{\mathsf T}$, with eigenvalues
$1+c,1-c,0$ where $c=|n_1\cdot n_2|$. Its top two lines are
the bisectors. In an orthonormal basis of those lines the two
unit vectors have coordinates
$(\sqrt{(1+c)/2},\ \pm\sqrt{(1-c)/2})$, with consistent lifts.

Write $D=T_1-T_2$ and $D\otimes D$ for the rank-one matrix
on the tensor space. It follows that
\[
 \mathbb E\left|D\otimes D-
                  \mathbb E[D\otimes D\mid\mathcal U]\right|^2
       \longrightarrow0 .
\]
Indeed the reconstruction of $D\otimes D$ from $T_+$ is continuous
on the indicated part of the pair orbit. Extend it to a bounded
test of $T_+$ by the same formula using the top two eigenspaces
and half the corresponding eigenvalue difference after rescaling,
clipped to $[0,1]$, setting it to zero at eigenvalue ties.
It is continuous almost surely at the limiting sum, since the
directions have a continuous density. Joint convergence from
Theorem~\ref{thm:pr-direction} and the packing bound give
convergence to zero of its squared prediction error. Conditional
expectation minimizes that error.

By the independence of the signs, the last displayed expectation
equals
\[
   \mathbb E\sum_{C<C'}\!
       |d_C\otimes d_{C'}+d_{C'}\otimes d_C|^2
   \ \ge\ \mathbb E\sum_{C\ne C'}|d_C|^2|d_{C'}|^2 .
\]
If $x_C=|d_C|^2$, then
$(\sum_{C\ne C_*}x_C)^2\le
 (\sum_C x_C)(\sum_C x_C-\max_C x_C)\le
 \sum_{C\ne C'}x_Cx_{C'}$. The conclusion now follows by
conditional orthogonality of the signs.
\end{proof}

This assertion controls tensor imbalance. It allows other large
components with small imbalance. The next argument treats
uniqueness of an infinite component directly in infinite volume.

\subsection{Uniqueness of the infinite overlap component}
\label{sec:pw-overlap}

Color the rods of the first sample red and those of the second
blue. The overlap graph joins rods with intersecting interiors,
necessarily of opposite colors. The following form of the
Burton--Keane argument \cite{BK} uses only the local specification.
The geometric point is to give several infinite paths
simultaneous access to an empty region.

\begin{proposition}\label{prop:pw-overlap}
Suppose $0<\delta<1/8$ and the two-color law is stationary and
translation-ergodic with the product of two hard-rod specifications
of positive finite activities. Almost surely the overlap graph
has at most one infinite component. If it exists, this component
has one end, meaning that removing any finite set leaves exactly
one infinite piece.
\end{proposition}

\begin{proof}
The number of infinite components is almost surely a constant.
The graph is locally finite with edge lengths at most $1+\delta$.
We can enforce any given probability-one assertion almost surely
after every finite deletion, and also after each such deletion
and almost every legal insertion of finitely many rods. Indeed,
in each fixed ball the conditional law has strictly positive
density on legal patterns for each pair of counts. For any subset
of the ordered interior poses to be kept, project to these poses
and apply Fubini to the assertion with new poses appended,
including zero new poses. Take countable intersections over counts,
subsets and integer radii. In particular, an open choice of legal
insertions suffices to obtain a contradiction to an almost sure
assertion. We work on this full-measure set. Distinct rods almost
surely have distinct supporting lines and no common axial endpoints.

\paragraph{Access to distinct paths.}
Given $k=2$ or $3$ distinct infinite components, take a simple
infinite path in each. We show that after finite deletions there
is an open choice of a finite connected set of insertions touching
an infinite tail of each path. The only required contacts are
between opposite colors.

Let $M_0=20$ and take arbitrarily large $R$. Trim each path to
the suffix following its last center in $B_R$. For each suffix
choose $M_0$ target centers with radii in $[2R,3R]$, all
$k M_0$ radii separated by at least $R/(2kM_0+2)$. Indeed,
assign the successive levels $R(2+j/(k M_0+1))$,
$1\le j\le k M_0$, to the paths in groups, and take first
crossings of the assigned levels. Overshoots are bounded by the
edge range. In $B_{5R}$ discard all rods except those belonging
to the trimmed paths. We will make a further cut of each suffix,
discarding an initial part and preserving the entire subsequent
tail. The cuts range from zero up to the first index beyond
the last visit of the suffix to $B_{5R}$. Only finitely many
rods are ever removed, including any visits outside $B_{5R}$
in a discarded prefix.

Use one straight probe per target, starting in $B_{R/3}$,
passing within $\delta/4$ of the target center and ending
at its outward crossing of $\partial B_{4R}$. We may take the
supporting lines of all probes pairwise separated by $cR$
for some $c>0$ along a sequence $R\to\infty$. To see this,
divide coordinates by $R$ and pass to a subsequence with
limiting target positions. These are distinct. Choose a generic
starting point well inside $B_{1/3}$ for each limiting target.
The lines can be chosen pairwise skew, missing the origin,
so that the finite collection has
positive minimum separation. Aim from these points at the
actual rescaled targets. All strict macroscopic separations
persist, also under sufficiently small perturbations.

Read a probe from its starting point. Its label is the path
of the first retained rod whose axial segment comes within
distance $\delta$ of the probe point. Leave the label blank
if there is no such contact before the end. Only the selected
paths can be seen. We can arrange a unique transverse first
entry for each nonblank probe for every choice of cuts.
Indeed, perturb the lines in the open set still meeting their
target balls. Boundaries of the $\delta$-neighborhoods of the
finitely many relevant segments are made of spherical and
cylindrical patches. Two distinct such surfaces have no common
open patch by the general position already stated. Their
intersections have dimension at most one. A generic line avoids
these intersections and all tangencies, as is also seen by
projecting the patches perpendicular to the line. Each additional
single-vertex cut can change the reading of at most one probe
because a rod cannot be seen by two separated probes.

We claim there are cuts with all $k$ labels present.
Let $q_i$ be the maximal cut index for path $i$. For
$p_i\ge0$, $\sum_{i=1}^k p_i=1$, use cuts
$q_i(1-kp_i)_+$ rounded independently to adjacent integers
with the indicated means. Let $N_i$ count probes reading $i$.
At least one path is uncut, so at least $M_0$ probes have
nonblank labels. The continuous map
\[
            F_i(p)=\frac{\mathbb E N_i}{\sum_j\mathbb E N_j}
\]
sends each face into itself since $p_i=0$ removes path $i$
from view. It attains the barycenter. Indeed, normalize the
positive parts of $p_i+1/k-F_i(p)$ to sum one and apply
Brouwer's fixed point theorem. The denominator is at least
one, and a fixed point must have all coordinates positive.
It therefore satisfies $F_i(p)=1/k$.
At such a $p$, $\mathbb E N_i\ge M_0/k$ for every $i$.
Rounding choices differ by at most $k$ single-vertex cuts,
so each gives $N_i\ge M_0/k-k>0$.

\paragraph{Realizing the connections.}
Keep one reading per label. Advance the corresponding probe
tip just beyond its first entry, by less than $\delta/8$ and
so little that no other retained rod is reached. Along the
probe the last unit segment ending at this tip can now carry
a rod opposite to the one first seen. The earlier portion
of the probe ending one unit before the tip stays strictly
farther than $\delta$ from every retained axial segment.

Here are details of joining these probes by legal rods,
including the color parity. In rescaled coordinates extend the
selected probes backwards into the empty ball by disjoint
polygonal routes from the origin, meeting only at the origin,
with turns strictly smaller than $\pi/2$ in the direction
of travel. The routes up to the probe starts lie in $B_{1/2}$.
They can begin in three horizontal directions separated by
$2\pi/3$, taking any two for $k=2$. Indeed, in the limiting
geometry choose short starting segments in these directions
and short backwards extensions at the probe starts, avoiding
the other segments and all probes. Join corresponding free
ends by broken lines with generic intermediate vertices in
$B_{1/2}$. In three dimensions these miss one another and
the existing segments except at prescribed joints. Round
any excessive turns by finite polygonal approximations to
short tangent circular arcs inside disjoint small neighborhoods
of the corners. This is a finite construction for each subset
of probes. All positive edge lengths and all separations of
disjoint closed edges stay bounded below in rescaled units
under small perturbations, with incident endpoints moved
together. The probes up to their chosen tips have lengths
bounded below as well, since there are no retained centers
in $B_R$.

In physical coordinates place one red rod vertically at the
origin. Offset the starting horizontal segments vertically to
distinct heights chosen from $-1/4,0,1/4$, moving the next joint
with each segment. This gives pairwise separation at least $1/4$
there and leaves the other strict geometric conditions intact.
Start each route in blue, alternate colors and end with the
required color at its tip. On each straight edge of length
$\ell$ place $l$ axial unit segments, with the first and last
outer endpoints at the ends of that edge, and equal gaps in
$[\delta/4,\delta/2]$ inside the edge. Either parity is available
for large $\ell$, since
\[
          1+\delta/4 \ \le\ (\ell-1)/(l-1)\
                                \le\ 1+\delta/2
\]
allows arbitrarily many consecutive integers $l$ as
$\ell\to\infty$. Consecutive rods overlap, including across
a joint. Nonconsecutive axial segments on a straight edge
or across one joint have distance at least one by the turn
bound. All other same-color separations are strict, including
those from the central red rod. The required overlaps and
exclusions persist throughout an open set of poses. This
proves the access assertion.

\paragraph{Counting the ends.}
For a finite constant number greater than one, deletion alone
cannot increase the count almost surely, and cannot destroy
all infinite pieces of any infinite component. The connection
with $k=2$ therefore reduces the count, a contradiction. If
the count is one, the same deletion observation proves the
one-end statement.

Finally, call a box good if it contains the centers of a finite
connected set whose deletion splits its component into at
least three infinite pieces. Almost surely no box in any
fixed regular tiling by cubes is good. Indeed, consider a
large cube tiled by these boxes and count good boxes away
from its inner collar of width $2(1+\delta)$. In the graph
induced by centers in the cube, contract one connected
witness per counted box, then take a spanning forest. Each
contracted witness separates at least three branches reaching
the collar. Follow paths to infinity up to their first exit
to see this, noting that contractions of other disjoint
connected sets cannot join distinct branches. Prune each
tree to its collar vertices, retaining the minimal subtree
spanning them. Each witness has degree at least three there.
Thus their number is bounded by the number of collar vertices,
of surface order by packing. Taking expectations and using
stationarity proves the assertion. Apply it also to cubes
centered at the origin of every integer side by choosing
the corresponding tilings. If the count were infinite, the
connection with $k=3$ would produce just such a witness,
the connected set of added rods. This contradicts the
local modification property and finishes the proof.
\end{proof}

\begin{corollary}\label{cor:pw-overlap}
Under the conclusions of Theorems~\ref{thm:pure} and
\ref{thm:pure-class}, for distinct lines $n,m$ the product
$\mu_n\otimes\mu_m$ almost surely has exactly one infinite
overlap component $C_\infty$. Its signed tensor measure has
intensity
\[
  \delta\,\mathbb E\!\sum_{i\in C_\infty}
    \sigma_i Q(u_i)\delta_{x_i}(dx)
      =a_{\lambda,\delta}\big(Q(n)-Q(m)\big)\,dx ,
\]
where red has sign $+1$ and blue $-1$.
\end{corollary}
\begin{proof}
The two states are mixing, hence their product is ergodic.
The signed tensor intensity on finite components vanishes.
For a bounded test window first count only components
contained in a larger box away from its interaction collar.
Conditional on the exterior and uncolored interior, either
coloring of each such component has equal weight by the
common activity. Let the box increase and apply bounded
convergence by local packing. Subtraction gives the displayed
nonzero intensity on infinite components, so existence follows
by ergodicity and uniqueness by Proposition~\ref{prop:pw-overlap}.
\end{proof}

\appendix

\section{Alignment on growing boxes without the iteration}
\label{sec:pr-one}

One Gaussian observation suffices to control alignment on growing
boxes in every stationary state. To resolve an error of order
$\delta$ we must first isolate the larger three-rod contribution
to the pressure \cite{Onsager,Straley3}. We use the gaps of
Sections~\ref{sec:pure-orbit} and \ref{sec:pure-local},
the gas estimates through \eqref{eq:pure-cavity},
the inverse and Lipschitz estimates \eqref{eq:palt-inverse}
and \eqref{eq:palt-lip}, the deletion bounds through
\eqref{eq:pure-delete-small} and the identity \eqref{eq:pr-action}.
The proof is independent of the connected expansions and the iteration.

Fix a bounded measurable Euclidean vector test $U(x,u)$ of
compact spatial support and let
\[
 Z_U(y)=\delta\sum_i U(y-x_i,u_i),\qquad
 z_U(n)=\int U(x,u) f_n(u)\,dx\,d\sigma(u).
\]
For example, a spatial test of unit integral times $Q$ gives
$z_U(n)=\beta_\lambda Q(n)$. Use physical lengths and large
tori commensurate with the meshes of Section~\ref{sec:pure-delete}.
For a bounded even Lipschitz density $f$ define
\[
 \mathcal C_1(f)(u)=
     4\int f(w)
       \int_{\mathbb S^1(u,w)}
          f(v)|v\times u|\,|v\times w|
                           \frac{d\varphi}{2\pi}\,d\sigma(w),
 \qquad
 \mathcal C(f)=\tfrac13\int f\mathcal C_1(f)\,d\sigma .
\]
The circle in the inner integral is the unit circle in the
plane spanned by representatives of $u,w$, defined off the null
set of parallel pairs.

\begin{proposition}\label{prop:pr-one}
At fixed sufficiently large $\lambda$, for all sufficiently
small $\delta>0$ and any stationary Gibbs state of the hard gas,
\begin{equation}\label{eq:pr-box}
 \mathbb E\inf_{n\in\mathbb{RP}^2}
   \frac1{|C_R|}\int_{C_R}|Z_U(y)-z_U(n)|^2\,dy
                       \le C_{\lambda,U}\,\delta(1+R^2)
\end{equation}
on every cube $C_R$ of side $R$. The pressure satisfies
\begin{equation}\label{eq:pr-trimer}
 \delta p(0)=-m_\lambda-\delta\log(1/\delta)\mathcal C(f_n)
                              +O_\lambda(\delta).
\end{equation}
\end{proposition}

In particular, one axis suffices on boxes of side
$R=o(\delta^{-1/2})$ as $\delta\to0$.

\subsection{The three-rod term}

Use the pose notation $X,Y,Z$ of Section~\ref{sec:pure-audit},
$B(u,v)=2|u\times v|$, and $f=f_\delta=1-e^{-\Phi_\delta}$.
On a torus of physical volume $V$ define
\[
 \mathcal T_\delta(q)=\frac1{6\delta^2}
 \iiint H_\delta(X,Y) H_\delta(X,Z) H_\delta(Y,Z)
                  q_X q_Y q_Z\,dX\,dY\,dZ .
\]
Recall that $H_\delta$ is just the hard overlap. For homogeneous
$q$ put $t_\delta(q)=V^{-1}\mathcal T_\delta(q)$. Its angular
derivative $t_\delta'(q)$ is then the homogeneous function
$\mathcal T_\delta'(q)$.

For scaled activity $a\le M$ and scaled intensity $r$ in the
stabilized gas we first strengthen \eqref{eq:pure-cavity} to
\begin{equation}\label{eq:pr-strength}
   \log\mathbb E U_X=-(\mathsf F_\delta r)_X
                        -\mathcal T_\delta'(r)(X)+O(\delta).
\end{equation}
The error is uniform in the pose, the size of the torus and
the choice of the activity under the cap.

For at most three specified poses $X_i$ and $0\le t_i\le1$
put
\[
 g(Y)=1-\prod_i(1-t_i f(X_i,Y)).
\]
The same deletion calculation as in \eqref{eq:pure-cavity-id},
using $a(1-tg)$ instead of $a(1-t f(X,\cdot))$, gives
\begin{equation}\label{eq:pt-three}
 \log\mathbb E\prod_{Y\in\eta}(1-g(Y))
       =-\delta^{-1}\langle g,r\rangle+O(\sqrt\delta).
\end{equation}
Indeed $0\le g\le\sum_i f(X_i,\cdot)$. The variance in the
cavity identity is $O(\delta)$ by the same $L^2$ estimate on
the sum of at most three rows of $f^2$. The cross form costs
at most $C\delta^{-2}\sum_{i,j} f^3(X_i,X_j)$ and
\[
 f^3(X_i,X_j)\le\|f(X_i,\cdot)\|_2\|f^2(X_j,\cdot)\|_2
                         \le C\delta^{5/2}.
\]
No admissibility of these test poses together is required.

For the single-pose interpolation $a(1-t f(X,\cdot))$,
$\mathbb E_t U_Y U_Z$ is the ratio of the expectations in
\eqref{eq:pt-three} for $(X,Y,Z)$ with coefficients $(t,1,1)$
and for $X$ with coefficient $t$. Compare its log with the sum
of the logs of $\mathbb E U_Y$ and $\mathbb E U_Z$ by that formula.
Since the linear terms cancel and the remaining products are
bounded by sums of pairwise products, $r\le M$ gives
\begin{align*}
 |\mathbb E_t U_Y U_Z-\mathbb E U_Y\,\mathbb E U_Z|
 \le C\Big(\sqrt\delta+
       \delta^{-1}[f^2(X,Y)+f^2(X,Z)+f^2(Y,Z)]\Big).
\end{align*}
Both logs compared are nonpositive. Insert this estimate in
the cross form of \eqref{eq:pure-cavity-id}, against
$\delta^{-2}a_Ya_Z f(X,Y)f(X,Z)f(Y,Z)\,dY\,dZ$.
The $\sqrt\delta$ term costs $O(\delta)$ by \eqref{eq:pure-loops}.
For an overlap incident at $X$ use
\[
 \delta^{-3}\int f(X,Y) [f^2(X,Y)]^2\,dY
       \le\delta^{-3} f^4(X,X)\le C\delta .
\]
For the overlap $f^2(Y,Z)$ drop $f(Y,Z)\le1$ from the
triangle. The remaining integral is again $f^4(X,X)$.

Thus we may replace the expectation by the product, at
cost $O(\delta)$. The variance already has this order.
Integrating $1-t$ gives $1/2$, so
\begin{equation}\label{eq:pt-logmean}
 e_X=-\frac1{2\delta^2}\iint
 f(X,Y)f(X,Z)f(Y,Z)r_Y r_Z\,dY\,dZ+O(\delta)
       =-\mathcal T_\delta'(r)(X)+O(\delta).
\end{equation}
Each term with a soft bond costs $O(\delta^3)$ before division,
by extracting one $\delta T$ in supremum and integrating the other
two edges by their row sums. This proves \eqref{eq:pr-strength}.
The triangle row bound and Schur's test also give, on $0\le q\le M$,
\begin{equation}\label{eq:pt-trinorm}
 \|\mathcal T_\delta'(q)\|_\infty+
 \|\mathcal T_\delta''(q)\|_{2\to2}
 +\|\mathcal T_\delta''(q)\|_{\infty\to\infty}
       \le C_M\delta\log(e/\delta),
\end{equation}
and the same bounds for $t_\delta$ on angular profiles.

\paragraph{Nearly coplanar triples.}
For bounded even Lipschitz $g$ we have
\begin{equation}\label{eq:pr-triangle}
 t_\delta'(g)(w)=\delta\log(1/\delta)\mathcal C_1(g)(w)+O_g(\delta)
\end{equation}
uniformly in $w$, with the variational derivative taken against
$d\sigma$. Call the integrated axes $u,v$. Translate to the
$u$-rod as origin, a change of relative displacements of
Jacobian one. Put $n=n(v,w)$, $d=|u\cdot n|$, $b=|v\times w|$,
ignoring null sets. As in \eqref{eq:pure-loops}, any nonprism
part costs $O(\delta^3)$ before division. Parameterize the two
incident prisms by the offsets
\[
 tu-sv+\delta \xi n(u,v),\qquad
 t'u-s'w+\delta\xi'n(u,w),\quad
 t,s,t',s'\in I,\quad |\xi|,|\xi'|\le1 .
\]
Their product Jacobian is
$\delta^2 |u\times v|\,|u\times w|$.
The third normal test is
$|(t-t')u\cdot n+\delta e|\le\delta$ with $|e|\le2$.
The region $d<\delta$ costs $O(\delta^3)$ after angular
integration by the measure of the band. For $d\ge\delta$
the allowed difference $t-t'$ is in an interval of length
$2\delta/d$ and magnitude at most $3\delta/d$.
Integrating the density $(1-|t-t'|)_+$ gives
$2\delta/d+O(\delta^2/d^2)$, also when the interval crosses
the endpoints. The tangential displacement beyond $-sv+s'w$
has norm at most $C\delta/d$. Its coefficients in the
$v,w$ basis have magnitude at most $C\delta/(db)$.
Thus imposing the remaining two longitudinal tests on
the third prism changes the integral over $s,s',t,t'$
by at most $C\delta^2/(d^2 b)$. For fixed $v,w$, $d$ has
uniform law on $[0,1]$. Also $\int b^{-1}d\sigma(v)$ at fixed $w$
is finite. Therefore after integrating the two free marks with
bounded densities all errors cost at most $C\delta^3$.
The leading term after integrating $\xi,\xi'$ has kernel
\[
  8\delta^3 |u\times v|\,|u\times w|\,\mathbf 1_{\{d\ge\delta\}}/d.
\]

The two integration axes carry densities $g(u),g(v)$.
At given signed height $u\cdot n$ replace $u$ in these factors
and the angular Jacobians by its point on the equator of $n$.
The error inside the height integral is bounded by $C_g d$,
before the $1/d$ factor. Integrating the leading term and
dividing by $2\delta^2$ yields the factor $4$ in
$\mathcal C_1(g)(w)$ with $u$ now on the circle in the span
of $v,w$. This proves \eqref{eq:pr-triangle}. Integration
against $g/3$ gives the corresponding formula for $t_\delta(g)$.

\subsection{An interpolation for spatially varying inputs}

Return to the field input $X$ of \eqref{eq:pr-action}. Write
$q=r_X$ for the deterministic optimizer and include the diagonal
factor in $W_\delta$. Uniformly for $X\in L^2$ we claim
\begin{equation}\label{eq:pr-onestep}
     \delta W_\delta(m_X)
           = W_0(m_X)-\mathcal T_\delta(q)+O(\delta V).
\end{equation}
The activity $m_X$ is bounded above and away from zero, and
uniformly Lipschitz in space by smoothing the capped source
with $P_0$. The same holds for $q$ by \eqref{eq:palt-euler}
and the translation argument after \eqref{eq:palt-lip}.

Choose the activity path so the deterministic response is
exactly $tq$. For $0<t\le1$ set
\[
    m_t=t q\exp(t\mathsf F q),\qquad
    a_t(Y)=m_t(Y)\exp(-\delta T(Y,Y)/2).
\]
Since $\mathsf F$ has nonnegative kernel, $a_t\le m_t\le t m_X$.
Write $r_t$ for the actual scaled intensity, $h_t=r_t-tq$
and $l_t=\log(r_t/(tq))$. By \eqref{eq:pr-strength}
and \eqref{eq:palt-lip},
\[
 l_t+\mathsf F_\delta h_t=-\mathcal T_\delta'(r_t)+O(\delta)
\]
in sup norm. The logarithmic mean $d=h_t/l_t$ (extended at
equality) satisfies $0\le d\le t M$, since both densities do.
Apply \eqref{eq:palt-inverse} to $I+\mathsf F_\delta d$.
With $\ell_\delta=\log(e/\delta)$, \eqref{eq:pt-trinorm} gives
$\|l_t\|_\infty\le C\delta\ell_\delta$ and
$\|h_t\|_\infty\le Ct\delta\ell_\delta$. Hence replacing $r_t$
by $tq$ in the triangle derivative costs $O(t\delta^2\ell_\delta^2)$.
Expand $h_t=tq(e^{l_t}-1)$ to obtain
\[
 (I+t M_q\mathsf F_\delta)h_t
       =-t q\,\mathcal T_\delta'(tq)+O(t\delta).
\]
Pair with $1/t$. Self-adjointness, \eqref{eq:palt-lip} on $q$
and homogeneity of the cubic give
\[
 \langle h_t,1/t+\mathsf F q\rangle
          =-3t^2\mathcal T_\delta(q)+O(\delta V).
\]
In particular the error stays integrable at zero. By
\eqref{eq:palt-stationary},
\[
 \frac d{dt}\delta W_\delta(m_t)
   =\langle r_t,1/t+\mathsf F q\rangle
   =\int q+t\langle q,\mathsf F q\rangle
                    -3t^2\mathcal T_\delta(q)+O(\delta V).
\]
Integration proves \eqref{eq:pr-onestep} by \eqref{eq:palt-euler},
since the ideal gas bound gives $\delta W_\delta(m_t)\to0$ at zero.

\subsection{A uniform upper bound that keeps the full local cost}

Write $\mathcal M=\{\mathcal B f_n\}$ and
\[
 J(X)=D_P(X)+\int\operatorname{dist}(X(x),\mathcal M)^2\,dx,\qquad
      c_\delta=-m_\lambda-t_\delta(f_n),
\]
where $t_\delta(f_n)$ is independent of $n$ by finite range
and rotations on a lifted patch. We will show
\begin{equation}\label{eq:pr-uniform-one}
 \delta F_0(X)\le c_\delta V+C\delta V-cJ(X),\qquad
 \delta F_0(m_n)\ge c_\delta V-C\delta V .
\end{equation}

First, \eqref{eq:pure-delete-rep} with the entire torus marked
and \eqref{eq:pure-delete-high} give
\[
 \delta F_0(X)\le \delta F_0^{\rm lin}(X)
       -\tfrac14\int(|PX|^2-|Y_{\rm c}|^2)\,dx
       +C V e^{-c/\delta}.
\]
Indeed the sum of \eqref{eq:pure-delete-small} over connected
sets through a small cell is exponentially small, since their
number grows at most exponentially in size at fixed $h$. Drop
incompatibilities and exponentiate. At $X=m_n$ the reverse
bound holds up to $CVe^{-c/\delta}$. To see this, in the linear
reference change the observation from all rods to retained rods
and apply Jensen to the ratio of the weights. The local exponent
changes only if there is crowding within fixed range, of probability
at most $Ce^{-c/\delta}$ by the net bound at activity at most
$M_{\rm lo}/\delta$. Packing bounds the change by a polynomial
in $\delta^{-1}$ per unit volume.

For $q=r_X$, compare successively $X(x)$, $PX(x)$, $Y_{\rm c}(x)$,
$w_q(x)$ and the tensor of the minimizing axis for the patch at $x$.
By \eqref{eq:pure-Sgap} and the pointwise bounds following it,
\[
 \mathcal L_x(X,q)+\tfrac14(|PX(x)|^2-|Y_{\rm c}(x)|^2)
 \ge c\big(d_{P,x}(X)+\operatorname{dist}(X(x),\mathcal M)^2\big).
\]
Thus \eqref{eq:pr-action} and \eqref{eq:pr-onestep} leave only
the variation of the triangle integral to control.

Choose a measurable nearest point $m_{n_x}$ to $X(x)$.
On every fixed-radius neighborhood of $x$,
\begin{equation}\label{eq:pr-one-patch}
 \|q-f_{n_x}\|_{\infty,\mathrm{near}\ x}
   \le C\left(\int e^{-2a\operatorname{dist}(y,x)}
                         |X(y)-m_{n_x}|^2\,dy\right)^{1/2}
      =: C b(x)
\end{equation}
for $a>0$ sufficiently small. Indeed at each fixed $x$, subtract
the log equations at $X$ and the constant $m_{n_x}$. The logarithmic
mean of the two densities lies in $[0,M]$. Apply
\eqref{eq:palt-inverse} in sup norm with exponential weight
$e^{-a\operatorname{dist}(\cdot,x)}$. The weighted log-activity
difference is at most $C b(x)$ by the Lipschitz cutoff and
Cauchy--Schwarz in the fixed smoothing kernel.

Moreover $\int b^2\le C J(X)$. In fact
$1-\widehat P(p)^2\ge c\min\{|p|^2,1\}$ implies
\[
 \int |X(x+z)-X(x)|^2\,dx\le C(1+|z|^2)D_P(X).
\]
Add the squared distance at $x$ and integrate in $z$ against the
exponential weight. In the triangle with first coordinate $x$
replace all three densities by $f_{n_x}$ using
\eqref{eq:pr-one-patch}. At the first coordinate this uses
the spatially continuous versions of $q(\cdot,u)$ for almost
all $u$. The resulting angularly integrated density is
$t_\delta(f_n)$ by rotation invariance. By the triangle row
bound and Cauchy--Schwarz,
\[
 |\mathcal T_\delta(q)-Vt_\delta(f_n)|
       \le C\delta\ell_\delta\sqrt{VJ(X)}
       \le \tfrac c2 J(X)+C'\delta V .
\]
At $X=m_n$ the deterministic cost vanishes and $q=f_n$.
This proves both bounds in \eqref{eq:pr-uniform-one}.

\subsection{A single Gaussian observation}

On a torus with physical partition function $Z_{\rm phys}$ let
$\xi$ be white noise independent of the hard gas. With
$0<\epsilon<1$ take
\[
 v=(1-\epsilon)P\mathsf B+\sqrt{(1-\epsilon)\delta}\,\xi,
       \qquad X=Pv ,
\]
using the bounded observation. Relative to the centered white
law of covariance $(1-\epsilon)\delta I$, the conditional
density of $v$ is
\[
 \exp\{\delta^{-1}[(X,\mathsf B)
                    -(1-\epsilon)\|P\mathsf B\|^2/2]\}.
\]
This follows from the finite-mode formula by convergence of the
Gaussian series for the pairing and its exponential moments.
Consequently by \eqref{eq:pr-uniform-one} and the bound on
$\mathsf B$,
\begin{align*}
 Z_{\rm phys}\,\mathbb E e^{c J(X)/\delta}
 &\le e^{c_\delta V/\delta+CV+C\epsilon V/\delta}
              \det(I-(1-\epsilon)P^2)^{-\dim E/2}.
\end{align*}
Indeed the Gaussian integral of $e^{\|X\|^2/(2\delta)}$
gives the determinant on scalar spatial functions. For fixed
$\epsilon>0$, its negative log per volume converges to
\[
 \int_{\mathbb R^3}-\log(1-(1-\epsilon)\widehat P(p)^2)
                                     \,\frac{dp}{(2\pi)^3}.
\]
This is bounded uniformly in $\epsilon$, since at $\epsilon=0$
there is only an integrable logarithmic singularity at zero
and the tail decays rapidly. Also $\log Z_{\rm phys}\ge F_0(m_n)$
since the constant input gives a nonpositive exponent.
Take the volume limit first, using the empty collar argument of
Section~\ref{subsec:palt-homogeneous}, then let $\epsilon\downarrow0$.
This gives $|\delta p(0)-c_\delta|\le C\delta$, hence
\eqref{eq:pr-trimer} by \eqref{eq:pr-triangle}.

To bound the costs in a stationary Gibbs state, embed its restriction
to a cube in the torus, filling a collar of fixed width with the
empty configuration. Take the width larger than all interaction
and observation ranges. For any admissible exterior the embedded
conditional law is dominated by the torus law times
$\exp(O_\delta(V^{2/3}))$. Indeed its normalizing denominator is at
least the free partition function on a cube reduced by one further
collar. The torus partition is at most this free partition times
the ideal partition of both collars. Use the same independent
noise law in both measures. Jensen's inequality and the exponential
estimate then bound the expected $J(X)$ in the embedded law by
$C(\delta+\epsilon)V+O_\delta(V^{2/3})$, using
\eqref{eq:pr-uniform-one} for the lower bound on $\log Z_{\rm phys}$
and the determinant estimate for sufficiently large $V$ at fixed
$\epsilon$. Average over exteriors. Outside a strip of fixed width
each local cost has its stationary expectation. Dropping the strip
by nonnegativity and sending $V\to\infty$ gives
\[
 \mathbb E\left[d_{P,0}(X)+\operatorname{dist}(X(0),\mathcal M)^2\right]
                                  \le C(\delta+\epsilon).
\]
Take $\epsilon\downarrow0$ by mean-square convergence at fixed points.

Replace $\mathsf B$ by $\mathsf B_{\rm raw}=P m_{\rm raw}(\eta)$
using all rods. We have
\begin{equation}\label{eq:pr-rawLtwo}
 \mathbb E|\mathsf B(0)-\mathsf B_{\rm raw}(0)|^2\le C e^{-c/\delta}
\end{equation}
by the local net estimate for crowding under the physical
insertion bound and the polynomial packing bound. Thus the same
estimate with right side $C\delta$ on the two costs holds for
\begin{equation}\label{eq:pr-raw-observation}
 v=P\mathsf B_{\rm raw}+\sqrt\delta\,\xi,\qquad X=Pv .
\end{equation}
By stationarity the Fourier inequality used after
\eqref{eq:pr-one-patch} holds also for expected increments with
$D_P$ replaced by $\mathbb E d_{P,0}$. Indeed integrate
$|e^{ip\cdot y}-1|^2\le C(1+|y|^2)(1-\widehat P(p)^2)$
against the trace spectral measure of $X$. Choose $n=n(v)$
by taking a measurable nearest point on $\mathcal M$ to $X(0)$.
Such a choice can be made, for example, by successive subdivisions
of a finite cover by compact chart rectangles, always retaining
the first subrectangle still attaining the minimum.
We obtain
\begin{equation}\label{eq:pr-one-v}
       \mathbb E|X(y)-m_n|^2\le C\delta(1+|y|^2).
\end{equation}

\subsection{The conditional gas and the physical tests}

The transfer applies to any line $n$ measurable in $v$ with
\begin{equation}\label{eq:pr-one-moment}
       \mathbb E|X(y)-m_n|^2\le C\delta\,b(y),
\end{equation}
where $b(y)=1+|y|^2$ or $b(y)=1$.

For a pose $Y=(y,u)$ let
\[
  G_X(Y)= b_N(u)\cdot (LP_0 P X)(y,u).
\]
Conditionally on $v$ the rods obey the specifications of the
stabilized gas with activities
\begin{equation}\label{eq:pr-posterior}
        a_X(Y)=\lambda\exp\{G_X(Y)-\delta T(Y,Y)/2\},
\end{equation}
in the scaled convention. Indeed fix the exterior of a bounded
region. Each interior configuration adds a compactly supported
smooth function to the exterior contribution to the mean of $v$.
The Gaussian likelihood ratio against the empty interior uses
only this bounded support. Its log has linear term
$\delta^{-1}(X,\mathsf B_{\rm raw})$ on the interior rods,
minus the quadratic of their contribution to $P\mathsf B_{\rm raw}$
and the cross term with the exterior, all with coefficient
$\delta^{-1}$ and pair factor $1/2$ on the square. This gives
exactly the pair energy of Section~\ref{sec:pure-audit} and
the diagonal in \eqref{eq:pr-posterior}.

For the comparison with a capped gas use $X_{\rm c}=\chi(|X|/H)X$,
applying the cutoff of Section~\ref{sec:pure-delete} directly to
$X$. Uniformly over unit spatial cubes $C$ and poses $Y$,
\begin{equation}\label{eq:pr-obs-cut}
 \Pr\{\sup_C |X|>H\}\le C_1 e^{-c/\delta},\qquad
 \mathbb E\exp(t|G_X(Y)|)\le C_t\quad(t>0\ \text{fixed}).
\end{equation}
For the contribution of the rods to the first bound, with
probability $1-C e^{-c/\delta}$ there is no crowded ball
in a fixed enlargement of $C$ by the net estimate for
\eqref{eq:pr-rawLtwo}. The deterministic bound
\eqref{eq:pure-delete-unif} then applies throughout the
required patch. For the smoothed noise use the embedding of
$H^2(C)$ into $L^\infty(C)$. The covariance of $P\xi$ in the
former Hilbert space has bounded trace, by smoothness of the
fixed kernel. Its squared norm has a finite exponential
moment at some positive parameter, by diagonalization.
The second bound follows from the Gaussian exponential moment
and the bound on the absolute contribution per rod by $C\delta$
within a fixed radius. In fact for the count $N_0$ there the
factorial moment bound gives
$\mathbb E\exp(t C\delta N_0)\le
 \exp\{C'\delta^{-1}(e^{t C\delta}-1)\}$. All radii here are
fixed independently of the diameter.

Let $R_y(u)$ be the conditional scaled intensity given $v$,
using the insertion version $a_X(Y)\mathbb E[U_Y\mid v]$.
It is jointly stationary with $v$. Indeed, for each fixed shift
the translated conditional law is a version after translating
$v$, and the insertion formula is covariant at every pose.
Thus $\mathbb E R_y(u)=\bar f(u)$ for almost every $u$, where
$\delta\,\mathbb E N(dy,du)=\bar f(u)\,dy\,d\sigma(u)$.

Periodize $X$ from a cube of side $4R_{\rm loc}$ centered at $x$,
where $R_{\rm loc}=C_2\log(1/\delta)$. Write $r_X^{\rm loc}$ for
the actual scaled intensity on this torus with activity
\eqref{eq:pr-posterior} evaluated at $X_{\rm c}$. It is bounded
above and away from zero by the cap and \eqref{eq:pure-cavity}.
Uniformly for $y$ within any fixed distance of $x$,
\begin{equation}\label{eq:pr-conditional}
 \mathbb E|r_X^{\rm loc}(y,u)-R_y(u)|^2\le C\delta^4,\qquad
 |\mathbb E r_X^{\rm loc}(y,u)-\bar f(u)|\le C\delta^2
\end{equation}
up to angular null sets. Indeed off the event of clipping on
the larger cube the activities agree on its concentric cube of
half the side. Condition on arbitrary admissible exteriors in
the two laws. Their induced activities are capped and agree
except in a fixed-width boundary collar. By \eqref{eq:pure-TV}
the laws on the required neighborhood, including the support
of $U_Y$, differ in total variation by at most
$C\delta^{-1}R_{\rm loc}^3 e^{-cR_{\rm loc}}$. This bound persists
after averaging the exteriors. Increase $C_2$ to make it smaller
than any required power. On the exceptional event use $R_y(u)\le
a_X(Y)$ and the fourth moment from \eqref{eq:pr-obs-cut} against
the exponentially small probability. This gives the first bound,
and Cauchy--Schwarz gives the second.

We also have, uniformly in the same neighborhood,
\begin{equation}\label{eq:pr-rvar}
          \mathbb E |r_X^{\rm loc}(y,u)-f_n(u)|^2\le C\delta\, b(x) .
\end{equation}
Put $q=\log(r_X^{\rm loc}/f_n)$ and $d=(r_X^{\rm loc}-f_n)/q$ with the continuous
value at equality. The constant input $m_n$ gives
$G_{m_n}=C_N f_n$. Subtracting the homogeneous equation gives
\[
 (I+\mathsf F_\delta d)q
     =G_{X_{\rm c}}-G_{m_n}+O(\delta\log(e/\delta)).
\]
Indeed $(\mathsf F_\delta-\mathsf F)f_n=O(\delta)$ uniformly
by \eqref{eq:palt-lip}, and the cavity error has the stated
size. Use \eqref{eq:palt-inverse} at $p=\infty$ with
weight $e^{-c\operatorname{dist}(y,x)}$ for torus distance.
The weighted sup norm of the source difference alone is
bounded by
\[
 C\left(\int e^{-2c\operatorname{dist}(y,x)}
                   |X(y)-m_n|^2\,dy\right)^{1/2}.
\]
This follows from the Lipschitz cap fixing $m_n$, bounded
range and convolution by a fixed smooth kernel. By
\eqref{eq:pr-one-moment} the expectation of its square is
$O(\delta\,b(x))$, uniformly in $R_{\rm loc}$, by integrating on the
cube centered at $x$. Both log densities are bounded
and $0\le d\le M$, proving \eqref{eq:pr-rvar}.

We claim that, jointly under the original rods and the white
noise in \eqref{eq:pr-raw-observation},
\begin{equation}\label{eq:pr-actual-test}
                 \mathbb E|Z_U(x)-z_U(n)|^2\le C_U\delta\, b(x).
\end{equation}
Given $v$ the line $n$ is fixed. First use the capped torus.
The mean is the integral of $U(x-y,u)r_X^{\rm loc}(y,u)$, whose difference
from $z_U(n)$ has squared expectation bounded by the right hand
side by \eqref{eq:pr-rvar} and Cauchy--Schwarz. For the variance
use the Poincar\'e inequality of Section~\ref{subsec:pure-gap}.
The add-one difference is $\delta U$ and the birth rate is at
most $M/\delta$, giving a bound $C_U\delta$.
To transfer this estimate, the same exterior comparison as for
\eqref{eq:pr-conditional} applies to the whole bounded test
region. Its total variation cost is smaller than any prescribed
power of $\delta$ by increasing $C_2$. The exceptional probability
is exponentially small. In both laws the square of the test
is bounded by a fixed polynomial in $\delta^{-1}$ by hard packing.
This proves \eqref{eq:pr-actual-test}.

Finally take $n$ from \eqref{eq:pr-one-v}, center $C_R$ at the
origin and integrate \eqref{eq:pr-actual-test} over that cube.
The pointwise infimum over constant axes inside the expectation
removes the dependence on the auxiliary noise. This proves
\eqref{eq:pr-box} and Proposition~\ref{prop:pr-one}.

\subsection{The order parameter measured in one neighborhood}
\label{subsec:pr-intrinsic}

The axis measured from the rods differs from the local
auxiliary director by $O(\sqrt\delta)$ in root mean square.
Using the preceding estimates in this appendix we show that
the resulting error in the mean order parameter is $O(\delta)$.
Fix a bounded, even, compactly supported spatial probability
density $\psi$. Let
\[
   T_\psi=\delta\sum_i\psi(x_i)Q(u_i),\qquad
   \widehat n=\text{a top eigenline of }T_\psi .
\]
Resolve ties by a measurable rule. On angular functions put
\[
 V_n=H_n^\dagger\mathcal C_1(f_n),\qquad
 \mathcal Q V_n=\beta_1 Q(n),\qquad
 t_*=\delta\log(1/\delta).
\]
Here $H_n=M_{1/f_n}+B$ is the homogeneous angular Hessian,
$B(u,w)=2|u\times w|$, and the dagger is the inverse on the
orthogonal complement of the kernel and zero on the kernel.
The forcing is invariant under the stabilizer of the line,
so is orthogonal to the tangents. Its inverse is invariant
under that stabilizer as well.

\begin{proposition}\label{prop:pr-intrinsic}
Under the assumptions of Proposition~\ref{prop:pr-one}, in
every stationary Gibbs state,
\begin{align}
 \tfrac32\mathbb E\lambda_{\max}(T_\psi)
            &=\beta_\lambda-t_*\beta_1+O_{\lambda,\psi}(\delta),
                                       \label{eq:pr-intrinsic}\\
 \bar f&=\mathbb E[f_{\widehat n}-t_*V_{\widehat n}]
                     +O_{\lambda,\psi}(\delta)
                        \quad\text{in }L^\infty(d\sigma).
                                       \label{eq:pr-uncond}
\end{align}
Here $\bar f$ is the scaled one-particle density. No
ergodicity or choice of a phase is required.
\end{proposition}

\begin{proof}
Use the raw observation of \eqref{eq:pr-raw-observation}.
Let $n_x$ be a top eigenline of $\mathfrak q X(x)$ with a
fixed measurable tie rule, and put $n=n_0$ in this proof.
Near $\mathcal M$ this is the smooth selector of
\eqref{eq:rg-retraction}. Its error in reconstructing $X(x)$
is at most a constant times the distance to $\mathcal M$,
also off the tube by boundedness of the orbit. Thus
\eqref{eq:pr-one-v} holds for this choice as well. On every
fixed range of displacements,
\[
 \mathbb E\operatorname{dist}(n_x,n)^2\le C\delta,
          \qquad\mathbb E|T_\psi-\beta_\lambda Q(n)|^2\le C\delta .
\]
Use the orbit chord bound and \eqref{eq:pr-actual-test} respectively.
All distances between lines can be taken to be the norms of
the differences of their orthogonal projections.

Put $d_x(u)=R_x(u)-f_{n_x}(u)$. By \eqref{eq:pr-conditional},
\eqref{eq:pr-rvar} and the line increment bound,
$\mathbb E|d_x(u)|^2\le C\delta$ for $x$ in any fixed neighborhood
of zero. At zero itself use the comparison torus centered there.
The estimates at each prescribed spatial point follow also from
continuity of the torus intensity in the inserted pose, by the
continuous source and the zero probability of a contact at a fixed
pose. For the conditional intensity the same assertion at each
fixed pose holds almost surely by disintegrating the null contact
event and using local finiteness.

\paragraph{Moving the reference point.}
Consider angular tests $h_n(u)$ with
\begin{equation}\label{eq:pr-env}
    \sup_n|h_n(u)|+\operatorname{Lip}_n h_n(u)\le a(u),
       \qquad \int a\,d\sigma\le C .
\end{equation}
Here the Lipschitz constant concerns only the line variable.
For the even finite-range kernel $K=\mathsf F_\delta$ or $T$
write $K^{\rm ang}(u,w)=\int K(z;u,w)\,dz$ for its spatial
integral, with $T$ the compensating pair kernel. We have
\begin{equation}\label{eq:pr-exchange}
 \mathbb E\langle h_n,(K R)(0)\rangle
           =\mathbb E\langle h_n,K^{\rm ang}R_0\rangle+O(\delta).
\end{equation}
Indeed, at fixed $z,u,w$ first consider $d_z(w)$ in $R_z(w)$.
In the expectation paired with $h_n(u)$ change $h_n(u)$
to $h_{n_z}(u)$ at cost $C\delta a(u)$ by Cauchy--Schwarz.
Translate back to zero. For the remaining term use the
evenness in $z$. Averaging a displacement with its negative
gives the exact identity
\begin{align*}
 &\tfrac12\sum_{\pm}
 \mathbb E\big[h_n(u)(f_{n_{\pm z}}(w)-f_n(w))\big]\\
 &\hspace{10mm}
 =\tfrac12\mathbb E\big[(h_n(u)-h_{n_z}(u))
                                     (f_{n_z}(w)-f_n(w))\big].
\end{align*}
This costs $C\delta a(u)$. The spatial integrals of the two
kernels at every pair of axes are bounded, by the prism
estimate and the fixed soft kernel. This proves
\eqref{eq:pr-exchange}. Exactly the same argument with one
mark, taking $w=u$, applies to a spatial probability smoothing
which is even, of fixed bounded range, and may depend on $u$.

\paragraph{The averaged insertion equation.}
We claim
\begin{equation}\label{eq:pr-cancel}
  \mathbb E\langle h_n,H_n d_0\rangle
       =-t_*\,\mathbb E\langle h_n,\mathcal C_1(f_n)\rangle
                                      +O(\delta).
\end{equation}
Apply \eqref{eq:pr-strength} to the capped torus at zero.
Expand $\log r_X^{\rm loc}$ about $f_n$. The expected absolute
remainder is $O(\delta)$ by \eqref{eq:pr-rvar} and the positive
lower bounds. Use \eqref{eq:pr-conditional} to replace the torus
intensity by $R$ in all linear terms. In the triangle derivative
replace both factors by $f_n$, with expected absolute error at
most $C\sqrt\delta\,\delta\ell_\delta$ by the triangle row bound.
Use \eqref{eq:pr-triangle} uniformly in $n$. The diagonal costs
$O(\delta)$ and the cap in $G_X$ can be dropped by
\eqref{eq:pr-obs-cut}. All bounds hold against \eqref{eq:pr-env}
by integration.

The rod part of $G_X$ is exactly $T(\delta N)$ by
\eqref{eq:pr-raw-observation}. Against the $v$-measurable
$h_n$ its expectation is that of $TR$. The noise part has
root mean square $O(\sqrt\delta)$ and its pairing has mean
$O(\delta)$. Indeed evaluate the selector instead on the
noise-free part of $X(0)$. The line changes by $O(\sqrt\delta)$
in root mean square, by smoothness on the tube and the
$O(\delta)$ probability of leaving it. After this replacement
the test is independent of the centered noise.

Consequently, writing both spatial terms at zero,
\[
 \mathbb E\Big\langle h_n,\log(f_n/\lambda)+d_0/f_n+
                   [(\mathsf F_\delta-T)R](0)\Big\rangle
   =-t_*\mathbb E\langle h_n,\mathcal C_1(f_n)\rangle+O(\delta).
\]
By \eqref{eq:pr-exchange} we may use the spatially integrated
kernel on $R_0$. This kernel equals $B+O(\delta)$ uniformly in
the marks by the prism volume and the soft Taylor bound.
Subtract $\log(f_n/\lambda)+Bf_n=0$ to get \eqref{eq:pr-cancel}.

\paragraph{Eliminating the tangents.}
Let $b(n)$ be a tangent vector on the sphere with
$b(-n)=-b(n)$ and bounded Lipschitz norm. Define
$g_n^b(u)=b(n)\cdot Q(u)n$. By choice of $n$,
$b(n)\cdot\mathfrak q X(0)n=0$. The contribution from the
smoothed white noise is $O(\delta)$ in expectation by the
same replacement by the noise-free selector. The rod part
uses the even unit-mass convolution $P^3P_0 L$ on each
axis. Take conditional expectations given $v$ and use the
one-mark version of \eqref{eq:pr-exchange}. Since
$\langle g_n^b,f_n\rangle=0$, we get
\begin{equation}\label{eq:pr-tan}
 \mathbb E\langle g_n^b,d_0\rangle=O(\delta),\qquad
             \mathbb E[b(n)\cdot T_\psi n]=O(\delta).
\end{equation}
The second equality uses the same argument with spatial
convolution by $\psi$.

For any bounded test $g_n(u)$ satisfying \eqref{eq:pr-env},
choose $b(n)$ by
\[
       \beta_\lambda b(n)\cdot v
                  =\langle g_n,\tau_{n,v}\rangle,\qquad v\perp n .
\]
This field is odd and uniformly Lipschitz, since the tangents are
smooth with bounded derivatives at fixed $\lambda$. Then
$g_n-g_n^b$ is orthogonal to the tangents by
$\mathcal Q\tau_{n,v}=\beta_\lambda(vn^{\mathsf T}+nv^{\mathsf T})$.
The test $h_n=H_n^\dagger(g_n-g_n^b)$ satisfies \eqref{eq:pr-env}
with a changed constant independent of the sup norm of $g$.

Here is a check of the last assertion. The inverse is bounded
on $L^2$ by the spectral gap and depends smoothly on $n$ in
operator norm by adding the smooth tangent projector to $H_n$
before inverting and subtracting that projector afterwards.
It is bounded on $L^\infty$ since
$H_n^\dagger z=f_n[(I-\mathsf P_n)z-B H_n^\dagger z]$, where
$\mathsf P_n$ projects onto the tangents and $B$ maps $L^2$
to $L^\infty$. The same argument for derivatives, or the inverse
identity for $H_n+\mathsf P_n$, gives a uniform Lipschitz bound
on $L^\infty$. Self-adjointness gives both bounds on $L^1$ by
duality. Thus $h_n$ has bounded norm and Lipschitz constant
in $L^1$. Use $h_n=f_n(g_n-g_n^b-Bh_n)$ and the bound of
$B$ from $L^1$ to $L^\infty$ to obtain a pointwise envelope
$C(1+a(u))$ in \eqref{eq:pr-env}. These identities also supply
jointly measurable versions. In particular $V_n$ is bounded
and Lipschitz in $n$ in sup norm by the formula for
$\mathcal C_1$.

Combining \eqref{eq:pr-tan} and \eqref{eq:pr-cancel} gives
\[
 \mathbb E\langle g_n,R_0\rangle
     =\mathbb E\langle g_n,f_n-t_*V_n\rangle+O(\delta),
\]
since $\langle g_n^b,V_n\rangle=0$. Apply this first to
$g_n(u)=\tfrac32 n\cdot Q(u)n$. By the one-mark comparison
its left side equals $\tfrac32\mathbb E[n\cdot T_\psi n]+O(\delta)$.
This gives \eqref{eq:pr-intrinsic}, since the difference
between the top eigenvalue and that Rayleigh quotient is
$O(|T_\psi-\beta_\lambda Q(n)|^2)$ by the fixed eigenvalue
gap, enlarging the constant off a fixed neighborhood.

Taking $g_n=g$ independent of $n$, for any bounded test
of $L^1$ norm at most one, gives \eqref{eq:pr-uncond} with
$n$ in place of $\widehat n$. Indeed the average of $R_0$ is
$\bar f$ by stationarity. To make the last replacement take
any even $C^2$ function $J$ on the sphere. Perturbation of
the simple top eigenline at $\beta_\lambda Q(n)$ gives
\[
 J(\widehat n)-J(n)
   =\beta_\lambda^{-1}\nabla_{\mathbb S^2}J(n)\cdot T_\psi n
       +O\big(\|J\|_{C^2}|T_\psi-\beta_\lambda Q(n)|^2\big).
\]
This follows by differentiating the eigenvector equation and
projecting onto $n^\perp$. The bound extends outside the tube
by increasing the constant. The expectation of the first term
is $O(\delta\|J\|_{C^2})$ by \eqref{eq:pr-tan}. Apply the
formula to $J(n)=f_n(u)$ uniformly in $u$. In the term with
$t_*$ use just the Lipschitz bound on $V_n$ and the root
mean square line error $O(\sqrt\delta)$ from the same gap.
This proves \eqref{eq:pr-uncond}.
\end{proof}

\subsection{Sign of the first correction at high activity}
\label{subsec:pr-sign}

The sign of the correction to the tensor does not follow
from the positivity of $\mathcal C_1$. We determine it by
pairing with the dilation of the limiting planar profile.

\begin{proposition}\label{prop:pr-sign}
Write $m_1=\int V_n\,d\sigma$. With $\mathcal C$ as in
Proposition~\ref{prop:pr-one} and $\beta_1$ as in
Proposition~\ref{prop:pr-intrinsic}, as $\lambda\to\infty$,
\[
     \lambda^{-2/3}\mathcal C(f_n)\ \longrightarrow\
           C_{\rm pl}(q)\in(0,\infty),\qquad
     \frac{m_1}{\mathcal C(f_n)}\longrightarrow \frac23,\qquad
     \frac{\beta_1}{\mathcal C(f_n)}\longrightarrow \frac23.
\]
In particular for every sufficiently large fixed $\lambda$
the first correction to the mean largest eigenvalue in
\eqref{eq:pr-intrinsic} is strictly negative. Here we measure
the tensor per unit volume in scaled units.
\end{proposition}

\begin{proof}
Return to the chart of \eqref{eq:pure-rescale} with $t=\lambda^{1/3}$
and $n=e_3$. Use the centered radial limiting profile $q$ from
\eqref{eq:pure-plane}. For $x\ne y$ write
$d_{xy}=|y-x|$ and $e_{xy}=(y-x)/d_{xy}$. Define
\[
 D_g(x)=8\int_{\mathbb R^2}g(y)
       \int_{\mathbb R}g(x+s e_{xy})|s|\,|s-d_{xy}|\,ds\,dy,
 \qquad C_{\rm pl}(g)=\tfrac13\int g D_g .
\]
We first check that, for every fixed $x$,
\begin{equation}\label{eq:pr-circle}
 D_t(x):=t^{-1}\mathcal C_1(f_n)(u_t(x))\longrightarrow D_q(x),
 \qquad |D_t(x)|\le C(1+|x|)^2,\quad x\in E_t .
\end{equation}

Use $w=u_t(y)$, so that $f_n(w)d\sigma(w)=tq_t(y)\,dy$.
For the inner circle use
\[
 v(s)=\cos(s/t)u_t(x)+\sin(s/t)a_t,\quad
 -\pi t/2\le s<\pi t/2 ,
\]
where $a_t$ is the unit vector toward $w$ in the tangent
plane at $u_t(x)$, obtained by projecting $w$ onto that plane
and normalizing. Evenness gives measure $ds/(\pi t)$.
For fixed $x,y,s$ with $x\ne y$ the chart coordinate of $v(s)$
converges to $x+s e_{xy}$, and $t$ times its two sine distances
converge to $|s|$ and $|s-d_{xy}|$. Its density divided by $t^3$
tends to $2\pi q(x+s e_{xy})$. This accounts for the factor
eight.

For domination put $b(v)=|v\times n|$. The two sine distances
are bounded by $b(v)+|x|/t$ and $b(v)+|y|/t$. By
\eqref{eq:pure-cap}, $f_n(v)\le Ct^3 e^{-ct b(v)}$. Thus in
the $ds$ integral the absolute integrand is bounded by
\[
 C(1+|x|)(1+|y|)\exp(-ct b(v)/2).
\]
For fixed $x$ use $tb(v)\ge 2|s|/\pi-|x|$ and the exponential
bound on $q_t(y)$ to pass to the limit. Uniformly in the circle,
the integral of the last exponential over $ds$ is bounded.
Indeed, measured from a point closest to $n$ on the circle,
$b(v)$ dominates the absolute sine of the circle angle,
since the norm of the projection of $n$ onto the plane is
at most one. This proves \eqref{eq:pr-circle} and
$t^{-2}\mathcal C(f_n)\to C_{\rm pl}(q)>0$.

The first variation of $C_{\rm pl}(g)$ at $q$ in the
direction $w_0=3q+x\cdot\nabla q$ is $\int w_0 D_q$.
To see the symmetry directly replace the two occurrences
of $g$ in $D_g$ by $g_2,g_3$, in that order, and pair with $g_1$.
Write $e=(\cos\theta,\sin\theta)$ and $x_a=z e^\perp+a e$.
Use $x=x_a$, $y=x_b$ with $b>a$ and $c=a+s$. Polar
coordinates of $y-x$ give $dx\,dy\,ds=(b-a)\,dz\,da\,db\,dc\,d\theta$.
Reversing $e$ and all four scalar signs exchanges the two
half-domains without changing any spatial point. The pairing
therefore equals
\[
 4\int_0^{2\pi}\!\int_{\mathbb R^4}
    |(b-a)(c-a)(c-b)|\,g_1(x_a)g_2(x_b)g_3(x_c)
                           \,dz\,da\,db\,dc\,d\theta .
\]
This expression is symmetric and absolutely convergent
for functions of exponential decay.
Dilation gives $C_{\rm pl}(a^3 q(a\,\cdot))=a^2 C_{\rm pl}(q)$
by a change of variables. Differentiation at one uses the same
exponential domination, with polynomial factors. Thus
\begin{equation}\label{eq:pr-cdil}
                 \int w_0 D_q=2 C_{\rm pl}(q).
\end{equation}

It remains to pass the inverse Hessian to this pairing.
Define $v_t$ by $V_n(u_t(x))=2\pi t^4 v_t(x)/j_t(x)$.
The equation $H_n V_n=\mathcal C_1(f_n)$ becomes
\[
       v_t/q_t+2 W_t v_t=D_t .
\]
Here $W_t$ acts by integration in $dy$. Both the solution
and the forcing are radial, by invariance under the axis
stabilizer. In $L^2(dx)$ coordinates $v_t/\sqrt{q_t}$, extend
the compact part of the operator by zero off the disk.
On radial functions the resulting identity plus compact
operator is bounded below uniformly by the centered gap of
Section~\ref{sec:pure-orbit}. The radial subspace is centered
for every $t$. Its operators converge in norm there, and
$\sqrt{q_t} D_t$ converges in $L^2$ by \eqref{eq:pr-circle},
extending by zero. Thus $v_t/\sqrt{q_t}$ converges in $L^2$
to $v/\sqrt q$ with $v/q+2W*v=D_q$. In particular the integrals
of $v_t$ converge to that of $v$, also when multiplied by
$\tfrac32((u_t(x)\cdot n)^2-1/3)$, since these bounded
multipliers converge pointwise to one. These two integrals are
exactly $t^{-2}m_1$ and $t^{-2}\beta_1$. Finally the dilation
identity $w_0/q+2W*w_0=3$ of Section~\ref{sec:pure-orbit}
and self-adjointness give
\[
       3\int v=\int w_0 D_q=2C_{\rm pl}(q)
\]
by \eqref{eq:pr-cdil}. This proves the limits.
\end{proof}

There is also an exact check on the density coefficient,
\[
         m_1=\frac{d}{d\log\lambda}\mathcal C(f_n).
\]
Indeed, keeping the axis fixed, the Euler equation on
stabilizer-invariant continuous functions has invertible
derivative $H_n$. The $L^2$ inverse on the invariant subspace
preserves continuous functions and is bounded in sup norm
by the same argument as in Proposition~\ref{prop:pr-intrinsic}.
The minimizing branch is continuous there by compactness
in \eqref{eq:pure-EL} and uniqueness at fixed principal axis.
The implicit function theorem gives
$H_n\,\partial_{\log\lambda} f_n=1$.
Pair with $V_n$, using that $\mathcal C_1(f_n)$ is the
gradient of $\mathcal C$ by \eqref{eq:pr-triangle} and
polarization of the symmetric three-rod integral.
This check does not differentiate an asymptotic remainder.

\section{The one-particle angular distribution}\label{sec:pr-profile}

The local estimate of Appendix~\ref{sec:pr-one} refers to a
director determined from the sample. Here we replace that
director by the fixed axis of a phase. We retain the notation
$\mathcal C_1,\mathcal C$ of that appendix.

Write $\bar f$ for the scaled physical intensity in a stationary
ergodic Gibbs state of director $n$,
\[
        \delta\,\mathbb E_\mu N(dx,du)=
                         \bar f(u)\,dx\,d\sigma(u).
\]
Here $N$ is the counting measure on poses. Existence and the
bound $0\le\bar f\le\lambda$ follow by insertion.

\begin{theorem}\label{thm:pr-profile}
At fixed sufficiently large $\lambda$, uniformly in the phase,
\begin{equation}\label{eq:pr-profile}
 \bar f= f_n-\delta\log(1/\delta)
                  H_n^{-1}\mathcal C_1(f_n)+O_\lambda(\delta)
                 \quad\text{in }L^\infty(d\sigma).
\end{equation}
Here $H_n=M_{1/f_n}+2T$ is the angular Hessian of
Proposition~\ref{prop:pure-orbit}, with inverse on the orthogonal
complement of its kernel. In particular integration against
$Q(u)$ gives, with the strictly positive coefficient of
Proposition~\ref{prop:pr-sign},
\[
 a_{\lambda,\delta}
   =\beta_\lambda-\delta\log(1/\delta)\beta_1+O_\lambda(\delta)
\]
for the order parameter of Theorem~\ref{thm:pure}.
\end{theorem}

There are two scales of error to separate. The fluctuations of
the local observations have variance $O(\delta)$ in the phase,
uniformly at small diameter. Triangles of nearly coplanar rods
give the larger correction of order $\delta\log(1/\delta)$.
We first prove the
variance estimate and then average a conditional insertion
equation, keeping the triangle.

\subsection{Variance at the first smoothing length}

Use coordinates of length $s_0$ and write
$\tau=s_0^3/\delta$, $A=P=Q$ in these units. Let
$\mathsf B=P m_{\rm raw}(\eta_{\rm g})$ be the original
bounded observation and write $\mathsf B_{\rm raw}$ for
$P m_{\rm raw}(\eta)$ using all particles. We will prove
\begin{equation}\label{eq:pr-thermal}
 \mathbb E_\mu |A^2\mathsf B_{\rm raw}(0)-m_n|^2\le C/\tau,
                 \qquad m_n=\mathcal B f_n .
\end{equation}
In \eqref{eq:pure-sharpvar} the cutoff on the stage may
depend on $\delta$. Here the constant must be uniform down to
stage zero. In particular we must cover the frequencies between
the first few widely separated smoothing lengths.

Take $0<\kappa<10^{-5}$ within all previous constraints.
Write $Y=A^2\mathsf B$ and measure momentum in units of $s_0^{-1}$.
The argument for \eqref{eq:pure-sharp} gives
\[
 \sigma_Y(0<|p|\le t)\le C\delta t\quad (0<t\le t_0),
 \qquad t_0=\tau^{-3\kappa}.
\]
Indeed the intervals of attainable dyadic logarithms there
overlap from depth three on. The next lower endpoint plus
$B_0$ is at most $B_0(1+0.62\kappa)^{j+1}$ and the current
upper endpoint plus $B_0$ is at least
$B_0(1+0.88\kappa)^j$ at depth $j$. The latter is larger
for $j\ge3$, and the lower endpoint at depth three is
at most $2\kappa B_0$. The extra $\kappa B_0$ absorbs all
fixed length factors and integer roundings. The smoothing of
$\mathsf B$ to $Y$ can only decrease spectral mass.

At $j=0$, \eqref{eq:stat-Y} with $d_A(p)=1-\widehat A(p)^2$ gives
$\int d_A\,d\sigma_Y\le C/\tau$. On $|p|>t_0$ we have
$d_A\ge c t_0^2$. Since the zero mode equals the mean by
ergodicity, and the limiting orbit differs from the first by
$O(\delta^{0.53})$, we have the preliminary estimate
\[
        \mathbb E|Y(0)-m_0(n)|^2\le C\tau^{-1+6\kappa},
\]
where $m_0$ is the normalized stage-zero center.

Apply the comparison of Section~\ref{subsec:pure-clt-entropy}
at stage zero with this bound. All inputs can now be tracked
uniformly at small diameter after the volume limit. In
\eqref{eq:pure-clt-second} one can use $C\tau^{6\kappa}$,
and in \eqref{eq:pure-clt-sparse} use
$C_*\tau^{-0.04+6\kappa}$. The entropy of the marked pattern
per volume is bounded by this last expression times
$C\log\tau$ by the binary entropy bound. In particular
the comparison gives
\[
 \limsup_{V\to\infty}V^{-1}
        D(\widetilde{\mathbb P}\mid\mathbb Q)\le C\tau^{-0.004}.
\]
Indeed the pressure discrepancy is $O(\tau^{-0.009})$ by
\eqref{eq:pure-clt-pressure}, the mass regulator costs
$O(\tau^{-0.005+6\kappa})$ and the marked contribution is
bounded by $C_*\tau^{-0.04+6\kappa}(\tau^{0.005}+\tau^{0.003})$.
These estimates use only bounds at the first scale, with
$C_*$ polynomial in $1+\log\tau$.

For $t_0\le l\le 1$ apply \eqref{eq:pure-clt-transport} with
$F$ the projection onto $l/2<|p|<2l$ followed by $A$.
From $M_D\ge I-A^2+\nu A^2$ we have $b_F\le Cl^{-2}$ and
$\limsup_{V\to\infty}V^{-1}\operatorname{Tr}(FC_DF^*)\le Cl$
uniformly in $D$, by integration of $\widehat A^2/d_A$ over
the band. Conditional expectation given the rods replaces
$Aw$ by $\sqrt\tau(Y-m_0(n))$ and decreases the second moment.
Indeed, twice the expected trace divided by $V$ plus
$4 b_F D(\widetilde{\mathbb P}\mid\mathbb Q)/V$ bounds $\tau$
times the expected band mass. Consequently
\[
 \sigma_Y(l/2<|p|<2l)
 \le C\tau^{-1}(l+\tau^{-0.004}l^{-2})
 \le C'\tau^{-1}l.
\]
For the volume limit, the expected spectral measures of the
embedded field converge weakly to the stationary measure.
Indeed their Fourier transforms converge at each displacement
by stationarity off a vanishing boundary fraction. Use the
open-set inequality for the band, which misses the constant mode.

Summing a geometric cover down to $t_0$ and using the bound
below $t_0$ gives $\sigma_Y(0<|p|\le l)\le C l/\tau$ up to
$l=1$. Above one use \eqref{eq:stat-Y}, since $d_A$ is bounded
away from zero there. The estimate on the mean and
\eqref{eq:pr-rawLtwo} now give \eqref{eq:pr-thermal}. Since
$\widehat A$ is bounded away from zero near the origin, this
also gives \eqref{eq:pure-sharp} for $\mathsf B$ up to a
physical cutoff independent of the diameter.

\subsection{From the measured axis to the phase axis}

In physical coordinates \eqref{eq:pr-thermal} implies
\eqref{eq:pr-one-moment} with $b=1$ in this phase, using
the raw observation \eqref{eq:pr-raw-observation} and the
deterministic line $n$. Hence by \eqref{eq:pr-actual-test}
\[
  \mathbb E|T_\psi-\beta_\lambda Q(n)|^2\le C\delta .
\]
In addition $\mathbb E T_\psi$ differs from a scalar multiple
of $Q(n)$ by at most $C e^{-c/\delta}$ by
\eqref{eq:pure-every}, \eqref{eq:pure-delete-physical} and
stationarity. In the Taylor formula for $J(\widehat n)$ at the end of
the proof of Proposition~\ref{prop:pr-intrinsic}, the expected linear term at this
fixed line is therefore exponentially small. The same estimates
as there give
\[
 \|\mathbb E f_{\widehat n}-f_n\|_\infty\le C\delta,\qquad
 \|\mathbb E V_{\widehat n}-V_n\|_\infty\le C\sqrt\delta .
\]
Substitution in \eqref{eq:pr-uncond} proves \eqref{eq:pr-profile}
without needing the classification of stationary states.
\fi

\end{document}